%% file: main.tex
\documentclass[11pt]{article}

\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools}
\usepackage{thmtools}
\makeatletter
\@ifundefined{newcounteralias}{}{%
  \renewcommand\thmt@autorefsetup{%
    \@xa\def\csname\thmt@envname autorefname\@xa\endcsname
      \@xa{\thmt@thmname}%
  }%
}
\IfFormatAtLeastTF{2024-11-01}{
  \renewcommand*\@addtoreset[2]{%
    \bgroup
      \edef\aliasctr@@truelist{\aliasctr@follow{#2}}%
      \let\@elt\relax
      \expandafter\@cons\aliasctr@@truelist{{#1}}%
    \egroup
    \expandafter\xdef\csname theH#1\endcsname{%
      \expandafter\noexpand\csname theH#2\endcsname.%
      \noexpand\the\noexpand\value{#1}}%
  }
}{}
\makeatother
\usepackage{thm-restate}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[tt=false, type1=true]{libertine}
\usepackage[varqu]{zi4}
\usepackage[libertine]{newtxmath}
\usepackage[margin=1in]{geometry}
\usepackage{microtype,parskip}
\usepackage{placeins}
\usepackage{float}

\usepackage{graphicx,xcolor}
\usepackage{booktabs,array,multirow,tabularx}
\usepackage{enumitem}
\setlist{topsep=4pt,itemsep=2pt,parsep=1pt}

\usepackage[ruled,vlined]{algorithm2e}
\SetKwInput{KwIn}{Input}
\SetKwInput{KwOut}{Output}
\SetKwInput{KwRequire}{Requires}
\SetKw{Return}{return}
\SetAlgoNoLine
\DontPrintSemicolon
\LinesNumbered
\SetKwComment{Comment}{\textcolor{blue}{// }}{}

\usepackage{subcaption}
\definecolor{ForestGreen}{rgb}{0.1333,0.5451,0.1333}
\definecolor{DarkRed}{rgb}{0.65,0,0}
\usepackage[bookmarks]{hyperref}
\hypersetup{
    colorlinks=true,
    linkcolor=DarkRed,
    filecolor=magenta,
    urlcolor=cyan,
    citecolor=ForestGreen,
    linktocpage=true,
    bookmarksopen=true,
    bookmarksnumbered=true,
    pdftitle={Perfect-Graph Recognition in O(n^{4+eps}) Time},
    pdfauthor={MohammadTaghi Hajiaghayi, Mahdi JafariRaviz}
}
\usepackage[nameinlink]{cleveref}
\usepackage{csquotes}
\usepackage[style=alphabetic,natbib=true,maxalphanames=3,minalphanames=3,maxbibnames=99,maxcitenames=3]{biblatex}
\usepackage{xspace,nicefrac}
\usepackage{needspace,xurl}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,fit,backgrounds,shapes.geometric}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\AddToHook{cmd/appendix/before}{\crefalias{section}{appendix}\crefalias{subsection}{appendix}}
\crefname{algocf}{algorithm}{algorithms}
\Crefname{algocf}{Algorithm}{Algorithms}
\crefname{claim}{claim}{claims}
\Crefname{claim}{Claim}{Claims}
\crefname{observation}{observation}{observations}
\Crefname{observation}{Observation}{Observations}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\len}{len}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diam}{diam}

\newcommand{\tO}{\widetilde{O}}
\newcommand{\eps}{\varepsilon}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\ind}[1]{\mathbf{1}_{#1}}

\title{Perfect-Graph Recognition in $O(n^{4+\varepsilon})$ Time}
\author{
MohammadTaghi Hajiaghayi\thanks{University of Maryland. Email: \texttt{hajiaghayi@gmail.com}.}
\qquad
Mahdi JafariRaviz\thanks{University of Maryland. Email: \texttt{mahdijafariraviz@gmail.com}.}
}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A graph is \emph{perfect} if in every induced subgraph the chromatic number equals the size of a largest clique. By the strong perfect graph theorem, a graph is perfect if and only if neither the graph nor its complement contains an \emph{odd hole} (an induced cycle of odd length at least five). The best previously known recognition algorithm runs in $O(n^7)$ time on $n$-vertex graphs.

We give a randomized word-RAM algorithm that recognizes $n$-vertex perfect graphs in $O_{c,\varepsilon}(n^{4+\varepsilon})$ worst-case time and space for every fixed $c,\varepsilon > 0$. It always accepts perfect graphs, and on every imperfect graph it rejects with probability at least $1-(n+2)^{-c}$ while outputting an odd hole in the graph or its complement. Powered by fast rectangular matrix multiplication, the algorithm runs four stages in both the graph and its complement: it eliminates odd holes of order at most nine in $\widetilde{O}(n^3)$ time via an $\mathbb{F}_2$ parity invariant, detects jewels by compressing region links and checking consistency along chains, detects great pyramids via a batched three-in-a-tree engine and random-prefix isolation, and finds a remaining shortest odd hole either from three consecutive heavy edges or by using priority cuts to isolate two disjoint major profiles.
\end{abstract}

\newpage
\tableofcontents
\newpage

\input{tex/01-introduction}
\input{tex/02-overview}
\input{tex/03-preliminaries}
\input{tex/04-small-obstructions}
\input{tex/05-jewels}
\input{tex/06-batched-tree-setup}
\input{tex/07-batched-tree-halving}
\input{tex/08-great-pyramids-structure}
\input{tex/09-great-pyramids-algorithm}
\input{tex/10-rims-and-heavy-edges}
\input{tex/11-cuts-compact-adjacent}
\input{tex/12-separated-and-completion}

\needspace{10\baselineskip}
\paragraph{AI Use Statement.}
This work resulted from extensive interaction between the authors and OpenAI Astra, with the authors providing suggestions and critically checking Astra's responses through iterative exchanges. OpenAI Astra was also used in writing and revising the manuscript through detailed prompts from the authors, with Gemini Argon assisting in some parts. The authors directed the process and evaluated the proposed ideas and arguments. Lean files formalizing the main theorem are available on GitHub at \url{https://github.com/mahdi-jfri/PerfectGraphRecognitionExp4}.

\clearpage
\printbibliography

\end{document}

%% file: tex/01-introduction.tex
\section{Introduction}\label{sec:intro}

A finite simple undirected graph $G$ is \emph{perfect} if, in every induced subgraph $H$ of $G$, the chromatic number equals the size of a largest clique. Berge~\cite{Berge1961} introduced perfect graphs in 1961 and formulated two conjectures about their structure. The weak conjecture, proved by Lov{\'a}sz~\cite{Lovasz1972}, states that the complement $\overline{G}$ of every perfect graph $G$ is also perfect. The strong conjecture, proved four decades later by Chudnovsky, Robertson, Seymour, and Thomas~\cite[Theorem~1.2]{CRST2006}, characterizes perfect graphs by forbidden induced cycles. A \emph{hole} is an induced cycle of length at least four, and an \emph{antihole} is a hole in the complement. A graph is \emph{Berge} if neither the graph nor its complement contains an odd hole. The strong perfect graph theorem states that a graph is perfect if and only if it is Berge.

Perfect graphs occupy a central place in combinatorial optimization. Gr{\"o}tschel, Lov{\'a}sz, and Schrijver~\cite{GLS1981,GLS1993} showed via the ellipsoid method that maximum clique, maximum independent set, minimum coloring, and minimum clique cover can all be solved in polynomial time on perfect graphs. Yet recognizing whether a given graph is perfect remained open for more than twenty years after those optimization algorithms. Following the proof of the strong perfect graph theorem, polynomial-time recognition was achieved first in $O(n^{18})$ time~\cite{CLV2003} and then in $O(n^9)$ time~\cite{CCLSV2005}, with later improvements lowering the running time to $O(n^8)$~\cite{LLT2020} and $O(n^7)$~\cite{ChiuLu2026}. In this paper, we bring the exponent of perfect-graph recognition down to four.

\subsection{Main result}

We design a randomized algorithm on a standard word RAM with $O(\log(n+2))$-bit words. When the input graph is imperfect, the algorithm does not merely report rejection: it returns an explicit odd hole in $G$ or $\overline{G}$ that is verified directly before the algorithm rejects.

\begin{restatable}[Perfect-graph recognition]{theorem}{thmMain}
\label{thm:main}
For every fixed $c, \eps > 0$, there is a randomized word-RAM algorithm that recognizes $n$-vertex perfect graphs in $O_{c,\eps}(n^{4+\eps})$ worst-case time and space. The algorithm always accepts every perfect graph. On every imperfect graph, with probability at least $1-(n+2)^{-c}$ it rejects and outputs an odd hole in the graph or its complement.
\end{restatable}

A rejection certificate specifies whether the cycle lies in $G$ or in $\overline{G}$ and lists its vertices in cyclic order. Before rejecting, the algorithm checks that the length is odd and at least five, that the vertices are distinct, and that every pair has the required adjacency or nonadjacency. No other step may authorize rejection. Because the verifier checks the certificate directly, perfect graphs are accepted with probability one, and every rejection is unconditionally certified~\cite{MMNS2011}.

The algorithm works by running four stages in both $G$ and $\overline{G}$: testing for odd holes of length at most nine, searching for jewels, searching for great pyramids, and cleaning a shortest odd hole by removing its major vertices. Only the first stage uses the assumption that both $G$ and $\overline{G}$ are odd-hole-free. Its algebraic parity invariant vanishes on every Berge graph of order $5$, $7$, or $9$, so a witness of order $7$ or $9$ guarantees an odd hole in either $G$ or $\overline{G}$, not necessarily in the side being scanned. Stages 2, 3, and 4 each operate on one side at a time (assuming small odd holes and jewels have been excluded on both sides where needed for complement arguments).

\subsection{Relation to previous work}

\paragraph{Recognizing perfect graphs and Berge graphs.}
A natural obstacle to finding odd holes is that forcing a prescribed vertex onto the cycle is hard: Bienstock~\cite{Bienstock1991} proved that deciding whether a graph contains an odd hole (or an even hole) passing through a given vertex is NP-complete. Algorithms must therefore exploit global structural properties of shortest odd holes or Berge graphs rather than fixing arbitrary vertices.

Using the structural decomposition developed for the strong perfect graph theorem~\cite{CRST2006}, Cornu{\'e}jols, Liu, and Vu{\v{s}}kovi{\'c}~\cite{CLV2003} gave the first polynomial-time algorithm to recognize perfect graphs, running in $O(n^{18})$ time. Chudnovsky, Cornu{\'e}jols, Liu, Seymour, and Vu{\v{s}}kovi{\'c}~\cite{CCLSV2005} simplified the approach to a direct search for forbidden configurations (jewels, pyramids, and configurations $T_1, T_2, T_3$) together with a cleaning procedure for shortest odd holes, obtaining an $O(n^9)$-time algorithm. As observed in~\cite{ChiuLaiLu2022}, implementing parts of that framework with fast square matrix multiplication gives $O(n^{6+\omega})$ time, where $\omega$ is the matrix multiplication exponent.

\paragraph{Odd holes, shortest odd holes, and three-in-a-tree.}
A separate line of work sought to detect an odd hole in a single graph without simultaneously excluding odd antiholes. A key structural primitive is the \emph{three-in-a-tree} problem: given a graph and three specified vertices, decide whether there is an induced tree containing all three. Chudnovsky and Seymour~\cite{CS2010} solved three-in-a-tree in $O(mn^2)$ time on an $n$-vertex, $m$-edge graph. Chudnovsky, Scott, Seymour, and Spirkl~\cite{CSSS2020} gave the first polynomial-time algorithm to detect an odd hole in $O(n^9)$ time.

Lai, Lu, and Thorup~\cite[Theorem~1.1]{LLT2020} achieved a major speedup by solving three-in-a-tree in $O(m \log^2 n)$ time through a stronger, more constructive strip characterization and dynamic graph data structures. Plugging this subroutine into odd-hole detection lowered both odd-hole detection and perfect-graph recognition to $O(n^8)$ time. Shortly thereafter, Chudnovsky, Scott, and Seymour~\cite{CSS2021} gave the first polynomial-time algorithm to find a \emph{shortest} odd hole in $O(n^{14})$ time. Their analysis established clean contact rules and metric isometry properties for shortest odd holes after excluding jewels and great pyramids. Our Stages 3 and 4 build directly on those structural lemmas. Most recently, Chiu and Lu~\cite{ChiuLu2026} (see also~\cite{ChiuLaiLu2022}) improved odd-hole detection and perfect-graph recognition to $O(n^7)$ time and shortest-odd-hole finding to $O(n^{13})$ time.

For comparison, recognizing \emph{even}-hole-free graphs followed a parallel trajectory: from $O(n^{40})$~\cite{CCKV2002} and $O(n^{31})$~\cite{CKS2005} down to $O(n^{11})$~\cite{ChangLu2015} and $O(n^9)$~\cite{LLT2020}, while finding a shortest even hole was solved in $O(n^{31})$ time by Cheong and Lu~\cite{CheongLu2022} and improved to $O(n^{23})$ time in~\cite{ChiuLaiLu2022}.

\paragraph{Rectangular matrix multiplication and batched graph primitives.}
Lowering perfect-graph recognition from $O(n^7)$ to $O(n^{4+\eps})$ requires both new structural reductions and batched algebraic primitives. Following recent progress on fast matrix multiplication~\cite{ADWXXZ2025}, Amanov, van den Berg, and Zuiddam~\cite[Theorem~1.2]{AVZ2026} proved over every field that multiplying an $n^a \times n^b$ matrix by an $n^b \times n^d$ matrix (with $a \ge b \ge d$) has exponent at most $\Psi(a,b,d)$, where $\Psi(a,b,d) = a+b$ whenever $d(a+b) \le ab$ and $\Psi(a,b,d) = (ab+ad+bd)^2/(4abd)$ otherwise. Two consequences drive our exponent-four bound:
\begin{itemize}
  \item Multiplying an $n^2 \times n$ matrix by an $n \times n^2$ matrix has exponent $\Psi(2,2,1) = 4$. This lets us evaluate arbitrary four-index neighborhood sums and build spanning forests for all $O(n^3)$ triple-indexed vertex masks simultaneously in $O_{c,\eps}(n^{4+\eps})$ time (using linear-sketch Bor{\r{u}}vka connectivity~\cite{AGM2012}).
  \item Multiplying an $n^p \times n$ matrix by an $n \times n$ matrix for $p \ge 1$ has exponent $m(p) = \Psi(p,1,1) = p + 1 + 1/(4p)$. At $p = 3$ this exceeds $4$ ($m(3) = 49/12$), so we cannot batch $n^3$ dense graphs directly. At $p = 2.9$, however, $m(2.9) = 3.9 + 1/11.6 < 3.987 < 4$, leaving room for batched Baswana--Sen spanners~\cite{BaswanaSen2007} and our parallel three-in-a-tree engine.
\end{itemize}
Our small-obstruction stage also uses color-coding~\cite{AYZ1995} over $\F_2$, and our batched three-in-a-tree engine adapts random-shift low-diameter decompositions~\cite{MPX2013} alongside the existential strip characterization of Lai, Lu, and Thorup~\cite{LLT2020}.

\subsection{Organization of the paper}

\Cref{sec:overview} gives an intuitive overview of all four stages and the main ideas behind the exponent-four bound. \Cref{sec:prelim} defines the computational model, certifying conventions, structural terminology, the four-stage reduction (\Cref{thm:stages}), and the shared algebraic and graph primitives used throughout the paper. \Cref{sec:small-obstructions} implements Stage~1 (odd holes and antiholes of order at most nine). \Cref{sec:jewels} implements Stage~2 (jewels). \Cref{sec:tree-setup,sec:tree-halving} build the batched three-in-a-tree engine and its pyramid corollaries. \Cref{sec:pyramid-structure,sec:pyramid-algorithm} implement Stage~3 (great pyramids). Finally, \Cref{sec:rims-heavy,sec:cuts-compact-adj,sec:separated-completion} implement Stage~4 (removing majors on a shortest odd hole) and complete the proof of \Cref{thm:main}.

%% file: tex/02-overview.tex
\section{Technical Overview}\label{sec:overview}

This section explains how the algorithm achieves exponent four ($O_{c,\eps}(n^{4+\eps})$ worst-case time and space) across all four stages. Each stage assumes that earlier stages returned no certificate in either $G$ or $\overline{G}$, and searches one side $F \in \{G, \overline{G}\}$ at a time. \Cref{fig:obstructions} depicts the three structural obstructions targeted after Stage~1.

\input{figures/obstructions}

\subsection{The algebraic backbone \texorpdfstring{(\Cref{sec:prelim})}{(Section 3)}}

Why did earlier perfect-graph recognition algorithms stall at $O(n^7)$ or higher? In Chudnovsky et al.~\cite{CCLSV2005,CSS2021} and later improvements~\cite{LLT2020,ChiuLu2026}, searching for jewels, pyramids, and cleanable shortest odd holes enumerates tuples of three to five vertices and runs a graph search (such as breadth-first search or three-in-a-tree) for each tuple. Even a three-vertex loop paired with an $O(n^2)$ dense graph search costs $O(n^5)$.

We replace per-tuple dense graph searches with two batched primitives built from the rectangular matrix multiplication bound $\Psi(a,b,d)$ of~\cite[Theorem~1.2]{AVZ2026}:
\begin{enumerate}
  \item \emph{Four-index operations at exponent four.} Because $\Psi(2,2,1) = 4$, multiplying an $n^2 \times n$ matrix by an $n \times n^2$ matrix runs at exponent four. This evaluates arbitrary four-index sums $\sum_j A(i,j) B_1(u,j) B_2(v,j) B_3(w,j)$ simultaneously for all $(i,u,v,w)$. Combined with dyadic random sampling (isolation) and Bor{\r{u}}vka merging over $\F_2$-sketched cut edges~\cite{AGM2012}, we compute spanning forests for all $O(n^3)$ triple-indexed masks $M_{uvw}(j) = B_1(u,j) B_2(v,j) B_3(w,j)$ at exponent four (\Cref{lem:triple-forests}).
  \item \emph{Batched operations on $\tO(n^p)$ graphs.} For $\tO(n^p)$ independent graphs ("rows") of order $O(n)$ obtained from $F$ by vertex deletions, type restrictions, bounded clique completions, and linear auxiliary edges, all neighborhood sums cost exponent $m(p) = \Psi(p,1,1) = p + 1 + 1/(4p)$. Using a batched Baswana--Sen clustering~\cite{BaswanaSen2007}, we build stretch-$(2k-1)$ spanners with $\tO(n^{1+1/k})$ edges per row at exponent $m(p+2/k)$ (\Cref{lem:spanner-batch}). We also answer sparse lists of simultaneous vertex deletions and single-vertex restoration queries across all rows at exponent $m(p)$ (\Cref{lem:simultaneous-restoration}). Whenever $p \le 2.9$, we have $m(p) < 3.987$, leaving positive slack below four.
\end{enumerate}

\subsection{Stage 1: Small odd holes and antiholes in \texorpdfstring{$\tO(n^3)$}{O(n^3)} time \texorpdfstring{(\Cref{sec:small-obstructions})}{(Section 4)}}

The structural lemmas for jewels, great pyramids, and rims require excluding odd holes of length $5$, $7$, and $9$ in both $G$ and $\overline{G}$. Brute-force search for a $9$-hole takes $O(n^9)$ time, and standard color-coding~\cite{AYZ1995} still struggles with the \emph{nonedge} constraints of an induced cycle.

We bypass nonedge constraints using an $\F_2$ parity invariant. For a graph $H$ of odd order $h \in \{5,7,9\}$, let $f(H) \in \F_2$ be the parity of the number of pairs $(C, D)$, where $C$ is an undirected Hamilton cycle of $H$ and $D$ is any noncrossing subset of chords of $C$ present in $H$ (including $D = \varnothing$). A hole $C_h$ has $f(C_h) = 1$, because it has one Hamilton cycle and no chords. Exhaustive computer verification over all Berge graphs of orders $5$, $7$, and $9$ ($33$, $906$, and $136{,}756$ isomorphism classes respectively) shows that $f(H) = 0$ whenever neither $H$ nor $\overline{H}$ contains an odd hole (\Cref{lem:finite-parity}).

Why is $f$ fast to detect? After randomly assigning $4$-bit colors and keeping $h$ color classes $V_1, \dots, V_h$, we evaluate the multilinear polynomial $\sum_{v_i \in V_i} f(F[\{v_1,\dots,v_h\}]) \prod_i X_{v_i}$ at a random bit assignment over $\F_2$. Each term $(C, D)$ specifies only \emph{required edges} forming a planar outerplanar graph (a polygon plus noncrossing chords), with no forbidden edges! Triangulating the polygon with unconstrained diagonals and clipping ears one by one reduces evaluating each pattern to ordinary $O(n^3)$ matrix multiplications. If the sum is $1$, binary search over the color classes isolates a single $h$-vertex witness with $f = 1$ in $O(\log n)$ evaluations, and direct inspection of its subsets in $G$ and $\overline{G}$ yields a checked odd hole or odd antihole.

\subsection{Stage 2: Jewels by comparing regions \texorpdfstring{(\Cref{sec:jewels})}{(Section 5)}}

A \emph{jewel} consists of an induced path $a, u, z, b$, a fifth vertex $y$ adjacent to $a$ and $b$, and an induced return path between $a$ and $b$ whose nonempty interior is anticomplete to $\{u, z, y\}$ (\Cref{fig:obstructions}(a)). Because Stage~1 excludes $5$-holes, $y$ must be adjacent to at least one of $u$ or $z$. Reversing the path if needed, we assume $yu \in E(F)$.

Fixing the nonadjacent anchor pair $(u, b)$ splits the remaining vertices into common neighbors $W = N(u) \cap N(b)$ (\emph{labels}), private neighbors $A = N(u) \setminus N[b]$ and $X = N(b) \setminus N[u]$ (\emph{ports}), and the nonneighborhood $D = V(F) \setminus (N[u] \cup N[b])$. For each label $v \in W$, define a \emph{$v$-region} as a connected component of $D - N(v)$. In a jewel, $y, z \in W$ disagree on $a \in A$, while the interior of the return path stays in $D - (N(y) \cup N(z))$ and reaches a port $x \in X$ nonadjacent to both $y$ and $z$. Thus the $y$-region $I$ and $z$-region $Z$ containing that interior are \emph{linked} at a vertex $s \in I \cap Z$ by $x$, disagree on $a$, and $Z$ is \emph{active} (some vertex of $A \setminus N(z)$ touches $Z$).

Testing all linked region pairs across all $O(n^2)$ anchor pairs $(u, b)$ directly would cost $O(n^5)$, since one pair $(u, b)$ can have $\Theta(n^3)$ linked region pairs. We compress all links into an $O(n^2)$-edge \emph{region graph} $\mathcal{G}_{u,b}$ per anchor pair:
\begin{enumerate}
  \item \emph{Batch precomputation.} Using \Cref{lem:triple-forests} and four-index sums at exponent four, we compute for all $(u, b)$ simultaneously all $v$-regions, all connected components of the bipartite nonadjacency graph $\mathcal{B}_s$ between labels avoiding $s$ and ports adjacent to $s$, and randomized fingerprints of each label's available ports $P_v(s)$ and $A$-contacts $B_v(s)$.
  \item \emph{Horizontal compression (\Cref{lem:horizontal}).} Within each component of $\mathcal{B}_s$, every active label must share the exact same port set $P_v(s)$ (else a certificate is recovered). We therefore replace all active-to-active links in that component by a star centered at one chosen active region. Every inactive label $y$ either is nonadjacent to that center with $P_y(s) = P_v(s)$ (added as a single star edge), or satisfies $I \subsetneq C_v(s)$ with $B_v(p) = \varnothing$ for all $p \in I$ (left isolated).
  \item \emph{Chain propagation (\Cref{thm:chain-consistency}).} Checking via fingerprints that $B_v(p)$ is constant across each component of $\mathcal{G}_{u,b}$ takes $\tO(n^2)$ time per anchor pair ($\tO(n^4)$ total). Any discrepancy produces a simple chain of linked regions where no two consecutive regions are inactive and every internal inactive label is nonadjacent to both neighbors' labels. Walking along this chain with a monotone stack of positive-class territories and gates recovers a checked odd hole or odd antihole in $O(n^4)$ time (run at most once, terminating the algorithm).
  \item \emph{The isolated inactive leftover (\Cref{lem:passive-edge}).} If a jewel's $y$-region $I$ was inactive and left isolated, an active label $v \in W$ has $I \subsetneq C_v$ and $va \in E(F)$. If $vx \notin E(F)$, then $C_v$ and $Z$ are two linked active regions disagreeing on $a$, already caught above. If $vx \in E(F)$, we obtain a \emph{passive-edge configuration} on edge $by$ with component $I$ of $V(F) \setminus (N[b] \cup N[y])$. Using our mark-before-recurse spanning tree (\Cref{lem:mark-tree}), whose tree-path chords all touch the at most two children of the path's highest vertex, we shortcut tree paths to induced paths $P$ in linear local time and test all of them simultaneously via fresh random weights and a single four-index parity sum at exponent four.
\end{enumerate}

\subsection{Stage 3: Batched three-in-a-tree and great pyramids \texorpdfstring{(\Cref{sec:tree-setup,sec:tree-halving,sec:pyramid-structure,sec:pyramid-algorithm})}{(Sections 6--9)}}

A \emph{pyramid} consists of a triangle (\emph{base}) and three induced paths (\emph{arms}) from a common apex to its three corners, with no other edges and at most one arm of length one. A \emph{rim} is a shortest odd hole in $F$. A pyramid is \emph{great} if two arms together with their base edge form a rim and the third arm is strictly shorter (\Cref{fig:obstructions}(b)). Deciding whether a fixed triangle is a pyramid base reduces to three-in-a-tree on a modified graph (\Cref{lem:base-tree}).

\paragraph{Batched three-in-a-tree (\Cref{sec:tree-setup,sec:tree-halving}).}
Running the $\tO(m)$ algorithm of Lai, Lu, and Thorup~\cite{LLT2020} independently on $\Theta(n^{2.9})$ dense graphs would cost $\tO(n^{4.9})$. Instead, we solve $\tO(n^p)$ three-in-a-tree instances ("charts") simultaneously in exponent $\max(3, m(p))$ (\Cref{cor:many-trees}), without porting their sequential data structures.

Our engine uses only the \emph{existential} structural certificate of negativity from~\cite[Theorem~3.1]{LLT2020}: every connected negative chart with three pendant terminals admits a \emph{weak strip decomposition} over a simple \emph{strong host} $J$ whose leaf-triangle augmentation is $3$-connected (\Cref{lem:strong-host}), whereas any valid weak strip decomposition unconditionally certifies negativity (\Cref{lem:peripheral,lem:finished}). Rather than searching for an induced tree directly, we learn the hidden host interfaces $I_q$ in parallel across all $\tO(n^p)$ charts:
\begin{itemize}
  \item \emph{Splitting.} Given currently known interfaces, we partition the labelled vertices into discrepancy and bridge classes (\Cref{lem:split-two-known}). If no class uses three or more labels, the chart is unconditionally negative (\Cref{lem:finished}). On a negative chart, large classes correspond to connected components of unknown host poles.
  \item \emph{Halving phases (\Cref{prop:halve-classes}).} In each large class graph, random-shift low-diameter clustering~\cite{MPX2013} combined with \Cref{lem:mark-tree} finds a balanced induced path $P$ whose radius-$O(\log n)$ ball cuts the class into components of at most half the size. We then learn all host poles in that ball using three row-cost primitives: learning an entire adjacent host layer (\Cref{lem:all-neighbours}), reading every unknown switch pole along a spoke-to-spoke induced path via randomized link sparsification and \Cref{lem:simultaneous-restoration} (\Cref{lem:all-switches}), and routing a spoke-to-spoke path near the far end of $P$ via a bounded-width thin-detour dynamic program (\Cref{lem:class-end}).
  \item \emph{Termination.} After $O(\log n)$ halving phases, every negative chart finishes with high probability while no positive chart can finish. Each chart is individually capped so hostless positive charts cannot exceed row cost. Running one exact $\tO(n^3)$ minimization via~\cite[Theorem~1.1]{LLT2020} on the first unresolved chart recovers a verified minimal induced tree if any chart is positive.
\end{itemize}
At $p = 2.9$, we have $m(2.9) < 4$. Setting $g = \lceil n^{1/10} \rceil$, sampling $\tO(n^3/g) = \tO(n^{2.9})$ triangles immediately eliminates the case of at least $g$ pyramid bases (\Cref{cor:fewbases}), leaving at most $3g$ \emph{base vertices}. Sampling subsets of common-neighbor lists also detects a pyramid whenever its third corner $t$ sits in a list containing few interfering common neighbors (\emph{contributors}; \Cref{cor:manycontacts}).

\paragraph{Turning abundant contributors into certificates (\Cref{sec:pyramid-structure,sec:pyramid-algorithm}).}
Fix a great pyramid of minimum height $\rho$ with long-arm base edge $xy$, third corner $t$, and component $S$ (of size $\ell$) of $D = F - (N[x] \cup N[y])$ containing the pyramid interior. Using \Cref{lem:triple-forests} and four-index sums, \Cref{lem:pure-pivots} builds an \emph{active list} at each $(xy, S)$ that retains $t$ and equips every listed $w \in N(x) \cap N(y)$ with a second $x$--$y$ path (a \emph{line}) avoiding $N[w]$.
\begin{itemize}
  \item If the active list has few non-base contributors, we catch $t$ either by \Cref{cor:manycontacts} (when $\ell \ge g^2$, with total threshold budget $O(n^3/g)$) or by direct replacement (\Cref{lem:choose-x}) plus exact three-in-a-tree on $O(\ell)$ vertices (when $\ell < g^2$, costing $\tO(n^3 g \ell^4) \le \tO(n^{3.9})$).
  \item Otherwise, the true active list contains at least $\max(g, \ell/g)$ non-base contributors, and every non-base contributor is a big major of the rim with a contact inside $S$ (\Cref{lem:nongenuine-major}). Taking one shared random vertex order and inspecting power-of-two prefixes of length at most $\min(\lceil n/g \rceil, \lceil ng/\ell \rceil)$ isolates \emph{exactly one} non-base contributor $w$ and \emph{zero} base vertices with constant probability! All prefix vertices come from a single pool of size $O(n^{0.9})$, so \Cref{cor:many-trees} tests all $O(n^{2.9})$ triangles touching the pool in exponent $m(2.9) < 4$. Because $w$ is isolated, we allocate its flanks and assign its markers inside $S$, build its induced line via a batched spanner (\Cref{lem:spanner-batch} with $k = 200$, giving $m(2.91) < 3.996 < 4$), and run a battery of hat, prism-determinant, prefix, flank, marker, and outer-hat tests (\Cref{prop:active-witness}). Applying the strong host decomposition (\Cref{lem:strong-host,lem:peripheral}) to the negative pooled triangles shows exhaustively that at least one test catches a certificate.
\end{itemize}

\subsection{Stage 4: Removing majors on a shortest odd hole \texorpdfstring{(\Cref{sec:rims-heavy,sec:cuts-compact-adj,sec:separated-completion})}{(Sections 10--12)}}

After Stages 1--3 exclude small odd holes, jewels, and great pyramids on both sides, any rim $C$ in $F$ has odd length $h = 2d+1 \ge 11$, and every major in $M = M(C)$ is big (at least four contacts on $C$). By Chudnovsky, Scott, and Seymour~\cite{CSS2021}, $C$ is isometric in the clean graph $F - M$, and replacing any arc of length at most $d$ by any clean shortest path preserves both being a rim and the exact major set $M$ (\Cref{thm:rim-isometry}). If some rim vertex is adjacent to every major (including $M = \varnothing$), a deterministic $O(n^4)$ scan finds an odd hole (\Cref{lem:common-major-test}). Assume no rim vertex is complete to $M$.

\paragraph{Nonnormal profiles and three consecutive heavy edges (\Cref{sec:rims-heavy}).}
The \emph{profile} of a subset $X \subseteq M$ on $C$ is the set of rim vertices complete to $X$. It is \emph{normal} if it is nonempty and every gap between consecutive vertices of the profile has length $1$ or is even. An edge of $C$ is \emph{heavy} if every major is adjacent to at least one of its endpoints. Choosing a rim $C$ that minimizes the number of heavy edges, we prove that if any anticonnected subset of $M$ has a nonnormal profile on $C$, then $C$ has three consecutive heavy edges (\Cref{thm:nonnormal-heavy}). To exploit this, \Cref{thm:weighted-balls} computes weighted-ball maxima $B_f(q, t) = \max\{f(z) \colon \dist_U(q, z) \le t\}$ across $\tO(n^2)$ masks at exponent four (via rectangular products at $m(2)+3/4 = 3.875$ and $1/4 + m(5/2) = 3.85$). Weighting vertices by their nonneighborhood count on the opposite side separates clean rim neighbors from majors, giving a direct exponent-four search (\Cref{thm:three-heavy}).

\paragraph{Priority cuts and two disjoint profiles (\Cref{sec:cuts-compact-adj,sec:separated-completion}).}
Call the anticomponents of $M$ its \emph{parents}. A uniform random vertex order would have $\Theta(n)$ prefixes—too many to test at exponent four. Instead, \Cref{lem:priority-cuts} runs a staged geometric-rate random sampling process that outputs only $O(\log^5 n)$ pairs $J \subset J' \subseteq V(F)$. Let $P$ be the union of parents meeting $J$. With high probability, some pair $(J, J')$ catches the exact round that eliminates the last surviving vertex of the union of rims with major set $M$, isolating a single parent $E \not\subseteq P$ such that: (1) the profile $A$ of $P$ is nonempty on some rim, whereas $A \cap B = \varnothing$ on every rim with major set $M$ (where $B$ is the profile of $E$), (2) $|E \cap J'| = 1$, and (3) a bounded number of deterministically designated vertices complete to $P$ are complete to every other parent meeting $J'$.

By the heavy-edge reduction above (handling $|A| = 1$ directly first so single-vertex clean substitution preserves $A \neq \varnothing$), we may assume $B$ is normal on $C$, which forces every major of $C$ to have a neighbor in $B$ (\Cref{cor:parent-meets-all}). For each of the polylogarithmically many cut pairs $(J, J')$, we run three searches covering all possible relative positions of $A$ and $B$:
\begin{enumerate}
  \item \emph{Compact profiles (\Cref{thm:compact-profile,cor:four-step}).} When $A$ fits inside four consecutive rim edges (in particular when $|A| = 1$ or $\diam_C(A) \le 4$ with $\dist_C(A, B) \ge 2$), ordering vertices outside $N[u]$ by the size of $Q_y = Q(N(u) \cap N(y))$ puts the far arc inside a clean prefix $K_t$. All-pairs shortest paths take $O(n^4)$ total time, and a linear scan paired with an opposite-edge parity test and two clean-neighbor proposal lists finds a rim deterministically in $\tO(n^4)$ time.
  \item \emph{Adjacent profiles (\Cref{thm:adjacent-profile}).} When $u \in A$ and $v \in B$ are adjacent on $C$, we refine the prefix order using the size of the unique qualifying anticomponent inside $S \cap N(b)$ (computed via complement spanning forests from \Cref{lem:triple-forests} at $\Psi(2,2,1)=4$) and catalogue anticomponents of common neighborhoods to recover $E$. This handles both a far vertex of $B$ (at distance $\ge 4$ from $u$, without needing normality) and $B$ concentrated within distance $3$ of $u$.
  \item \emph{Separated profiles (\Cref{sec:separated-completion}).} When $\dist_C(A, B) \ge 2$ and $\diam_C(A) \ge 5$ (so $|A| \ge 3$), we build a grouped two-root optional-terminal search (\Cref{lem:grouped-roots}) using exponent $\max(1 + m(5/3), m(8/3)) < 3.82 < 4$. We classify gaps of $A$ containing vertices of $B$ (\emph{occupied gaps}) by whether the endpoint class $X_u = C(u, P)$ has size at most $n^{1/3}$ (\Cref{lem:small-gap}, solved via \Cref{thm:weighted-balls}) or greater than $n^{1/3}$ (\Cref{lem:large-gap}, solved via capped binary search using \Cref{lem:grouped-roots} or a substitution into \Cref{cor:adjacent-shift}). A final counting and parity argument shows that at least one of these cases or the single-occupied-gap case must apply, completing Stage~4 (\Cref{thm:clean-search}) and \Cref{thm:main}.
\end{enumerate}

%% file: figures/obstructions.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  vertex/.style={circle, draw=black, fill=white, inner sep=1.6pt, thick},
  filled/.style={circle, draw=black, fill=black!80, inner sep=1.6pt, thick},
  major/.style={diamond, draw=DarkRed, fill=DarkRed!15, inner sep=1.8pt, thick},
  edge/.style={thick},
  path/.style={thick, densely dashed},
  opt/.style={thin, dotted, gray!80!black},
  every label/.style={font=\small}
]

\begin{scope}[xshift=0cm]
  \node[vertex, label=left:$a$] (a) at (-1.55, 0) {};
  \node[vertex, label=below:$u$] (u) at (-0.52, 0) {};
  \node[vertex, label=below:$z$] (z) at (0.52, 0) {};
  \node[vertex, label=right:$b$] (b) at (1.55, 0) {};
  \node[filled, label=above:$y$] (y) at (0, 1.15) {};
  \draw[edge] (a) -- (u) -- (z) -- (b);
  \draw[edge] (y) -- (a) (y) -- (b);
  \draw[opt] (y) -- (u) (y) -- (z);
  \draw[path] (a) .. controls (-1.3, -1.35) and (1.3, -1.35) .. (b)
    node[midway, below=2pt, font=\footnotesize] {induced return (anticomplete to $u,z,y$)};
  \node[font=\small\bfseries] at (0, -2.05) {(a) Jewel};
\end{scope}

\begin{scope}[xshift=5.3cm]
  \node[filled, label=above:$a$] (ap) at (0, 1.45) {};
  \node[vertex, label=below left:$x$] (x) at (-1.45, -0.85) {};
  \node[vertex, label=below right:$y$] (yy) at (1.45, -0.85) {};
  \node[vertex, label=below:$t$] (t) at (0, -0.35) {};
  \draw[edge, DarkRed, very thick] (x) -- (yy);
  \draw[edge] (x) -- (t) -- (yy);
  \draw[path, DarkRed, very thick] (ap) .. controls (-1.2, 0.7) .. (x)
    node[midway, left=3pt, font=\footnotesize, text=DarkRed] {$L$};
  \draw[path, DarkRed, very thick] (ap) .. controls (1.2, 0.7) .. (yy)
    node[midway, right=3pt, font=\footnotesize, text=DarkRed] {$M$};
  \draw[path, ForestGreen, very thick] (ap) -- (t)
    node[pos=0.58, fill=white, inner sep=1.2pt, font=\footnotesize, text=ForestGreen] {$\rho < L,M$};
  \node[font=\small\bfseries] at (0, -2.05) {(b) Great pyramid};
\end{scope}

\begin{scope}[xshift=10.6cm]
  \def\R{1.2}
  \foreach \i in {0,...,10} {
    \pgfmathsetmacro{\ang}{90 - \i*360/11}
    \node[vertex] (c\i) at (\ang:\R) {};
  }
  \foreach \i in {0,...,9} {
    \pgfmathtruncatemacro{\j}{\i+1}
    \draw[edge] (c\i) -- (c\j);
  }
  \draw[edge] (c10) -- (c0);
  \node[major] (m1) at (-0.42, 0.05) {};
  \node[major] (m2) at (0.42, 0.05) {};
  \node[font=\footnotesize, text=DarkRed, above=2pt] at (m1) {$m_1$};
  \node[font=\footnotesize, text=blue!65!black, above=2pt] at (m2) {$m_2$};
  \foreach \k in {0,1,5,8} {
    \draw[thin, DarkRed!75] (m1) -- (c\k);
  }
  \foreach \k in {2,3,6,9} {
    \draw[thin, blue!65!black] (m2) -- (c\k);
  }
  \node[font=\footnotesize] at (0, -1.52) {rim $C$ of odd length $h \ge 11$};
  \node[font=\small\bfseries] at (0, -2.05) {(c) Rim and majors};
\end{scope}

\end{tikzpicture}
\caption{The three structural obstructions targeted after small odd holes and antiholes are excluded. Dashed edges denote induced paths of length at least two (or at least one for the short arm $\rho$ of a great pyramid), and dotted edges are optional. In (a), either $a,u,z,b$ or $a,y,b$ closes with the return path into an odd hole. In (b), the two long arms of lengths $L,M$ together with the base edge $xy$ form a shortest odd hole (rim), while the third arm has length $\rho < \min(L,M)$. In (c), a major of a rim $C$ is an outside vertex whose neighbors on $C$ do not fit in three consecutive vertices.}
\label{fig:obstructions}
\end{figure}

%% file: tex/03-preliminaries.tex
\section{Preliminaries and Shared Graph Primitives}\label{sec:prelim}

This section sets up the computational model, certifying conventions, and graph terminology used throughout the paper. It then states the four-stage reduction (\Cref{thm:stages}) and records the basic contact rules for shortest odd holes (\Cref{lem:rim-contacts}). Finally, \Cref{sec:shared} builds the shared algebraic and graph primitives—rectangular matrix products, isolation, batched spanning forests, a chord-controlled spanning tree, batched spanners, and simultaneous sparse deletions—that power Stages 2, 3, and 4.

\subsection{Model, cost conventions, and certifying searches}

Graphs are finite, undirected, and simple. Throughout the paper, $n$ denotes the number of vertices of the input graph.

\paragraph{Word RAM and exponent notation.}
We work on a classical word RAM with word length $O(\log(n+2))$ bits, enough to store vertex addresses and polynomial-size integers. Basic word arithmetic, elementary bit operations, and independent random words take $O(1)$ time (or polylogarithmic time when iterating over bits of a word). We write $\tO(\cdot)$ to suppress factors polylogarithmic in $n+2$.

Saying that an algorithm runs at \emph{exponent $a$} means that for every fixed confidence parameter $c > 0$ and every fixed slack $\eps > 0$, its worst-case time and space are $O_{c,\eps}(n^{a+\eps})$ on every $n$-vertex input, where hidden constants may depend on $c$ and $\eps$. Both time and space (measured in words) are charged. Unless stated otherwise, vertex sets are stored using both membership arrays and vertex lists, so scanning an induced subgraph on $s$ vertices costs $O(s^2)$ once its vertex list is known. Forming the adjacency matrices of both $G$ and $\overline{G}$ takes $O(n^2)$ time and space.

\paragraph{Certifying searches, caps, and randomness.}
A \emph{rejection certificate} specifies either $G$ or $\overline{G}$ and lists vertices $v_0, \dots, v_{h-1}$ in cyclic order. To check a certificate, we verify that $h \ge 5$ is odd, that the vertices are pairwise distinct, and that every consecutive pair (modulo $h$) is an edge while every nonconsecutive pair is a nonedge in the indicated graph ($G$ or $\overline{G}$). Only a passed check authorizes rejection, and no certificate is required on acceptance.

A \emph{certifying search} has its stated worst-case time and space bounds on \emph{every} input, returns only checked rejection certificates, and returns some checked certificate with \emph{prescribed confidence} $1 - (n+2)^{-c}$ whenever its coverage hypothesis holds. The returned certificate need not be the specific structure named in the coverage hypothesis. Whenever a subroutine malfunctions, fails to recover a witness, or exceeds a stated work or storage cap, it simply returns no certificate. We enforce all bounds that rely on random events through explicit worst-case caps and charge all attempts.

Uniform sampling from a polynomial-size integer range uses rejection sampling from the next power of two, capped at $O_c(\log(n+2))$ draws. Whenever a procedure makes adaptive batches of queries, we fix the queries in a batch before drawing fresh independent randomness for that batch, or prove simultaneous correctness over a fixed larger family. We absorb polynomially many calls and trials by increasing $c$ by an additive constant, and absorb polylogarithmic factors and fixed nestings by allocating smaller positive slacks inside exponent bounds. All claims about negative tests in subsequent proofs hold on the corresponding high-probability success event. For any fixed bounded range of $n$ we may fall back to exhaustive search, and we round nonintegral size thresholds up (a fixed rational power $n^{p/q}$ can be rounded by comparing $q$-th powers with $n^p$).

\subsection{Graph terminology and the four-stage reduction}

For a graph $F$ and a vertex $u \in V(F)$, let $N(u)$ and $N[u] = N(u) \cup \{u\}$ denote the open and closed neighborhoods of $u$ in $F$. When both $G$ and $\overline{G}$ are discussed, we specify which graph $F \in \{G, \overline{G}\}$ is active. Names of auxiliary sets and indices are local to the search under discussion.

A vertex $v$ \emph{touches} a vertex set $S$ if $N(v) \cap S \neq \varnothing$, is \emph{complete} to $S$ if $S \subseteq N(v)$, and is \emph{anticomplete} to $S$ if $N(v) \cap S = \varnothing$. Two disjoint sets $A$ and $B$ are \emph{complete} (respectively, \emph{anticomplete}) to each other if every vertex of $A$ is complete (respectively, anticomplete) to $B$. A \emph{contact} of a vertex on a path or cycle is a neighbor of that vertex on the path or cycle. Path and cycle \emph{lengths} count edges. A path \emph{through} a set $K$ is a path whose internal vertices all lie in $K$, while its endpoints may lie outside $K$. In particular, an edge between two adjacent vertices is an induced path of length $1$ through any set $K$.

We now define the structural objects targeted by Stages 2, 3, and 4 (illustrated in \Cref{fig:obstructions}).

\begin{definition}[Jewel, pyramid, rim, and major]\label{def:obstructions}
Let $F$ be a graph.
\begin{itemize}
  \item A \emph{jewel} in $F$ consists of an induced four-vertex path $a, u, z, b$, a fifth vertex $y$ adjacent to both $a$ and $b$, and an induced \emph{return path} between $a$ and $b$ whose nonempty interior is disjoint from $\{a, u, z, b, y\}$ and anticomplete to $\{u, z, y\}$. There is no adjacency restriction on the pairs $yu$ and $yz$. Because the paths $a, u, z, b$ and $a, y, b$ have lengths $3$ and $2$, one of them closes with the return path to form an odd hole.
  \item A \emph{pyramid} in $F$ consists of a triangle (its \emph{base}) and three induced paths (its \emph{arms}) from a common \emph{apex} outside the triangle to the three base vertices, such that the arms meet only at the apex, there are no edges between arms other than the three base edges, and at most one arm has length one. Because two arms have the same parity, those two arms together with their base edge form an odd hole.
  \item A \emph{rim} in $F$ is a shortest odd hole in $F$ (not necessarily shortest across both $G$ and $\overline{G}$).
  \item A pyramid is \emph{great} if two of its arms together with their base edge form a rim in $F$, and its third arm is strictly shorter than both of those two arms. The length of this shortest arm is the \emph{height} of the great pyramid.
  \item Given a rim $C$ in $F$, a vertex $v \in V(F) \setminus V(C)$ is a \emph{major} of $C$ if its contacts on $C$ do not lie within three consecutive vertices of $C$. A major is \emph{big} if it has at least four contacts on $C$. A vertex of $F$ that is not a major of $C$ (including every vertex of $C$ itself) is called \emph{clean} for $C$.
\end{itemize}
\end{definition}

Our definitions of jewel, great pyramid, and big major match those of Chudnovsky, Scott, and Seymour~\cite[Section~2]{CSS2021}. In particular, excluding jewels excludes all jewelled shortest odd holes.

\begin{theorem}[Stages of the search]\label{thm:stages}
To prove \Cref{thm:main}, it suffices to run the following four certifying searches, in order, in both $G$ and $\overline{G}$, stopping at the first checked certificate. Each stage runs at exponent at most four.
\begin{enumerate}
  \item Test for odd holes and odd antiholes of order at most nine (\Cref{thm:order-nine}).
  \item Search for jewels (\Cref{thm:jewels}).
  \item Search for great pyramids (\Cref{thm:great-pyramids}).
  \item Search for a rim by removing majors (\Cref{thm:clean-search}).
\end{enumerate}
\end{theorem}
\begin{proof}
Suppose the input graph $G$ is imperfect. By the strong perfect graph theorem~\cite[Theorem~1.2]{CRST2006}, at least one of $G$ or $\overline{G}$ contains an odd hole. Consider the first stage among Stages 1--4 whose coverage hypothesis holds in either $G$ or $\overline{G}$ (such a stage exists because Stage~4 requires only that some odd hole exist in the graph being searched). On the high-probability success event of all earlier stages, every earlier stage returned no certificate only because its obstruction is absent in both $G$ and $\overline{G}$. Hence the preconditions of that first applicable stage are met, and it outputs a checked odd hole in $G$ or $\overline{G}$ with probability at least $1-(n+2)^{-c}$.

Conversely, if $G$ is perfect, neither $G$ nor $\overline{G}$ contains an odd hole, so no certificate can pass verification. After all four stages finish without returning a certificate, the algorithm accepts. Combining the confidence conventions and exponent-four bounds of all four stages yields \Cref{thm:main}.
\end{proof}

Two immediate consequences of excluding jewels are used repeatedly in Stages 3 and 4:
\begin{itemize}
  \item \emph{No pyramid has arms of lengths one and two together.} Suppose a pyramid has apex $a$, base $x, y, z$, length-$1$ arm $a, x$, and length-$2$ arm $a, v, y$. Then the induced path $z, y, v, a$, the fifth vertex $x$ (adjacent to $z$ and $a$), and the third arm between $a$ and $z$ (of length at least $2$, so nonempty interior) form a jewel.
  \item \emph{A major with three contacts (two consecutive and one isolated) yields a height-$1$ great pyramid.} Take the isolated contact as apex and the triangle formed by the major and its two consecutive contacts as base. The two paths along the rim from the apex to the consecutive contacts have lengths strictly greater than $1$ (since the third contact is isolated) and together with the base edge form the rim, while the direct edge from the apex to the major is an arm of length $1$.
\end{itemize}

The remaining contact properties of majors come directly from Chudnovsky, Scott, and Seymour~\cite{CSS2021}.

\begin{lemma}[Rim contact rules {\cite[3.1 and 5.2]{CSS2021}}]\label{lem:rim-contacts}
Let $C$ be a rim of length at least eleven in a graph with no jewel.
\begin{enumerate}
  \item Every major of $C$ with at most four contacts has either three or four contacts, with exactly one adjacent pair on $C$.
  \item Every induced path between two nonadjacent big majors whose internal vertices all lie on $C$ has even length.
\end{enumerate}
\end{lemma}
\begin{proof}
Statements~(1) and~(2) are~\cite[3.1 and~5.2]{CSS2021}, using the absence of jewels in the four-contact case of~(1).
\end{proof}

\subsection{Shared graph operations}\label{sec:shared}

We now assemble the algebraic and graph-theoretic primitives used across Stages 2, 3, and 4.

\paragraph{Rectangular matrix products.}
Given real exponents $a, b, d > 0$, permute them into nonincreasing order $a' \ge b' \ge d'$ and define
\begin{equation*}
  \Psi(a, b, d) =
  \begin{cases}
    a' + b' & \text{if } d'(a' + b') \le a'b', \\
    \dfrac{(a'b' + a'd' + b'd')^2}{4a'b'd'} & \text{otherwise.}
  \end{cases}
\end{equation*}
By Amanov, van den Berg, and Zuiddam~\cite[Theorem~1.2]{AVZ2026}, multiplying an $n^a \times n^b$ matrix by an $n^b \times n^d$ matrix over any field has matrix multiplication exponent at most $\Psi(a, b, d)$. In particular:
\begin{itemize}
  \item $\Psi(2, 1, 2) = 4$ (because with sorted exponents $2 \ge 2 \ge 1$, we have $1 \cdot (2+2) \le 2 \cdot 2$);
  \item $\omega \le \Psi(1, 1, 1) = 9/4$;
  \item for every $p \ge 1$, defining $m(p) = \Psi(p, 1, 1)$ gives
  \begin{equation*}
    m(p) = p + 1 + \frac{1}{4p}.
  \end{equation*}
\end{itemize}
For any fixed rational triple $(a, b, d)$ and positive slack $\eps > 0$, the rank bound over $\mathbb{Q}$ supplies a fixed finite bilinear block scheme, which can be found by enumerating rational tensors and testing on basis matrices, and applied recursively after padding to powers of the block dimensions. Integer matrix products with polynomially bounded entries can be computed exactly modulo a power of a fixed prime avoiding the finitely many denominators of the scheme, so residues fit in $O(\log(n+2))$ bits (one can also apply the rank bound directly over a fixed prime field and extend scalars). Varying rational shapes are rounded up onto a sufficiently fine fixed rational grid by continuity of $\Psi$, using direct outer products in degenerate dimensions. These bounds apply to both time and space.

\paragraph{Randomized isolation.}
Whenever a subroutine computes weighted sums (or $\F_2$ parities) over a set of active \emph{senders} from a universe of size $N$, we can recover a witnessing sender at the cost of a polylogarithmic factor in queries. Independently retain each sender at every dyadic rate $2^{-r}$ down to $1/(2N)$, and compute both the total count (or parity) and the count (or parity) weighted by each bit of the sender's binary name. If $s \ge 1$ desired senders exist, the dyadic rate in $[1/(2s), 1/s]$ isolates a unique desired sender with probability bounded below by a positive constant; its bit sums decode its exact name, which we then verify directly (including membership in the requested set). Repeating $O_c(\log(n+2))$ times achieves prescribed confidence across polynomially many requests.

To list all desired senders when there are at most $b$ of them, hash senders uniformly into $B$ buckets (where $B$ is a power of two with $B \ge 2b$) and apply single-witness recovery inside each bucket; each desired sender lands alone in its bucket with probability at least $1/2$, so $O_c(\log(n+2))$ repetitions find all of them. Hashing \emph{group names} instead of individual senders recovers one representative sender from each represented group. When ordinary integer counts are available, comparing the total count against $b$ also detects overflow of the list bound.

\paragraph{Spanning forests from neighbor parities.}
Suppose we can query neighbor parities for arbitrary sender masks. Following the graph-sketching approach of~\cite{AGM2012}, we can build a spanning forest in $O(\log(n+2))$ Bor{\r{u}}vka rounds: in each round, for each bit position of the current component labels, use parity isolation to find an incident edge to a vertex whose label differs in that bit. Every component with an outgoing edge selects one, and we unite components along edges connecting distinct components. The number of components that still have an outgoing edge drops by at least half in each round. We draw fresh randomness after fixing the component partition at the start of each round.

\begin{lemma}[Triple-indexed spanning forests]\label{lem:triple-forests}
Let $B_1, B_2, B_3$ be given Boolean tables indexed by $O(n)$ names, and for each triple $(u, v, w)$ define the vertex mask
\begin{equation*}
  M_{uvw}(j) = B_1(u, j)\, B_2(v, j)\, B_3(w, j).
\end{equation*}
With prescribed confidence at exponent four, we can simultaneously compute, for all triples $(u, v, w)$:
\begin{enumerate}
  \item a spanning forest of the subgraph induced by $M_{uvw}$,
  \item the degree of every vertex in $M_{uvw}$, and
  \item one neighbor in $M_{uvw}$ for every vertex that has one.
\end{enumerate}
The same bound holds when $M_{uvw}(j)$ is any fixed Boolean combination of a bounded number of Boolean tables indexed by $u$, $v$, or $w$ (in particular, deleting three closed neighborhoods).
\end{lemma}
\begin{proof}
Any fixed Boolean combination of boundedly many tables expands multilinearly into a bounded sum of products of the form $B_1'(u, j) B_2'(v, j) B_3'(w, j)$, after combining factors sharing the same index pointwise. Let $A$ be the adjacency matrix. Evaluating the neighbor sum $\sum_j A(i, j) B_1'(u, j) B_2'(v, j) B_3'(w, j)$ for all $(i, u, v, w)$ is a single rectangular matrix product with rows indexed by $(i, u)$, columns indexed by $(v, w)$, and inner index $j$. Its dimensions are $O(n^2) \times O(n)$ by $O(n) \times O(n^2)$, which runs at exponent $\Psi(2, 1, 2) = 4$. Applying isolation to the inner index $j$ yields degrees and one neighbor per vertex across all masks at exponent four.

To construct spanning forests simultaneously across all $O(n^3)$ masks, run $O(\log(n+2))$ Bor{\r{u}}vka rounds. At the start of a round, every mask's current tree partition is fixed. Draw fresh independent random samples of the \emph{undirected edges} of the graph at all dyadic rates down to $1/(2N)$ (with $N = O(n^2)$), repeated $O_c(\log(n+2))$ times. For each retained vertex $i$ in a mask, compute via the same $(n^2, n, n^2)$ products the parity modulo $2$ of the number of sampled incident edges inside the mask, together with the parity of each bit of the unordered edge identifier (with $A$ restricted to sampled edges and bit indicators). For every current tree in a mask, sum these vertex parities modulo $2$. Every edge with both endpoints inside the same tree appears twice and cancels modulo $2$, leaving exactly the sampled edges crossing the cut of the tree. An isolated cut edge decodes directly from the bit parities; we verify its endpoints, edge presence, and distinct tree labels before merging. Each round uses polylogarithmically many $(n^2, n, n^2)$ products and $\tO(n)$ local work per mask, giving exponent four overall.
\end{proof}

\paragraph{A chord-controlled spanning tree.}
Both Stage~2 (\Cref{lem:passive-edge}) and our batched three-in-a-tree engine (\Cref{prop:halve-classes}) rely on a linear-time spanning tree whose tree-path chords are severely restricted.

\begin{lemma}[Mark-before-recurse spanning tree]\label{lem:mark-tree}
Let $H$ be a connected graph with a chosen root $r$. Mark $r$ and run the following recursive traversal: upon visiting a vertex $v$, first mark all still-unmarked neighbors of $v$ and make them children of $v$, and then recursively visit those children in order. The resulting spanning tree $\mathcal{T}$ can be built in $O(|V(H)| + |E(H)|)$ time and satisfies three properties:
\begin{enumerate}
  \item Every root-to-vertex path in $\mathcal{T}$ is an induced path in $H$.
  \item No edge of $H$ joins strict descendants of two distinct children of the same vertex in $\mathcal{T}$.
  \item On every path $P$ in $\mathcal{T}$, every chord of $P$ in $H$ has an endpoint at one of the at most two children on $P$ of the highest (minimum-depth) vertex of $P$.
\end{enumerate}
\end{lemma}
\begin{proof}
Each vertex is marked once and each edge is scanned twice, so constructing $\mathcal{T}$ takes linear time.
For~(1), when $v$ is visited, every neighbor of $v$ not yet marked becomes a child of $v$; hence no neighbor of $v$ can be a grandchild or deeper descendant of $v$.
For~(2), suppose $c_1$ and $c_2$ are distinct children of $v$, with $c_1$ visited before $c_2$. Every vertex in the subtree of $c_1$ is visited before the traversal enters the subtree of $c_2$, so any neighbor of a vertex in $c_1$'s subtree is already marked before $c_2$ is visited. In particular, no vertex in $c_1$'s subtree can be adjacent to a strict descendant of $c_2$.
For~(3), let $h$ be the highest vertex of $P$. Because $P$ is a path in $\mathcal{T}$, its vertices other than $h$ form one or two vertical paths descending from at most two children $c_1, c_2$ of $h$. By~(1), neither vertical path has a chord (including from $h$). By~(2), no edge joins a strict descendant of $c_1$ to a strict descendant of $c_2$. Hence every chord of $P$ must be incident to $c_1$ or $c_2$.
\end{proof}

\paragraph{General rows and batched spanners.}
\Crefrange{sec:tree-setup}{sec:pyramid-algorithm} operate simultaneously on $\tO(n^p)$ auxiliary graphs with $p \ge 1$. Each instance, called a \emph{row}, consists of a single graph or a vertex-disjoint union of graphs of total order $O(n)$, built from a subset of $V(F)$ with its ordinary adjacency under the following allowances (with all lists supplied explicitly per row):
\begin{itemize}
  \item Assign each vertex one of boundedly many types and suppress all edges between specified pairs of types (including possibly a type with itself). After type suppression, no physical edges remain between distinct graphs inside the same row.
  \item Within each graph, complete a bounded number of disjoint vertex sets into cliques, and add explicitly listed edges and auxiliary vertices of total size $O(n)$ per row.
\end{itemize}
Given $\tO(n^p)$ rows ($p \ge 1$), computing neighborhood sums of vertex weights across all rows simultaneously runs at exponent $m(p)$: compute separate $n^p \times n$ by $n \times n$ products for each allowed pair of types; for each completed clique, add the total clique weight minus the receiver's own weight and subtract the already-counted physical neighbors inside that clique; and handle explicit edges and auxiliary vertices by linear scans (skipping duplicate edges). The same machinery supports a bounded number of copies per vertex, role restrictions, and vertex deletions.

\begin{lemma}[Batched spanners]\label{lem:spanner-batch}
Fix $p \ge 1$ and an integer $k \ge 2$. Across $\tO(n^p)$ general rows, we can compute in every row a spanner of stretch $t = 2k - 1$ having $\tO_{c,k}(n^{1+1/k})$ edges per row, with prescribed confidence at exponent at most $m(p + 2/k)$.
\end{lemma}
\begin{proof}
We run a batched version of the clustering algorithm of Baswana and Sen~\cite{BaswanaSen2007}. Start with every vertex as a singleton active cluster, and perform $k-1$ phases. In phase $i$ ($1 \le i \le k-1$), independently sample each active cluster with probability $n^{-1/k}$. Every sampled cluster remains active. Every vertex in an unsampled active cluster that is adjacent to at least one sampled cluster joins one such cluster by adding an edge to a member of that cluster from before phase $i$. Every other vertex in an unsampled active cluster \emph{retires}, adding one edge to each old active cluster to which it is adjacent. In phase $k$, every remaining active vertex retires by the same rule. All edges added in earlier phases are retained (including edges incident to retired vertices).

By induction on $i$, after phase $i$ every active cluster has a spanning tree of radius at most $i$ around its persistent center. Consider any edge $uv$ of the row whose first endpoint to retire (say $u$) retires in phase $i \le k$. At the start of phase $i$, the other endpoint $v$ still belongs to an active cluster $C_v$ of radius at most $i-1$. Since $u$ touches $C_v$, when $u$ retires it adds an edge to some vertex $w \in C_v$; routing from $u$ to $w$ and then through $C_v$'s spanning tree to $v$ yields a path of length at most $1 + 2(i-1) = 2i - 1 \le 2k - 1$.

Set $b = O_{c,k}(n^{1/k} \log(n+2))$. On a high-probability event, every retiring vertex meets at most $b$ active clusters: in phases $1, \dots, k-1$, any vertex adjacent to more than $b$ active clusters misses all sampled clusters with probability at most $(1 - n^{-1/k})^b \le (n+2)^{-O(c)}$; in phase $k$, independent thinning of the original cluster centers leaves at most $b$ active clusters in total. Using group-name isolation (hashing cluster names into $O(b)$ buckets), finding joining edges and retiring cluster representatives requires $\tO(b^2)$ masks per row and $\tO(n b^2)$ local work per row. Because each vertex retires once and joins at most $k-1$ times, each row receives $\tO(n b) = \tO_{c,k}(n^{1+1/k})$ spanner edges, and $\tO(n^p b^2) = \tO(n^{p+2/k})$ masks run at exponent at most $m(p + 2/k)$.
\end{proof}

\Cref{lem:spanner-batch} applies to any family of graphs supporting neighborhood sums at exponent $m(p)$. Taking a spanning forest of the resulting spanner computes connectivity in each row; we can verify a candidate spanning forest by checking its edges and counting edges between vertices whose component labels differ in each bit. Moreover, any shortest path in a stretch-$t$ spanner can be shortened to an induced path in the underlying graph in $O(t^2 n)$ local time (linear for fixed $t$): because every edge of the underlying graph has spanner distance at most $t$, any chord of a shortest spanner path connects two vertices at most $t$ steps apart along the path, so a shortest forward-edge path along the spanner path is induced and found by scanning only pairs within index distance $t$.

\paragraph{Sparse lists of simultaneous deletions.}
Our batched three-in-a-tree engine repeatedly needs to test connectivity under many sparse vertex deletions at once and to check whether restoring a single deleted vertex reconnects it to a target set.

\begin{lemma}[Simultaneous sparse deletions and restoration]\label{lem:simultaneous-restoration}
In each of $\tO(n^p)$ general rows ($p \ge 1$), suppose we are given a list of vertex-deletion masks $M_1, \dots, M_q$ such that every vertex belongs to at most $b = \tO(1)$ masks, the total number of vertex-mask entries $\sum_i |M_i|$ is $\tO(n)$, and we are given $\tO(n)$ connectivity queries (each specifying a mask index $i$ and a pair of vertices). With prescribed confidence at exponent $m(p)$, we can simultaneously:
\begin{enumerate}
  \item answer all connectivity queries in every graph after deleting its specified mask $M_i$, and
  \item for a fixed target set $T$ per row (whose vertices may themselves be deleted) and every entry $(i, x)$ with $x \in M_i$, test whether restoring only $x$ in the graph minus $M_i$ connects $x$ to $T \setminus (M_i \setminus \{x\})$.
\end{enumerate}
\end{lemma}
\begin{proof}
Handle empty masks using a spanning forest of the original graph. For the restoration task, attach an undeletable auxiliary \emph{hub} vertex adjacent precisely to the target set $T$; restoring $x$ connects it to $T$ (including the case $x \in T$) if and only if $x$ reaches the hub after deleting $M_i \setminus \{x\}$. For general connectivity queries, omit the hub.

We first construct a sparse edge set per row that preserves connectivity under every single mask deletion $M_i$. Perform $O_c(b \log(n+2))$ independent trials: in each trial, independently select each nonempty mask $M_i$ with probability $1/(4b)$, delete the union of the selected masks, and compute a spanning forest of the surviving graph (via \Cref{lem:spanner-batch} with fixed $k$ or Bor{\r{u}}vka sketching, costing exponent $m(p)$ since $b = \tO(1)$). Let $E^*$ be the union of all these spanning forests; then $|E^*| = \tO(n)$ per row. Fix any mask $M_i$ and any edge $uv$ surviving the deletion of $M_i$. Each of $u$ and $v$ belongs to at most $b$ masks (none equal to $M_i$), so at most $2b$ other masks touch $\{u, v\}$. Hence a trial selects $M_i$ while avoiding every mask touching $\{u, v\}$ with probability at least $(1/(4b))(1 - 1/(4b))^{2b} \ge 1/(8b)$. On that event, the trial's forest avoids $M_i$ and connects $u$ to $v$. Thus with high probability, $E^* - M_i$ has the exact same connected components as the full graph minus $M_i$, for every $i$.

To answer all $\tO(n)$ connectivity queries in $\tO(n)$ local time per row, build a segment tree over the mask indices $1, \dots, q$. Each edge $uv \in E^*$ is deleted by at most $2b$ masks, so its active indices split into at most $2b + 1$ intervals, each represented by $O(\log n)$ canonical segment-tree nodes. Place every edge on its canonical nodes and run a depth-first traversal of the segment tree using union-by-size with rollback upon backtracking; at leaf $i$, the union-find structure represents the exact components after deleting $M_i$, answering every query in $O(\log n)$ time.

For the restoration task, ignore vertices outside the original connected component of the hub, and fix a spanning tree $\mathcal{T}_0$ of that component. For each mask $i$, let $A_i$ be the set of vertices reaching the hub after deleting $M_i$. We first observe that for any subset of masks $J \subseteq \{1, \dots, q\}$, we can evaluate $z(v) = \sum_{i \in J} \ind{A_i}(v)$ for all vertices $v$ in $\tO(n)$ local time. Order the vertices of $\mathcal{T}_0$ by depth-first entry time. For each $i \in J$, deleting $M_i$ removes at most $|M_i|$ tree vertices and cuts at most $\sum_{x \in M_i} \deg_{\mathcal{T}_0}(x)$ tree edges; splitting the depth-first order at every vertex of $M_i$ and at both endpoints of the subtree interval of each broken tree edge partitions the surviving vertices into intervals, each contained in a single surviving connected component. Summing over all $i \in J$, each vertex $x$ contributes $O(1 + \deg_{\mathcal{T}_0}(x))$ splits per mask containing it; since $x$ lies in at most $b$ masks and $\sum_x \deg_{\mathcal{T}_0}(x) = O(n)$, the total number of intervals across all $i \in J$ is $O(bn) = \tO(n)$. Querying hub reachability for one representative vertex per interval (via the segment tree above) and applying prefix-sum range additions computes $z(v)$ for all $v$ in $\tO(n)$ local time.

Finally, draw $O_c(b \log(n+2))$ fresh independent subfamilies $J$ by including each mask with probability $1/(4b)$. For a fixed $J$, let $U_0$ be the vertices deleted by no mask in $J$, and for each vertex $x$ deleted by \emph{exactly one} mask $i \in J$, compute via one masked neighbor sum and one masked neighbor count over $y \in N(x) \cap U_0$ the value
\begin{equation*}
  \sum_{y \in N(x) \cap U_0} \bigl(z(y) - z(x)\bigr).
\end{equation*}
Notice that for every $j \in J \setminus \{i\}$, neither $x$ nor $y$ is deleted by $M_j$, and $xy$ is an edge, so $\ind{A_j}(y) = \ind{A_j}(x)$ and their difference cancels. Meanwhile $x \in M_i$ implies $\ind{A_i}(x) = 0$. Therefore the sum equals $\sum_{y \in N(x) \cap U_0} \ind{A_i}(y)$ (including $y$ equal to the hub when $x \in T$). A positive sum certifies that restoring $x$ reconnects it to the hub. Conversely, if some neighbor $y$ of $x$ lies in $A_i$ (so $y \notin M_i$), then a random $J$ selects $i$ while avoiding the at most $2b$ other masks touching $\{x, y\}$ with probability at least $1/(8b)$, making the sum positive. Across $O_c(b \log(n+2))$ trials, every restorable pair $(i, x)$ is detected with prescribed confidence, using polylogarithmically many neighborhood sums and $\tO(n)$ local work per row, at total exponent $m(p)$.
\end{proof}

%% file: tex/04-small-obstructions.tex
\section{Stage 1: Detecting Small Odd Holes and Antiholes}\label{sec:small-obstructions}

This section implements the first stage of \Cref{thm:stages}, testing whether the input graph $G$ or its complement $\overline{G}$ contains an odd hole of length $5$, $7$, or $9$. Only \Cref{thm:order-nine} is used in later sections.

\begin{theorem}[Small-obstruction test]\label{thm:order-nine}
For every fixed $c > 0$, there is a randomized certifying algorithm running in $O_c(n^3 \log^2(n+2))$ worst-case time and $O(n^2)$ space that returns only checked odd holes in $G$ or $\overline{G}$. Whenever $G$ or $\overline{G}$ contains an odd hole of length at most nine, the algorithm returns a checked certificate with probability at least $1 - (n+2)^{-c}$.
\end{theorem}

The difficulty in testing for induced cycles of length $h \in \{5, 7, 9\}$ in cubic time is that an induced cycle forbids chords, and enforcing nonedges directly breaks simple dynamic programming or matrix multiplication. We resolve this by designing a graph invariant over $\F_2$ that counts Hamilton cycles together with \emph{noncrossing subsets of chords}. Because we sum over all subsets of chords rather than forbidding them, evaluating the invariant over $h$ vertex classes requires no nonedge constraints and reduces via polygon triangulation to $O(n^3)$ matrix multiplications.

All arithmetic in this section is over $\F_2$. For any graph $H$ of odd order $h \in \{5, 7, 9\}$, let $f(H) \in \F_2$ be the parity of the number of pairs $(C, D)$ where $C$ is an undirected Hamilton cycle of $H$ (counted without a distinguished starting vertex or direction) and $D$ is any subset of chords of $C$ present in $H$ such that no two chords in $D$ cross when the vertices are drawn in the cyclic order of $C$. The empty chord set $D = \varnothing$ is allowed. On an $h$-hole $C_h$, there is a single Hamilton cycle and no chords, so $f(C_h) = 1$.

\begin{lemma}[Finite parity verification]\label{lem:finite-parity}
Let $H$ be a graph of order $h \in \{5, 7, 9\}$. If neither $H$ nor $\overline{H}$ contains an odd hole, then $f(H) = 0$.
\end{lemma}
\begin{proof}
Because $h \le 9$, the claim is a finite verification over all isomorphism classes of Berge graphs up to order $9$. We specify the exact enumeration and parity computation so that the verification is completely reproducible.

Let $R_0$ contain the single $0$-vertex graph. For each $k = 1, \dots, 9$, build $R_k$ from $R_{k-1}$ by extending each graph in $R_{k-1}$ in all $2^{k-1}$ ways by one new vertex $v$, retaining only extensions in which $v$ has minimum degree. Discard any extension in which some odd subset of size at least $5$ containing $v$ induces a connected $2$-regular graph in either the graph or its complement. Deduplicate by canonicalizing each surviving graph using the lexicographically greatest lower-triangular adjacency bitstring over all vertex orderings of nondecreasing degree (allowing all permutations within degree ties). Two graphs receive the same key if and only if they are isomorphic.

This enumeration misses no Berge graph of order $k \le 9$: given any Berge graph of order $k$, deleting a minimum-degree vertex yields a Berge graph of order $k-1$ isomorphic to a representative in $R_{k-1}$, and reattaching that vertex produces an isomorphic copy in $R_k$, while any forbidden induced odd hole or antihole avoiding $v$ was already discarded at an earlier order.

For each graph $H \in R_h$ with $h \in \{5, 7, 9\}$, enumerate all undirected Hamilton cycles of $H$ by fixing vertex $0$ as the start and listing all closed walks $p_0, p_1, \dots, p_{h-1}, p_0$ of distinct adjacent vertices with $p_1 < p_{h-1}$. For one such cycle order $p_0, \dots, p_{h-1}$, let $F(i, j) \in \F_2$ be the parity of the number of noncrossing chord subsets inside the vertex interval $\{p_i, \dots, p_j\}$ (always excluding the polygon sides of the cycle), and let $B(i, j) \in \F_2$ be the same parity when the pair $p_i p_j$ is also forbidden as a chord. Set $F(i, i) = 1$. For $i < j$, either $p_i$ is incident to no chosen chord inside $\{p_i, \dots, p_j\}$, or its last chosen neighbor $p_t$ ($i+2 \le t < j$) splits the interval into independent subproblems on $[i, t]$ (without reusing $p_i p_t$) and $[t, j]$; hence
\begin{equation*}
  B(i, j) = F(i+1, j) + \sum_{t = i+2}^{j-1} \ind{p_i p_t \in E(H)}\, B(i, t)\, F(t, j).
\end{equation*}
Next, if $1 < j - i < h - 1$ and $p_i p_j \in E(H)$, then toggling whether the boundary chord $p_i p_j$ is included pairs up all noncrossing chord subsets on $[i, j]$ into canceling pairs, so $F(i, j) = 0$. Otherwise $F(i, j) = B(i, j)$. Summing $F(0, h-1)$ over all enumerated Hamilton cycles computes $f(H)$.

\Cref{tab:finite-parity} records the complete counts at every order $k = 1, \dots, 9$. The two extension columns count extensions before deduplication, first after the minimum-degree filter and then after discarding odd holes and odd antiholes. For $k \in \{5, 7, 9\}$, zero graphs in $R_k$ have $f(H) = 1$. The verification checks only graphs of bounded order and uses no recognition subroutine.
\end{proof}

\begin{table}[htbp]
\centering
\begin{tabular}{@{}rrrrr@{}}
\toprule
$k$ & Minimum-degree extensions & No odd hole/antihole & $|R_k|$ & Graphs with $f(H) = 1$ \\
\midrule
1 & 1 & 1 & 1 & -- \\
2 & 2 & 2 & 2 & -- \\
3 & 5 & 5 & 4 & -- \\
4 & 16 & 16 & 11 & -- \\
5 & 70 & 69 & 33 & 0 \\
6 & 332 & 323 & 148 & -- \\
7 & 2{,}506 & 2{,}299 & 906 & 0 \\
8 & 24{,}526 & 20{,}718 & 8{,}887 & -- \\
9 & 395{,}035 & 294{,}337 & 136{,}756 & 0 \\
\bottomrule
\end{tabular}
\caption{Exhaustive verification counts for \Cref{lem:finite-parity}.}
\label{tab:finite-parity}
\end{table}

We now combine \Cref{lem:finite-parity} with color-coding~\cite{AYZ1995} and polygon triangulation to prove \Cref{thm:order-nine}.

\begin{proof}[Proof of \Cref{thm:order-nine}]
Run the following procedure for each $F \in \{G, \overline{G}\}$ and each odd order $h \in \{5, 7, 9\}$.

In one trial, assign each vertex of $F$ an independent uniform $4$-bit color, and let $V_1, \dots, V_h$ be the vertex subsets receiving the first $h$ colors. Introduce formal variables $X_v$ for $v \in V(F)$ and consider the multilinear polynomial over $\F_2$ defined by
\begin{equation*}
  P(X) = \sum_{(v_1, \dots, v_h) \in V_1 \times \dots \times V_h} f\bigl(F[\{v_1, \dots, v_h\}]\bigr) \prod_{i=1}^{h} X_{v_i}.
\end{equation*}
Because the color classes $V_1, \dots, V_h$ are pairwise disjoint, every tuple $(v_1, \dots, v_h)$ produces a distinct monomial. Suppose $F$ contains an $h$-hole $C$. With probability $h! / 16^h$, the $h$ vertices of $C$ receive the first $h$ colors in some order. On that event, the monomial corresponding to $C$ has coefficient $f(C) = 1$, so $P$ is not identically zero.

Now assign each variable $X_v$ an independent uniform bit in $\F_2$. Conditioning on the event that some monomial $\prod_{i=1}^h X_{u_i}$ has coefficient $1$ in $P$, fix all variables outside $\{u_1, \dots, u_h\}$ arbitrarily. The resulting restricted polynomial in $X_{u_1}, \dots, X_{u_h}$ still has degree-$h$ coefficient $1$, so its sum over all $2^h$ assignments to $(X_{u_1}, \dots, X_{u_h})$ equals $1 \in \F_2$. Hence at least one of those $2^h$ assignments evaluates to $1$, giving $\Pr[P(X) = 1] \ge 2^{-h}$ on a good coloring, and overall success probability at least $h! / 32^h = \Omega(1)$ per trial.

We evaluate $P(X)$ for any given bit assignment $X \in \F_2^{V(F)}$ in $O(n^3)$ time and $O(n^2)$ space as follows. First delete every vertex $v$ with $X_v = 0$, leaving subsets $U_i \subseteq V_i$. Expanding the definition of $f$, the value $P(X)$ equals the sum modulo $2$, over every undirected Hamilton cycle $C_0$ on the $h$ color indices $\{1, \dots, h\}$ and every noncrossing chord set $D_0$ of $C_0$, of the number of tuples $(v_1, \dots, v_h) \in U_1 \times \dots \times U_h$ such that $v_i v_j \in E(F)$ for every edge $ij$ of $C_0 \cup D_0$. Crucially, pairs outside $C_0 \cup D_0$ carry no edge or nonedge constraint.

Fix one pattern $(C_0, D_0)$ (there are only a constant number of patterns for $h \le 9$). Complete $D_0$ to a triangulation of the $h$-gon $C_0$ by adding arbitrary noncrossing diagonals. On every edge $ij$ of the triangulation, attach a binary table $T_{ij} \colon U_i \times U_j \to \F_2$: set $T_{ij}(u, w) = \ind{uw \in E(F)}$ if $ij \in C_0 \cup D_0$, and set $T_{ij}(u, w) = 1$ if $ij$ is an added diagonal. Repeatedly remove an ear vertex $r$ of the triangulation (a vertex whose only two remaining neighbors in the triangulation are $p$ and $q$, joined by a diagonal $pq$): compute the matrix product $M(u, w) = \sum_{z \in U_r} T_{pr}(u, z) T_{rq}(z, w) \pmod 2$ and replace $T_{pq}$ by its entrywise product with $M$. When a single triangle $p, q, r$ remains, compute the same matrix product over $U_r$, multiply entrywise with $T_{pq}$, and sum all entries modulo $2$. Each ear elimination is one Boolean/$\F_2$ matrix multiplication followed by $O(n^2)$ work, so with ordinary $O(n^3)$ multiplication and $O(n^2)$ space, evaluating all patterns for $P(X)$ takes $O(n^3)$ time and $O(n^2)$ space.

Whenever a trial evaluates to $P(X) = 1$, we isolate a single witnessing tuple by binary search: pick any class $U_i$ with $|U_i| \ge 2$, split $U_i$ into two halves, and evaluate the polynomial on the first half; since the two halves sum to $1$ in $\F_2$, one half evaluates to $1$ and we replace $U_i$ by that half. After $O(\log(n+2))$ evaluations, every class is a singleton, leaving a single $h$-vertex set $S$ with $f(F[S]) = 1$. By \Cref{lem:finite-parity}, $F[S]$ or $\overline{F[S]}$ contains an odd hole; brute-force inspection of all subsets of $S$ in both $G$ and $\overline{G}$ takes $O(1)$ time and returns a checked rejection certificate.

Repeating the initial random trials $O_c(\log(n+2))$ times with fresh independent colors and bits boosts the failure probability below $(n+2)^{-c}$ while using at most $O_c(\log(n+2))$ evaluations (plus one $O(\log(n+2))$-evaluation binary search if a trial succeeds), for a total worst-case time of $O_c(n^3 \log^2(n+2))$ and space $O(n^2)$.
\end{proof}

%% file: tex/05-jewels.tex
\section{Stage 2: Detecting Jewels by Comparing Regions}\label{sec:jewels}

This section implements Stage~2 of \Cref{thm:stages}: detecting jewels (\Cref{def:obstructions}) at exponent four once Stage~1 (\Cref{thm:order-nine}) rules out odd holes and antiholes of order at most nine. Only \Cref{thm:jewels} is used later. Throughout, we fix $F \in \{G, \overline{G}\}$ with no $5$-hole; neighborhoods and adjacencies refer to $F$ unless stated otherwise, and a \emph{certificate} is a checked odd hole in $F$ or $\overline{F}$.

In a jewel—induced path $a,u,z,b$, vertex $y$ adjacent to $a,b$, and induced return path between $a,b$ with nonempty interior anticomplete to $\{u,z,y\}$—vertex $y$ must touch $\{u,z\}$, else $(a,u,z,b,y,a)$ is a $5$-hole. Reversing $a,u,z,b$ if needed gives $yu \in E(F)$, so $y,z \in N(u) \cap N(b)$ disagree on $a \in N(u) \setminus N[b]$. We compare how common neighbors of $u,b$ interact with $N(u) \setminus N[b]$ across the remaining graph.

Fix a nonadjacent \emph{anchor pair} $(u,b)$ and partition $V(F) \setminus \{u,b\}$ into
\begin{equation*}
  W = N(u) \cap N(b), \qquad A = N(u) \setminus N[b], \qquad X = N(b) \setminus N[u], \qquad D = V(F) \setminus (N[u] \cup N[b]).
\end{equation*}
Call $W$ \emph{labels} and $X$ \emph{ports}. A \emph{$v$-region} ($v \in W$) is a component $I$ of $D - N(v)$, carrying $v$ as part of its identity. Set $B(I) = \{c \in A \setminus N(v) \colon c \text{ touches } I\}$ and $R(I) = \{t \in X \setminus N(v) \colon t \text{ touches } I\}$. Call $I$ \emph{active} if $B(I) \neq \varnothing$, else \emph{inactive}. A $v$-region $I$ and an $h$-region $H$ are \emph{linked} (at $s$ by $x$) if $s \in I \cap H$ and $x \in X \setminus (N(v) \cup N(h))$ is adjacent to $s$.

\emph{Basic rule.} For a $v$-region $I$, any $c \in B(I), t \in R(I)$ are nonadjacent (else $(c,t,b,v,u,c)$ is a $5$-hole), and every induced $c$--$t$ path $P$ through $I$ is even (else closing via $t,b,v,u,c$ gives an odd hole of length $\len(P)+4 \ge 7$, since the interior lies in $D-N(v)$).

\emph{Recovery convention.} Every structural statement below is implicitly certifying: on any failure with its input objects supplied, the proof deterministically recovers a checked certificate in $O(n^3)$ worst-case time unless stated otherwise. Searches invoke local recovery only on a first failure and halt immediately.

\subsection{Parity rules}

A set $T \subseteq V(F)$ is \emph{anticonnected} if $\overline{F}[T]$ is connected; an \emph{anticomponent} is a component in $\overline{F}$; an \emph{antipath} is an induced path in $\overline{F}$. A vertex is \emph{$T$-full} if complete to $T$ (hence outside $T$) and \emph{$T$-nonfull} otherwise; an edge is \emph{$T$-full} if both endpoints are $T$-full.

\begin{lemma}[Anchored parity]\label{lem:anchored-parity}
Let $T \subseteq V(F)$ be nonempty and anticonnected, and let $P = (p_0,\dots,p_r)$ be an induced path disjoint from $T$ with $T$-full endpoints.
\begin{enumerate}
  \item \emph{(Setting~1.)} If a $T$-full vertex $z \notin V(P) \cup T$ is anticomplete to $\{p_1,\dots,p_{r-1}\}$, then the number of $T$-full edges of $P$ has the parity of $r$.
  \item \emph{(Setting~2.)} If $r \ge 4$ and that count differs in parity from $r$, then in $O(n^3)$ time we either recover a certificate or find nonadjacent $w_1, w_2 \in T$ with $N(w_1) \cap \{p_1,\dots,p_{r-1}\} = \{p_1\}$ and $N(w_2) \cap \{p_1,\dots,p_{r-1}\} = \{p_{r-1}\}$; in particular, if $N(p_1) \cap T \subseteq N(p_{r-1}) \cap T$, we always recover a certificate.
\end{enumerate}
\end{lemma}
\begin{proof}
On parity failure, maximal subpaths (gaps) between successive $T$-full vertices of $P$ have lengths summing to $r$, with unit gaps being the $T$-full edges, so some gap $Q = (q_0,\dots,q_m)$ has odd length $m \ge 3$. Maintain nonempty anticonnected $T' \subseteq T$ (initially $T$) and an odd gap $Q = (q_0,\dots,q_m)$ of $P$ ($m \ge 3$) with $T'$-full endpoints and $T'$-nonfull interior, keeping $P$. Every nonempty subinterval $I = \{q_i,\dots,q_j\} \subseteq \{q_1,\dots,q_{m-1}\}$ admits a $T'$-full vertex $z^* \notin I \cup T'$ anticomplete to $I$—taking $z^* = z$ in Setting~1, or $z^* \in \{p_0,p_r\}$ in Setting~2 by inducedness of $P$—except possibly in Setting~2 when $I = \{p_1,\dots,p_{r-1}\}$. Because $r \ge 4$, that exception has at least three vertices and never consists of two consecutive vertices. Loop until terminating or shrinking $|T'|$.

\emph{Case~1: $T'$ is independent.} For $e \in E(Q)$, let $B_e \subseteq T'$ be the common neighbors of $e$'s endpoints; since $m \ge 3$, every edge has an internal endpoint, so $B_e \subsetneq T'$. Since $m$ is odd, choose $B^* \subsetneq T'$ of minimum size with odd multiplicity in $\{B_e \colon e \in E(Q)\}$, and put $J = T' \setminus B^* \neq \varnothing$. By minimality of $|B^*|$, strict subsets of $B^*$ appear evenly often while $B^*$ appears oddly often, so oddly many edges satisfy $B_e \subseteq B^*$ ($B_e \cap J = \varnothing$), leaving evenly many with $B_e \cap J \neq \varnothing$.

Mark every vertex of $Q$ touching $J$ (including $q_0,q_m$). Since $m$ is odd, oddly many gaps between consecutive marks are odd, whereas evenly many edges have $B_e \cap J \neq \varnothing$ (unit gaps with a common neighbor in $J$). Hence some odd gap $Q' = (q_i,\dots,q_j)$ is not such an edge. If $q_i,q_j$ share a neighbor $w \in J$, then $j-i \ge 3$ and closing $Q'$ via $w$ gives an odd hole. Else $1 \le i < j \le m-1$ ($q_0,q_m$ are $J$-full). Pick $w_1 \in J \cap N(q_i), w_2 \in J \cap N(q_j)$; they are distinct, nonadjacent ($T'$ is independent), anticomplete to $\{q_{i+1},\dots,q_{j-1}\}$, with $w_1 q_j, w_2 q_i \notin E(F)$. If $z^*$ exists for $\{q_i,\dots,q_j\}$, then $(z^*,w_1,q_i,\dots,q_j,w_2,z^*)$ is an odd hole; else we hit the Setting~2 exception $(q_i,q_j) = (p_1,p_{r-1})$, giving the claimed pair $(w_1,w_2)$ (excluded when $N(p_1) \cap T \subseteq N(p_{r-1}) \cap T$).

\emph{Case~2: $T'$ is not independent.} Then $H = \overline{F}[T']$ is connected and not a clique ($|T'| \ge 3$). Build an antipath $R$ in $T'$ of order $l \ge 3$ with endpoints $v,w$ so that $U = T' \setminus \{v\}, V = T' \setminus \{w\}$ are anticonnected, as is $M = U \cap V$ when $l$ is even: if $H$ has a cut vertex $c$, root a spanning tree of $H$ at $c$ and take a shortest path in $H$ between leaves in distinct components of $H-c$ (passing through $c$, so $l \ge 3$, and deleting either or both leaves keeps the tree connected); if $H$ is $2$-connected, take three consecutive vertices on a shortest path in $H$ between two nonadjacent vertices ($l = 3$).

Test whether $Q$ has oddly many $U$-full edges, then $V$-full edges, and (if $l$ is even) $M$-full edges. On the first failure for $T'' \in \{U,V,M\}$, replace $(T',Q)$ by $T''$ and an odd gap of length at least $3$ between successive $T''$-full vertices, and continue. If all tests pass, no internal vertex of $Q$ is both $U$- and $V$-full ($U \cup V = T'$), so the $U$- and $V$-full edge sets on $Q$ are disjoint and each has odd size.

If $l \ge 4$ is even, the $M$-full edges also have odd count and include the even-sized union of $U$- and $V$-full edges, giving an $M$-full edge $q_i q_{i+1}$ full to neither $U$ nor $V$. Both endpoints are complete to $R \setminus \{v,w\} \subseteq M$, while $v,w$ each have a nonneighbor in $\{q_i,q_{i+1}\}$. An endpoint nonadjacent to both $v,w$ closes $R$ in $\overline{F}$ to an odd antihole of order $l+1 \ge 5$; else, reversing $R$ if needed, $q_i v, q_{i+1} w \notin E(F)$ and $q_i w, q_{i+1} v \in E(F)$, so both are internal in $Q$, and with $z^*$ nonadjacent to both, $R$ (from $v$ to $w$) followed by $q_{i+1},z^*,q_i,v$ in $\overline{F}$ gives an odd antihole of order $l+3 \ge 7$.

If $l \ge 3$ is odd, let $A_U, A_V$ be the disjoint nonempty sets of internal $U$- and $V$-full vertices of $Q$. Nonadjacent $x \in A_U, y \in A_V$ close $R$ via $w,y,x,v$ in $\overline{F}$ to an odd antihole of order $l+2 \ge 5$. Else $A_U, A_V$ are complete to each other; since $Q$ has no $4$-cycle, one is a singleton (say $|A_U|=1$, reversing $R$). Since $m \ge 3$ and $Q$ has oddly many $U$-full edges, reversing $Q$ if needed gives $A_U = \{q_1\}$, forcing $A_V = \{q_2\}$ (sole internal neighbor of $q_1$) and then $q_2 q_m \in E(F)$ by the odd $V$-full edge count, forcing $m = 3$. Following $R$ from $v$ to $w$ then $q_2,q_0,q_3,q_1,v$ in $\overline{F}$ gives an odd antihole of order $l+4 \ge 7$ (nonconsecutive pairs among $\{q_0,q_1,q_2,q_3\}$ are exactly $E(Q)$).

Each Case~2 iteration runs depth-first search and parity scans in $O(n^2)$ ($O(n^3)$ across at most $n$ shrinkages); Case~1 runs at most once in $O(n^3)$ by comparing length-$|T'|$ vectors for $B_e$; certificate verification takes $O(n^2)$.
\end{proof}

\emph{Votes, territories, and the Gate Rule.} Fix $a \in A$. A label $v \in W$ is \emph{positive} for $a$ if $va \in E(F)$, else \emph{negative}. A \emph{positive class} for $a$ is an anticomponent of $W \cap N(a)$ (distinct classes are disjoint, nonempty, anticonnected, and mutually complete). For nonempty anticonnected $L \subseteq W$, an \emph{$L$-territory} is a component of the $L$-nonfull vertices of $D$ (a $v$-region when $L = \{v\}$), and a \emph{gate} of $S$ is an $L$-full vertex of $D \cup A \cup X$ touching $S$.

By \Cref{lem:anchored-parity}(1), we get the \emph{Gate Rule}: if $S$ is an $L$-territory, $v \in X \cup A$ is $L$-nonfull, and $g$ is a gate of $S$ with $g \in D$ or $v,g$ in opposite sets of $\{X,A\}$, then every induced $v$--$g$ path $P$ through $S$ is odd ($\len(P) = 1$ if $vg \in E(F)$; else prepend the anchor adjacent to $v$ and apply \Cref{lem:anchored-parity}(1) with the other anchor).

\begin{lemma}[Crossing]\label{lem:crossing}
Let $L, K \subseteq W$ be disjoint nonempty anticonnected sets complete to each other, and let $P = (p_0,\dots,p_r)$ be an induced path disjoint from $L \cup K$ with $p_0$ $L$-full and $K$-nonfull, $p_r$ $K$-full and $L$-nonfull, and interior nonfull to both. If some $z \notin V(P) \cup L \cup K$ is complete to $L \cup K$ and anticomplete to $V(P)$, then $r$ is odd.
\end{lemma}
\begin{proof}
Suppose $r \ge 2$ is even. Form $F'$ from $F[V(P) \cup L \cup \{z\}]$ by adding a vertex $w^*$ adjacent to the $K$-full vertices $L \cup \{z,p_r\}$. Path $P' = (p_0,\dots,p_r,w^*)$ is induced of odd length $r+1 \ge 3$ with $L$-full endpoints, zero $L$-full edges, and $z$ anticomplete to its interior, so \Cref{lem:anchored-parity}(1) in $F'$ returns an odd hole or antihole $C$ in $O(n^3)$ time. Done if $w^* \notin V(C)$; assume $w^* \in V(C)$.

If $C$ is an odd hole in $F'$, then $z \notin V(C)$: its other neighbor on $C$ would lie in $N_{F'}(z) \setminus \{w^*\} = L \subseteq N_{F'}(w^*)$, making a triangle. Thus $C - w^*$ is an induced odd path in $F$ ($\len \ge 3$) disjoint from $K$, with $K$-full endpoints and interior in $V(P) \setminus \{p_r\}$ ($K$-nonfull, avoiding $N(z)$); \Cref{lem:anchored-parity}(1) for $K, C-w^*, z$ recovers a certificate.

If $C$ is an odd antihole in $F'$, the two nonneighbors $a_1, a_2$ of $w^*$ on $C$ lie in $V(P) \setminus \{p_r\}$ ($K$-nonfull, nonadjacent to $z$, $a_1 a_2 \in E(F)$), while $V(C) \setminus \{w^*,a_1,a_2\}$ is $K$-full. Let $R$ be a shortest antipath from $a_1$ to $a_2$ through $K$ ($\len(R) \ge 2$). Closing $R$ via $z$ in $\overline{F}$ yields an odd antihole if $\len(R)$ is odd; if $\len(R)$ is even, replacing $(a_1,w^*,a_2)$ on $C$ in $\overline{F'}$ by $R$ gives an odd antihole in $\overline{F}$ of order $|V(C)| - 2 + \len(R) \ge 5$ ($V(C) \setminus \{w^*,a_1,a_2\}$ is complete to $K$). Lifting costs $O(n^3)$.
\end{proof}

\subsection{Moving a comparison}

Four lemmas transport label votes on $a \in A$ across territories, gates, and linked regions.

\begin{lemma}[Common port]\label{lem:common-port}
Fix $a \in A$, a nonempty anticonnected set $L \subseteq W$ of positive labels for $a$, an $L$-nonfull port $x \in X$, and a negative label $h \in W$ for $a$ with $hx \notin E(F)$. If $x$ reaches $a$ through $L$-nonfull vertices of $D$, and either (1) $h$ is $L$-nonfull or (2) $x$ also reaches $a$ through $D - N(h)$, then we recover a certificate in $O(n^3)$ time.
\end{lemma}
\begin{proof}
Here $h \notin L$. If $xa \in E(F)$, then $(a,x,b,h,u,a)$ is a $5$-hole. Else let $P$ be a shortest $x$--$a$ path through $L$-nonfull vertices of $D$; by the Gate Rule for $L$, $\len(P) \ge 3$ is odd.

If $h$ is $L$-nonfull, $L' = L \cup \{h\}$ is anticonnected, and $(b,x,\dots,a,u)$ is an induced odd path ($\len \ge 5$) with $L'$-full endpoints, zero $L'$-full edges ($ah \notin E(F)$), and $N(x) \cap L' \subseteq L = N(a) \cap L'$, recovering a certificate via \Cref{lem:anchored-parity}(2).

Otherwise $h$ is $L$-full and a shortest $x$--$a$ path $P_2$ exists through $D - N(h)$. If $P$ avoids $N(h)$ internally, closing via $a,u,h,b,x$ gives an odd hole. Else let $r$ be the first internal neighbor of $h$ on $P$, $P_1 = P[x,r]$, and $q$ the last vertex of $P_2$ in or touching $V(P_1)$; since $a \notin V(P_1)$, $q \notin V(P_1)$ (else its successor on $P_2$ touches $V(P_1)$). Shortest paths from $x, r$ to $q$ in $F[V(P_1) \cup \{q\}]$ plus $P_2[q,a]$ form induced paths $Q_x, Q_r$ to $a$. Path $Q_r$ (interior in $\{x\} \cup (D - N(h))$) is odd via $a,u,h,r$. Path $Q_x$ is even: via $a,u,h,b,x$ if $r \notin V(Q_x)$, or splitting at $r$ into two odd paths via $r,h,b,x$ and $a,u,h,r$. Let $z_0$ be the first $L$-full vertex on $P_2[q,a]$ (hence also on $Q_x, Q_r$, as $V(P_1)$ is $L$-nonfull). Prefixes $Q_x', Q_r'$ to $z_0$ have opposite parities, yet $Q_x'$ is odd (Gate Rule for $L$) and $(h,r,\dots,z_0)$ forces $Q_r'$ odd by \Cref{lem:anchored-parity}(1) with $z = u$, recovering a certificate in $O(n^3)$ time.
\end{proof}

\begin{lemma}[Leaving a territory]\label{lem:leaving-territory}
Fix $a \in A$, disjoint nonempty anticonnected sets $L, K \subseteq W$ complete to each other, an $L$-territory $S$, and a $K$-territory $U$. Suppose $s \in S \cap U$, $U \not\subseteq S$, and $p$ touches $S$ while avoiding $U$ and its neighbors.
\begin{enumerate}
  \item If $p = a$, $K = \{h\}$, and $L$ is positive or a negative singleton, then no $L$-nonfull port $v \in X \setminus N(h)$ has $vs \in E(F)$ and $va \notin E(F)$.
  \item If $L, K$ are positive, $p \in D \cup \{a\}$ is $L$-full, and some $v \in A \cup X$ is nonfull to both $L, K$, touches $U$, and is adjacent to $p$, then there exists a $K$-full $q \in S$ (independent of $v$) touching $U$ and adjacent to $p$ that is adjacent to every such $v$.
\end{enumerate}
\end{lemma}
\begin{proof}
Connectivity of $U \subseteq D$ with $s \in S \cap U$ and $U \not\subseteq S$ forces an $L$-full vertex in $U$. In~(1), let $v \in X$ be a purported port and let $E$ be a shortest path in $U$ from $s$ to the $L$-full vertices of $U$ (sole $L$-full vertex $e_0$, rest in $S \cap U$). In~(2), put $E = U$. Set $d = \ind{p \text{ is } L\text{-full}}$ ($d=1$ in~(2); in~(1), $d=1$ if $L$ is positive, $0$ if $L=\{\ell\}$ is negative).

Fix a shortest $s$--$p$ path $P_S$ through $S$ (independent of $v$ in~(2)), and let $q$ be its last vertex in or touching $E$. Since $p$ avoids $U$ and its neighbors, $q \neq p$, so $q \notin E$ (else its successor touches $E$), and $q \neq s$, so $q \in S \subseteq D$ is $L$-nonfull and touches $E$. Let $Q_{\mathrm{tail}} = P_S[q,p]$ and $J = V(Q_{\mathrm{tail}}) \setminus \{q,p\} \subseteq S$; then $J \cup \{p\}$ avoids $E$ and its neighbors. Take a shortest path $P_1$ in $F[E \cup \{q\}]$ from the $L$-full vertices of $E$ (say $e_1$) to $q$, and follow it by $Q_{\mathrm{tail}}$ to get an induced path $P_{\mathrm{all}}$ ($\len \ge 2$, $L$-nonfull interior in $D$). Then $\len(P_{\mathrm{all}}) \equiv 1-d \pmod 2$: by \Cref{lem:anchored-parity}(1) ($z=b$) if $d=1$, or via $a,u,\ell,e_1$ if $d=0$.

Two shared facts hold. First, \emph{if $v$ touches $J$, then $J$ is $K$-nonfull and $q$ is $K$-full}: else shortest paths from the $L$-full vertices of $E$ to $v$ through $E$ and from $v$ to the $K$-full vertices of $J$ through $J$ are odd (Gate Rule) and concatenate to an even crossing violating \Cref{lem:crossing} (anchor nonadjacent to $v$); if $q$ were also $K$-nonfull, $\{q\} \cup J$ would join $U$ and make $p$ touch $U$. Second, \emph{whenever $q$ is $K$-full (always true in~(2), as $E=U$ and $q \in D \setminus U$ touches $U$), $\len(Q_{\mathrm{tail}}) \equiv d \pmod 2$}: \Cref{lem:crossing} on $P_1$ ($z=b$) makes $\len(P_1)$ odd, and $\len(P_1)+\len(Q_{\mathrm{tail}}) = \len(P_{\mathrm{all}}) \equiv 1-d \pmod 2$.

\emph{Proof of~(1).} Here $p=a, K=\{h\}, vs \in E(F)$, and $va,vh \notin E(F)$. If $v$ touches $J$, then $J \neq \varnothing$ avoids $N(h)$, $qh \in E(F)$, and $\len(Q_{\mathrm{tail}}) \equiv d \pmod 2$. A shortest $v$--$a$ path $P_v$ through $J$ ($\len \ge 2$) has $\len(P_v) \equiv d \pmod 2$ via $L$ (Gate Rule if $d=1$, or via $a,u,\ell,b,v$ if $d=0$) and $\len(P_v) \equiv \ind{ah \in E(F)} \pmod 2$ via $h$ (closing via $a,h,b,v$ or $a,u,h,b,v$), so $\ind{ah \in E(F)} = d$; then $Q_{\mathrm{tail}}$ ($\len \ge 2$, interior $J$ anticomplete to $\{h,u\}$) closes via $h$ ($d=1$) or $u,h$ ($d=0$) to an odd hole. If $v$ avoids $N(J)$, follow a shortest $v$--$q$ path $P_2$ through $E$ by $Q_{\mathrm{tail}}$ to get an induced $v$--$a$ path $P_{\mathrm{alt}}$. We get $\len(P_{\mathrm{alt}}) \equiv d \pmod 2$: via $L$ if $e_0 \notin V(P_2)$, or splitting at $e_0$ into an odd prefix (Gate Rule) plus a suffix of length at least $2$ and parity $1-d$ (as for $P_{\mathrm{all}}$). Some vertex of $\{q\} \cup J$ touches $h$ (else $\{q\} \cup J \subseteq U$ makes $a$ touch $U$); to the first neighbor $z_1$ of $h$ on $Q_{\mathrm{tail}}-a$, the prefixes of $P_{\mathrm{all}}, P_{\mathrm{alt}}$ have opposite parities yet both are odd (\Cref{lem:crossing} with $z=b$, and Gate Rule for $\{h\}$).

\emph{Proof of~(2).} Here $L,K$ are positive, $d=1, E=U$, $q \in S$ is $K$-full touching $U$, and $\len(Q_{\mathrm{tail}})$ is odd. For any qualifying $v \in A \cup X$, suppose $vq \notin E(F)$. If $v$ avoids $N(J)$, a shortest $v$--$q$ path through $U$ is odd ($\len \ge 3$, Gate Rule for $K$) and closes with $Q_{\mathrm{tail}}, pv$ to an odd hole. Thus $v$ touches $J$, so $J$ is $K$-nonfull. Take shortest paths $T_v$ from $v$ to $q$ through $J$ and $R_v = (r_0,\dots,r_m=v)$ from the $L$-full vertices of $U$ to $v$ through $U$; both $\len(T_v)$ and $m$ are odd (Gate Rule). If $q$ is anticomplete to $R_v$, concatenating $R_v, T_v$ violates \Cref{lem:crossing} (anchor nonadjacent to $v$). Else let $i \le j$ be the first and last indices in $\{0,\dots,m-1\}$ adjacent to $q$: \Cref{lem:crossing} ($z=b$) on $(r_0,\dots,r_i,q)$ makes $i$ even, and Gate Rule for $K$ on $(r_m,\dots,r_j,q)$ makes $j$ odd, so $i < j \le m-2$. Then $(r_0,\dots,r_i,q)$ plus reversed $T_v$ is an induced $r_0$--$v$ path through $L$-nonfull vertices of $D$ of even length $(i+1)+\len(T_v)$, violating Gate Rule for $L$. Thus $vq \in E(F)$ for all qualifying $v$.

Pick one qualifying $v$ and suppose $\len(Q_{\mathrm{tail}}) \ge 3$. If $v$ avoids $N(J)$, closing $Q_{\mathrm{tail}}$ via $v$ gives an odd hole; hence $v$ touches $J$ and $J$ is $K$-nonfull. If $p$ is $K$-full, \Cref{lem:anchored-parity}(1) on $Q_{\mathrm{tail}}$ for $K$ ($z=b$) recovers a certificate. Else $p \in D$ is $K$-nonfull. With anchor $z \in \{u,b\}$ nonadjacent to $v$, shortest antipaths $R_1$ from $q$ to $v$ through $L$ and $R_2$ from $v$ to $p$ through $K$ ($\len \ge 2$) are even (else close via $z$ in $\overline{F}$), so $R_1, R_2$, and nonedge $pq$ form an odd antihole of order $\len(R_1)+\len(R_2)+1 \ge 5$ ($L,K$ mutually complete, $q$ $K$-full, $p$ $L$-full, $qv,vp \in E(F)$). Recovery costs $O(n^3)$.
\end{proof}

\emph{Vote transfer.} Immediately from \Cref{lem:leaving-territory}(1): fix $a \in A$, let $L$ be a positive class or negative singleton $\{\ell\}$ for $a$, let $S$ be an $L$-territory touching $a$, let an $h$-region $U$ ($h \in W$) meet $S$ at $s$ with $U \not\subseteq S$, and let $x \in X$ be $L$-nonfull with $xs \in E(F)$ and $xa,xh \notin E(F)$ (assuming $h\ell \in E(F)$ if $L=\{\ell\}$). Then $h$ has the same vote on $a$ as $L$, and $U$ touches $a$: indeed, $h \notin L$ (else $U \subseteq S$), $h$ is $L$-full (by assumption, maximality of $L$, or \Cref{lem:common-port}(1) if $L$ is positive and $h$ negative), \Cref{lem:leaving-territory}(1) makes $U$ touch $a$, and \Cref{lem:common-port}(2) excludes opposite votes.

\begin{lemma}[Transmission]\label{lem:gate-visibility}
Fix $a \in A$, distinct positive classes $L, K \subseteq W$ for $a$, a $K$-territory $U$ with an $L$-nonfull gate $q \in D$, and an $L$-full neighbor $p \in D \cup \{a\}$ of $q$ avoiding $U$ and its neighbors. If nonadjacent $x \in X, c \in A$ are nonfull to both $L, K$ and adjacent to $p, q$, then every $K$-nonfull $t \in X$ touching $U$ is adjacent to $q$, and likewise for every $K$-nonfull $t \in A$ touching $U$ with either $p \in D$ or $tp \in E(F)$.
\end{lemma}
\begin{proof}
Suppose a qualifying $t \in X \cup A$ has $tq \notin E(F)$. A shortest path $P = (t=p_0,\dots,p_d=q)$ through $U$ is odd of length $d \ge 3$ (Gate Rule for $K$). Since $t \neq p$, $tp \notin E(F)$ (else $(t,p_1,\dots,p_d,p,t)$ is an odd hole). This settles $tp \in E(F)$; if $t \in A$ and $p \in D$, swap $(u,b)$ and $(x,c)$ (the rest uses only that $L, K \subseteq W$ are disjoint, nonempty, anticonnected, and mutually complete), reducing to $t \in X$ with $tp \notin E(F)$.

A shortest antipath $R = (q,y_1,\dots,y_l,x)$ through $L$ ($l \ge 1$ as $qx \in E(F)$) has even length $l+1$ (else close via $u$ in $\overline{F}$). Put $T = V(R) \setminus \{q\} = \{y_1,\dots,y_l,x\}$; since $t \neq x$, $T$ is disjoint from the induced odd path $P^* = (b,p_0,\dots,p_d,p)$ ($\len = d+2 \ge 5$) with $T$-full endpoints. No $p_i$ ($0 \le i \le d$) is $T$-full: $p_d = q \notin N(y_1)$; if $p_i$ ($i \le d-2$) were $T$-full, a shortest antipath $R'$ from $x$ to $p_i$ through $K$ ($\len \ge 2$, even via $u$ in $\overline{F}$) would close with $R$ and $p_i q$ to an odd antihole of order $\len(R)+\len(R')+1 \ge 5$; and if $p_{d-1}$ were $T$-full, $(b,p_0,\dots,p_{d-1})$ with $z = p$ would violate \Cref{lem:anchored-parity}(1).

By \Cref{lem:anchored-parity}(2) on $T, P^*$, nonadjacent $w_1, w_2 \in T$ satisfy $N(w_1) \cap V(P) = \{p_0\}$ and $N(w_2) \cap V(P) = \{p_d\}$. Since $y_1$ is the sole nonneighbor of $q$ in $T$, $w_1 = y_1$, so $P-t$ is $L$-nonfull. Applying \Cref{lem:anchored-parity}(1) for $L$ on $P^*$ ($z = u$) makes $bt$ $L$-full, so $t$ is $L$-full; hence $w_2 = x$ is anticomplete to $P-q$. Now $tc \notin E(F)$ (else $5$-hole $(b,x,p,c,t,b)$, with $c \neq p$). For the first neighbor $p_i$ ($i \ge 1$) of $c$ on $P$, \Cref{lem:anchored-parity}(1) for $L$ on $(p_0,\dots,p_i,c,u)$ ($z = b$) forces $i+2$ even, so $2 \le i < d$ and $(p_0,\dots,p_i,c,p,x,b,p_0)$ is an odd hole of length $i+5 \ge 7$. Recovery costs $O(n^3)$.
\end{proof}

\begin{lemma}[Linked nonadjacent labels]\label{lem:nonadjacent-pair}
If a $v$-region $I$ and an $h$-region $H$ are linked (at $s \in I \cap H$ by $x \in X \setminus (N(v) \cup N(h))$) with $vh \notin E(F)$, then every $c \in B(I)$ and $t \in R(H)$ are nonadjacent and joined by an induced even path through $I \cup H$.
\end{lemma}
\begin{proof}
If $c$ touches $H$, then $ch \notin E(F)$ by \Cref{lem:common-port}(1) (target $c$, positive $\{h\}$, port $x$, negative $v$), so $c \in B(H)$ and the Basic Rule in $H$ suffices. If $t$ touches $I$ and $tv \notin E(F)$, use $I$; if $tv \in E(F)$, then $h$ is anticomplete to $I$ (else a shortest $t$--$h$ path through $I$ closes via $h,b,t$ and $h,u,v,t$ with opposite parities), so $I \subseteq H$ by connectivity at $s$, reducing to the first case.

Else $c$ avoids $N(H)$ and $t$ avoids $N(I)$. Let $P = (c=p_0,\dots,p_m=t)$ be a shortest path in $F[I \cup H \cup \{c,t\}] - ct$; then $p_1 \in I \setminus H, p_{m-1} \in H \setminus I$, so $m \ge 3$. Deleting $I \cap H$ from $(p_1,\dots,p_{m-1})$ leaves maximal consecutive groups $G_1,\dots,G_{2r}$ ($r \ge 1$) alternating between $I \setminus H$ and $H \setminus I$, with first and last vertices $\alpha_j, \beta_j$ on $P$. Each \emph{transition} $T_j = P[\beta_j,\alpha_{j+1}]$ ($1 \le j < 2r$) has interior in $I \cap H$ and endpoints bordering opposite regions (adjacent to opposite labels among $v, h$), so closing via $v,b,h$ forces $\len(T_j)$ even. Prefix $P_{\mathrm{pre}} = P[c,\alpha_2]$ ($\len \ge 2$, interior in $I$, $\alpha_2 v \in E(F)$) is odd via $\alpha_2,v,u,c$, and symmetrically $P_{\mathrm{suf}} = P[\beta_{2r-1},t]$ is odd via $t,b,h,\beta_{2r-1}$. Each \emph{intermediate section} $M_j = P[\beta_{j-1},\alpha_{j+1}]$ ($2 \le j < 2r$) contains $T_{j-1}, T_j$ ($\len \ge 4$), has interior in $H$ (even $j$) or $I$ (odd $j$), and closes via $h$ (or $v$) to force $\len(M_j)$ even. Covering $P$ by $P_{\mathrm{pre}}, M_2,\dots,M_{2r-1}, P_{\mathrm{suf}}$ double-counts only the transitions $T_j$:
\begin{equation*}
  \len(P) = \len(P_{\mathrm{pre}}) + \sum_{j=2}^{2r-1} \len(M_j) + \len(P_{\mathrm{suf}}) - \sum_{j=1}^{2r-1} \len(T_j) \equiv 1 + 0 + 1 - 0 \equiv 0 \pmod 2.
\end{equation*}
Thus $m \ge 4$ is even; if $ct \in E(F)$, $P$ plus $ct$ is an odd hole, else $P$ suffices. Recovery costs $O(n^3)$.
\end{proof}

\subsection{Consistency along a chain}

Label votes on $a \in A$ cannot flip along a simple chain of linked regions whose inactive regions are isolated and nonadjacent to their neighbors' labels; we track the chain with a monotone stack of positive-class territories and gates.

\begin{theorem}[Chain consistency]\label{thm:chain-consistency}
Fix an anchor pair $(u, b)$ and $a \in A$. Suppose $(I_0,\dots,I_m)$ is a simple chain of distinct regions ($I_j$ a $v_j$-region) where: (1) each $I_j, I_{j+1}$ are linked at supplied $s_j \in I_j \cap I_{j+1}$ by supplied $x_j \in X \setminus (N(v_j) \cup N(v_{j+1}))$; (2) no two consecutive regions are inactive; (3) every internal inactive label $v_j$ ($1 \le j < m$) is nonadjacent to $v_{j-1}, v_{j+1}$; and (4) vertex $a$ touches $I_0, I_m$, while $v_0, v_m$ disagree on $a$. Then we deterministically recover a checked certificate in $O(n^4)$ worst-case time.
\end{theorem}
\begin{proof}
Reversing if needed, $v_0$ is positive and $v_m$ negative for $a$, so $a \in B(I_m)$ and $I_m$ is active ($I_0$ may be inactive).

\emph{Invariants and reset.} Walking from $I_0$ to $I_m$, we maintain a stack $(L_i,S_i,q_i)_{i=0}^k$ ($k \ge 0, q_0=a$) of positive classes, $L_i$-territories, and gates such that for $1 \le i \le k$:
\begin{enumerate}
  \item[(S1)] gate $q_i \in S_{i-1}$ is $L_i$-full, touches $S_i$, and is adjacent to $q_{i-1}$, while $S_i$ avoids $q_0,\dots,q_{i-1}$ and their neighbors;
  \item[(S2)] every $L_i$-nonfull $t \in X$ touching $S_i$, and every $L_i$-nonfull $c \in A$ touching $S_i$ with $ca \in E(F)$, is adjacent to $q_i$.
\end{enumerate}
By~(S1), $q_0,\dots,q_k$ are pairwise distinct ($q_i q_{i-1} \in E(F)$ and $q_i \in S_{i-1}$ avoids $q_0,\dots,q_{i-2}$), so $k \le |D| < n$. At the current $v$-region $I$:
\begin{enumerate}
  \item[(R1)] we have $I \subseteq S_k$, and $B(I) \cup R(I)$ is $L_i$-nonfull for $0 \le i \le k$;
  \item[(R2)] if $k > 0$, then $v$ is positive and $B(I) \cup R(I)$ is complete to $\{q_0,\dots,q_k\}$;
  \item[(R3)] if $k > 0$ and $I$ is inactive, we keep $c^* \in B(J)$ from $I$'s active predecessor $J$ with $J$ positive, $J \subseteq S_k$, and $c^*$ anticomplete to $R(I)$, $L_i$-nonfull ($0 \le i \le k$), and complete to $\{q_0,\dots,q_k\}$.
\end{enumerate}
Whenever a region $H$ has positive label $h$ whose positive class $K$ has territory $U \supseteq H$ touching $a$, \emph{reset} to $k=0$ with $(L_0,S_0,q_0)=(K,U,a)$: (S1)--(S2) and~(R2)--(R3) are vacuous, and~(R1) holds as $B(H) \cup R(H)$ avoids $N(h)$. Initialize by resetting at $I_0$ (even if inactive).

Assume the invariants hold at $I$ (label $v$) and step to $H$ (label $h$), linked at $s \in I \cap H$ by $x \in R(I) \cap R(H)$. By~(R1)--(R2), $x$ is $L_i$-nonfull ($0 \le i \le k$), and complete to $\{q_0,\dots,q_k\}$ (hence $xa \in E(F)$) if $k > 0$.

\emph{Entry.} Invoked when $H \subseteq S_k$ (directly or after Escape), given $x \in R(H)$ $L_i$-nonfull ($0 \le i \le k$) and $xa \in E(F)$ if $k > 0$, plus for inactive $H$ (internal, so $I$ is active and $vh \notin E(F)$) $I \subseteq S_k$ and an $L_k$-nonfull $c_0 \in B(I)$ ($v$ positive, $c_0 a \in E(F)$ if $k > 0$). First, $B(H) \cup R(H)$ is $L_k$-nonfull: for active $H$, any $c \in B(H), t \in R(H)$ are nonadjacent with an induced even path through $H \subseteq S_k$ (Basic Rule), forcing equal $L_k$-fullness (else Gate Rule fails), so $t=x$ fixes $B(H)$ then $R(H)$; for inactive $H$, \Cref{lem:nonadjacent-pair} on $I,H$ gives $c_0 t \notin E(F)$ and an induced even path through $I \cup H \subseteq S_k$, forcing $R(H)$ $L_k$-nonfull.

If $k=0$, we are done. Else $k > 0$: $xa \in E(F), xh \notin E(F)$ force $h$ positive ($5$-hole $(a,x,b,h,u,a)$). Put $C_H = B(H)$ if $H$ is active—each $c \in B(H)$ has $ca \in E(F)$, else its even path to $x$ through $H \subseteq S_k$ (avoiding $N[a]$ by~(S1)) closes via $x,a,u,c$—or $C_H = \{c_0\}$ if $H$ is inactive. By~(S2) at $k$, $C_H \cup R(H)$ is complete to $q_k$. Propagate for $i = k,\dots,1$: given $C_H \cup R(H) \subseteq N(q_i)$, all of $C_H \cup R(H)$ touch $S_{i-1}$ ($q_i \in S_{i-1}$). For each $c \in C_H$, $(b,x,q_i,c)$ ($z=u$) forces $c$ $L_{i-1}$-nonfull (\Cref{lem:anchored-parity}(1)); fixing one $c \in C_H$, $(t,q_i,c,u)$ ($z=b$) forces each $t \in R(H)$ $L_{i-1}$-nonfull. If $i > 1$,~(S2) at $i-1$ gives completeness to $q_{i-1}$; at $i=1$, $C_H$ already touches $a$, and each $t \in R(H)$ has $ta \in E(F)$ (else $(b,t,q_1,a)$ with $z=u$ fails \Cref{lem:anchored-parity}(1) for $L_0$). This restores~(R1)--(R3) (keeping $c^*=c_0, J=I$ if $H$ is inactive).

\emph{Escape.} Suppose $H \not\subseteq S_k$. If $xa \notin E(F)$, then $k=0$ by~(R2), and Vote Transfer (\Cref{lem:leaving-territory}) on $L_0,S_0,H,x$ gives $h$ positive and $H$ touching $a$, so reset at $H$. Else $xa \in E(F)$, forcing $v,h$ positive ($5$-holes via $a,x,b,u$). Let $K$ be $h$'s positive class and $U$ its territory containing $H$; reset if $U$ touches $a$, else $U$ avoids $N(a)$. Pick $c \in A$ with $ca \in E(F), cx \notin E(F)$, touching $U$ and $K$-nonfull, and (if $k > 0$) complete to $\{q_0,\dots,q_k\}$ and $L_i$-nonfull ($0 \le i \le k$):
\begin{itemize}
  \item If $k=0$ and $H$ is active, take any $c \in B(H)$ ($cx \notin E(F)$ by Basic Rule; $ca \in E(F)$ else even path through $H \subseteq U$ closes via $x,a,u,c$).
  \item If $I$ is active and $vh \notin E(F)$ (covering every inactive $H$), take any $c \in B(I)$: then $v \in K$, so $I \subseteq U$ across $s$, making $c$ $K$-nonfull and touching $U$ ($ca \in E(F)$ as above if $k=0$; old invariants from~(R1)--(R2) if $k > 0$).
  \item If $k > 0$, $I$ is active, and $vh \in E(F)$, take any $c \in B(I)$: Vote Transfer with target $c$, negative $\{v\}$, territory $I$, escaping $H$ ($H \not\subseteq S_k \supseteq I$), and port $x$ gives $c \in B(H)$, hence $K$-nonfull and touching $U$.
  \item If $k > 0$ and $I$ is inactive, take $c = c^* \in B(J)$ from~(R3): label $v$ is nonadjacent to both $J$'s positive label $w_J$ and $h$, so $w_J,v,h \in K$ and $J,I \subseteq U$ across the links, making $c^*$ $K$-nonfull and touching $U$.
\end{itemize}

Let $j \in \{1,\dots,k\}$ be minimal with $q_j$ in or touching $U$ (or $j=k+1$ if none). Truncate to depth $j-1$ and put $(L,S,p) = (L_{j-1},S_{j-1},q_{j-1})$; then $U$ avoids $q_0,\dots,q_{j-1}$ and their neighbors, and $x$ is $L_i$-nonfull ($0 \le i < j$) and adjacent to $p$.

In \emph{Case~T1} ($j \le k$, $q_j \notin U$ touches $U$), put $q = q_j$: then $q \in D \setminus U$ is $K$-full, $q \in S$ ($L$-nonfull) and $qp \in E(F)$ by old~(S1), and since old $k \ge 1$, $x,c$ are $L$- and $K$-nonfull and adjacent to $p,q$. In \emph{Case~T2} ($j=k+1$, or $j \le k$ with $q_j \in U$), $S \cap U$ contains $s$ or $q_j$. If $U \subseteq S$, then $j \le k$ ($H \not\subseteq S_k$) and $H \subseteq U \subseteq S_{j-1}$, so invoke Entry at depth $j-1$ (for inactive $H$, the second bullet gives $I \subseteq U \subseteq S_{j-1}$, $v$ positive, and $c \in B(I)$ adjacent to $a$ and $L_{j-1}$-nonfull since old $k \ge 1$). If $U \not\subseteq S$, then $K \neq L$, and \Cref{lem:leaving-territory}(2) on $L,K,S,U,p,x$ gives a $K$-full $q \in S$ touching $U$ with $qp,qx \in E(F)$. If old $k > 0$, vertex $c$ also satisfies \Cref{lem:leaving-territory}(2) and is adjacent to $q$; if old $k=0$ ($j=1, p=a$), $cq \in E(F)$ (else a shortest $c$--$q$ path through $U$ is odd by Gate Rule for $K$ and closes via $a$), and then $(b,x,q,c)$ ($z=u$) makes $c$ $L$-nonfull (\Cref{lem:anchored-parity}(1)).

Whenever $q$ is produced (Case~T1 or $U \not\subseteq S$ in Case~T2), $q \in S$ is $K$-full and $L$-nonfull ($K \neq L$) with $qp \in E(F)$, $U$ avoids $q_0,\dots,q_{j-1}$ and their neighbors, and nonadjacent $x \in X, c \in A$ are $L$- and $K$-nonfull and adjacent to $p,q$. Push $(L_j,S_j,q_j) = (K,U,q)$: (S1) holds by construction and \Cref{lem:gate-visibility} gives~(S2) ($p=a$ if $j=1$, $p \in D$ if $j > 1$). Invoke Entry into $H \subseteq U$ (with $I \subseteq U, v \in K, c \in B(I)$ if $H$ is inactive).

\emph{Termination and $O(n^4)$ time.} Entering $I_m$ (negative $v_m$, $a \in B(I_m)$) fails:~(R2) forbids $k > 0$, while~(R1) at $k=0$ makes $a$ $L_0$-nonfull, contradicting that $L_0$ is positive. For $(u,b),a$, precompute positive classes and $L$-fullness ($O(n^2)$), all $L$-territories and contacts ($O(n^2)$ per class, $O(n^3)$ total), and all $v$-regions, $B(I), R(I)$ ($O(n^3)$). At most $|W|\cdot|D| \le n^2$ regions exist, so $m \le n^2$. Each step updates the stack ($H \subseteq S_k$ and scanning $q_1,\dots,q_k$ in $O(n)$, one $O(n^2)$ BFS in $S$ for $P_S,q$ in Case~T2) and checks all conclusions—nonadjacency of $B(H) \times R(H)$, $L_i$-nonfullness and gate adjacencies over $B(H) \cup R(H)$ and $k < n$ records, witness properties of $c$, and~(S2) on $U$ over $X \cup A$—in $O(n^2)$ time. Local $O(n^3)$ recovery runs once on the first failure and halts: total $O(n^3) + n^2 \cdot O(n^2) + O(n^3) = O(n^4)$.
\end{proof}

\subsection{All links at one vertex}

To keep the region graph sparse ($O(n^2)$ edges), we compress all links at a vertex $s \in D$ into a star. Fix $(u,b)$ and $s \in D$, and define the bipartite \emph{incidence graph} $\mathcal{B}_s$ on $W_s = W \setminus N(s)$ and $X_s = X \cap N(s)$, with $vx \in E(\mathcal{B}_s)$ when $vx \notin E(F)$. For $v \in W_s$, let $C_v$ be the $v$-region containing $s$ and $P_v = X_s \setminus N(v) = N_{\mathcal{B}_s}(v)$, calling $v$ \emph{active} or \emph{inactive} according to $C_v$. Regions $C_v, C_h$ are linked at $s$ exactly when $P_v \cap P_h \neq \varnothing$.

\begin{lemma}[Horizontal structure]\label{lem:horizontal}
In any connected component of $\mathcal{B}_s$:
\begin{enumerate}
  \item all active labels have the exact same port set $P_v$;
  \item for every active $y$ and inactive $z$ in the component, either (a) $yz \notin E(F)$ and $P_y = P_z$, or (b) $C_z \subsetneq C_y$ and every vertex of $A$ touching $C_z$ is adjacent to $y$.
\end{enumerate}
\end{lemma}
\begin{proof}
We first establish the properties of alternating antipaths in $\mathcal{B}_s$, then extend them to intersecting and disjoint port sets.

\paragraph{Part 1: Alternating antipaths.}
Let $R = (r_0,\dots,r_{2k}) = (y,x_1,w_1,\dots,w_{k-1},x_k,z)$ ($k \ge 1$) be an antipath alternating between $w_i \in W_s$ and $x_i \in X_s$. We claim: (A1) for each $a \in B(C_y)$, either $C_z \subsetneq C_y$ or $a \in B(C_z)$; (A2) if $C_z \subseteq C_y$, every $a \in A \setminus N(y)$ touching $C_z$ lies in $B(C_z)$.

For an edge $e=pq$ disjoint from $N[b]$, \emph{mark} $r_j$ if $e$ is $\{r_j\}$-full, let $\sigma(e) \in \F_2$ be the parity of consecutive pairs $(r_j,r_{j+1})$ ($0 \le j < 2k$) containing a mark, and sum $\sigma(P) = \sum_{e \in E(P)} \sigma(e) \pmod 2$ over paths disjoint from $N[b]$.

\emph{Path identity:} on any induced path $P$ from $s$ to $a \in A \setminus N(y)$ through $D$, $\sigma(P) = \ind{za \in E(F)} \pmod 2$. Append $u$ to form $P^+ = (s,\dots,a,u)$ (disjoint from $N[b]$). For each consecutive pair $M_j = \{r_j,r_{j+1}\}$ (nonadjacent label and port, both adjacent to $b$ which is anticomplete to $V(P^+)$), mark vertices of $P^+$ touching $M_j$ (including $s,u$). Every odd gap between marks must be a unit gap with a common neighbor in $M_j$ (longer odd gaps with a common neighbor close through it; odd gaps with opposite neighbors close via $r_j,b,r_{j+1}$). Conversely, each edge where $M_j$ has a mark is such a unit gap, so $M_j$ contributes $\len(P^+) \pmod 2$. Summing over $2k$ pairs gives $\sigma(P^+) = 0$. On $au$, no port is adjacent to $u$, internal labels $w_1,\dots,w_{k-1}$ lie in two pairs (canceling), $y$ is unmarked ($ay \notin E(F)$), and $z$ lies in one pair, giving $\sigma(P) = \sigma(au) = \ind{za \in E(F)}$.

\emph{Suffix identity:} for any edge $e=pq$ disjoint from $N[b]$ with $y$ unmarked, $\sigma(e)$ equals the parity of nonempty suffixes $K_j = \{r_j,\dots,r_{2k}\}$ ($1 \le j \le 2k$) for which $e$ is $K_j$-full; hence $\sigma(e) = 0$ if $y,z$ are unmarked. Partition marks into maximal runs $[r_\alpha,r_\beta]$ ($\alpha \ge 1$). Any bounded run ($\beta < 2k$) has odd size $t = \beta-\alpha+1$: else antipath $R' = (r_{\alpha-1},\dots,r_{\beta+1})$ of even order $\ell = t+2 \ge 4$ has $p,q$ complete to its interior and unmarked flanks, closing in $\overline{F}$ via an endpoint nonadjacent to both flanks (order $\ell+1 \ge 5$) or via $p,b,q$ when $p,q$ fail opposite flanks (order $\ell+3 \ge 7$). Bounded runs touch $t+1 \equiv 0 \pmod 2$ pairs; a final run at $z$ of size $t$ touches $t$ pairs and contains $t$ full nonempty suffixes.

If $C_y,C_z$ are comparable and $a \in A \setminus N(y)$ touches $C_y \cap C_z$ (covering~(A2), and~(A1) unless $C_z \subsetneq C_y$), a shortest $s$--$a$ path $P$ through $C_y \cap C_z$ has $y,z$ unmarked throughout, so $\ind{za \in E(F)} = \sigma(P) = 0$.

Now assume $C_y,C_z$ are incomparable and $a \in B(C_y)$. Let $B_0$ be a shortest path in $C_z$ from $s$ to $C_z \setminus C_y$, ending at $r \in C_z \setminus C_y$ ($ry \in E(F), rz \notin E(F)$, $B_0-r \subseteq C_y \cap C_z$). On a shortest $s$--$a$ path $P_0$ through $C_y$, let $q$ be the last vertex in or touching $V(B_0)$ ($q \notin V(B_0)$ since $a \notin V(B_0)$). Shortest paths in $F[V(B_0) \cup \{q\}]$ from $s,r$ to $q$ plus $P_0[q,a]$ yield induced paths $P$ (from $s$) and $T$ (from $r$) to $a$. Both $y,z$ are unmarked on every edge up to $q$ ($r$ is the sole neighbor of $y$ in $V(B_0) \cup \{q\}$, and $V(B_0) \subseteq C_z$), so $\sigma(T) = \sigma(P) = \ind{za \in E(F)}$.

Closing $T$ (interior in $C_y$) via $a,u,y,r$ gives an induced cycle $H$ of length $\len(T)+3 \ge 4$, forcing $\len(T)$ odd and $H$ even. Since $y$ is unmarked on $T$, the suffix identity gives $\sigma(T) = \sum_{j=1}^{2k} n_{K_j}(T) \pmod 2$, where $n_K(T)$ counts $K$-full edges of $T$. Fix $K = K_j$. If $T$ has no $K$-full vertex, $n_K(T) = 0$. Else let $p,p'$ be the first and last $K$-full vertices on $T$; by \Cref{lem:anchored-parity}(1) ($z=b$), $n_K(T) \equiv \len(T[p,p']) \pmod 2$. Splitting even cycle $H$ into $T[p,p']$, $Q_1 = (y,r,\dots,p)$, and $Q_2 = (y,u,a,\dots,p')$ gives $\len(T[p,p']) \equiv \len(Q_1)+\len(Q_2) \pmod 2$; both $Q_1,Q_2$ are induced since $r$ is $K$-nonfull ($rz \notin E(F)$, so $p,p' \neq r$). For $j \ge 2$ ($x_1 \notin K$), $y$ is $K$-full: by \Cref{lem:anchored-parity}(1) ($z=b$), $Q_1$ has zero $K$-full edges ($\len(Q_1)$ even), while on $Q_2$ only $yu$ and (if $p'=a$) $ua$ can be $K$-full; since $x_k \in K_j$ has $x_k u \notin E(F)$ for $2 \le j < 2k$, only $K_{2k}=\{z\}$ contributes, giving $n_{\{z\}}(T) \equiv 1+\ind{za \in E(F)} \pmod 2$ whenever $T$ touches $z$. For $K_1$, $n_{K_1}(T) = 0$ if $p=p'$; if $p \neq p'$, prepending $b$ gives induced paths $Q_1' = (b,y,r,\dots,p)$ and $Q_2' = (b,y,u,\dots,p')$ with $K_1$-full endpoints, zero $K_1$-full internal vertices ($y,u \notin N(x_1)$), and extra vertices $p',p$ anticomplete to their interiors (inducedness of $H$, $p \neq p',r$), so \Cref{lem:anchored-parity}(1) makes $\len(Q_1)+1$ and $\len(Q_2)+1$ even, hence $\len(Q_1)+\len(Q_2) \equiv 0 \pmod 2$.

Thus $\sigma(T) = n_{\{z\}}(T) \pmod 2$. If $za \in E(F)$, then $a \in V(T)$ is adjacent to $z$ so $\sigma(T) = 0 \neq 1$, contradiction. Hence $za \notin E(F)$ and $\sigma(T) = 0$, forbidding any neighbor of $z$ on $T$; connectivity from $r \in C_z$ places $T-a \subseteq C_z$, so $a \in B(C_z)$, proving~(A1)--(A2).

\paragraph{Part 2: Intersecting port sets and shortest incidence paths.}
For $y,z \in W_s$: (F1) if $yz \notin E(F)$ and $t \in P_z \setminus P_y$, then $C_y \subseteq C_z$ (else a shortest $t$--$z$ path via $C_y$ closes via $z,b,t$ and $z,u,y,t$ with opposite parities); (F2) if $P_y \neq P_z$, then $B(C_y) \cap B(C_z) = \varnothing$ (swapping $y,z$ so $t \in P_z \setminus P_y$ and swapping $(u,b)$, any $a \in B(C_y) \cap B(C_z)$ fails \Cref{lem:common-port}(2) with target $t$, positive $\{y\}$, negative $z$, port $a$); (F3) if $P_y \cap P_z \neq \varnothing$ and $C_z \subseteq C_y$, every $a \in A$ touching $C_z$ has the same adjacency to $y,z$ (so $B(C_z) \subseteq B(C_y)$, else $x \in P_y \cap P_z$ fails \Cref{lem:common-port}(2) via $C_z$).

\emph{Intersecting port sets ($P_y \cap P_z \neq \varnothing, y \neq z$).} If $yz \notin E(F)$ and $P_y = P_z$, (1)--(2) hold. If $yz \notin E(F)$ and $P_y \neq P_z$,~(F1)--(F3) make $C_y,C_z$ comparable with $B(\text{smaller}) \subseteq B(\text{larger})$ and $B(C_y) \cap B(C_z) = \varnothing$, so the smaller region is inactive; thus not both are active, and for active $y$, inactive $z$ we get $C_z \subsetneq C_y$ and every $a \in A$ touching $C_z$ adjacent to $z$, hence to $y$ by~(F3). If $yz \in E(F)$,~(A1)--(A2) on $(y,x,z)$ ($x \in P_y \cap P_z$) forbid two active labels with $P_y \neq P_z$ ($C_z \subsetneq C_y \subsetneq C_z$ via~(F2)) and give~(2b) for active $y$, inactive $z$ ($B(C_z) = \varnothing$).

\emph{Disjoint port sets ($P_y \cap P_z = \varnothing$).} With at least one of $y,z$ active, let $R = (y=w_0,x_1,w_1,\dots,x_k,w_k=z)$ be a shortest path in $\mathcal{B}_s$ ($k \ge 2$); each $x_i$ is nonadjacent only to $w_{i-1},w_i$ on $R$. At any active endpoint (say $y$), $w_0 w_1 \in E(F)$: else $x_2 \in P_{w_1} \setminus P_y$ gives $C_y \subseteq C_{w_1}$ by~(F1) and $x_1 \in P_y \cap P_{w_1}$ gives $B(C_y) \subseteq B(C_{w_1})$ by~(F3), contradicting the intersecting case ($P_y \neq P_{w_1}$).

All port pairs $x_i x_j$ ($i<j$) and nonconsecutive label pairs $w_\alpha w_\beta$ ($\alpha+2 \le \beta$) share one adjacency $e \in \{0,1\}$. For nonconsecutive $w_\alpha,w_\beta$ and incident ports $x_p \in P_{w_\alpha}, x_q \in P_{w_\beta}$ on $R$, disagreeing adjacencies yield a $5$-hole $(w_\alpha,w_\beta,x_p,s,x_q,w_\alpha)$ or $(x_p,x_q,w_\alpha,u,w_\beta,x_p)$, so $\ind{w_\alpha w_\beta \in E(F)} = \ind{x_p x_q \in E(F)}$. Comparing $x_i x_j$ via $w_{i-1} w_j$ equates it with $x_{i-1} x_j$ ($i>1$) and $x_i x_{j+1}$ ($j<k$), inductively matching $e = \ind{x_1 x_k \in E(F)}$, and then $w_\alpha w_\beta$ matches $x_{\alpha+1} x_\beta$.

\emph{Subcase $e=0$.} Reversing if needed, $z$ is active. Since $yz \notin E(F)$,~(F1) with $x=x_1 \in P_y \setminus P_z$ and $t=x_k \in P_z \setminus P_y$ gives $C_y = C_z$. Pick $a \in B(C_z)$; then $ay \in E(F)$ by~(F2) and $at \notin E(F)$ by Basic Rule. If $k \ge 3$, port $x_{k-1}$ (adjacent to $y,z$, nonadjacent to $w_{k-1}$) must be adjacent to $a$ (else a shortest $x_{k-1}$--$a$ path via $C_y$ closes via $a,y,x_{k-1}$ and $a,u,z,x_{k-1}$ with opposite parities), forcing $a w_{k-1} \in E(F)$ ($5$-hole $(a,x_{k-1},b,w_{k-1},u,a)$); since $y w_{k-1} \notin E(F)$ and $t \in P_{w_{k-1}} \setminus P_y$,~(F1) gives $C_y \subseteq C_{w_{k-1}}$, and a shortest $t$--$a$ path via $C_y$ closes via $a,y,t$ and $a,w_{k-1},b,t$ with opposite parities. If $k=2$ ($R=(y,x,w_1,t,z)$), take a shortest path $Q=(s=q_0,\dots,q_m=a)$ through $C_y=C_z$. Here $m \ge 2$ (if $sa \in E(F)$, whichever pair $(y,w_1),(w_1,z)$ disagrees on $a$ fails \Cref{lem:common-port}(2) via $s$) and $ax \notin E(F)$ ($5$-hole $(a,x,s,t,y,a)$ as $xt \notin E(F)$). Let $i,j \in \{0,\dots,m-1\}$ be the last indices adjacent to $x,t$. Suffixes $Q_x=(x,q_i,\dots,a)$ and $Q_t=(t,q_j,\dots,a)$ ($\len \ge 2$) close via $a,y,b,x$ (odd) and $a,y,t$ (even), so $i,j$ have opposite parities. If $i<j$ and $j \ge 2$, $(t,q_j,\dots,a,u,z,x,s,t)$ is an odd hole; if $j<i$ and $i \ge 2$, $(x,q_i,\dots,a,y,t,s,x)$ is an odd hole ($s$ and the earlier port are anticomplete to the suffix). Else $\{i,j\}=\{0,1\}$. Let $q_r$ be the first neighbor of $w_1$ among $q_1,\dots,q_{m-1}$, or $r=m$ ($q_r=a$) if none. Prefixes of $Q_x,Q_t$ to $q_r$ have opposite parities (lengths $\ge 1$, so the even one has length $\ge 2$): if $r<m$, closing the even prefix via $q_r,w_1,b$ gives an odd hole; if $r=m$, both lengths are at least $2$ and closing via $a,w_1,b$ ($a w_1 \in E(F)$) or $a,u,w_1,b$ ($a w_1 \notin E(F)$) gives an odd hole for one prefix.

\emph{Subcase $e=1$.} Consecutive internal labels $w_i,w_{i+1}$ ($1 \le i \le k-2$) are adjacent, else $(u,x_i,w_i,w_{i+1},x_{i+2},u)$ is a $5$-antihole. If both $y,z$ are active, the active-endpoint rule makes $R$ an antipath; reversing so $|C_y| \le |C_z|$ ($C_z \not\subsetneq C_y$),~(A1) for any $a \in B(C_y)$ gives $a \in B(C_z)$, contradicting~(F2). If $y$ is active and $z$ inactive, only $(h,z)=(w_{k-1},w_k)$ can fail adjacency. If $hz \in E(F)$, $R$ is an antipath and~(A1)--(A2) give~(2b). If $hz \notin E(F)$, $x_{k-1} \in P_h \setminus P_z$ gives $C_z \subseteq C_h$ by~(F1), and $x_k \in P_h \setminus P_y$ forces $h$ inactive by the active case; the intersecting case ($k=2$) or~(A1)--(A2) on $R'=(y,x_1,\dots,x_{k-1},h)$ ($k \ge 3$) gives $C_h \subsetneq C_y$ and every $a \in A$ touching $C_h$ adjacent to $y$, hence also for $C_z \subseteq C_h$.

Building $\mathcal{B}_s$, finding $R$, regions, port sets, and evaluating $\sigma$ and all $n_{K_j}(T)$ across $2k \le 2n$ suffixes take $O(n^2)$ (precomputing each vertex's last nonneighbor on $R$ in $O(n^2)$), plus one $O(n^3)$ call to \Cref{lem:anchored-parity} or \Cref{lem:common-port} on the first failure.
\end{proof}

\subsection{The jewel search and passive-edge elimination}

We assemble Stage~2: a region-comparison search across all anchor pairs, passive-edge elimination (\Cref{lem:passive-edge}), and \Cref{thm:jewels}.

\paragraph{The region-comparison search.}
Precompute region and incidence tables across all anchor pairs $(u,b)$ at exponent four via \Cref{lem:triple-forests} and four-index sums (\Cref{sec:shared}):
\begin{enumerate}
  \item \emph{Regions:} Mask $M_{ubv}(j) = \ind{j \notin N[u]}\ind{j \notin N[b]}\ind{j \notin N(v)}$ in \Cref{lem:triple-forests} yields spanning forests and all $v$-regions $C_v(s)$ across all $(u,b,v)$.
  \item \emph{Incidence components:} On bipartite $F_{\mathrm{bip}}$ with copies $V_{\mathrm{L}},V_{\mathrm{X}}$ of $V(F)$ ($vx \in E(F_{\mathrm{bip}})$ when $v \neq x, vx \notin E(F)$), masking $V_{\mathrm{L}}$ by $\ind{j \in N(u)}\ind{j \in N(b)}\ind{j \notin N(s)}$ and $V_{\mathrm{X}}$ by $\ind{j \notin N[u]}\ind{j \in N(b)}\ind{j \in N(s)}$ induces $\mathcal{B}_s$ for $ub \notin E(F), s \in D$; \Cref{lem:triple-forests} yields all incidence components.
  \item \emph{Counts, witnesses, fingerprints:} For $s \in D, v \in W_s$, put $P_v(s) = N(s) \cap X \setminus N(v)$ and $B_v(s) = N(s) \cap A \setminus N(v)$. Weighted sums $\sum_{j \in P_v(s)} f(j) = \sum_j (\ind{j \notin N[u]}\ind{j \in N(b)})(\ind{j \in N(s)}\ind{j \notin N(v)} f(j))$ evaluate across all $(u,b,s,v)$ by one $(n^2,n,n^2)$ product at exponent $\Psi(2,1,2)=4$, and symmetrically for $B_v(s)$. Taking $f \equiv 1$ gives sizes; randomized isolation (\Cref{sec:shared}) gives one verified member when nonempty; drawing $r = O_c(\log(n+2))$ independent uniform bit-vectors $\sigma_1,\dots,\sigma_r \in \F_2^{V(F)}$ non-adaptively gives $r$-bit parity fingerprints separating all $O(n^8)$ pairs of unequal sets simultaneously with prescribed confidence.
\end{enumerate}

Work on the simultaneous high-probability success event of Steps~1--3 and process each nonadjacent $(u,b)$. Scanning the at most $|W|\cdot|D| \le n^2$ occurrences $(v,p)$ ($v \in W, p \in D-N(v)$) determines each region's activity ($|B_v(p)|>0$ for some $p \in I$) and stores one witness in $B(I)$. Build the \emph{region graph} $\mathcal{G}_{u,b}$ on all regions:
\begin{itemize}
  \item \emph{Active stars:} In each $\mathcal{B}_s$-component ($s \in D$) with an active label, select one active $v^*$, check via counts and fingerprints that $P_v(s)=P_{v^*}(s)$ for all active $v$ in the component (triggering recovery on mismatch), and if at least two active labels exist ($P_{v^*}(s) \neq \varnothing$), verify port witness $x \in P_{v^*}(s)$ is nonadjacent to each active $v$ (else recover) and add a star linking $C_{v^*}(s)$ to each $C_v(s)$ at $s$ by $x$.
  \item \emph{Inactive regions:} For each inactive $y$-region $I$, inspect every $s \in I$ whose $\mathcal{B}_s$-component has a selected active label $v$. In \emph{Branch~1 (isolation)}, if any such $(s,v)$ has $vy \in E(F)$ or differing fingerprints for $P_v(s),P_y(s)$, pick one $(s,v)$, check in $O(|I|)$ that $I \subsetneq C_v(s)$ ($C_v(p)=C_v(s)$ for all $p \in I$, $|C_v(s)|>|I|$) and $|B_v(p)|=0$ for all $p \in I$ (else recover), and leave $I$ isolated. In \emph{Branch~2 (linking)}, else verify for each inspected $(s,v)$ that witness $x \in P_v(s)$ is nonadjacent to $y$ (else recover) and link $I$ to $C_v(s)$ at $s$ by $x$.
  \item \emph{Component consistency:} Find components of $\mathcal{G}_{u,b}$, sort all $O(n^2)$ occurrences $(v,p)$ by $p$ and the component of $C_v(p)$, and verify that the count and fingerprint of $B_v(p)$ are constant per group (else recover).
\end{itemize}

\emph{Deterministic recovery and cost.} On recovery for $(u,b)$, deterministically rebuild all regions, exact $\mathcal{B}_s$-components, exact sets $P_v(s),B_v(s)$, and $\mathcal{G}_{u,b}$ for $(u,b)$ in $O(n^3)$. Active-star or inactive-region failures invoke \Cref{lem:horizontal} ($O(n^3)$). A component-consistency failure $B_{v_0}(p) \neq B_{v_m}(p)$ yields $a \in B_{v_0}(p) \triangle B_{v_m}(p)$ in $O(n)$ and a simple path $(I_0,\dots,I_m)$ in $\mathcal{G}_{u,b}$ whose edges join active to active or inactive to active with nonadjacent labels, so \Cref{thm:chain-consistency} recovers a checked certificate in $O(n^4)$ and halts. If the rebuild finds no violation (off the high-probability event), halt without a certificate. Since $\mathcal{G}_{u,b}$ has at most $n^2$ vertices and $2n^2$ edges, each pair takes $\tO(n^2)$ ($\tO(n^4)$ total), plus exponent-four precomputation and at most one $O(n^4)$ recovery: exponent four overall. On success without certificate, \emph{no two linked active regions disagree on a vertex of $A$ touching their intersection} (they share a $\mathcal{B}_s$-component, hence a component of $\mathcal{G}_{u,b}$ via the active star).

\begin{lemma}[Passive-edge elimination]\label{lem:passive-edge}
Suppose Stage~1 (\Cref{thm:order-nine}) and the region-comparison search returned no certificate (on their high-probability success events). There is a certifying search at exponent four returning a checked certificate with prescribed confidence whenever $F$ contains a \emph{passive-edge configuration}: edge $by \in E(F)$, component $I$ of $V(F) \setminus (N[b] \cup N[y])$, nonadjacent $a \in N(y) \setminus N[b]$ and $t \in N(b) \setminus N[y]$ touching $I$, and common neighbor $v \notin I$ of $a,t,b$ anticomplete to $I$.
\end{lemma}
\begin{proof}
\emph{Step~1: Representatives and trees.} For $(b,y,a,r) \in V(F)^4$, put $M_{byar} = N(b) \cap N(r) \setminus (N[y] \cup N[a])$. Weighted sums $\sum_{t' \in M_{byar}} f(t') = \sum_{t'} (\ind{t' \in N(b)}\ind{t' \notin N[y]})(\ind{t' \notin N[a]}\ind{t' \in N(r)} f(t'))$ evaluate across all quadruples via one $(n^2,n,n^2)$ product at exponent $\Psi(2,1,2)=4$; randomized isolation (\Cref{sec:shared}) yields one verified witness $t' \in M_{byar}$ whenever nonempty, simultaneously with prescribed confidence.

For each edge $by$ and component $I$ of $V(F) \setminus (N[b] \cup N[y])$, build the mark-before-recurse tree $\mathcal{T}_{b,y,I}$ of $F[I]$ (\Cref{lem:mark-tree}) in $O(n^2)$ per $(b,y)$ ($O(n^4)$ total). For each $a \in N(y) \setminus N[b]$ touching $I$, deleting $N(a) \cap I$ splits $\mathcal{T}_{b,y,I}$ into tree components $J \subseteq I \setminus N(a)$. Pick one tree edge $ps$ ($p \in J, s \in N(a) \cap I$) and scan $r \in J$ for the first isolation witness $t_0 \in M_{byar}$.

\emph{Step~2: Induced paths in $O(|J|)$.} Given $(J,ps,r,t_0)$, form $P_{\mathrm{raw}} = (t_0,r=u_0,\dots,u_\ell=p,s,a)$ along $\mathcal{T}_{b,y,I}$ and shorten greedily to an induced $t_0$--$a$ path $P$ by jumping to last forward neighbors. Vertex $s$ is $a$'s sole neighbor on $P_{\mathrm{raw}}$ ($t_0 a \notin E(F), J \cap N(a) = \varnothing$), and every other chord is incident to $t_0$ or to one of the at most two children $c_1,c_2$ on $(u_0,\dots,u_\ell,s)$ of its highest vertex in $\mathcal{T}_{b,y,I}$ (\Cref{lem:mark-tree}(3)), so scanning against $t_0,c_1,c_2$ yields $P$ in $O(|J|)$. Since $P$'s interior lies in $I$ (anticomplete to $\{b,y\}$) and $\len(P) \ge 2$, closing via $a,y,b,t_0$ gives an induced cycle of length $\len(P)+3 \ge 5$: return it if $\len(P)$ is even, else save the odd path $P$ ($\len \ge 3$). Disjointness of $J$ per $(b,y,a)$ and $|V(P)| \le 4|J|$ keep total time and space $O(n^4)$.

\emph{Step~3: Violating common neighbor.} In a passive-edge configuration $(b,y,I,a,t,v)$, vertices $a,t$ share no neighbor $z \in I$ ($5$-hole $(a,z,t,b,y,a)$), so $t$ touches some component $J$ at $r_t \in J$. Then $t \in M_{byar_t}$, so $J$ gets representative $t_0$ (neighbor $r \in J$) and saved odd path $P$. We claim $t_0 v \in E(F)$: else on anchor pair $(b,a)$, we have $y,v \in W' = N(b) \cap N(a)$, $t,t_0 \in A' = N(b) \setminus N[a]$, $s \in X' = N(a) \setminus N[b] \setminus (N(y) \cup N(v))$, and $J \subseteq D' - (N(y) \cup N(v))$, so the $y$- and $v$-regions containing $J$ are linked at $p$ by $s$, active via $t,t_0$, and disagree on $t$, contradicting the region-comparison search.

For any saved odd path $P$ ($\len \ge 3$) between $t_0,a$ and any $w \in N(a) \cap N(t_0)$ ($w \notin V(P)$), put $\delta(w,P) = 1 + \sum_{ij \in E(P)} \ind{w \in N(i) \cap N(j)} \pmod 2$. Since $\len(P)$ is odd, oddly many gaps between contacts of $w$ on $P$ are odd, and unit gaps are edges with $w \in N(i) \cap N(j)$; thus $\delta(w,P)=1$ yields an odd gap of length at least $3$ closing via $w$ to an odd hole. Since $v \in N(a) \cap N(t_0)$ is anticomplete to $I$, $\delta(v,P)=1$.

\emph{Step~4: Parity tests with fresh randomness.} After fixing all saved paths $P$, run $O_c(\log(n+2))$ independent trials. Each trial draws fresh uniform bits $\rho_w \in \F_2$ ($w \in V(F)$) and computes for all $(a,t_0,i,j) \in V(F)^4$
\begin{equation*}
  \Phi(a,t_0,i,j) = \sum_{w \in V(F)} \bigl(\ind{w \in N(a)}\ind{w \in N(t_0)}\bigr)\bigl(\ind{w \in N(i)}\ind{w \in N(j)} \rho_w\bigr) \pmod 2
\end{equation*}
by one $(n^2,n,n^2)$ product over $\F_2$ at exponent $\Psi(2,1,2)=4$. For each saved path $P$, evaluate in $O(|J|)$ time
\begin{equation*}
  \tau(P) = \Phi(a,t_0,a,t_0) + \sum_{ij \in E(P)} \Phi(a,t_0,i,j) = \sum_{w \in N(a) \cap N(t_0)} \delta(w,P)\, \rho_w \pmod 2.
\end{equation*}
Whenever some $w$ has $\delta(w,P)=1$, freshness of $\rho$ after fixing $P$ gives $\Pr[\tau(P)=1]=1/2$ per trial, so $O_c(\log(n+2))$ trials detect $\tau(P)=1$ with prescribed confidence. On the first $\tau(P)=1$, scan $w \in N(a) \cap N(t_0)$ in $O(n^2)$ to find $\delta(w,P)=1$, close an odd gap of length at least $3$ via $w$, verify the odd hole, and halt. Reusing the $O(n^4)$ table $\Phi$ keeps time and space at exponent four.
\end{proof}

\begin{theorem}[Jewel search]\label{thm:jewels}
Suppose Stage~1 (\Cref{thm:order-nine}) returned no certificate in $G$ or $\overline{G}$. Running the region-comparison search followed by \Cref{lem:passive-edge} in $F \in \{G,\overline{G}\}$ is a certifying search at exponent four returning a checked odd hole in $G$ or $\overline{G}$ with prescribed confidence whenever $F$ contains a jewel.
\end{theorem}
\begin{proof}
In a jewel with induced path $a,u,z,b$, fifth vertex $y$ ($yu \in E(F)$ after reversing if needed), and return path $P_{\mathrm{ret}}$, anchor pair $(u,b)$ gives $y,z \in W, a \in A, ya \in E(F), za \notin E(F)$. We have $\len(P_{\mathrm{ret}}) \ge 4$: length $1$ fails $ab \notin E(F)$, while lengths $2$ and $3$ give $5$-holes $(a,v_1,b,z,u,a)$ and $(a,v_1,v_2,b,y,a)$.

Let $p,x$ be the first and last internal vertices of $P_{\mathrm{ret}}$ and $s$ the predecessor of $x$ ($x \notin \{p,s\}, ax \notin E(F)$). By inducedness, $x \in X \setminus (N(y) \cup N(z))$ and $P_{\mathrm{ret}}[p,s] \subseteq D - (N(y) \cup N(z))$. Let $I,Z$ be the $y$- and $z$-regions containing $P_{\mathrm{ret}}[p,s]$; they are linked at $s$ by $x$, with $a \in B_z(p) \setminus B_y(p)$, so $Z$ is active.

On the high-probability success events of both searches, suppose the region-comparison search returned no certificate. Since $B_y(p) \neq B_z(p)$, $I$ and $Z$ lie in distinct components of $\mathcal{G}_{u,b}$. Since $y,z$ share a $\mathcal{B}_s$-component (via $x$) and $Z$ is active, $I$ is neither active (star at $s$) nor linked by Branch~2; thus $I$ is inactive and isolated by Branch~1.

We obtain a passive-edge configuration for \Cref{lem:passive-edge}. Because $yu \in E(F)$ and $W \subseteq N(b)$, $V(F) \setminus (N[b] \cup N[y]) = (D - N(y)) \cup (A \setminus N(y))$, so $I$ (a component of $D-N(y)$ with $B(I)=\varnothing$) is a component of $V(F) \setminus (N[b] \cup N[y])$. Branch~1 supplied $s' \in I$ and active $v \in W$ with $I \subsetneq C_v(s')$ ($v \notin I$ anticomplete to $I$, $p,s \in C_v(s')$) and $B_v(q)=\varnothing$ for all $q \in I$; taking $q=p$ forces $va \in E(F)$. Also $vx \in E(F)$, else active regions $C_v(s'), Z$ are linked at $s$ by $x$ and disagree on $a$ at $p$, contradicting the region-comparison search. Hence $by \in E(F)$, component $I$, nonadjacent $a,x$ touching $I$, and common neighbor $v$ of $a,x,b$ trigger \Cref{lem:passive-edge} at exponent four.
\end{proof}

%% file: tex/06-batched-tree-setup.tex
\section{Batched Three-in-a-Tree: Hidden Host Interfaces and Layer Learning}\label{sec:tree-setup}

Stage~3 finds great pyramids in $F \in \{G, \overline{G}\}$, reducing pyramid-base testing to \emph{three-in-a-tree}: finding an induced tree through three terminals. Calling~\cite[Theorem~1.1]{LLT2020} separately on $\tO(n^p)$ dense instances (up to $p = 2.9$) would cost $\tO(n^{p+2})$, exceeding exponent $\max(3, m(p))$. Instead, this section and \Cref{sec:tree-halving} learn hidden host interfaces in parallel and call the exact test at most once. We build triangle charts (\Cref{lem:base-tree}), strong hosts (\Cref{def:weak-strip,lem:peripheral,lem:strong-host}, exported to \Cref{sec:pyramid-structure}), splits (\Cref{lem:finished,lem:split-two-known}), and layer expansion (\Cref{lem:all-neighbours}).

\subsection{Charts and pyramid bases}

In any pyramid (\Cref{def:obstructions}), two arms share parity and close with their base edge into an odd hole. A \emph{chart} is a graph in a general row (\Cref{sec:shared}) with three \emph{terminals}, called \emph{positive} if an induced tree contains them and \emph{negative} otherwise. For a triangle $B = \{c_1, c_2, c_3\}$ in $F$, form its \emph{triangle chart} $H_B$ by keeping all noncorner vertices adjacent to at most one corner, completing each private neighborhood $P_i = \{v \in V(F) \setminus B \colon N_F(v) \cap B = \{c_i\}\}$ into a clique (\Cref{sec:shared}), adding a \emph{special vertex} $s_i$ complete only to $P_i$, and attaching a degree-$1$ \emph{pendant terminal} $t_i$ to $s_i$.

\begin{lemma}[Triangle chart and minimal tree recovery]\label{lem:base-tree}
The triangle chart $H_B$ is positive if and only if $B$ is a pyramid base in $F$. In one positive chart of order $s = O(n)$, an inclusion-minimal terminal tree takes $\tO(n^3)$ time.
\end{lemma}
\begin{proof}
In a pyramid on $B$ with apex $a$, each corner $c_i$ has one arm neighbor $v_i \in P_i$ (even if $v_i = a$, as at most one arm has length $1$), while other noncorner vertices are anticomplete to $B$. All noncorner vertices survive in $H_B$, one per $P_i$, so completion adds no edges among them. Deleting $B$'s edges, swapping $c_i$ for $s_i$, and attaching $t_i$ gives an induced tree.

Conversely, an inclusion-minimal induced tree $\mathcal{T}$ through $t_1, t_2, t_3$ has leaves $t_1, t_2, t_3$ and unique branch $a$. Since $s_i$ is complete to the clique $P_i$, we have $|\mathcal{T} \cap P_i| = 1$ (else a triangle with $s_i$) and $a \notin \{s_i, t_i\}$. Stripping $t_i$, swapping $s_i$ for $c_i$, and restoring $B$ yields a pyramid, as disjointness of $P_1, P_2, P_3$ puts $a$ in at most one $P_i$.

To minimize a positive chart $H$ ($s = O(n)$ vertices, $m = O(n^2)$ edges), try deleting each nonterminal $v$ once, keeping the deletion if $H - v$ stays positive via~\cite[Theorem~1.1]{LLT2020} in $O(m \log^2(s+2))$ time on the common terminal component (if any). By monotonicity, failed deletions stay destructive later, taking $\tO(n^3)$ time.
\end{proof}

For general charts, attach a fresh pendant terminal to any terminal of degree different from $1$ (preserving positivity both ways) and restrict to the common terminal component, declaring separated terminals negative.

\subsection{Weak strip decompositions and strong hosts}

A connected negative chart decomposes into bags glued along complete multipartite interfaces over a \emph{host} $J$ whose leaves hold the terminals, forcing terminal paths to lift simple host paths and trapping any branch in an edge bag with two exits.

\begin{definition}[Weak strip decomposition]\label{def:weak-strip}
A \emph{weak strip decomposition} of $H$ has a simple \emph{host} $J$ (vertices called \emph{poles}) partitioning $V(H)$ into \emph{vertex bags} $V_q$, \emph{edge bags} $E_{qu} = E_{uq}$, and \emph{triangle bags} $T_{quv}$ (for poles, edges, and triangles of $J$), with a \emph{$q$-face} and \emph{$u$-face} in each $E_{qu}$ (any bag or face may be empty).
Members of the $q$-face or $u$-face carry \emph{mark} $q$ or $u$; edge-bag vertices with zero, one, or two marks are \emph{unmarked}, \emph{singles}, and \emph{doubles}, while vertex and triangle bags are unmarked. The \emph{interface} $I_q$ is the union of all $q$-faces at $q$. Intra-bag adjacency is arbitrary; cross-bag edges satisfy (1) vertices in distinct edge bags are adjacent if and only if they share a mark, and (2) the only other cross-bag edges join $V_q$ to $I_q$ or $T_{quv}$ to doubles on $qu, uv, vq$. A \emph{rung} of $E_{qu}$ is an induced path in $H[E_{qu}]$ meeting each face once, at its ends (a double qualifies). A vertex $x$ is \emph{peripheral} at a leaf $q$ if $I_q = \{x\}$.
\end{definition}

\begin{lemma}[Peripheral paths and negativity]\label{lem:peripheral}
In a weak strip decomposition of $H$ over $J$: (1) every induced path between vertices peripheral at distinct leaves of $J$ traverses one rung per edge of a simple host path between those leaves, in order; and (2) no induced tree contains three vertices peripheral at distinct leaves of $J$.
\end{lemma}
\begin{proof}
For~(1), let $P$ be an induced path between peripheral vertices at distinct leaves $\ell_1, \ell_2$ (both in edge bags). Along $P$, any non-edge-bag subpath between vertices in distinct edge bags stays in one $V_q$ or $T_{quv}$ by rule~(2), forcing those endpoints to share a mark (in $I_q$ or as doubles on two triangle edges) and be adjacent by rule~(1), a chord. Every edge-bag change is thus a \emph{direct switch} sharing a unique mark.

Give both ends switches by attaching fresh leaves $\ell'_i$ to $\ell_i$ with edge bags $E_{\ell'_i \ell_i} = \{z_i\}$ (fresh doubles, no edges to $V_{\ell_i}$). Since $I_{\ell_1}, I_{\ell_2}$ are the singleton endpoints of $P$ and $\ell_1 \neq \ell_2$, appending $z_1, z_2$ keeps $P'$ induced. Maximal runs in one bag meet at direct switches $s_1, \dots, s_m$ ($m \ge 2$), where $s_i = (u_i, v_i)$ shares pole $q_i$ ($q_1 = \ell_1$, $q_m = \ell_2$). No pole repeats at distance $\ge 2$: if $q_i = q_j = q$ ($j \ge i + 2$), $u_i$ precedes $u_j, v_j$ by $\ge 2$ steps and shares $q$ with whichever lies outside $u_i$'s bag, a chord. Nor can $q_i = q_{i+1} = q$: avoiding a chord $u_i v_{i+1}$ puts both in one bag $E_{pq}$, forcing $1 < i$ and $i + 1 < m$ (else $v_2 = z_1$ or $u_{m-1} = z_2$), so $s_{i-1}, s_{i+2}$ touch $E_{pq}$. Non-repetition at distance $\ge 2$ excludes $q$, forcing $q_{i-1} = q_{i+2} = p$ at distance $3$, impossible.

Thus $q_1, \dots, q_m$ is a simple host path, and each subpath from $v_i$ to $u_{i+1}$ has edge-bag vertices in $E_{q_i q_{i+1}}$. Adjacency to $u_i, v_{i+1}$ restricts it to meeting each face once, at its ends, forbidding outside excursions (which bracket two vertices on one face). Stripping $z_1, z_2$ gives~(1).

For~(2), in an inclusion-minimal induced tree $\mathcal{T}$ through peripheral vertices $x_1, x_2, x_3$ at distinct leaves $\ell_1, \ell_2, \ell_3$, part~(1) keeps each $x_i$--$x_j$ path off $\ell_k$'s leaf edge (hence off $x_k$). Thus $x_1, x_2, x_3$ are leaves of $\mathcal{T}$, leaving a unique branch $b \in E_{pq}$ with arms $A_1, A_2, A_3$. Give $A_i$ its exit direction $d_i \in \{p, q\}$: $\ell_i$ if $x_i \in E_{pq}$, else its first switch pole leaving $E_{pq}$. By~(1), every $A_i \cup A_j$ traverses $E_{pq}$ between opposite faces, forcing three distinct directions in $\{p, q\}$, impossible.
\end{proof}

A decomposition obeying \Cref{lem:strong-host} is a \emph{strong host}, and adding the triangle on its terminal leaves gives its \emph{leaf-triangle augmentation} $J^+$.

\begin{lemma}[Existence of a strong host]\label{lem:strong-host}
Every connected negative chart $H$ with three pendant terminals admits a weak strip decomposition over a simple host $J$ such that: (1) the terminals are peripheral at distinct leaves; (2) $J^+$ is $3$-connected; (3) every edge bag has a rung; and (4) every face vertex lies on a rung of its edge bag.
\end{lemma}
\begin{proof}
Prune nonterminals of degree $\le 1$ iteratively, recording each deleted vertex's unique neighbor. Since $H$ is connected with three degree-$1$ terminals, no two terminals are adjacent, yielding a connected negative chart $H_0$ whose only leaves are the terminals.

Apply the taming aiding net theorem~\cite[Sections~2.2 and~3--3.2, Theorem~3.1, and Lemmas~3.4--3.5]{LLT2020} to $H_0$, giving a simple host $J$ with $3$-connected $J^+$ whose Conditions~N2--N6~\cite[Section~3.1]{LLT2020} supply edge bags $E_{qu}$ with singleton leaf faces, marked cross-bag adjacency, and rungs through all face vertices. By taming~\cite[Section~3.2 and Lemmas~3.4--3.5]{LLT2020}, any two net neighbors of an outside component $K$ of $H_0$ share an edge bag or mark. Put $K$ unmarked in $E_{qu}$ if all lie there. Otherwise the contact edges are pairwise incident in $J$, sharing one pole $q$ or forming a triangle $\{q, u, v\}$. Comparing contacts across distinct edges forces mark $q$ in the first case (put $K$ in $V_q$) and forces every contact double in the second (put $K$ in $T_{quv}$). Restore pruned vertices in reverse order, unmarked in their surviving neighbor's bag.
\end{proof}

\paragraph{Lifts, valid interfaces, and row cost.}
Fix one strong host $J$ (\Cref{lem:strong-host}) per negative chart before sampling. Any simple host path \emph{lifts} to an induced path by joining one rung per edge (consecutive rungs join via rule~(1), nonconsecutive edges are anticomplete), prescribing one face vertex per edge if desired (\Cref{lem:strong-host}(4)).

Starting from $\{t_1\}, \{t_2\}, \{t_3\}$, our engine learns labeled sets, called \emph{valid interfaces} when each equals an exact full interface $I_q$ ($q \in V(J)$) with leaf labels on the leaves. Deduplicate equal lists by sorting. Distinct poles have distinct nonempty interfaces because $I_{q_1} \cap I_{q_2} \subseteq E_{q_1 q_2}$, internal poles have $\deg_J = \deg_{J^+} \ge 3$ with nonempty faces (\Cref{lem:strong-host}(3)), and leaves are nonadjacent. Valid labels thus biject with \emph{known poles} $L \subseteq V(J)$ containing all leaves.

For $\tO(n^p)$ rows ($1 \le p \le 3$, \Cref{sec:shared}), \emph{row cost} means exponent $m(p) = p + 1 + 1/(4p)$ ($O_{c,\eps}(n^{m(p)+\eps})$ worst-case time and space), covering polylogarithmically many rounds of masked sums, parities, isolation, Bor{\r{u}}vka forests, stretch-$t$ spanners (\Cref{lem:spanner-batch}, $t = 2k - 1$ for constant $k$ with $m(p + 2/k) \le m(p) + \eps$), simultaneous sparse deletions/restorations (\Cref{lem:simultaneous-restoration}), and $\tO(n^{1+2/k})$ local work per row. Claims on valid interfaces hold with confidence $1 - (n+2)^{-c}$, enforcing all proved bounds as worst-case per-chart caps.

\subsection{Splitting at known poles}

We use Menger's theorem only for two vertex-disjoint paths between disjoint sets $A, B$ (or internally disjoint paths between nonadjacent vertices): either two exist, or one vertex separates them. Split internal vertices (and $A \cup B$ for disjoint sets) into unit-capacity arcs, bidirect edges at capacity $2$, and add source/sink complete to $A$/$B$. Augmenting from one unit-flow path yields flow $2$ decomposing into two disjoint paths (discarding cycles). Else the residual reachable cut has capacity $1$ (saturated outgoing arcs, zero incoming), giving a separating vertex.

Given labeled subsets in $H$, let $S$ be the labeled vertices and $\operatorname{tag}(x)$ the nonempty label set of $x \in S$. Every split checks the \emph{tag invariants}: every $x \in S$ has $|\operatorname{tag}(x)| \in \{1, 2\}$, and each leaf label appears solely on its terminal. Equivalence \emph{classes} partition $S$ via the transitive closure of \emph{Rule~1 (Discrepancy)} (uniting distinct vertices whose adjacency disagrees with tag intersection) and \emph{Rule~2 (Bridge)} (uniting disjoint-tag vertices touching one component of $H - S$). A class is \emph{large} if it uses at least three labels.

\begin{lemma}[Unconditional negativity without large classes]\label{lem:finished}
If $H$ carries arbitrary labels on $S$ obeying the tag invariants and no class is large, then $H$ is negative.
\end{lemma}
\begin{proof}
Every class uses one or two labels. Build a host $J'$ on the labels in $S$: add edge $pq$ with all classes using exactly $\{p, q\}$ in $E_{pq}$, and give each one-label class $C$ on $\{p\}$ a fresh leaf $f_C$ with $C$ in $E_{p f_C}$. Use $\operatorname{tag}(x)$ as marks. By the second tag invariant, each leaf label $\ell_i$ has degree $1$ and $I_{\ell_i} = \{t_i\}$, making the terminals peripheral at distinct leaves. Distinct edge bags come from distinct classes, so Rule~1 gives cross-bag rule~(1).

For each component $K$ of $H - S$, let $\mathcal{F}_K$ be its contact tags in $S$. If two tags in $\mathcal{F}_K$ are disjoint, Rule~2 puts them in one class $C \subseteq E_{pq}$, forcing singletons $\{p\}, \{q\}$. Every other contact is disjoint from $\{p\}$ or $\{q\}$ (joining $C$) or equals $\{p, q\}$ (in $E_{pq}$), so put $K$ unmarked in $E_{pq}$. Otherwise $\mathcal{F}_K$ is pairwise intersecting: put $K$ in $V_{\ell_1}$ if empty, or in $V_p$ if all tags contain $p$. Failing this, total intersection is empty, so all tags have size $2$. From $\{p, q\} \in \mathcal{F}_K$, some tag avoids $q$ while meeting $\{p, q\}$ (giving $\{p, r\}$), and some avoids $p$ while meeting both (giving $\{q, r\}$); only these three pairs meet all three. Since each occurs as a tag, $pqr$ is a triangle of $J'$ with all contacts doubles on its edges. Put $K$ in $T_{pqr}$ and apply \Cref{lem:peripheral}(2).
\end{proof}

Let $D \subseteq S$ be the union of all large classes, checking singleton tags on $D$ and setting $D_q = \{x \in D \colon \operatorname{tag}(x) = \{q\}\}$. Let $T \subseteq V(H) \setminus S$ be the components of $H - S$ touching at least two labels in $D$ and no two-label vertex. Each $S$-contact of such a component has a singleton tag disjoint from one of those two labels, so Rule~2 puts all contacts in one large class $C$. Letting $T(C)$ be its retained components, call $H[C \cup T(C)]$ the \emph{class graph} of $C$.

\begin{lemma}[Structure of large classes on valid interfaces]\label{lem:split-two-known}
On valid interfaces for known poles $L \subseteq V(J)$ (containing all leaves): (1) $D$ has singleton tags, and large classes biject with the components of $J - L$; (2) for each component $U$ of $J - L$, its large class $C_U$ is the union of known-end faces of all \emph{boundary edges} of $U$ (between $L$ and $U$); and (3) $H[C_U \cup T(C_U)]$ is connected, contains every rung on edges incident to $U$ (hence every $I_u$ for $u \in U$), and uses only bags meeting $U$.
\end{lemma}
\begin{proof}
Call a host edge \emph{known-known}, \emph{boundary}, or \emph{unknown-unknown} when $2$, $1$, or $0$ ends lie in $L$. Thus $S = \bigcup_{q \in L} I_q$ consists of all faces of known-known edges and known-end faces of boundary edges.

On a known-known edge $pq$, no vertex of $S \cap E_{pq}$ unites with $S \setminus E_{pq}$: Rule~1 matches tag intersection across bags (marks lie in $\{p, q\}$), no neighbor in $H - S$ lies in another edge bag (else in $S$), $E_{pq} \setminus S$ has no exit, $V_p$ or $V_q$ touches one label, and any $T_{pqr}$ meets $pq$ only at doubles $\{p, q\}$ and is sealed from $H - S$ by its boundary doubles in $S$ (carrying $p$ or $q$). Classes meeting $E_{pq}$ stay inside $E_{pq}$ with at most $\{p, q\}$ and cannot be large, so large classes use only boundary edges and $D$ has singleton tags.

Fix a component $U$ of $J - L$. Since $J^+ \setminus J$ lies in $L$, we have $|N_J(U)| \ge 3$ (else $N_J(U)$ separates $U$ from a leaf in $3$-connected $J^+$). Lifting a simple path through $U$ between prescribed boundary vertices of distinct labels (\Cref{lem:strong-host}(4)) yields an induced path avoiding $S$ internally, uniting its ends via Rule~1 (length $1$) or Rule~2 (interior in $H - S$). Same-label boundary vertices unite via another label in $N_J(U)$, putting all boundary faces of $U$ in one large class.

Conversely, classes never mix distinct components $U \neq U'$ of $J - L$. Boundary vertices for $U, U'$ share no unknown mark, so Rule~1 agrees with adjacency. Any component $K$ of $H - S$ touching two boundary labels avoids all-known bags ($E_{pq} \setminus S$ has no exit, $V_p$ one label, $T_{pqr}$ sealed in $S$). Every other bag's unknown poles form a clique in $J - L$, and cross-bag edges in $H - S$ share an unknown pole (edge-edge cannot share a known mark, $V_u$ meets $I_u$, and $T_{abc}$ meets doubles in $H - S$ on an unknown-unknown edge). By connectivity, $K$ meets one component $U$, and each boundary contact on $qu'$ has $u'$ in its neighbor's bag, so $u' \in U$. This gives~(1), (2), and the bag restriction of~(3).

For the rest of~(3), a component $K$ of $H - S$ touching two labels in $C_U$ and a two-label $z \in S$ (double on known-known $pq$) meets $z$ in some $T_{pqu}$ ($u \in U$), sealed by boundary doubles in $S$, forcing $K \subseteq T_{pqu}$. Edge-bag lifts avoid $T_{pqu}$, putting their nonempty interiors in $T(C_U)$ and every boundary rung in $C_U \cup T(C_U)$ (doubles lie in $C_U$). For an unknown-unknown edge $uv$ in $U$, two-path Menger in $J^+$ between $\{u, v\}$ and $L$ gives two disjoint paths; stopping at the first poles of $L$ avoids $J^+ \setminus J$ and lifts any rung of $uv$ into $T(C_U)$. \Cref{lem:strong-host}(4) puts every $I_u$ ($u \in U$) in the class graph, and boundary lifts plus $T(C_U)$ give connectivity.
\end{proof}

\paragraph{Implementation of splitting at row cost.}
Check tag invariants in linear local time. For Rule~1, Bor{\r{u}}vka parity sketching (\Cref{sec:shared}) evaluates $d(x) = \sum_{y \in S \setminus \{x\}} \ind{\ind{xy \in E(H)} \neq \ind{\operatorname{tag}(x) \cap \operatorname{tag}(y) \neq \varnothing}} w(y) \pmod 2$ for $w \colon S \to \F_2$ using label parities $W_\ell$ and exact two-label parities $W_{\{\ell_1, \ell_2\}}$ in $\tO(n)$ local time: tag-intersection parity is $W_\ell$ on $\{\ell\}$ and $W_{\ell_1} + W_{\ell_2} + W_{\{\ell_1, \ell_2\}} \pmod 2$ on $\{\ell_1, \ell_2\}$ (correcting the double count), plus $w(x)$ (diagonal) and masked adjacency parity on $S$.

For Rule~2, encode labels in $O(\log(n+2))$ bits. Disjoint tags of size $\le 2$ form at most four cross pairs, each differing in some bit. Over all $O(\log^4(n+2))$ tuples of at most four bits and $2^{16}$ colorings $f \colon \{0, 1\}^4 \to \{0, 1\}$, color labels by $f$ and call $x \in S$ \emph{monochromatic} of color $b$ if all its labels get $b$. Using one forest of $H - S$ and two sums, mark components touching both monochromatic colors, take a forest on marked components and monochromatic $S$-vertices (no intra-$S$ edges), and merge per tree. This is exact: some coloring separates every Rule~2 pair, and same-color contacts unite via an opposite-color contact.

Union-find gives all classes and $D$ (checking singleton tags). One sum from two-label vertices discards components touching them. Surviving marked components enter $T$ if their contact class is large. Distinct class graphs share only complete joins within each $D_q$ (not merged by Rule~1), so subtracting $(W_{D_q} - W_{C \cap D_q})$ at $x \in C \cap D_q$ decouples them at row cost. Finally, take bipartite forests on $H[D]$ across each label bit (no intra-side edges) and merge. On valid interfaces, distinct-label vertices in $D$ are adjacent if and only if both are doubles on one unknown pole (rule~(1)), so nontrivial components are complete multipartite by label, indexing unknown poles with boundary doubles from multiple known labels.

\subsection{Learning an entire layer}

We now learn the full interfaces of all host neighbors of the known poles at row cost while shrinking the active sets into the previous $T$.

\begin{lemma}[Layer expansion]\label{lem:all-neighbours}
On $\tO(n^p)$ negative charts ($1 \le p \le 3$) with valid interfaces and active sets $(D_{\mathrm{orig}}, T_{\mathrm{orig}})$, at row cost and prescribed confidence we learn the exact full interfaces of all unknown poles adjacent to a known pole (possibly with further exact interfaces), yielding a new split $(D', T')$ with $D' \cup T' \subseteq T_{\mathrm{orig}}$.
\end{lemma}
\begin{proof}
First check monotonicity for known sets $L \subseteq L'$ (splits $(D, T)$ and $(D', T')$): $D' \setminus D \subseteq T$ and $T' \subseteq T$. Any $x \in D' \setminus D$ lies on the $q'$-face of a boundary edge $q' v$ ($q' \in L', v \notin L'$, \Cref{lem:split-two-known}). Here $q' \notin L$ (else $x \in D$), so $x \notin S$ while $I_{q'} \subseteq D \cup T$, putting $x \in T$. Any component $K' \subseteq T'$ of $H - S'$ lies in a component $K$ of $H - S$. If $K$ meets $S' \setminus S$ at some $z \in I_{q'}$ ($q' \in L' \setminus L$), then $z \in T$, forcing $K' \subseteq K \subseteq T$. Else $K' = K$ has all contacts in $S$, with two labels in $D' \cap S \subseteq D$ and two-label tags persisting, so $K' = K \subseteq T$.

Freeze $L_0$ (split $(D_{\mathrm{orig}}, T_{\mathrm{orig}})$) and sweep descending dyadic scales $h = N, N/2, \dots, 1$ from a power-of-two bound $N = O(n)$ on chart order. At scale $h$, re-split for $(D, T)$ and multipartite components on $D$, calling $D$-vertices labeled in $L_0$ \emph{candidates} (known-end faces of remaining original boundary edges). Scale $h$ learns every unknown pole with a nontrivial multipartite component on $D$ or on an original boundary edge with $\ge h$ candidates.

Inductively, each remaining original boundary edge has $< 2h$ candidates and each vertex of $T$ touches $< 6h$ candidates (immediate at $h = N$). For $h \le N/2$, scale $2h$ learned all edges with $\ge 2h$ candidates, and no remaining unknown pole supplies candidate doubles from two labels of $L_0$ (else it had a nontrivial multipartite component at $2h$). By \Cref{lem:split-two-known}, a vertex of $T$ carries no known mark and lies in a bag meeting an unknown pole: on $E_e$, it touches candidates only on $e$ ($< 2h$, if $e$ has one unknown end) or as doubles at unknown ends of $e$ ($< 2h$ each, at most two), totaling $< 4h$; in $V_{u'}$, doubles from one edge ($< 2h$); in $T_{abc}$, doubles on three edges ($< 6h$). After $h = 1$, every original boundary edge (nonempty by \Cref{lem:strong-host}(3)) is learned, so $D' \cap D_{\mathrm{orig}} = \varnothing$ and monotonicity yields $D' \cup T' \subseteq T_{\mathrm{orig}}$.

Fix $h$. The five stages below run independently in each decoupled class graph.

\paragraph{Stage~1: Path prefixes.}
Save two distinct-label doubles per nontrivial multipartite component for Stage~4 and drop those components from the candidate pool, leaving no cross-label edges among remaining candidates. Sample them at rate $\min(1, C_c \log(n+2)/h)$. By binomial tails, every original boundary edge with $\ge h$ candidates is covered or sampled, while each gets $O_c(\log(n+2))$ samples ($2h$ bound) and each $T$-vertex touches $O_c(\log(n+2))$ samples ($6h$ bound). Isolate sampled neighbors per $T$-vertex (\Cref{sec:shared}) and reverse to list each sample's $T$-neighbors. For each sample $x$ on $qu$, we seek $p \in E_{qu}$ carrying $u$.

For each label bit $r$ and $o \in \{0, 1\}$, call labels with bit $r = o$ \emph{sources} and bit $r = 1 - o$ \emph{destinations}. Mark \emph{roots} in $T$ touching a destination, saving one adjacent destination $d(v)$ per root $v$. Build a stretch-$t$ spanner of $H[T]$ ($t = 2k - 1$, \Cref{lem:spanner-batch}) and let \emph{level} $\ell(y)$ be spanner distance to the roots (ignoring $\infty$), so adjacent finite-level vertices obey $|\ell(y) - \ell(z)| \le t$. After fixing levels, draw independent priorities $\pi(y)$ on $T$ with $\Pr[\pi(y) \ge j] = 2^{-j}$ ($0 \le j \le j_{\max} = \Theta_c(\log(n+2))$). Over any polynomial family of fixed subsets $A \subseteq T$, at most $O_c(\log(n+2))$ vertices of $A$ maximize $\pi$: hitting $j_{\max}$ has probability $\le n 2^{-j_{\max}} = (n+2)^{-\Omega(c)}$, and given $B = \{y \in A \colon \pi(y) \ge j\}$ of size $\ge M = \Theta_c(\log(n+2))$ ($j < j_{\max}$), each advances with probability $1/2$, so none advances with probability $2^{-|B|} \le (n+2)^{-\Omega(c)}$. Each finite-level nonroot picks a parent $\operatorname{par}(y) \in N_H(y) \cap T$ minimizing $\ell$ then maximizing $\pi$ (breaking ties once per receiver), computed at row cost over $O_c(t \log(n+2))$ pairs of $\ell \bmod (2t + 1)$ and priority $j$. Each sampled source scans its $T$-list by the same rule for an entry $y_1$.

By \Cref{lem:split-two-known}, each sample $x \in D_q$ reaches another label via a lift through $T$ (nonempty interior since $x$ has no cross-label edge), so some $(r, o)$ gives a finite-level neighbor. Assign $x$ to the first such $(r, o)$, forming $P_x$ from $x, y_1$ via $\operatorname{par}(\cdot)$ to a root $v$ and $d(v)$. Here $P_x$ is induced: levels decrease on $P_x \cap T$, a chord to a later $T$-vertex beats minimum-level choice, $x d(v) \notin E(H)$, and no earlier vertex touches $d(v)$ (else level $0$). Appending fresh peripheral doubles at both end labels keeps $P_x$ induced, so \Cref{lem:peripheral}(1) shows $P_x$ lifts a simple host path with no internal known poles. Its last vertex $p \in E_{qu}$ is $x$ (double) or a $u$-single in $T$.

Freeze all $P_x$ and hash samples into $B = O_c(\log(n+2))$ bins so each $x$ is alone on $qu$ in its bin with probability $\ge 0.99$. Repeat binning and Stages~2--3 $O_c(\log(n+2))$ times and take the majority per sample. By binomial tails, we need recover $p$ only when $x$ is \emph{isolated} on $qu$ in its bin.

Fix a repetition, bin, and $(r, o)$, retaining its paths. Using subtree sums on $\operatorname{par}(\cdot)$, \emph{keep} $T$-vertices on one path $P_x$. Since usage $\ge 2$ propagates upward, kept vertices form disjoint prefixes of $P_x \cap T$. First, an isolated $x$ on $qu$ keeps its first rung in $T$ because $q$ is a source label and paths avoid internal known poles, so no other bin path enters $E_{qu}$. Second, each $E_e$ holds kept vertices from logarithmically many paths: on source edges by the sample bound, and elsewhere because entry through $F_v = (\text{$v$-face of } E_e) \cap T$ comes from a predecessor complete to $F_v$, optimizing $(\ell, -\pi)$ on fixed $F_v$ (logarithmically many optima per direction by the tie bound over $O(n^2)$ faces), while repeated entries at one vertex merge and leave no kept vertices in $E_e$. Thus each face has logarithmically many kept vertices, and each $T$-vertex touches logarithmically many kept vertices per edge bag ($\le 2t + 1$ per path).

\paragraph{Stage~2: Thinning.}
Pick $\tau = \lceil C'_c \log^2(n+2) \rceil$ exceeding $10$ times every Stage~1 logarithmic bound (handling bounded $n$ directly). With all kept vertices active and $Z = \varnothing$, sweep descending scales $\sigma = N, N/2, \dots, 1$: sample active vertices at rate $\min(1, 8\tau / \sigma)$, add selections to $Z$, count active neighbors in $Z$ by one sum, and deactivate vertices selected or reaching $\ge \tau$ neighbors in $Z$.

Inductively, each $I_w$ starts scale $\sigma$ with $< 2\sigma$ active vertices (immediate at $\sigma = N$). When $I_w$ has $\ge \sigma$ active vertices and $8\tau / \sigma < 1$, we have $\sigma > 8\tau$. Each active vertex touches all others off its face ($< \tau < \sigma / 2$ kept vertices), leaving $\ge \sigma / 2$ active neighbors and $\ge 4\tau$ expected selections, so Chernoff clears $I_w$ to $< \sigma$ active vertices with probability $1 - \exp(-\Omega(\tau)) = 1 - (n+2)^{-\Omega(c)}$. Each scale adds $O(\tau)$ selections per $I_w$ ($O(\tau \log(n+2))$ total). Every omitted kept vertex touches $\ge \tau$ vertices of $Z$, while each $T$-vertex touches polylogarithmically many vertices of $Z$ (its bag and $\le 3$ poles).

\paragraph{Stage~3: Finding the switch.}
For each $a \in Z$ with predecessor $\operatorname{pred}(a)$ and source label $q$, set $M_a = N_H[a] \setminus (N_H[\operatorname{pred}(a)] \cup D_q)$. Every vertex of $T \cup D$ lies in polylogarithmically many $M_a$: on $T$ by Stage~2, and for $y \in D_{q'}$ on $q' w$ we need $q' \neq q$ and $a \in N_H(y) \cap Z$, so either $a \in I_w \cap Z$ (Stage~2) or $a \in E_{q' w}$ (then $q'$ is a destination, making $a$ a root, one per path across logarithmically many paths). Isolate pairs $(a, y)$ (on $T$, and on $D$ across differing label bits) and discard $y \in N_H[\operatorname{pred}(a)]$ in $O(1)$ time.

For each bit $r'$ and $o' \in \{0, 1\}$, form $G_{r', o'}$ on $T$, bin starts with bit $r' = o'$, class $D$-vertices with bit $r' = 1 - o'$ (\emph{targets}), and an undeletable hub complete to targets, suppressing $D$--$D$ edges. Say $M_a$ \emph{blocks} $x \in D_q$ if $x$ cannot reach the hub in $G_{r', o'} - M_a$ whenever $q$ has bit $r' = o'$ (deleted $x$ fails). Evaluate all blocking queries via \Cref{lem:simultaneous-restoration}(1) at row cost.

Assume $x \in D_q$ is isolated on $qu$ in this bin. First, \emph{if $p \in Z$, then $M_p$ blocks $x$.} Here $p \in T$ is a $u$-single, $x$ a $q$-single, and $\operatorname{pred}(p) \in E_{qu}$ lacks $u$, so $M_p$ deletes $I_u \setminus E_{qu}$. With $q$ on side $o'$, $x$ is the sole vertex of $D_q \cap E_{qu}$ and $D$--$D$ edges are suppressed. Without $I_u \setminus E_{qu}$ or doubles on $qu$, neither $x$ nor $E_{qu} \cap T$ leaves $E_{qu} \cup V_u$.

Second, \emph{no $a \in Z$ strictly after $p$ on $P_x$ blocks $x$.} Write $e = \operatorname{pred}(a)$ and $a \in E_{wv} \neq E_{qu}$ ($q \notin \{w, v\}$). The initial rung $R_0$ from $x$ to $p$ survives $M_a$: earlier vertices avoid $N_H[a]$ by inducedness, and $p$ avoids $N_H[a]$ or equals $e$. Pick one pole $f \notin \{q, u\}$ below. Routing in $3$-connected $J^+ - \{q, f\}$ from $u$ to some $q^* \in L \setminus \{q, f\}$ ($|L| \ge 3$) and stopping at the first $q' \in L$ gives a simple path $Q$ in $J - \{q, f\}$ from $u$ to $q' \neq q$ with unknown interior. Lifting $Q$ gives an induced path $R$ from $I_u \setminus E_{qu}$ (touching $p$) through $T$ to a target $y^* \in D_{q'}$ (nonempty $T$-interior even if $x = p$ is double, as $x$ has no cross-label edge). For a bit separating $q, q'$, $R_0 \cup R$ connects $x$ to $y^*$ in $G_{r', o'} - M_a$ once $V(R) \cap M_a = \varnothing$, verified in four cases:
(2a) unmarked $a$ ($N_H[a] \subseteq E_{wv}$): pick $f \in \{w, v\} \setminus \{u\}$ ($f \neq q$), keeping $R$ off $E_{wv}$;
(2b) single $a$ with mark $m \neq u$: here $m \notin L$, so $f = m$ keeps $R$ off $E_{wv} \cup I_m$;
(2c) single $a$ with mark $u$ on $uv$ ($v \neq q, u$): a rung meets its $u$-face only at entry, so $a$ follows $p$, $e = p$ protects $I_u \setminus E_{qu}$, and $f = v$ keeps $R$ off $E_{qu}, E_{uv}$;
(2d) double $a$ traversed $w \to v$: here $v \notin \{q, u\}$ ($P_x$ lifts a simple path leaving $u$ after $p$, and $a \in T$), so $f = v$ keeps $R$ off $E_{wv} \cup I_v$, while $e$ in the preceding bag $E_{e_{\mathrm{prev}}}$ protects $I_w \setminus E_{e_{\mathrm{prev}}}$. If $Q$ uses $e_{\mathrm{prev}}$ (avoiding $\{q, v\}$), prescribe its rung through $e$ (\Cref{lem:strong-host}(4)), meeting the $w$-face of $E_{e_{\mathrm{prev}}}$ solely at $e \notin M_a$.

Recovery rule for $x$: let $p'$ be the last vertex of $Z$ on $P_x$'s kept prefix blocking $x$ (or $p' = x$ if none). If the kept prefix has an omitted vertex, let $a$ be its \emph{first} omitted vertex and scan its listed neighbors $b \in N_H(a) \cap Z$ on other paths for one with $b \notin N_H(p')$ and $\operatorname{pred}(b) \notin N_H[a]$. If found and $M_b$ blocks $x$, return $a$, else $p'$. Disjoint kept prefixes keep this to one scan and one query $M_b$ per path, fitting row cost.

For isolated $x$ on $qu$, this returns $p$. If $p = x$ or $p \in Z$, then $p' = p$. Any qualifying $b \in Z$ lies on another path, hence off $E_{qu}$ (no other bin path visits $E_{qu}$). Since $b \notin N_H(p)$ and $p \in E_{qu}$ carries $u$, rule~(1) implies $b$ lacks $u$ (and $q$, as $b \in T$). Thus $b$ is anticomplete to $R_0$, and Cases~(2a), (2b), and~(2d) show $M_b$ does not block $x$ (Case~(2c) cannot occur; in~(2d) if $e = \operatorname{pred}(b)$ is a double start on $w q''$, $q'' \neq q$, then $w \neq u$, so $Q$ has length $\ge 2$ and the rung $(e)$ ends $R$ at target $e \in D_{q''}$ off $M_b$). Hence $p$ is returned.

Otherwise $p \neq x$ and $p \notin Z$. Since $x$ is isolated on $qu$, the first rung in $T$ is kept. Earlier vertices are unmarked in $E_{qu}$ with logarithmically many ($< \tau$) neighbors in $Z$ (all in $E_{qu}$), forcing $a = p$. Since no selection after $p$ blocks $x$, $p'$ precedes $p$ in $E_{qu}$ and lacks $u$. Among the $\ge \tau$ neighbors $b \in N_H(a) \cap Z$, logarithmically many lie in $E_{qu}$ and only $p$'s successor lies on $P_x$ (inducedness). Every other $b$ lies on another path in some $E_{uw} \neq E_{qu}$, hence in $I_u \setminus E_{qu}$ (rule~(1)), avoiding $N_H(p')$. If $b$ \emph{departs from $u$}, its predecessor lies in $I_u \setminus E_{uw}$ off $E_{qu}$, touching $a$ via $u$ and failing the filter. For departing $b \in I_u \cap T$ with $\operatorname{pred}(b) \in E_{e_1}$, since $(I_u \cap T) \setminus E_{e_1} \subseteq N_H(\operatorname{pred}(b)) \cap T$, $b$ optimizes $(\ell, -\pi)$ on $(I_u \cap T) \setminus E_{e_1}$. Letting $y^* \in E_{e^*}$ be an overall optimum on $I_u \cap T$, $b$ optimizes either $I_u \cap T$ ($e_1 \neq e^*$) or $(I_u \cap T) \setminus E_{e^*}$ ($e_1 = e^*$). Applying the Stage~1 tie bound simultaneously to all fixed sets $I_u \cap T$ and $(I_u \cap T) \setminus E_e$ limits departing vertices in $I_u \cap T$ to $O_c(\log(n+2)) < \tau / 2$. Every remaining $b$ \emph{arrives at $u$}: its predecessor lies earlier in $E_{uw}$ or in a preceding bag at $w$, off $E_{qu}$ and lacking $u$, passing all filters. Hence some $b$ qualifies, every qualifying $b$ arrives at $u$, and $M_b$ deletes all $u$-singles in $E_{qu} \cap T$, trapping $x$ and returning $a = p$.

\paragraph{Stage~4: Exposure.}
Merge duplicate saved multipartite doubles and Stage~3 switches $p$; each lies on one boundary edge $qu$ with source label $q$. Distinct-label positions are adjacent if and only if they share their unknown pole (rule~(1)). Find cross-label components via bipartite forests across label bits, putting two distinct-label positions per nontrivial component in Batch~1 and remaining positions (one edge per pole, logarithmically many per pole) in Batch~2. Each pole has logarithmically many batch positions, so every $T$-vertex (its bag and $\le 3$ poles) and $y \in D_{q'}$ with $q' \neq q$ (its unknown mark) lies in $N_H[p]$ for logarithmically many positions.

For each batch and bit pair $(r, o)$, restrict to positions whose label $q$ has bit $r = o$, form the class graph on $T$ with independent targets $D_{r, 1-o} = \{y \in D \colon \text{label of } y \text{ has bit } r = 1 - o\}$, isolate $M_p^{\mathrm{exp}} = N_H[p] \cap (T \cup D_{r, 1-o})$, and run \Cref{lem:simultaneous-restoration}(2) for all $y \in M_p^{\mathrm{exp}}$ whose single-vertex restoration reaches $D_{r, 1-o}$ (restored targets succeed). Taking the union over $(r, o)$ matching $q$ gives $U(p)$ at row cost.

We claim $U(p) = U_{u, q} = I_u \setminus E_{qu}$ for $p \in E_{qu}$ carrying $u$. Any $y \in I_u \cap E_{uv}$ ($v \neq q$) lies in $N_H[p]$: if $v \in L$, a double $y \in D_v$ succeeds immediately and a $u$-single uses a rung through $y$ (\Cref{lem:strong-host}(4)) off $N_H[p]$ after $y$. If $v \notin L$, routing in $J^+ - \{q, u\}$ from $v$ to a first $q' \in L \setminus \{q\}$, prepending $uv$, and lifting through $y$ reaches $D_{q'}$ off $N_H[p]$. Conversely, any $y \in N_H[p] \cap (T \cup (D \setminus D_q))$ off $I_u \setminus E_{qu}$ lies in $E_{qu} \setminus D_q$, $V_u$, or (for double $p$) some $T_{quv}$. Removing $D_q$ and $I_u \setminus E_{qu}$ seals all three ($E_{qu} \setminus D_q$ has no double on $qu$, $V_u$ meets only $I_u$, and boundary doubles of $T_{quv}$ lie on $qu, vq$, absent with $D_q$, or on $uv$, deleted in $I_u \setminus E_{qu}$).

Batch~1 unions $U_{u, q_1} \cup U_{u, q_2}$ recover $I_u$. Deduplicate Batch~2 lists by sorting; any list $U_{u, q}$ holding a double $z \in D$ (on another edge $q' u$) gets one extra batch on one such $z$ per list, yielding $I_u = U_{u, q} \cup U_{u, q'}$. Merge equal lists by sorting. Distinct unknown poles $u \neq v$ yield distinct lists: since $\deg_J(u) \ge 3$ with nonempty faces, $U_{u, q}$ meets $\ge 2$ edges at $u$ while $I_u \cap I_v \subseteq E_{uv}$ meets $\le 1$, and $U_{u, q} \subsetneq I_u$. Dropping completed interfaces leaves distinct lists $U_u = U_{u, q(u)} = I_u \setminus E_{q(u) u} \subseteq T$, each $T$-vertex in $\le 2$ lists.

\paragraph{Stage~5: Completion.}
Set $U = \bigcup_u U_u \subseteq T$ and $W = (U \cup N_H(U)) \cap (D \cup T)$ (one sum). Let $R_{\mathrm{free}}$ be the components of $H[(D \cup T) \setminus W]$ meeting $D$ (one forest), and call $x \in W \setminus U$ \emph{stopped} if $x \in D$ or $x$ touches $R_{\mathrm{free}}$ (one sum).

We claim a stopped $x \in W \setminus U$ lies in $I_u \cap E_{q(u) u}$ if and only if $N_H(x) \cap U = U_u$. Draw $b = C_c \log(n+2)$ uniform vectors $r^{(1)}, \dots, r^{(b)} \colon U \to \F_2$, compute each $U_u$'s $b$-bit parity fingerprint in $O(b n)$ local time ($\sum_u |U_u| \le 2|U|$) and each stopped $x$'s fingerprint of $N_H(x) \cap U$ via $b$ masked parities, and sort to match. Unequal sets collide with probability $2^{-b} = (n+2)^{-C_c}$, completing $I_u$ with prescribed confidence.

For $x \in I_u \cap E_{q(u) u}$, every $U_v \subseteq I_v$ carries unknown mark $v$ and $U_u$ avoids $E_{q(u) u}$, so $U \cap E_{q(u) u} = \varnothing$, giving $x \notin U$ and $N_H(x) \cap U = U_u \neq \varnothing$. On a rung of $E_{q(u) u}$ through $x$ (\Cref{lem:strong-host}(4)), either $x \in D_{q(u)}$ stops immediately or its predecessors are $q(u)$-singles or unmarked in $E_{q(u) u}$ and lie in $R_{\mathrm{free}}$, so $x$ stops.

Conversely, let $x \in W \setminus U$ be stopped with $N_H(x) \cap U = U_u$. If $x$ carries $u$, then $x \in I_u \setminus U \subseteq I_u \cap E_{q(u) u}$. Assume for contradiction $x$ lacks $u$; since $\deg_J(u) \ge 3$, $U_u$ meets $\ge 2$ edges at $u$. In $V_z$, touching $U_u$ on two edges forces $z = u$, yet $I_u \subseteq W$ (as $I_u \setminus U_u$ touches $U_u \neq \varnothing$) seals $V_u$ from $D$. In $E_{uv}$, $x$ cannot touch $U_u$ on another edge $uw$ without $u$. Otherwise $x \in E_{vw}$ ($u \notin \{v, w\}$) or $x \in T_{abc}$. Touching $U_u$ on two edges at $u$ (each $y \in U_u$ shares a mark with $x$ in $E_{vw}$, or is a triangle-edge double for $T_{abc}$) forces those edges to be $uv, uw$ and $U_u$ solely doubles on $uv, uw$, with $x$ double on $vw$ or in $T_{uvw}$. Since $U_u \subseteq T$, both $v, w$ are unknown. Every vertex of $I_v \setminus E_{uv}$ touches $U_u \cap E_{uv} \subseteq U$ (in $W$), and $E_{uv}$ has no $v$-single: by \Cref{lem:strong-host}(4), a rung through one ends at a $u$-single on $uv$, contradicting that $I_u \cap E_{uv} \subseteq U_u$ has only doubles. Thus $I_v, I_w \subseteq W$. Putting $K_{\mathrm{trap}} = E_{vw} \cup V_v \cup V_w \cup \bigcup_z T_{vwz}$, we have $x \in K_{\mathrm{trap}}$ and $K_{\mathrm{trap}} \cap D = \varnothing$. On a path from $D$ to $x$ avoiding $W$ before $x$, the first vertex in $K_{\mathrm{trap}}$ has a predecessor off $K_{\mathrm{trap}} \cup W$, contradicting that by rules~(1)--(2) every outside neighbor of $K_{\mathrm{trap}}$ lies in $I_v \cup I_w \subseteq W$.

Adding the completed interfaces, deduplicating by sorting, and iterating across all $O(\log(n+2))$ scales $h$ finishes the proof at row cost.
\end{proof}

%% file: tex/07-batched-tree-halving.tex
\section{Reading Paths, Halving Classes, and Pyramid Corollaries}\label{sec:tree-halving}

From \Cref{sec:tree-setup} we have a strong host $J$ in every negative chart (\Cref{lem:strong-host}), splits into large classes $D$ and retained components $T$ (\Cref{lem:split-two-known}), and layer expansion (\Cref{lem:all-neighbours}). We now read unknown poles along spoke-to-spoke paths (\Cref{lem:all-switches}), route such paths near any vertex (\Cref{lem:short-turn,lem:class-end}), and halve the maximum class order per phase (\Cref{prop:halve-classes}). Iterating yields batched three-in-a-tree (\Cref{cor:many-trees}) and two pyramid corollaries (\Cref{cor:fewbases,cor:manycontacts}), the only results used in \Cref{sec:pyramid-structure,sec:pyramid-algorithm}. All host distances are in $J$.

\subsection{Reading all unknown poles along a spoke-to-spoke path}

Call a split snapshot on valid interfaces a \emph{saved class graph}, and its vertices, poles, and bags \emph{old}. By \Cref{lem:split-two-known}, it corresponds to a connected component $K$ of unknown old poles in $J$, keeping every rung incident to $K$ and the full interface $I_u$ of every $u \in K$.

Attach a \emph{full spoke} to each represented known pole $q$ ($D_q \neq \varnothing$): a \emph{first spoke vertex} adjacent precisely to $D_q$ plus a \emph{pendant spoke terminal} adjacent only to it, modeling a fresh leaf edge $q\ell_q$. Because known $q$ has no $V_q$ here (\Cref{lem:split-two-known}) and triangle bags touch only doubles, $D_q$ equals the class restriction of $I_q$, obeying all weak strip rules. We may likewise give one newly learned $p \in K$ a full spoke via its old interface $I_p$, marking $I_p$ known for that test. Dropping pendant terminals gives \emph{trimmed spokes}, making each first vertex a peripheral double on $q\ell_q$.

From any old pole $x$, a host path inside the class reaches a spoke pole avoiding any two other old poles $u, v$: if $x$ lacks a spoke, $x \in K$ is not an original leaf, so follow $J^+ - \{u, v\}$ (\Cref{lem:strong-host}) to a surviving original leaf and stop at the first known or spoke pole.

\begin{lemma}[Reading all switches on a spoke-to-spoke path]\label{lem:all-switches}
Given an induced path between distinct pendant spoke terminals per saved class graph (with full spokes), on valid interfaces we can at row cost learn all unknown poles along it.
\end{lemma}
\begin{proof}
We locate the true switches with trimmed spokes, then extract each unknown interface with full spokes and \Cref{lem:simultaneous-restoration}.

\paragraph{Stage 1: Locating true switches.}
Pass to trimmed spokes, shortening the path to an induced path $P = (P_0, \dots, P_d)$ ($d \ge 2$) between peripheral doubles at distinct leaves $\ell_{q_0}, \ell_{q_d}$. By \Cref{lem:peripheral}, $P$ traverses one rung per edge of a simple host path $R = (\ell_{q_0}, r_0, \dots, r_m, \ell_{q_d})$ ($r_0 = q_0, r_m = q_d, m \ge 1$), with $\{P_0\}, \{P_d\}$ on the spoke edges. Call $i \in \{0, \dots, d-1\}$ \emph{true} if $P_i, P_{i+1}$ lie in different edge bags of $R$, and \emph{false} otherwise. Indices $0$ and $d-1$ are true, and the true indices $0 = i_0 < \dots < i_m = d-1$ represent $r_0, \dots, r_m$ via $(P_{i_k}, P_{i_k+1})$.

Call other trimmed spokes \emph{third terminals}, and let $U$ be the off-$P$ vertices anticomplete to $P$. An off-$P$ vertex is a \emph{single hat} at $i$ if its $P$-contacts are $\{P_i, P_{i+1}\}$, and a \emph{double hat} at $\{i, j\}$ ($|i-j| \ge 2$) if its contacts are $\{P_i, P_{i+1}, P_j, P_{j+1}\}$ (uniquely paired). On $\{0, \dots, d-1\} \cup \{\star\}$ ($\star = d+1$), link $i, j$ via a double hat at $\{i, j\}$ or via single hats at $i, j$ that are adjacent or touch one $U$-component, and link $i$ to $\star$ if a single hat at $i$ is a third terminal or touches a $U$-component containing one.

An internal index $c$ is true if and only if for every $0 \le u < c < v \le d-1$, some link joins $(u, v)$ to outside $[u, v]$ (allowing $\star$).

If $c$ is true, take the last true $u' \le u$ and first true $v' \ge v$, and route $Q$ from the pole at $c$ to a spoke leaf $\ell_Q$ avoiding the poles at $u', v'$. Stop $Q$ at its first pole of $R$ outside $[u', v']$ or third leaf (if $\ell_Q$ is an end leaf of $R$, $Q$ hits $q_0$ with $u' > 0$ or $q_d$ with $v' < d-1$), and start subpath $Q'$ at the last preceding pole of $R$ in $(u', v')$ ($c$ qualifies), with index $a \in (u, v)$. Then $Q'$ ends at index $b \notin [u', v']$ or a third leaf $\ell_Q$, with no internal pole or edge on $R$ (if $Q'$ is a single edge between poles of $R$, $u'$ or $v'$ separates them, so $|a-b| \ge 2$). Lifting $Q'$, $P$-contacts arise only at its ends: a one-vertex double lift gives $(a, \star)$ or double-hat link $(a, b)$, while a longer lift joins a single hat at $a$ through one $U$-component to a third terminal in $U$ (penultimate pole off $R$) or a single hat at $b$.

Conversely, suppose $c$ is false, with nearest true $u < c < v$. Rung $P_{u+1}, \dots, P_v$ of one old edge $pq$ has distinct single ends and no doubles. Only $E_{pq}$ can touch two vertices of this rung: other edges (since $J$ is simple) and vertex bags touch at most one face, and triangle bags touch only doubles. By simplicity of $R$, $E_{pq}$ touches $P$ outside the rung only at $P_u, P_{v+1}$, barring double-hat exits from $[u, v]$. An interior single hat $h \in E_{pq}$ avoids $P_u, P_{v+1}$, hence is unmarked in $E_{pq}$ (not a third terminal). Neighbors of unmarked vertices in $E_{pq}$ stay in $E_{pq}$ (and stay unmarked in $U$), so by induction $h$'s $U$-component stays unmarked in $E_{pq}$ and reaches no outside hat or third terminal.

\paragraph{Computing switches at row cost.}
One masked count finds $U$, isolation on $2$- and $4$-contact vertices finds hats and double-hat links, and a spanning forest on $U$ plus one masked sum gives target links.

To sparsify single-hat links, run $O_c(\log(n+2))$ independent trials retaining each index's single hats with probability $1/2$. Each builds a spanning forest $F$ on $U$ plus retained hats at row cost, keeping direct forest edges between retained hats and, per $U$-component $\Gamma$, links from every incident hat index in $F$ to the minimum and maximum such indices $m_\Gamma, M_\Gamma$ ($O(n)$ valid links per trial, $\tO(n)$ total). For any $u < v$ with a single-hat link between $a \in (u, v)$ and $b \notin [u, v]$, a trial retains $a, b$ and drops $u, v$ with probability $1/16$, so a union bound over $\binom{d}{2} \le n^2$ pairs guarantees a good trial. Its forest walk between $a, b$ avoids $u, v$, so consecutive hats jump from $i_k \in (u, v)$ to $i_{k+1} \notin [u, v]$, giving a kept exit via direct edge $\{i_k, i_{k+1}\}$, $\{i_k, m_\Gamma\}$ ($i_{k+1} < u$), or $\{i_k, M_\Gamma\}$ ($i_{k+1} > v$).

Compute extreme linked indices $l_i, r_i$ (including $i$, with $\star = d+1$). Call $(u, v)$ \emph{blocked} if $l_j \ge u$ and $r_j \le v$ on $(u, v)$, so true switches lie in no blocked interior. Sweep $v = 2, \dots, d-1$ with an ordered set $A$ of left ends $u \le v-2$ having $l_j \ge u$ on $(u, v)$ (start $A = \{0\}$) and a max-heap $H$ of $j < v$. At $v$ ($i = v-1$), permanently delete $(l_i, i)$ from $A$, push $i$ into $H$, and pop its top $j$ while $r_j \le v$ (monotone in $v$). Then $r_j \le v$ on $(u, v)$ requires $u \ge \max H$ (or $0$ if empty). Mark $(u, v)$ in a difference array for the least such $u \in A$, then insert $i$ into $A$. Each index enters and leaves $A, H$ once ($O(d \log d)$ time), and prefix sums yield the true switches $0 = i_0 < \dots < i_m = d-1$.

\paragraph{Stage 2: Reading the interfaces.}
Restore full spokes. For each old edge $e = pq$ on $R$ with rung ends $a, b$ (equal for a double), delete $M_e = N[a] \cup N[b]$. Simplicity of $R$ and at most three poles per bag put each vertex in at most $6$ masks ($\sum |M_e| = O(n)$). List all masks by isolation and apply \Cref{lem:simultaneous-restoration}(2) targeting pendant terminals, letting $L_e$ be the old vertices of $M_e$ restoring singly to one. On old vertices,
\begin{equation*}
  L_e = (I_p \cup I_q) \setminus E_e.
\end{equation*}
Every old $x \in (I_p \cup I_q) \setminus E_e$ lies in $M_e$ and restores via its own rung (\Cref{lem:strong-host,lem:split-two-known}, avoiding $M_e$ after $x$) and a host path from the far end avoiding $p, q$ to a pendant terminal outside $M_e$. Every other old vertex in $M_e$ lies in $B_e = E_{pq} \cup V_p \cup V_q \cup \bigcup_r T_{pqr}$, whose boundary lies in $(I_p \cup I_q) \setminus E_{pq}$ and the first spoke vertices at $p, q$ ($T_{pqr}$ exits only to doubles on $pr, qr$), all in $M_e$, with no pendant terminal in $B_e$. Setting $L_e$ on each end spoke to its spoke pole's known old interface extends the formula to all of $R$.

Skip switches $0, m$ and internal switches whose representatives share a known label (the known switches, since $r_k$ is their sole shared pole). For an unknown switch $q = r_k$ between old edges $A = pq$ and $B = qs$, let $C, D$ be the adjacent edges before $A$ and after $B$, and $C', D'$ the edges beyond $C, D$ when old. Set $Q_{\mathrm{ext}} = (L_A \cap L_B) \setminus (L_C \cap L_D)$. Because $L_A \cap L_B$ holds $I_q \setminus (E_A \cup E_B)$ plus doubles on $ps$, simplicity gives $ps \notin \{C, D\}$, removing those doubles via $L_C \cap L_D$, while any $x \in I_q \setminus (E_A \cup E_B)$ carries $q$ (not on $C, D$) and at most one other mark, which cannot match both far ends of $C, D$. Thus $Q_{\mathrm{ext}} = I_q \setminus (E_A \cup E_B)$, nonempty since $\deg_J(q) \ge 3$ (\Cref{lem:strong-host}). Pick $z \in Q_{\mathrm{ext}}$.

Next, $I_q \cap E_A$ consists of all $x \in L_B \setminus L_A$ adjacent to $z$, absent from $L_D$, and (if $D = st$ is old) absent from $L_{D'}$. Every $x \in I_q \cap E_A$ passes by simplicity. Any other survivor lacks mark $q$ (as $I_q \cap (L_B \setminus L_A) \subseteq E_A$), so $x \in I_s \setminus E_B$. Then $x \notin L_D$ forces $x \in E_D$ (making $D = st$ old, so $D'$ exists), and $x \notin L_{D'}$ rules out mark $t$, leaving $x$ an $s$-single on $D$, nonadjacent to $z \in E_{qr}$ ($r \notin \{p, s\}, q \notin \{s, t\}$). Symmetrically, $I_q \cap E_B$ consists of all $x \in L_A \setminus L_B$ adjacent to $z$, absent from $L_C$, and (if $C$ is old) absent from $L_{C'}$. Their union is $I_q$. Scanning each $L_e$ at most $6$ times and testing each entry against at most one $z$ takes $\tO(n)$ local time per class and row cost overall.
\end{proof}

\subsection{Routing a spoke-to-spoke path near any vertex}

An old vertex's \emph{support} $\supp(x)$ is its bag's pole clique (size at most $3$ in $J$). A spoke vertex at $q$ has $\supp(x) = \{q\}$. Adjacent vertices have intersecting supports.

\begin{lemma}[Short turns between repeated marks]\label{lem:short-turn}
If $x, y$ on an induced path $Q$ in a saved class graph (possibly with spokes) carry old mark $p$, every intervening vertex $w$ has $\supp(w)$ within distance $2$ of $p$ in $J$.
\end{lemma}
\begin{proof}
If $x, y$ are nonconsecutive they are nonadjacent, hence lie in one old edge bag $E_{pq}$ ($\dist_J(p, q) = 1$, as spokes hold one $p$-vertex), with support $\{p, q\}$. Take any maximal subpath $W$ between $x, y$ with ends $a, b \in E_{pq}$ and nonempty interior outside $E_{pq}$, with first and last internal vertices $a', b'$. If $a' \in V_r$ ($r \in \{p, q\}$) or $a' \in T_{pqr}$ (so $a$ is a double on $pq$), leaving that bag hits an exterior face adjacent to $a$ (a chord), keeping the interior inside it (distance $\le 1$). Reversing handles $b'$ in a vertex or triangle bag. Otherwise $a', b'$ lie in other edge bags. If $a'$ or $b'$ carries $p$, it touches both $x, y$ and is the sole intervening vertex (distance $\le 1$). Else both switches $(a, a'), (b', b)$ occur at $q$, making $a \in E_{pq} \cap I_q$ adjacent to $b' \in I_q \setminus E_{pq}$, so inducedness forces $a' = b'$ in some $E_{qr}$ (support $\{q, r\}$ within distance $2$ of $p$).
\end{proof}

\begin{lemma}[A terminal path near any vertex]\label{lem:class-end}
Given one old vertex $z$ per saved class graph, on valid interfaces we can at row cost learn valid interfaces so that some known pole lies within distance $6$ of $\supp(z)$ in $J$.
\end{lemma}
\begin{proof}
Progress is needed only when no known pole lies within distance $6$ of $\supp(z)$, yet we run one procedure everywhere and check validity regardless. Keep full spokes, join each spoke leaf $\ell_q$ to a fresh \emph{hub} pole $h_*$ by a one-double edge, and attach a pendant edge $h_* \ell_*$ with one double $v_*$ (the \emph{sink}). Physically these new vertices form a clique, each nonsink also touches its pendant terminal, and $v_*$ has no other edges, fitting \Cref{sec:shared} via one clique sum and $O(n)$ explicit edges.

\paragraph{A thin family of detours.}
In a stretch-$t$ spanner (\Cref{lem:spanner-batch}, odd $t = 2k-1$ large enough for row cost), shorten a $z$-to-$v_*$ geodesic via physical chords (span at most $t$) to an induced baseline $P = (P_0, \dots, P_d)$ ($P_0 = z, P_d = v_*$). Spanner distance from $z$ strictly increases on $P$ and changes by at most $t$ on physical edges.

Let $U$ be the off-$P$ vertices anticomplete to $P$. For each remaining \emph{contact} $x$, let $f(x), g(x)$ be its extreme neighbor indices on $P$. List all nonempty intervals
\begin{equation*}
  I(x) = [f(x) + 1,\; g(x) - 2],
  \qquad
  I(x, y) = \bigl[\max(f(x) + 1, g(x)),\; \min(f(y), g(y) - 2)\bigr],
\end{equation*}
for contacts $x$ and ordered contacts $(x, y)$ adjacent or touching one $U$-component. Every covered $i$ admits an induced $z$-to-$v_*$ detour whose prefix ends before $i$, suffix starts after $i+1$, and new vertices except the last avoid $P_{i+1}, \dots, P_d$: route from $P_{f(x)}$ to $P_{g(x)}$ via $x$ (for $i \in I(x)$), or from $P_{f(x)}$ to $P_{g(y)}$ via $x, y$ joined directly or by an induced path in their $U$-component (for $i \in I(x, y)$, where $f(x) < i \le f(y)$ and $g(x) \le i \le g(y)-2$ force $x \neq y$ and inducedness).

By spanner distances, $g(x)-f(x) \le 2t$, contacts sharing a neighbor have $|f(x)-f(y)| \le 4t$, and adjacent contacts have $|f(x)-f(y)| \le 3t$. Partitioning $P$ modulo $8t+8$ puts at most one neighbor per class, recovering contact lists, $f, g$, and $U$ in $O(t)$ masked sums. Bucketing contacts by $(f \bmod (8t+8),\, g-f)$ fixes exact $(f, g)$ per bucket in any neighborhood, so bucket isolation at contacts finds all direct intervals $I(x, y)$. Bucket isolation on $U$ plus a spanning forest scans each $U$-component $\Gamma$ in $O_t(|\Gamma|)$ time for $x_\Gamma$ (neighbor $u_\Gamma \in \Gamma$) minimizing $\alpha(x) = \max(f(x)+1, g(x))$, $y_\Gamma$ (neighbor $v_\Gamma \in \Gamma$) maximizing $\beta(y) = \min(f(y), g(y)-2)$, and $l_\Gamma = \min f, r_\Gamma = \max f$. Widest interval $I_\Gamma = [\alpha(x_\Gamma), \beta(y_\Gamma)]$ covers all intervals via $\Gamma$ ($x_\Gamma \neq y_\Gamma$ when nonempty).

Greedily cover the union of listed intervals (repeatedly picking a covering interval of the least uncovered index with maximum right end), forming $\mathcal{I}_{\mathrm{sel}}$. Keep $P$ and witness contacts of $\mathcal{I}_{\mathrm{sel}}$ (each $\Gamma$ chosen at most once). In a fresh stretch-$t$ spanner of $U$, for each chosen $\Gamma$ with $x_\Gamma y_\Gamma \notin E$, shorten a $u_\Gamma$-to-$v_\Gamma$ geodesic in $\Gamma$ (checking span-$\le t$ chords and contacts of $x_\Gamma, y_\Gamma$, $O_t(n)$ total) to an induced path $W_\Gamma$ making $(x_\Gamma, W_\Gamma, y_\Gamma)$ induced. Let $F_{\mathrm{det}}$ be induced by $P$, selected contacts, and kept paths $W_\Gamma$. Every covered index retains a detour in $F_{\mathrm{det}}$.

\paragraph{Projecting from the first mark.}
Let $J_{\mathrm{det}}$ be the host edges (on old poles, spoke leaves, $h_*$, dropping $\ell_*$) with a rung in $F_{\mathrm{det}}$. Let $X = P_j$ be the first marked vertex on $P$ (existing since $v_*$ is marked), with mark set $C$ ($|C| \in \{1, 2\}$). Earlier unmarked vertices stay in starting bag $B_z$ (support $\supp(z)$), and $X$ is $z$ or adjacent to $P_{j-1}$, so $\supp(X)$ (including $C$) lies within distance $1$ of $\supp(z)$ (\emph{prefix support bound}). When progress is needed, $C$ consists of unknown old poles and $X$ is old.

On any induced $z$-to-$v_*$ path $Q$ in $F_{\mathrm{det}}$ meeting $C$, let $y$ be its last vertex carrying some $c \in C$. No later vertex lies in $I_c$ or $V_c$ (exiting $V_c$ requires $I_c$). Prepending a fresh peripheral double on $c\ell_0$ to the suffix from $y$ and applying \Cref{lem:peripheral} (dropping $\ell_0 c, h_* \ell_*$) yields a simple route $R_Q$ in $J_{\mathrm{det}}$ from $c \in C$ to $h_*$ with no internal pole in $C$. On $P$ this is the \emph{baseline route} $R_P$ from $c_0 \in C$ to $h_*$.

Only one exception avoids $C$. Let $Y$ be the first marked vertex of $Q$ (earlier vertices stay in $B_z$). If $j = 0$ then $Y = X$, if $B_z = V_q$ both carry $q \in C$, and if $B_z = T_{pqr}$ both are doubles on triangle edges, which intersect in $C$. Thus the sole exception is $z$ unmarked in $E_{pq}$, $X$ a $p$-single ($C = \{p\}$), and $Y$ a $q$-single in $E_{pq}$ with $Q$ avoiding $I_p$. Project $Q$ from its last $q$-vertex to a simple route from $q$ to $h_*$ avoiding $p$ and internal $q$, and prepend $pq$ (both initial segments join $X, Y$ in $E_{pq} \cap V(F_{\mathrm{det}})$ via $z$ with unmarked interiors, supplying a rung in $J_{\mathrm{det}}$).

\paragraph{Bypassing every internal pole of $R_P$.}
Assume no known pole lies within distance $6$ of $\supp(z)$, and fix an internal pole $s$ of $R_P$ ($s \notin C, s \neq h_*$) with switch $(P_i, P_{i+1})$ and outgoing edge $sw$. Here $j < i$, since $i = j$ makes $X = P_i$ carry $c_0 \in C$ and $s \notin C$.

First, any induced detour $Q$ in $F_{\mathrm{det}}$ covering $i$ projects to $R_Q$ avoiding $s$. By simplicity of $R_P$, its unchanged suffix (after $P_{i+1}$) lacks marks $s, C$. Suppose $R_Q$ visits $s$. In the exception ($z \in E_{pq}, C = \{p\}, Y$ a $q$-single on $pq$), rule out $q = s$ and $q = w$. If $q = s$, $Y$ touches $P_{i+1}$ ($ps \neq sw$), yet neither $p$ nor $s$ recurs after $sw$, so the suffix avoids $E_{ps}, V_s, I_s$, forcing $Y$ before the last new vertex—contradicting inducedness of $P$ or the detour property. If $q = w$, $R_Q$ switches at $s$ after its last $q$-vertex, so its first $s$-representative (off the suffix) and hence $Y$ precede the last new vertex, yet $Y$ on $pw \neq sw$ touches the $w$-face of $sw$ (index $\ge i+1$), same contradiction. With $q = s$ excluded, $R_Q$ switches at $s$ with first representative preceding the last new vertex (neither lies in the suffix), hence distinct from and nonadjacent to $P_{i+1}$. Both carry $s$, forcing it onto $E_{sw}$, so $R_Q$ enters $s$ from $w$. This fails if $w = h_*$. Else $w$ is an internal pole of $R_P$ with switch $(P_{i'}, P_{i'+1})$ ($i' \ge i+1$). Since $w \notin C$ and $q \neq w$, $R_Q$ has an earlier $w$-switch whose first representative precedes the last new vertex and is distinct from and nonadjacent to both $P_{i'}, P_{i'+1}$, impossible since all three carry $w$ on distinct edge bags.

Second, some listed interval covers $i$. Let $e_X = c_0 c_0'$ contain $X$. Route $B_0$ from $c_0$ to $h_*$ avoiding $s, c_0'$: if $s$ is old, reach a spoke avoiding $s, c_0'$ and go via its leaf to $h_*$. If $s = \ell_r$, then $r \neq c_0$ ($r$ known, $c_0$ unknown), so reach spoke $r' \neq r$ avoiding $r, c_0'$ and go via $\ell_{r'}$ to $h_*$. Stop $B_0$ at its first pole on $R_P$ after $s$ (at latest $h_*$), and start subpath $B$ at the last preceding pole on $R_P$ before $s$ (at earliest $c_0$). Then $B$ has no internal pole on $R_P$, end edges off $R_P$, and first edge $\neq e_X$ when starting at $c_0$. Lift $B$ to an induced path $L$. Its first vertex lies in or touches the strict prefix before $P_i$ (via its start pole's first switch representative, or $X = P_j$ with $j < i$). Its last vertex $y$ touches $P_{i+2}, \dots, P_d$ (via its end pole's second representative, or $P_d = v_*$ with $d \ge i+2$), forcing $y \notin V(P)$ (before $P_i$ gives a chord, and $P_i, \dots, P_d$ is barred as $B$'s last edge is off $R_P$) and $g(y) \ge i+2$. Earlier vertices of $L$ avoid $P_{i+1}, \dots, P_d$, and only the first can touch $P_i$ (if $B$ starts right before $s$ and $P_i$ is a double). If $f(y) \le i-1$, then $i \in I(y)$. Else let $x$ be the last off-$P$ vertex before $y$ on $L$ touching the strict prefix before $P_i$ (the first vertex of $L$, or the neighbor after its last visit there, preceding $y$ as $f(y) \ge i$). By maximality (and vertices after $x$ avoiding $P_i$), every vertex strictly between $x, y$ on $L$ lies in $U$, giving $i \in I(x, y)$.

Contract $C$ to $c_*$ in $J_{\mathrm{det}}$. Nonadjacent to $h_*$ ($C$ unknown old, $h_*$ touches only spoke leaves) and separated by no pole (any separator lies on $R_P$, bypassed), Menger gives two internally disjoint routes from $c_*$ to $h_*$, starting at $c_1, c_2 \in C$ with no internal $C$ and exiting via distinct spoke leaves. Drop hub edges and lift to induced paths $L_1, L_2$ in $F_{\mathrm{det}}$ to distinct pendant terminals. Joining them directly if $c_1 = c_2$ (one first edge differs from $e_X$) or via double $X$ if $c_1 \neq c_2$ yields an induced terminal path $Q^*$ in $F_{\mathrm{det}}$ meeting $N[X]$ without the hub-and-sink gadget.

\paragraph{Finding the path by bounded-width dynamic programming.}
Order $\mathcal{I}_{\mathrm{sel}}$ by selection as $[a_1, b_1], \dots, [a_s, b_s]$ with demands $d_1 < \dots < d_s$. Both $(b_k)$ and $(a_k)$ strictly increase ($b_{k+1} \ge d_{k+1} > b_k$, and $a_{k+1} \le a_k$ makes $[a_{k+1}, b_{k+1}]$ available at $d_k$). Charge each $a_k, b_k$ by $1$ and set $\phi(i) = |\{k \colon a_k \le i\}| + |\{k \colon b_k \le i\}|$, so $|\phi(i_2)-\phi(i_1)| \le 2|i_2-i_1|$. Any listed $[\alpha, \beta]$ holds at most $4$ charges. After the first $b_k \in [\alpha, \beta]$, either $d_{k+1} > \beta$ or $[\alpha, \beta]$ is available at $d_{k+1}$, forcing $b_{k+1} \ge \beta$ and $b_{k+2} > \beta$ ($\le 2$ right ends). For the first demand $d_r \ge \alpha$ (earlier $a_m \le d_m < \alpha$), if $d_r > \beta$ only $m = r$ can have $a_m \in [\alpha, \beta]$ (available at $d_r$), while if $d_r \in [\alpha, \beta]$ then $b_r \ge \beta < d_{r+1}$, allowing only $m \in \{r, r+1\}$ ($\le 2$ left ends).

Set $W = 6t + 8$. Each selected contact $x$ has $\phi(f(x))$ within $4t+2$ of a charge of its $[a_k, b_k]$ ($a_k = f(x)+1$ for single, $a_k-f(x) \le g(x)-f(x) \le 2t$ and $f(y)-2 \le b_k \le f(y)$ for two-contact), so any width-$W$ window holds $O_t(1)$ selected contacts. Contact-to-$P$ and contact-to-contact edges span $\le 2t$ and $\le 3t$ indices ($\le 4t$ and $\le 6t$ units). For each selected $\Gamma$, $\alpha(x_\Gamma) \le l_\Gamma+2t$ and $\beta(y_\Gamma) \ge r_\Gamma-2$, so $[l_\Gamma+2t, r_\Gamma-2]$ (if nonempty) holds $\le 4$ charges and the remaining $\le 2t+2$ indices add $\le 4t+4$, giving $\phi(r_\Gamma)-\phi(l_\Gamma) \le 4t+8 \le W$.

Sweep $F_{\mathrm{det}}$ without the hub-and-sink gadget for $i = 0, \dots, d$: introduce $P_i$ (keeping $P_{i-1}$ live) and selected contacts with $f(x) = i$ (live while $\phi(i') \le \phi(f(x))+W$), scan $W_\Gamma$ for each selected $\Gamma$ with $r_\Gamma = i$ (keeping consecutive vertices live and retiring the last before the next component), then retire $P_{i-1}$ and expired contacts. Because $P$ and $W_\Gamma$ are induced, $U$-components avoid $P$ and each other, and all contact spans are at most $W$, every edge joins simultaneously live vertices. Always $|S_{\mathrm{live}}| = O_t(1)$, so direct lookups find all live edges in $O_t(n)$ time.

Run a finite-state dynamic program storing selected $A \subseteq S_{\mathrm{live}}$, degrees in $\{0, 1, 2\}$ on $A$, component partition of $A$, and a vanished-component flag. Forbid selection once the flag is set. Selecting $v$ adds all edges to $A$, rejecting cycles or degrees above $2$ ($1$ for pendant terminals). On retiring $v \in A$, require degree $1$ (pendant terminal) or $2$ (else), allowing a component's last live vertex to retire only when $A = \{v\}$, setting the flag. Accepting only $A = \varnothing$ with flag set captures induced paths between distinct pendant terminals. Minimize the least baseline index in the selection's closed neighborhood ($\max(0, k-1)$ on $P_k$, $f(x)$ on contacts, $+\infty$ on $U$) with backpointers in $O_t(n)$ time.

When progress is needed, $Q^*$ is accepted, so the returned $Q$ achieves minimum baseline index $k^* \le j$. Run \Cref{lem:all-switches} on $Q$. By \Cref{lem:peripheral}, every $u \in V(Q)$ has both poles of $\supp(u)$ known. Picking $u \in V(Q) \cap N[P_{k^*}]$ yields a known pole $w \in \supp(P_{k^*})$, within distance $1$ ($\le 6$) of $\supp(z)$ by the prefix support bound. Otherwise any returned $Q$ is still an induced terminal path, so \Cref{lem:all-switches} yields valid interfaces, and an empty answer adds none.
\end{proof}

\subsection{Halving the maximum class graph order}

\begin{proposition}[Halving the maximum class graph order]\label{prop:halve-classes}
On valid interfaces, we can at row cost add valid interfaces so that after splitting again, the maximum class graph order in every negative chart is at most half its previous value.
\end{proposition}
\begin{proof}
Snapshot the current split into saved class graphs ($D, T$). In each, pick a represented known pole $r_0$ and attach its first spoke vertex (no pendant terminal) as root $v_0$ of weight $0$. Old vertices get weight $1$, totaling $W$.

\paragraph{Finding a balanced induced path.}
Build a stretch-$t$ spanner $H$ at row cost (\Cref{lem:spanner-batch}). Following Miller, Peng, and Xu~\cite{MPX2013}, draw independent shifts $h_v$ with $\Pr[h_v \ge i] = 2^{-i}$ capped at $L = \lceil C_c \log_2(n+2) \rceil$, and assign each $x$ to center $v$ maximizing $s(v, x) = h_v - \dist_H(v, x)$ (fixed tie-break) via bucketed multi-source breadth-first search in $O(|V| + |E(H)|)$ time. Winning scores $M_x \ge h_x \ge 0$ force $\dist_H(v, x) \le L$, and stepping toward $v$ on a shortest path raises $s(v, \cdot)$ by $1$ and other scores by at most $1$, so clusters are connected of radius at most $L$.

For any edge $xy$ with $y$ in cluster $u$, $\dist_H(x, y) \le t$ gives $s(u, x) \ge s(u, y) - t \ge M_x - 2t$. Couple $h_v = \min(\tilde{h}_v, L)$ with uncapped geometric $\tilde{h}_v$ (cap probability $\le n 2^{-L} \le (n+2)^{-O(c)}$). Off the cap, conditioning on $A_{x, j} = \{u \colon \tilde{h}_u - \dist_H(u, x) \ge j\}$ ($j \in [-2t, L]$), memorylessness lets each $u \in A_{x, j}$ independently reach $j+2t+1$ with probability $\ge 2^{-2t-1}$, so $|A_{x, j}| > K = \lceil C_{c, t} \log_2(n+2) \rceil$ gives $\Pr[M_x \le j+2t] \le (1-2^{-2t-1})^K \le (n+2)^{-O(c)}$. A union bound over $x, j$ bounds every vertex's incident clusters by $K = O_{c, t}(\log(n+2))$, and group-name isolation builds the sparse quotient $Q$ ($\tO(n)$ edges, weights equal member sums).

In the mark-before-recurse tree $\mathcal{T}$ of $Q$ (\Cref{lem:mark-tree}) rooted at $C_0 \ni v_0$, follow the unique child of subtree weight $> W/2$ to $C_m$. By \Cref{lem:mark-tree}(1), $\Pi = (C_0, \dots, C_m)$ is induced in $Q$. Deleting $N_Q[\Pi]$ removes all hanging children $B \notin V(\Pi)$ of $\Pi$, leaving strict-descendant sets $\mathcal{T}_B \setminus \{B\}$ of weight $\le W/2$, pairwise nonadjacent by \Cref{lem:mark-tree}(2) (for children $B_1$ of $C_i$ and $B_2$ of $C_j$ with $i < j$, $\mathcal{T}_{B_2} \subseteq \mathcal{T}_{C_{i+1}} \setminus \{C_{i+1}\}$ and $C_{i+1} \neq B_1$). Every component of $Q - N_Q[\Pi]$ has weight $\le W/2$.

In a fresh stretch-$t$ spanner of the $\Pi$-clusters, shorten a $v_0$-to-$C_m$ geodesic ($m \ge 1$) to an induced path $P$ ending at old $z \in C_m$. Inducedness of $\Pi$ forces $P$ through every $C_i$. If $m = 0$, set $P = (v_0, z)$ for any $z \in D_{r_0}$. With $R = 4L + 1$, every vertex in $N_Q[\Pi]$ reaches some $C_i$ in $\le 2L+1$ steps and $V(P) \cap C_i$ in $\le 2L$ more, so $B_R(P)$ covers $N_Q[\Pi]$ and components of the saved class graph minus $B_R(P)$ have $\le W/2$ old vertices.

\paragraph{Learning all host poles in the radius-$R$ ball.}
Write $P = (v_0, u_1, \dots, u_\ell)$ ($u_\ell = z, u_1 \in D_{r_0}$). Apply \Cref{lem:class-end} at $z$ (learning a pole within distance $6$ of $\supp(z)$) plus $7$ rounds of \Cref{lem:all-neighbours} (fresh splits). Since $\supp(z)$ has diameter $\le 1$, all poles of $\supp(z)$ are now known.

Back in the saved class graph, let $u_b$ be the last old vertex on $P$ carrying a known mark $p$ (existing via $u_1 \in D_{r_0}$). Suffix $u_{b+1}, \dots, u_\ell$ stays in bag $B_z$ (known support $\supp(z)$), as none carries a pole of $B_z$ while exiting an edge, vertex, or triangle bag requires one. Let $u_a$ ($1 \le a \le b$) be the first old vertex on $P$ marked $p$. If $p = r_0$, then $a = 1$ and $\supp(u_1)$ lies within distance $1$ of $r_0$. Else give the saved class graph full spokes (adding $p$ via its old $I_p$ if new, by \Cref{lem:split-two-known}) and extend $(v_0, u_1, \dots, u_a)$ by $r_0$'s pendant terminal and $p$'s full spoke, induced by minimality of $a$ and $p \neq r_0$. Applying \Cref{lem:all-switches} makes both ends of every old edge on $u_1, \dots, u_a$ known (\Cref{lem:peripheral}). By \Cref{lem:short-turn}, $u_{a+1}, \dots, u_{b-1}$ have supports within distance $2$ of $p$, and $\supp(u_b)$ within $1$. Every $y \in V(P)$ now has $\supp(y)$ within distance $2$ of the known set $K_{\mathrm{known}}$.

For $x \in B_R(P)$, let $M(v) = \max_{q \in \supp(v)} \dist_J(q, K_{\mathrm{known}})$ and take a shortest path $(y_0, \dots, y_r)$ ($r \le R$) from $y_0 \in V(P)$ to $x$. Then $M(y_0) \le 2$, and each step shares a pole $q_i \in \supp(y_{i-1}) \cap \supp(y_i)$ with $\operatorname{diam}_J(\supp(y_i)) \le 1$, giving $M(y_i) \le M(y_{i-1}) + 1$ and $M(x) \le R+2$.

Run $R+2 = O_c(\log(n+2))$ further rounds of \Cref{lem:all-neighbours} (fresh splits), still row cost, yielding $(D', T')$. Every old $x \in B_R(P)$ now has all bag poles known, so $B_R(P)$ avoids $D' \cup T'$ (\Cref{lem:split-two-known}). Also $D' \cup T' \subseteq T$ (from the first round of \Cref{lem:all-neighbours}, as valid interfaces never expand $D \cup T$). Distinct saved class graphs have no cross edges inside $T$, so each connected new class graph (\Cref{lem:split-two-known}) lies in one saved class graph minus $B_R(P)$ and has order at most $W/2$.
\end{proof}

\subsection{Completing the batched tree search and pyramid corollaries}

\begin{corollary}[Batched three-in-a-tree]\label{cor:many-trees}
Given $\tO(n^p)$ general rows (\Cref{sec:shared}, $1 \le p \le 3$) with three terminals per chart, we can detect positivity and recover a checked minimal induced tree in one positive chart when one exists, at worst-case time and space exponent $\max(3, m(p))$ with the prescribed confidence.
\end{corollary}
\begin{proof}
Append pendant terminals if needed (\Cref{sec:tree-setup}), find each chart's common terminal component via a batched spanning forest (finishing disconnected charts as negative), initialize singleton leaf labels, and split. For a linear bound $N = O(n)$ on enlarged row order, run $\lceil \log_2 N \rceil + 1$ phases of \Cref{prop:halve-classes} plus splitting across unresolved charts (separate vertex names, empty-mask padding for finished charts). On simultaneous high-probability success, every negative chart learns valid interfaces for its strong host (\Cref{lem:strong-host}), halves its maximum class order per phase, and finishes, while no positive chart can finish (\Cref{lem:finished}). If any chart remains unresolved, run \Cref{lem:base-tree} (\cite[Theorem~1.1]{LLT2020}) on the first in $\tO(n^3)$ time and space, strip added leaves, re-minimize if needed, and verify the induced tree directly.

To guarantee worst-case exponent $\max(3, m(p))$ even on hostless positive charts, cap every proved bound per chart and freeze any violating chart as \emph{malformed} (left unresolved, padded with empty masks): count usages and memberships before writing prefix sums or sparse lists (\Cref{lem:simultaneous-restoration,lem:all-switches,prop:halve-classes}), merge equal interface lists by sorting before each split, enforce all split syntax checks (\Cref{sec:tree-setup}: at most two labels per vertex, singleton tags in large classes, three distinct leaf labels exclusively at their terminals), and cap DP live sets (\Cref{lem:class-end}) and auxiliary lists during construction. On high-probability success no negative chart trips a cap and all finish, so the $\tO(n^3)$ test still finds a positive chart.

Across $O(\log n)$ phases, polylogarithmically many row-cost batches run with sparse work summed by vertex, membership, or entry. Taking fixed $k$ large enough gives exponent $m(p)$ for halving and $\max(3, m(p))$ overall. Confidence, rounding, fresh-randomness, and union-bound conventions (\Cref{sec:prelim}) apply over fixed strong hosts of negative charts.
\end{proof}

Count each pyramid base triangle $\{x, y, t\}$ once regardless of arms or apex, and set $g = \lceil n^{1/10} \rceil$. From \Cref{sec:shared}, $m(p) = \Psi(p, 1, 1) = p + 1 + 1/(4p)$ satisfies
\begin{equation*}
  m(2.9) = 3.9 + \frac{1}{11.6} = \frac{578}{145} < 4.
\end{equation*}

\begin{corollary}[Eliminating many pyramid bases]\label{cor:fewbases}
At exponent $m(2.9) < 4$, we can find a checked odd hole with the prescribed confidence whenever $G$ or $\overline{G}$ has at least $g = \lceil n^{1/10} \rceil$ pyramid bases.
\end{corollary}
\begin{proof}
In each $F \in \{G, \overline{G}\}$, sample $M = \lceil C_c (n^3/g)\log(n+2) \rceil = \tO(n^{2.9})$ uniform triples. Each hits a base with probability at least $g/n^3$, so some draw succeeds with probability at least $1 - (n+2)^{-C_c}$. Keep triangles, build their charts (\Cref{lem:base-tree}) in $O(n)$ time each ($\tO(n^{3.9})$ total), and apply \Cref{cor:many-trees} at $p = 2.9$ (exponent $m(2.9) < 4$). A verified minimal tree restores a pyramid in $F$, whose two equal-parity arms and base edge yield a checked odd hole.
\end{proof}

For a pyramid $P_{\mathrm{pyr}}$ in $F \in \{G, \overline{G}\}$ with base $\{x, y, t\}$ and $t$-arm neighbor $p$ of $t$ (possibly the apex), call $w \in N(x) \cap N(y)$ a \emph{contributor} if $w$ touches $P_{\mathrm{pyr}} \setminus \{x, y, t, p\}$. Thus $t$ is never a contributor.

\begin{corollary}[Testing common-neighbor lists with few contributors]\label{cor:manycontacts}
Fix $F \in \{G, \overline{G}\}$, and suppose lists $L \subseteq N(x) \cap N(y)$ at edges $xy \in E(F)$ come with thresholds $H \ge 1$ summing to $\tO(n^3/g) = \tO(n^{2.9})$. At exponent $m(2.9) < 4$, we can find a checked odd hole in $F$ with the prescribed confidence whenever $F$ has a pyramid with base $\{x, y, t\}$ where $t$ lies in a list $L$ at $xy$ containing at most $H$ contributors.
\end{corollary}
\begin{proof}
For each $(xy, L, H)$, pick a dyadic rate $r = 2^{-j} \in [1/(4H), 1/(2H)]$ ($j \ge 1$ since $H \ge 1$) and draw $M_L = \lceil C_c H \log(n+2) \rceil$ independent subsets $U \subseteq L$ at rate $r$, totaling $\tO(\sum H) = \tO(n^{2.9})$ subsets. For each $(xy, U)$, form a \emph{synthetic third-corner chart} $G_{xy, U}$ (\Cref{sec:shared}): exclude $x, y$ and $N(x) \cap N(y)$, retain ordinary vertices touching at most one of $\{x, y, U\}$ (having a neighbor in $U$), partition one-corner vertices into disjoint private sets $A_1$ ($N(x)$), $A_2$ ($N(y)$), and $A_3$ (touching $U$), and for each $i \in \{1, 2, 3\}$ complete $A_i \cup \{s_i\}$ into a clique with pendant terminal $q_i$ at $s_i$.

For completeness, if $P_{\mathrm{pyr}}$ has $t \in L$ and $k \le H$ contributors in $L$, since $t$ is not a contributor, a trial contains $t$ and no contributor with probability
\begin{equation*}
  r(1 - r)^k \ge \frac{1}{4H}\Bigl(1 - \frac{1}{2H}\Bigr)^H \ge \frac{1}{8H}
\end{equation*}
by Bernoulli's inequality ($H \ge 1$), so some $U$ succeeds with prescribed confidence. In $V_{\mathrm{arm}} = V(P_{\mathrm{pyr}}) \setminus \{x, y, t\}$, at most one arm has length $1$ (\Cref{def:obstructions}), so $V_{\mathrm{arm}}$ avoids $N(x) \cap N(y)$. Vertex $p$ touches $t \in U$ and avoids $x, y$ (even if $p$ is the apex, the other arms have length at least $2$), giving $p \in A_3$. Avoiding contributors keeps $V_{\mathrm{arm}} \setminus \{p\}$ out of $N(U)$, so $V_{\mathrm{arm}}$ is retained and meets each $A_i$ once, extending via $s_i, q_i$ to an induced tree spanning $q_1, q_2, q_3$.

For soundness, a minimal induced tree $T^*$ spanning $q_1, q_2, q_3$ has sole leaves $q_1, q_2, q_3$ and meets each clique $A_i \cup \{s_i\}$ in one vertex $v_i \in A_i$. Stripping $q_i, s_i$ leaves an induced tree $T_0$ in $F$ avoiding $\{x, y\} \cup (N(x) \cap N(y))$ with distinct $v_1, v_2, v_3$. Pick $u \in U$ adjacent to $v_3$. Then $\{x, y, u\}$ is a triangle whose sole neighbors in $T_0$ are $v_1, v_2, v_3$ respectively (any ordinary neighbor of $u \in U$ lies in $A_3$). Minimality leaves at most one of $v_1, v_2, v_3$ at the branch vertex of $T_0$ (at most one length-$1$ arm), yielding a pyramid $V(T_0) \cup \{x, y, u\}$.

Generate all $U$ in $\tO(n^4/g) = \tO(n^{3.9})$ time and space, and multiply their $\tO(n^{2.9}) \times n$ indicator matrix by $F$'s adjacency matrix at exponent $m(2.9)$ (\Cref{sec:shared}) to build all charts in $\tO(n^{3.9})$ time. Apply \Cref{cor:many-trees} at $p = 2.9$ (exponent $m(2.9) < 4$). From a returned minimal tree $T^*$, scan $U$ in $O(n)$ time for a neighbor $u$ of $v_3$, extract the equal-parity odd hole from the pyramid on $\{x, y, u\}$, and verify it directly.
\end{proof}

%% file: tex/08-great-pyramids-structure.tex
\section{Stage 3: Structure and Second-Path Tests for Great Pyramids}\label{sec:pyramid-structure}

After Stages~1 and~2 exclude jewels and odd holes of length at most nine in $G$ and $\overline{G}$, Stage~3 searches for a great pyramid at exponent four.

\begin{theorem}[Great-pyramid search]\label{thm:great-pyramids}
Assuming neither $G$ nor $\overline{G}$ contains a jewel or an odd hole of length at most nine, there is a certifying search at exponent four for a great pyramid in $G$ or $\overline{G}$.
\end{theorem}

This section analyzes a minimum-height great pyramid and its interfering common neighbors, then builds second-path tests (\Cref{prop:active-witness}) that turn one isolated interfering neighbor into a checked odd hole without knowing the rim. \Cref{sec:pyramid-algorithm} proves coverage of these tests and combines \Cref{prop:active-witness} with the batched three-in-a-tree engine (\Cref{sec:tree-setup,sec:tree-halving}) to prove \Cref{thm:great-pyramids}. Only \Cref{thm:great-pyramids} is exported beyond Stage~3 (to \Cref{thm:stages}).

Throughout this section we fix $F \in \{G,\overline{G}\}$ under the assumptions of \Cref{thm:great-pyramids}. Call a vertex a \emph{base vertex} if it belongs to some pyramid base in $F$, and set $g = \lceil n^{1/10} \rceil$. By \Cref{cor:fewbases} (exponent $m(2.9) < 4$), we may assume $F$ has fewer than $g$ pyramid bases and thus at most $3g$ base vertices. Fixing a rim base edge $xy$, we seek the third corner $t$. Recall (\Cref{sec:tree-halving}) that a common neighbor of $x,y$ is a \emph{contributor} if it touches the pyramid outside $\{x,y,t,p_*\}$ (where $p_*$ is the neighbor of $t$ on its arm, so $t$ is not a contributor). Lists with few contributors are handled by \Cref{cor:manycontacts} or replacement (\Cref{lem:choose-x}), whereas abundant contributors supply a non-base contributor exposing a second $x$--$y$ path.

\subsection{Neighbors of the corners}

Fix a great pyramid in $F$ of minimum height (shortest arm length) $\rho$, with apex $a$, base $x,y,t$, and arms
\begin{equation*}
  a=A_0,\dots,A_L=x, \qquad
  a=B_0,\dots,B_M=y, \qquad
  a=R_0,\dots,R_\rho=t,
\end{equation*}
where the $x$- and $y$-arms with $xy$ form a rim $C$ of odd length $N+1 \ge 11$ ($N=L+M$) and $\rho < \min(L,M)$. The cycles through the $t$-arm with the $x$- or $y$-arm have lengths $L+\rho+1$ and $M+\rho+1$ in $[4,N]$, hence are even by shortestness of $C$. Thus $L,M$ share the parity opposite to $\rho$, and $L,M \ge 3$ (immediate for $\rho \ge 2$, and for $\rho=1$ because arms of lengths $1$ and $2$ cannot occur together in a jewel-free graph, \Cref{sec:prelim}).

In any pyramid of $F$, two same-parity arms cannot both have length $1$ and thus form an odd hole with their base edge, so their lengths sum to at least $N$. At equality they form a rim, so a strictly shorter third arm yields a great pyramid of height at least $\rho$. Relative to a triangle, call a vertex \emph{private} for a corner if adjacent solely to it. Write $\alpha=A_{L-1}$ and $\gamma=B_{M-1}$ for the rim \emph{flanks}, and $p_*=R_{\rho-1}$ ($p_*=a$ if $\rho=1$).

\begin{lemma}[Private neighbors avoid opposite flanks]\label{lem:private-flanks}
The flank $\alpha$ is nonadjacent to every vertex private for $y$, and $\gamma$ to every vertex private for $x$. If $\rho \ge 3$, then $p_*$ is nonadjacent to every vertex private for $x$ or $y$.
\end{lemma}
\begin{proof}
By symmetry, suppose $q$ private for $x$ touches the penultimate vertex $Z$ of another arm ending at $b \in \{y,t\}$ of length $B \ge 3$. Let $d \in \{y,t\} \setminus \{b\}$ have arm length $D$. Since $\alpha$ is the only pyramid vertex private for $x$ and $\alpha Z \notin E(F)$ ($L,B \ge 3$), $q$ lies outside the pyramid. Let $P$ be the path from $d$ via $a$ to $Z$, and let $K \neq a$ precede $Z$ on the $b$-arm.

On $P$, $x$ touches only $d$ and $b$ touches only $d,Z$ ($L,B \ge 3$). If $q$ touches only $Z$ on $P$, then $[d,x,q,Z;b]$ returns along $P$ (length $D+B-1 \ge 3$) for a jewel. If $q$ touches $P$ before $K$, let $w'$ be its first contact from $d$. Then $w' \neq d$ avoids $b,Z$, so $[d,b,Z,q;x]$ returns along $P[d,w'],q$ for a jewel. Thus $N(q) \cap V(P) = \{K,Z\}$, giving $qa \notin E(F)$.

Let $A_i$ ($1 \le i \le L$) be the first contact of $q$ on the $x$-arm from $a$. The cycle $A_i,\dots,a,\dots,K,q,A_i$ is induced of length $B+i \in [4,N]$, hence even by shortestness of $C$, so $i \equiv B \pmod 2$.

If $i=L$, parity forces $b=y$ ($Z=\gamma, K=B_{M-2}$), and $[x,y,Z,K;q]$ returns along the rest of $C$ (length $N-2 \ge 8$) for a jewel (since $i=L$ and $N(q) \cap V(P) = \{K,Z\}$).

If $i \le L-2$, take apex $a$ on $q,Z,K$ with arms $a,\dots,A_i,q$ (length $i+1 \ge 2$), the $d$-arm plus $d,b,Z$ (length $D+2 \ge 3$), and $a,\dots,K$ (length $B-2 \ge 1$). Cross edges are excluded since $i \le L-2$ omits $x$, $B \ge 3$ separates $b$ from $a,\dots,K$, and $q$ has no earlier contacts. The first two arms share parity ($i \equiv B \not\equiv D \pmod 2$) and sum to $i+D+3 \le N$: if $b=y$, then $D=\rho \le M-1$, and if $b=t$, then $D=M$ and parity gives $i \le L-3$. Minimality of $N$ forces equality ($M=\rho+1, i=L-2$ or $i=L-3$), leaving third arm $B-2$ below both others and below $\rho$, contradicting minimality of $\rho$.

If $i=L-1$, parity forces $b=t$ ($B=\rho \ge 3$, $Z=p_*$, $K=R_{\rho-2}$, $d=y$). Taking apex $a$ on $q,\alpha,x$ with arms $a,\dots,K,q$ (length $\rho-1 \ge 2$), $a,\dots,\alpha$ (length $L-1 \ge 2$), and the $y$-arm plus $yx$ (length $M+1 \ge 4$) gives a pyramid (contacts of $q$ prevent cross edges) whose last two arms share parity and sum to $N$, contradicting minimality of $\rho$ since $\rho-1 < \min(L-1,M+1)$.
\end{proof}

A vertex is \emph{clean} for $C$ if it is not a major of $C$ (\Cref{def:obstructions}). The next lemma replaces $\alpha,\gamma$ locally on small lists.

\begin{lemma}[Flank replacement for small lists]\label{lem:choose-x}
Let $V_0$ be the vertex set of our minimum-height great pyramid. Put $u=A_{L-2}$, $v=B_{M-2}$, and $z=p_*$ if $\rho=2$ and $z=a$ otherwise. Let $d$ be private for $x$ with $du \in E(F)$ and $dz \notin E(F)$, and let $b,b'$ be private for $y$ with $bv,b'v \in E(F)$, $bz \notin E(F)$, and $b'd \notin E(F)$. Such choices exist (for example, $d=\alpha$, $b=b'=\gamma$, and $\gamma d \notin E(F)$ for every valid $d$), and $(V_0 \setminus \{\alpha,\gamma\}) \cup \{d,b,b'\}$ induces a graph containing a pyramid on $x,y,t$.
\end{lemma}
\begin{proof}
Since $L,M \ge 3$, both $\alpha,\gamma$ avoid $a,p_*$, so $\alpha,\gamma,\gamma$ qualify, and $\gamma d \notin E(F)$ by \Cref{lem:private-flanks}. Also $da,ba \notin E(F)$: by definition for $\rho \neq 2$, and for $\rho=2$ an edge $da$ gives the $5$-hole $x,d,a,p_*,t,x$ (symmetrically for $b$).

\emph{Single replacement.} Replacing $\alpha$ alone by any $d$ private for $x$ with $du \in E(F)$ and $da \notin E(F)$ leaves a pyramid on $x,y,t$ in $(V_0 \setminus \{\alpha\}) \cup \{d\}$ (symmetrically for $b$ replacing $\gamma$). Assume $d \neq \alpha$ ($d \notin V_0$), and let $A_j$ ($1 \le j \le L-2$) be its first contact from $a$. Since $da,dy,dt \notin E(F)$, $d$ touches another arm only at internal vertices (so the $t$-arm is untouched if $\rho=1$). If $d$ avoids both other arms, replace $A_{j+1},\dots,x$ by $d,x$. If $d$ touches both, take apex $d$ with $dx$ and the suffixes from its last contacts $B_k,R_r$ (only $dx$ has length $1$). If $d$ touches only one other arm $H=(a=H_0,\dots,H_h)$ (leaving arm $U$ untouched), let $H_i$ ($1 \le i \le h-1$) be its last contact on $H$. For $i \ge 2$, take apex $d$ with $dx$, $d,H_i,\dots,H_h$, and $d,A_j,\dots,a$ followed by $U$ (only $dx$ has length $1$, and $i \ge 2$ separates $a$ from $H_i,\dots,H_h$). For $i=1$, take apex $H_1$ with $H_1,d,x$, $H_1,\dots,H_h$, and $H_1,a$ followed by $U$ (only the $H$-arm can have length $1$, and if $U$ is the $t$-arm with $\rho=1$, then $H$ is the $y$-arm with $M \ge 4$, so $H_1 t \notin E(F)$). Extreme contacts and privacy exclude all cross edges.

\emph{Double replacement.} First suppose $d$ is clean for $C$. Touching $x,u$ at distance $2$ on $C$ ($|C| \ge 11$) forces $N(d) \cap V(C) \subseteq \{u,\alpha,x\}$. Moreover, $d$ avoids $\{R_1,\dots,R_{\rho-1}\}$: vacuous for $\rho=1$ and given for $\rho=2$. For $\rho \ge 3$, a first contact $R_i$ from $a$ closes via $u,\dots,a$ and via $x,y,\dots,a$ into induced cycles of lengths $L+i \in [4,N-1]$ (even by shortestness of $C$) and $M+i+3$ (odd, at least $7$, hence at least $N+1$), forcing $i \ge L-2 \ge \rho-1$ (as $L>\rho$ has opposite parity) and thus $i=\rho-1$, contradicting \Cref{lem:private-flanks}. Replacing $\alpha$ by $d$ therefore preserves our minimum-height great pyramid, and single replacement of $\gamma$ by $b$ finishes this case.

Now suppose $d$ is a major of $C$. It cannot be a three-contact major: by \Cref{lem:rim-contacts}(1), touching $x,u$ while avoiding $y$ (and not taking consecutive triple $u,\alpha,x$) forces isolated contact $x$ and pair $\{A_{L-3},u\}$, giving a pyramid with apex $x$, base $d,u,A_{L-3}$, and arms $x,d$ (length $1$) and $x,\alpha,u$ (length $2$), impossible in a jewel-free graph. Thus $d$ is big. The same test excludes a three-contact major $b'$, and the induced path $d,x,y,b'$ of odd length $3$ excludes a big major $b'$ by \Cref{lem:rim-contacts}(2). Hence $b'$ is clean for $C$, with rim contacts in $\{v,\gamma,y\}$. Unless $\rho=2$ and $b'p_* \in E(F)$, the same argument shows $b'$ avoids $\{R_1,\dots,R_{\rho-1}\}$, so replacing $\gamma$ by $b'$ preserves the great pyramid and single replacement of $\alpha$ by $d$ succeeds.

In the exception ($\rho=2, b'p_* \in E(F)$), let $A_j$ ($1 \le j \le L-2$) be the first contact of $d$ from $a$, and take apex $p_*$ on $x,y,t$ with arms $p_*,t$ (length $1$), $p_*,b',y$ (length $2$), and $p_*,a,A_1,\dots,A_j,d,x$ (length $j+3 \ge 4$). Here $b' \neq \gamma$ (as $\gamma p_* \notin E(F)$) and $j \le L-2$ avoids $\alpha$. Cleanliness of $b'$ (avoiding $A_0,\dots,A_L$) and the nonedges $b'd, b't, dp_*, da, dy, dt$ exclude all cross edges.
\end{proof}

\subsection{Candidates, markers, and common rim contacts}

For an edge $xy$, put $D = F - (N[x] \cup N[y])$ and let $S$ be a component of $D$. At $w \in N(x) \cap N(y)$, color vertices private for $x,y,w$ (on triangle $x,y,w$) \emph{red}, \emph{blue}, and \emph{green}, and set $W = N(w) \cap D$. In \Cref{sec:pyramid-algorithm} (\Cref{lem:pure-pivots}), we compute at each $(xy,S)$ an \emph{active list} of candidates $w \in N(x) \cap N(y)$ with $W \cap S \neq \varnothing$, each accompanied by nonadjacent red and blue vertices touching the same component of $S-W$.

On the true edge $xy$, choose $S$ containing all pyramid vertices outside $\{x,y,t,\alpha,\gamma\}$ (they lie in $D$ and connect through $a$ since $L,M \ge 3$ and $p_*$ avoids $x,y$). Write the rim cyclically as
\begin{equation*}
  x=c_0, \ \alpha=c_1, \ c_2, \ \dots, \ c_L=a, \ \dots, \ \gamma=c_{N-1}, \ y=c_N, \ x,
\end{equation*}
so $c_2,\dots,c_{N-2} \in S$. Call contacts of $w \in N(x) \cap N(y)$ in $\{c_2,\dots,c_{N-2}\}$ \emph{markers}.

\begin{lemma}[Non-base contributors]\label{lem:nongenuine-major}
On the true rim base edge $xy$, every non-base contributor $w \in N(x) \cap N(y)$ is a big major of $C$ with a marker in $\{c_2,\dots,c_{N-2}\}$.
\end{lemma}
\begin{proof}
Since $|C| \ge 11$, $w \notin V(C)$. Suppose first that $w$ is clean for $C$. Touching $xy$, its rim contacts lie in three consecutive vertices, so it has no marker and touches at most one flank. If $w$ avoids $\alpha,\gamma$, being a contributor (while touching no other rim vertex) gives a first contact $R_i$ ($1 \le i \le \rho-2$) from $a$, and replacing the $t$-arm by $a,\dots,R_i,w$ yields a pyramid on $x,y,w$, impossible. Suppose instead $w\alpha \in E(F)$ and $w\gamma \notin E(F)$ (reflect for $\gamma$). If $w$ avoids $\{R_1,\dots,R_\rho\}$, then $[\alpha,w,y,t;x]$ returns via $a$ for a jewel. Otherwise let $R_i$ ($1 \le i \le \rho$) be its first contact from $a$. If $i<\rho$, closing $w,R_i,\dots,a$ via $\alpha$ or via $y$ yields induced cycles of opposite parities ($L \equiv M \pmod 2$) and lengths $i+L+1 \in [5,N-1]$ and $i+M+2 \in [6,N]$, forcing a shorter odd hole. If $i=\rho$, replacing $x$ by $w$ (arm $a,\dots,\alpha,w$) yields a pyramid on $w,y,t$, impossible.

A three-contact major is a base vertex of a height-$1$ great pyramid by \Cref{lem:rim-contacts}(1). Thus $w$ is big. Without a marker, its rim contacts are $\{\alpha,x,y,\gamma\}$, giving the jewel $[\alpha,x,y,\gamma;w]$ returning along $c_1,\dots,c_{N-1}$.
\end{proof}

\begin{lemma}[Common contacts of nonadjacent big majors]\label{lem:gp-common-edge}
Any two nonadjacent big majors $w_1,w_2$ of $C$ share a rim edge, and every nonunit gap along $C$ between consecutive common contacts is even.
\end{lemma}
\begin{proof}
Put $M_k = N(w_k) \cap V(C)$ ($k=1,2$) and mark $M_1 \cup M_2$ on $C$, calling marks in $M_1 \cap M_2$ \emph{common} and others \emph{single} (type $1$ or $2$). Two parity facts hold: an arc $Q$ between consecutive marks of opposite single types has even length (extending to $w_1,w_2$ gives an induced path of length $\len(Q)+2$, even by \Cref{lem:rim-contacts}(2)), and every nonunit gap of length $d \ge 2$ of one big major $w_k$ is even (since $|M_k| \ge 4$ forces $d \le N-2$, closing via $w_k$ to an induced cycle of length $d+2 \in [4,N]$).

Let $P$ be an arc of length at least $2$ between consecutive common marks $c,c'$ with no internal common marks (allowing $c=c', P=C$ if $|M_1 \cap M_2|=1$). Without internal single marks, $P$ is a nonunit gap of $w_1$ (forcing $c \neq c'$ as $|M_1| \ge 4$), hence even. Otherwise, split the internal single marks into maximal runs $R_1,\dots,R_s$ of alternating types (if $c=c'$, then $s \ge 2$ as $|M_1|,|M_2| \ge 4$). For each $r$, the subarc $P_r$ of $P$ from the mark immediately before $R_r$ to the one after is a nonunit gap of the opposite major, hence even. Consecutive $P_r,P_{r+1}$ overlap on the even arc $Q_r$ between $R_r$ and $R_{r+1}$, giving $\sum_{r=1}^s \len(P_r) = \len(P) + \sum_{r=1}^{s-1} \len(Q_r)$, so $\len(P)$ is even.

This proves every nonunit common gap is even and excludes $|M_1 \cap M_2|=1$ ($\len(C)=N+1$ is odd). If $M_1 \cap M_2 = \varnothing$, cyclic alternating runs $R_1,\dots,R_s$ ($s \ge 2$ even) similarly satisfy $\sum_{r=1}^s \len(P_r) = \len(C) + \sum_{r=1}^s \len(Q_r)$ (each $P_r$ a proper nonunit gap since $|M_1|,|M_2| \ge 4$), forcing $\len(C)$ even, impossible. Thus $|M_1 \cap M_2| \ge 2$, and since the common gaps sum to the odd integer $N+1$, some gap has length $1$.
\end{proof}

\subsection{Three-contact majors}

Three-contact majors arise only when $\rho=1$: by \Cref{lem:rim-contacts}(1), a three-contact major $z$ has an isolated contact and an adjacent pair on $C$, giving a height-$1$ great pyramid on $C$ whose long arms (and nonunit gaps) have even length at least $4$. Two lemmas handle $\rho=1$ alongside $\rho \ge 2$ in \Cref{sec:pyramid-algorithm}.

\begin{lemma}[Three-contact rule]\label{lem:three-contact-rule}
Let $z$ be a three-contact major of $C$ with isolated contact $a'$ and adjacent pair $\{x',y'\}$, and let $w$ be a big major of $C$ nonadjacent to $z$. Either $w$ touches both $x',y'$, or $wa' \in E(F)$ and on one long arm of the height-$1$ great pyramid of $z$ on $C$ the contacts of $w$ are precisely $a'$ and its neighbor on that arm.
\end{lemma}
\begin{proof}
Form the height-$1$ great pyramid on $C$ with apex $a'$, base $x',y',z$, and long arms $a'=A'_0,\dots,A'_{L'}=x'$ and $a'=B'_0,\dots,B'_{M'}=y'$ ($L',M' \ge 4$ even, $L'+M'=N$). Assume $w$ avoids $x'$ or $y'$.

Not all rim contacts of $w$ lie on one long arm, say $A'_0,\dots,A'_{L'}$: its extreme contacts $A'_i,A'_k$ satisfy $k-i \ge 3$ (at least four contacts), so replacing $A'_i,\dots,A'_k$ by $A'_i,w,A'_k$ gives a pyramid on $x',y',z$ with arm lengths at most $L'-1, M', 1$, all pair sums below $N$, impossible.

Hence $w$ touches both $\{A'_1,\dots,A'_{L'}\}$ and $\{B'_1,\dots,B'_{M'}\}$. Let $A'_k,B'_l$ be its last contacts from $a'$, with $k<L'$ or $l<M'$. If $wa' \in E(F)$ and $k,l \ge 2$, taking apex $w$ on $x',y',z$ with arms $w,A'_k,\dots,x'$, $w,B'_l,\dots,y'$, and $w,a',z$ gives a pyramid (at most one unit arm, $k,l \ge 2$ avoids $a'$) of lengths at most $L'-1, M'-1, 2$, all pair sums below $N$ ($L',M' \ge 4$), impossible. Thus $k=1$ or $l=1$.

Now assume $wa' \notin E(F)$. Then $w$ has two nonadjacent contacts on some arm (else its $\ge 4$ contacts form two separate pairs, contradicting \Cref{lem:rim-contacts}(1)). By symmetry let $A'_i$ be its first contact on the $x'$-arm, with $1 \le i$ and $k \ge i+2 \ge 3$. If $l \ge 2$, taking apex $w$ on $x',y',z$ with arms $w,A'_k,\dots,x'$ (length $L'-k+1$), $w,B'_l,\dots,y'$ (length $M'-l+1$), and $w,A'_i,\dots,a',z$ (length $i+2 \ge 3$) gives a pyramid ($k \ge i+2$ and $l \ge 2$ prevent cross edges, at most one unit arm) with pair sums at most $N-3$, $L'+1$, and $N-1$, all below $N$ (as $k \ge 3$, $l \ge 2$, $i \le k-2 \le L'-2$, $M' \ge 4$). If $l=1$, taking apex $B'_1$ on $x',y',z$ with arms $B'_1,w,A'_k,\dots,x'$ (length $L'-k+2 \ge 2$), $B'_1,\dots,y'$ (length $M'-1 \ge 3$), and $B'_1,a',z$ (length $2$) gives a pyramid ($k \ge 3$ separates $A'_k,\dots,x'$ from $a'$) with pair sums at most $N-2$, $L'+1$, and $M'+1$, all below $N$, contradicting minimality of $N$.
\end{proof}

\begin{lemma}[Three-contact classification]\label{lem:three-contact-class}
Suppose $\rho=1$, and let $z$ be a three-contact major of $C$ nonadjacent to $x$ and $y$.
\begin{enumerate}
  \item We have $zt \in E(F)$ if and only if all three contacts of $z$ on $C$ lie on a single long arm (possibly including $a$), in which case $za \in E(F)$.
  \item If $za \notin E(F)$, then (up to exchanging the $x$- and $y$-arms) the contacts of $z$ on $C$ are $\alpha=c_1$, $c_{L+1}$, and $c_{L+2}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Here $N(t) \cap V(C) = \{x,a,y\}$, $L,M \ge 4$ are even, and $N(z) \cap V(C) \subseteq \{c_1,\dots,c_{N-1}\}$.

\emph{Case 1: all three contacts lie on one long arm}, say $\{c_1,\dots,c_L\}$. The gap of $z$ containing the $y$-arm and $xy$ has even length $d \in [M+2,N-4]$ (the other two gaps have lengths $1$ and at least $4$). If $zt \notin E(F)$, replacing $a,B_1,\dots,y,x$ by $a,t,x$ and closing via $z$ gives an odd hole of length $d-M+3 \in [5,N-5]$, impossible. Thus $zt \in E(F)$. If moreover $za \notin E(F)$, let $c_p,c_q$ ($1 \le p < q \le L-1$) be the extreme contacts from $x$ toward $a$. Closing $x,\dots,c_p$ and $c_q,\dots,a$ via $z,t$ gives induced cycles of lengths $p+3$ and $L-q+3$ in $[4,L]$, hence even. Because $L$ is even, $p,q$ are odd, so $q-p$ is even and at least $6$ (spanning gaps of length $1$ and at least $4$). Closing the opposite gap via $z$ gives an odd hole of length $N+3-(q-p) \le N-3$, impossible. Thus $za \in E(F)$.

\emph{Case 2: $z$ touches both $\{c_1,\dots,c_{L-1}\}$ and $\{c_{L+1},\dots,c_{N-1}\}$.} Suppose $zt \in E(F)$, and let $c_{L-i}$ ($1 \le i \le L-1$) and $c_{L+j}$ ($1 \le j \le M-1$) be the contacts closest to $x$ and $y$. Closing the suffixes via $z,t$ gives induced cycles of lengths $L-i+3$ and $M-j+3$ in $[4,N-2]$, hence even, making $i,j$ odd. Then $z,c_{L-i},\dots,x,y,\dots,c_{L+j},z$ is an odd hole of length $N+3-i-j \ge 5$, so shortestness of $C$ forces $i+j \le 2$, hence $i=j=1$. All contacts of $z$ then lie in $\{c_{L-1},c_L,c_{L+1}\}$, contradicting that $z$ is a major. Thus $zt \notin E(F)$, proving~(1).

Finally, assume $za \notin E(F)$. By~(1), we are in Case~2 with $zt \notin E(F)$. Swapping arms if needed, write the contacts as $c_i,c_j,c_{j+1}$ ($1 \le i < L < j \le N-2$), with $j-i$ even. The cycle $t,a=c_L,\dots,c_i,z,c_{j+1},\dots,y,t$ is induced (separated on $C$ by $c_j$ and $x$, with $t$ touching only $a,y$ and $z$ only $c_i,c_{j+1}$) of odd length $N+L-i-j+3 \ge 7$. Shortestness of $C$ gives $i+j \le L+2$, while $i \ge 1, j \ge L+1$ force $i=1, j=L+1$, proving~(2).
\end{proof}

\subsection{Second-path setup, hats, and the strong host}

We now build second-path tests that turn one active non-base contributor $w$ at the true $(xy,S)$ into a checked odd hole using an arbitrary second $x$--$y$ path avoiding $N[w]$. To decouple these tests from the scheduling in \Cref{sec:pyramid-algorithm}, we assume three inputs for $w$ at $(xy,S)$:
\begin{itemize}
  \item \emph{Pooling:} $w$ lies in a pool $P \subseteq V(F)$ whose every incident triangle is tested by \Cref{cor:many-trees} and \Cref{lem:opposite-branch}.
  \item \emph{Flank allocation:} a list of \emph{allocated} vertices for $(xy,S,w)$, each adjacent to $w$ and to exactly one of $x,y$, containing $\{\alpha,\gamma\} \cap N(w)$.
  \item \emph{Marker assignment:} a list of \emph{assigned} vertices in $W \cap S$ containing all markers of $w$ in $\{c_2,\dots,c_{N-2}\}$.
\end{itemize}

\begin{proposition}[Active non-base witness]\label{prop:active-witness}
On the true rim base edge $xy$ and component $S$, let $w \in N(x) \cap N(y)$ be an active non-base contributor (a big major of $C$ with a marker, by \Cref{lem:nongenuine-major}). If $w$ is pooled, its adjacent flanks in $\{\alpha,\gamma\}$ are allocated, and its markers in $\{c_2,\dots,c_{N-2}\}$ are assigned (as in \Cref{sec:pyramid-algorithm}), then the second-path tests of this section return a checked odd hole with prescribed confidence.
\end{proposition}

\paragraph{Conventions and lines.}
Because $w$ is pooled, $x,y,w$ is tested first via \Cref{cor:many-trees}, so assume its triangle chart (\Cref{lem:base-tree}) is negative. In proofs, neither a jewel nor any pyramid with $w$ in its base exists. Write $[a,b,c,d;e]$ for the jewel on induced path $a,b,c,d$ with fifth vertex $e$ (adjacent to $a,d$), specifying the return separately. Any pyramid or jewel reached by a test yields a checked odd hole directly (from two same-parity arms with their base edge, or the return path). All tests run in both orders of $x,y$.

For a triangle $x,y,w$ and component $S$ of $D$ with $W \cap S \neq \varnothing$, a \emph{line} is $x=L_0, A=L_1,\dots,B=L_{m-1}, y=L_m$ ($m \ge 3$), induced apart from $xy$, whose \emph{internal vertices} $L_1,\dots,L_{m-1}$ avoid $w$ and each lie in or touch $S$ (so $A$ is red, $B$ is blue, and $L_2,\dots,L_{m-2} \in S-W$). Even $m$ gives an odd hole directly, so assume $m \ge 3$ is odd. The primary active line (\Cref{lem:pure-pivots}) joins nonadjacent $A,B$ through a component of $S-W$ and has $m \ge 5$ odd. The hat rule and Tests~1--2 apply to any line of length $m \ge 3$ (including length-$3$ lines from a red--blue edge touching $S$).

\paragraph{Four-index queries.}
Write $I_u \colon V(F) \to \{0,1\}$ for adjacency to $u$. At exponent four, we tabulate sums over $z \in V(F)$ of all products of at most four indicators (also permitting closed neighborhoods, equality, or complements $1-I_u$) by splitting into two pairs and using $\Psi(2,1,2)=4$ (\Cref{sec:shared}). For any bounded linear combination over $\Z$ (polynomially bounded weights) or $\F_2$, randomized isolation (\Cref{sec:shared}) finds a nonzero-weight vertex if present in polylogarithmic time: tabulate sums on independent dyadic samples at rates $2^{-r}$ down to $1/(2n)$, repeated $O_c(\log(n+2))$ times per rate, unweighted and weighted by each bit of $z$'s binary name (verifying every proposal). Draw fresh samples after fixing each polynomial query family, and enforce exclusions by subtraction.

\paragraph{Hats, the hat rule, and Tests~1 and~2.}
Fix a line $x=L_0, A=L_1,\dots,B=L_{m-1}, y=L_m$ ($m \ge 3$ odd) for a negative triangle $x,y,w$. A \emph{hat} at index $i \in \{0,\dots,m-1\}$ is a vertex off the line whose line contacts are precisely $L_i,L_{i+1}$. Indices $0,m-1$ are \emph{outer hats}, and $1,\dots,m-2$ are \emph{internal hats}. Outer hats avoid $w$: an outer hat $h$ at $0$ adjacent to $w$ gives jewel $[A,h,w,y;x]$ returning along $L_1,\dots,L_m$ (reflect for $m-1$).

By the \emph{hat rule}, walking from $w$ through $D$ until the first vertex $v \in D$ touching $\{L_1,\dots,L_{m-1}\}$ always reaches an internal hat $v$. Indeed, $v$ lies off the line (if $v=L_r$, its predecessor cannot be $w$ and already touches $\{L_1,\dots,L_{m-1}\}$) and avoids $x,y$. Shorten the walk to an induced path $P$ from $w$ to $v$, with extreme line contacts $L_p,L_q$ ($1 \le p \le q \le m-1$). If $p=q$, taking apex $L_p$ on $x,y,w$ via $L_p,\dots,x$, $L_p,\dots,y$ (at most one unit arm as $m \ge 3$), and $L_p,v$ plus $P$ reversed gives a pyramid. If $q \ge p+2$, taking apex $v$ on $x,y,w$ via $v,L_p,\dots,x$, $v,L_q,\dots,y$, and $P$ reversed gives a pyramid. Both contradict negativity of $x,y,w$, forcing $q=p+1$. This rule holds for any negative triangle and line of length at least $3$, including after changing corners.

Call a vertex of $S$ off the line \emph{blank} if anticomplete to $\{L_0,\dots,L_m\}$, a blank component \emph{attached} if it meets $W$, and an internal hat \emph{accessible} if it lies in $W$ or touches an attached component. Every attached component $C_0$ touches an internal hat: since $A$ touches $S$, $C_0$ has a neighbor $v \in S \setminus C_0$ (neither on the line nor blank, hence touching $\{L_1,\dots,L_{m-1}\}$), and walking from $w$ through $C_0$ to $v$ applies the hat rule. We use two tests (in both orders of $x,y$):
\begin{enumerate}
  \item \emph{Test~1 (Single-contact approach).} If an internal hat $v$ at $i \in \{1,\dots,m-2\}$ is reached from $x$ via a vertex $r$ touching only $x$ on the line and zero or more blank vertices, shorten this route to an induced path $P$ from $x$ to $v$. Taking apex $x$ on $v,L_i,L_{i+1}$ via $P$, $x,\dots,L_i$, and $x,y,\dots,L_{i+1}$ gives a pyramid (only the prefix avoiding $y$ can have length $1$).
  \item \emph{Test~2 (Induced tree to two distinct-index hats).} Let $T$ be an induced tree containing $w$ and hats $u,v$ at $0 \le i < j \le m-1$ with blank remainder. Prune $T$ to a minimal subtree on $\{w,u,v\}$, and let $z$ be its branch vertex (or middle vertex among $\{w,u,v\}$ if $T$ is a path).
  \begin{itemize}
    \item If $z \notin \{u,v\}$, taking apex $z$ on $u,L_i,L_{i+1}$ via $T[z,u]$, $T[z,w]$ plus $w,x,\dots,L_i$, and $T[z,v]$ plus $v,L_j,\dots,L_{i+1}$ omits $y,L_{j+1}$. The second arm has length $1$ only if $z=w, i=0$ (when $u$ is an outer hat, forcing $uw \notin E(F)$ and $\dist_T(z,u) \ge 2$), giving a pyramid.
    \item If $z=u$, taking apex $u$ on $v,L_j,L_{j+1}$ via $T[u,v]$, $u,L_{i+1},\dots,L_j$, and $T[u,w]$ plus $w,y,\dots,L_{j+1}$ omits $L_i,x$. Two unit arms arise only if $uv \in E(F)$ and $j=i+1$, giving jewel $[L_i,u,v,L_{i+2};L_{i+1}]$ returning around the rest of the cycle. Thus adjacent hats at consecutive indices are impossible even without $T$.
    \item If $z=v$, reflect $x$ and $y$.
  \end{itemize}
\end{enumerate}

The next two lemmas apply the strong host decomposition (\Cref{lem:strong-host,lem:peripheral}) of a negative chart to locate accessible hats.

\begin{lemma}[Host position of the first line-touching rim vertex]\label{lem:hat-host}
Suppose $w\gamma \notin E(F)$, and let $c_\nu$ be the last marker of $w$ in $\{c_2,\dots,c_{N-2}\}$. If $c_q$ is the first vertex in $c_\nu,\dots,c_{N-2}$ touching $\{L_1,\dots,L_{m-1}\}$, then:
\begin{enumerate}
  \item the vertex $c_q$ is an accessible internal hat on some edge $ef = L_i L_{i+1}$ ($1 \le i \le m-2$),
  \item the vertex $c_{q+1}$ is adjacent to at least one of $e$ or $f$ in the triangle chart of $x,y,w$, and
  \item no earlier marker $c_j$ ($2 \le j < \nu$) is a hat on $ef$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $H_{\mathrm{chart}}$ be the component of the negative chart of $x,y,w$ containing pendant terminals $t_x,t_y,t_w$ (with special neighbors $s_x,s_y,s_w$). By \Cref{lem:strong-host}, $H_{\mathrm{chart}}$ admits a weak strip decomposition over a simple strong host $J$ with peripheral leaves $\ell_x,\ell_y,\ell_w$, where adding the leaf triangle makes $J$ $3$-connected and every edge bag has a rung covering all its face vertices.

For any accessible internal hat $v$ on $ef=L_iL_{i+1}$, form disjoint paths $P_e=(e,\dots,A,s_x,t_x)$, $P_f=(f,\dots,B,s_y,t_y)$, and $P_v$ (a shortest blank path from $v$ to $W$, then $s_w,t_w$). Only one red, blue, and green vertex appear, so clique completions add no edges and only $ef,ev,fv$ cross between them. Pairing any two via their triangle edge gives an induced peripheral path, so by \Cref{lem:peripheral} the vertices $e,f,v$ lie in edge bags $E_e,E_f,E_v$. Directing each bag from its own terminal fixes its entry and exit poles across both pairings (each prefix to $e,f,v$ is fixed). No two of $e,f,v$ share a bag: if $e,f \in E_{ab}$, their directions oppose, so $v$ could neither join $E_{ab}$ (matching one direction) nor occupy another bag $E'$ (whose exit pole would equal both $a$ and $b$, contradicting simplicity of $J$). Thus $E_e,E_f,E_v$ are three distinct host edges meeting at one pole $p$ (determined by $E_e,E_f$), with $e,f,v$ in the faces at $p$.

Moreover, any two green hats on $ef$ share one edge bag. Let $\ell_w q_w$ be the host edge at leaf $\ell_w$. Adding the leaf triangle leaves $\deg_J(q_w)$ unchanged, so $3$-connectivity gives $\deg_J(q_w) \ge 3$. Thus $t_w$ cannot be a double in $E_{\ell_w q_w}$ (every incident bag has a rung, so mark $q_w$ gives $t_w$ neighbors in at least two other bags, contradicting $\deg(t_w)=1$). Hence $s_w \in E_{\ell_w q_w}$. For any green hat $v \in W$ on $ef$, the path $(t_w,s_w,v)$ stays in $E_{\ell_w q_w}$ if $q_w=p$ (simple host path) and switches at $q_w$ into the unique edge $q_w p$ otherwise (simple $J$), so $E_v$ depends only on $q_w$ and $p$.

Now walk from $w$ along $c_\nu,\dots,c_q$ in $S \subseteq D$: by the hat rule, $c_q$ is an accessible internal hat on some $ef=L_iL_{i+1}$, proving~(1). The path $Q=(t_w,s_w,c_\nu,\dots,\gamma,s_y,t_y)$ has one green vertex ($c_\nu$), one blue vertex ($\gamma$), and no red vertex, so it is an induced peripheral path whose prefix to $c_q$ is $P_{c_q}$. Since a rung meets its exit face only once (\Cref{lem:peripheral}), $c_{q+1}$ switches at $p$ into a bag $E' \neq E_{c_q}$ carrying mark $p$. Because $E_e \neq E_f$ both meet $p$, $E'$ differs from at least one of them, making $c_{q+1}$ adjacent to $e$ or $f$ in $H_{\mathrm{chart}}$ (for $q=N-2$ and $f=B$, this edge may come from the blue clique), proving~(2).

For~(3), suppose an earlier marker $c_j$ ($2 \le j < \nu$) is also a hat on $ef$. Then $c_j \in W$ carries mark $p$ in $E_{c_j}$, while $c_{q+1}$ is not green ($q+1>\nu$ and $w\gamma \notin E(F)$). If $E_{c_j}=E_{c_q}$, then $c_j \in E_{c_q}$ and $c_{q+1} \in E' \neq E_{c_q}$ share mark $p$, forcing physical edge $c_j c_{q+1}$. If $E_{c_j} \neq E_{c_q}$, then $q>\nu$ (else both are green hats on $ef$ and share a bag), so $c_q$ is neutral and mark $p$ forces physical edge $c_j c_q$. Both edges are chords of $C$, a contradiction.
\end{proof}

Our second host lemma is also used in \Cref{sec:pyramid-algorithm} on other negative triangles containing $w$.

\begin{lemma}[Opposite-branch separation]\label{lem:opposite-branch}
Let $x,y,w$ be a negative triangle and $S$ a component of $D = F - (N[x] \cup N[y])$. Suppose $F - \{xy,xw,yw\}$ contains an induced path $P^*$ from $x$ through $w$ to $y$ whose two halves from $w$ each traverse one or more vertices of $S$ and then one private neighbor of their endpoint. If Tests~1 and~2 fail on any single line of length at least three at $(x,y,w,S)$ (when one exists), then no component of $S-W$ touches both red and blue vertices, and no red--blue edge has an endpoint touching $S$.
\end{lemma}
\begin{proof}
Suppose a red--blue edge touches $S$ or a component of $S-W$ touches both red and blue. Since the neighbors of $w$ on $P^*$ lie in $W \cap S$, $W \cap S \neq \varnothing$. Form one line $x=L_0, A=L_1,\dots,B=L_{m-1}, y=L_m$ ($m \ge 3$): use a red--blue edge touching $S$ if available, else a shortened red--blue path through a component of $S-W$. Even $m$ gives an odd hole. If $m=3$, walking from $w$ through $S$ to $\{A,B\}$ shows by the hat rule that both $A,B$ touch $S$. Thus Tests~1 and~2 apply and fail here.

Write the halves of $P^*$ as $w,u_1,\dots,u_k,r,x$ ($u_t \in S$, $r$ red) and $w,v_1,\dots,v_l,b,y$ ($v_t \in S$, $b$ blue). On the $x$-half, if some $u_t$ touches $\{L_1,\dots,L_{m-1}\}$, the first such $u_a$ is an accessible internal hat by the hat rule. Otherwise $u_1,\dots,u_k$ lie in an attached blank component $C_x$ touched by $r$, so $r \neq A$ lies off the line. Also $r$ avoids $\{L_2,\dots,L_{m-1}\}$: a last contact $L_j$ ($j \ge 2$) yields the line $x,r,L_j,\dots,y$ of length at least $3$ on which $u_k$ makes a single first contact $r$ from $w$, violating the hat rule. Thus $r$ touches only $\{x\}$ (Test~1 via $C_x$ and an incident internal hat) or $\{x,A\}$ (an outer hat at $0$). Reflect on the $y$-half to get hats $h_x$ (at $i \in \{0,\dots,m-2\}$) and $h_y$ (at $j \in \{1,\dots,m-1\}$) whose prefixes from $w$ along $P^*$ form an induced tree through $w,h_x,h_y$ with blank remainder.

If $i \neq j$, Test~2 succeeds. Hence $i=j \in \{1,\dots,m-2\}$, so $h_x=u_a$ and $h_y=v_{b'}$ are internal hats on $ef=L_iL_{i+1}$. By the strong-host analysis in \Cref{lem:hat-host}, $E_{h_x}$ and $E_{h_y}$ both end at pole $p$ with $h_x,h_y$ carrying mark $p$, and $E_{h_x}=E_{h_y}$ if both are green. In fact $E_{h_x}=E_{h_y}$ always: otherwise one of $h_x,h_y \in S$ is neutral, forcing physical edge $h_x h_y$ and contradicting that $P^*$ is induced. Now $(t_w,s_w,u_1,\dots,u_k,r,s_x,t_x)$ is an induced peripheral path in $H_{\mathrm{chart}}$ (one green, one red, no blue). By \Cref{lem:peripheral}, the vertex $z_{\mathrm{next}}$ after $h_x$ ($u_{a+1}$ if $a<k$, or $r$ if $a=k$) switches at $p$ into $E' \neq E_{h_x}$ carrying mark $p$. Since $h_y \in E_{h_x} \neq E'$ also carries mark $p$, while $z_{\mathrm{next}}$ (neutral or red) and $h_y$ (green or neutral) cannot share a color clique, $z_{\mathrm{next}} h_y \in E(F)$, contradicting that $P^*$ is induced.
\end{proof}

\subsection{Prisms, the determinant test, and the prefix test}

A \emph{prism} consists of two disjoint triangles $\{a_1,a_2,a_3\}$ and $\{b_1,b_2,b_3\}$ joined by three disjoint induced paths $P_r$ from $a_r$ to $b_r$ ($r=1,2,3$) with no other edges between them. Every accessible internal hat $v$ on $ef=L_iL_{i+1}$ gives a prism joining $\{x,y,w\}$ and $\{e,f,v\}$ via $P_1=(x,\dots,e)$, $P_2=(y,\dots,f)$, and $P_3$ (a shortest blank approach from $w$ to $v$).

\paragraph{The determinant test.}
For a prism with paths $P_r$ from $a_r$ to $b_r$, let $M(d)$ be the $3 \times 3$ matrix with $r$-th row $(1, I_{a_r}(d)+I_{b_r}(d), I_{a_r}(d)I_{b_r}(d))$, and test whether some $d \in V(F)$ has $\det M(d) \neq 0$. Expanding gives $12$ degree-$3$ monomials, answered via four-index queries over $\Z$. Writing $k_r(d) = I_{a_r}(d)+I_{b_r}(d) \in \{0,1,2\}$, the rows $(1,0,0), (1,1,0), (1,2,1)$ are linearly independent, so $\det M(d) \neq 0$ if and only if $\{k_1(d),k_2(d),k_3(d)\}=\{0,1,2\}$. No exclusions are needed: internal vertices of $P_r$ have $k_s=0$ for $s \neq r$, and corners (say $a_1$) have $k_2=k_3=1$ (open adjacency). Thus $\det M(d) \neq 0$ detects precisely an outside vertex $d$ whose contacts among the six corners, after permuting paths and possibly swapping triangles, are $a_1,a_2,b_1$.

We recover a certificate from $d$ as follows. If $d$ touches $P_3$, taking apex $d$ on $b_1,b_2,b_3$ via $db_1$ and the suffixes of $P_2,P_3$ from its last contacts omits $a_1,a_3$ (only $db_1$ has length $1$), giving a pyramid. Otherwise $d$ avoids $P_3$. If $a_2$ is its sole contact on $P_2$, taking apex $a_2$ on $b_1,b_2,b_3$ via $a_2,d,b_1$, $P_2$, and $a_2,a_3$ plus $P_3$ omits $a_1$ (only $P_2$ can have length $1$), giving a pyramid. Else let $u$ be the last contact of $d$ on $P_2$ (strictly internal), and take apex $d$ on $b_1,b_2,b_3$ via $db_1$, $d,u$ plus $P_2[u,b_2]$, reaching $a_3$ (then $P_3$) via $a_2$ if $ua_2 \notin E(F)$ (omitting $a_1$) or via $a_1$ if $a_1b_1 \notin E(F)$ (omitting $a_2$). In both cases only $db_1$ has length $1$, yielding a pyramid. If $ua_2,a_1b_1 \in E(F)$, then $[u,a_2,a_1,b_1;d]$ returning along $P_2[u,b_2],b_1$ is a jewel (its interior contains $b_2$ and avoids $a_2,a_1,d$ by $ua_2 \in E(F)$ and last contact $u$). Run this test on every accessible internal hat $v$.

\paragraph{The prefix test.}
In \Cref{sec:pyramid-algorithm}, we scan the line and $S$ for every allocated $d$ (touching $x,w$ and avoiding $y$, or symmetrically for $y,w$). In the \emph{prefix test}, suppose an allocated $d$ (touching $x,w$, avoiding $y$) avoids $v,f$ at an accessible internal hat $v$ on $ef=L_iL_{i+1}$ and touches the \emph{internal prefix} $\{L_1,\dots,L_i\}$ (excluding $x$, unlike the flank test). Form the prism on $\{x,y,w\}$ and $\{e,f,v\}$ with paths $P_x=(x,\dots,e)$, $P_y=(y,\dots,f)$, and $P_w$ (blank approach from $w$ to $v$). If $de \in E(F)$, the determinant test catches $d$ (contacts $x,w,e$). Otherwise $d$ avoids $\{e,f,v\}$, with last contact $L_l$ ($1 \le l \le i-1$, so $i \ge 2$) on $P_x$.

If $d$ touches $P_y$, taking apex $d$ on $e,f,v$ via $d,L_l,\dots,e$ and the suffixes from last contacts on $P_y,P_w$ omits $x,y$ (all arms have length at least $2$), giving a pyramid. Otherwise $d$ avoids $P_y$. If $w$ is its sole contact on $P_w$, taking apex $w$ on $e,f,v$ via $P_w$, $w,y$ plus $P_y$, and $w,d,L_l,\dots,e$ omits $x$ (only $P_w$ can have length $1$). Else let $u \neq w$ be the last contact of $d$ on $P_w$ (blank internal vertex), and take apex $d$ on $e,f,v$ via $d,L_l,\dots,e$, $d,u$ plus $P_w[u,v]$, reaching $y$ (then $P_y$) via $x$ if $l \ge 2$ (omitting $A,w$) or via $w$ if $uw \notin E(F)$ (omitting $x$), giving a pyramid. If $l=1$ and $uw \in E(F)$, then $[A,x,w,u;d]$ returning via $P_x[A,e], ev$, and $P_w[u,v]$ reversed is a jewel (its interior contains $e,v$ and avoids $x,w,d$ by last contacts $A,u$ and edge $wu$).

\subsection{The flank, marker, and outer-hat tests}

\paragraph{The flank test.}
Let $d$ touch $x,w$ and avoid $y$ (symmetrically for $y,w$), reach an internal hat $v$ on $ef=L_iL_{i+1}$ directly or through blank vertices, and touch at most one of $\{e,f,v\}$. Shorten the route from $d$ to $v$ to an induced path $Q$ with blank interior. Here the \emph{prefix to $e$} is $\{L_0,\dots,L_i\}$ (including $x$) and the \emph{suffix from $y$ to $f$} is $\{L_{i+1},\dots,L_m\}$.

If $d$ touches the suffix, let $L_a$ ($0 \le a \le i$) and $L_b$ ($i+1 \le b \le m-1$, as $dy \notin E(F)$) be its contacts nearest $e$ and $f$. Taking apex $d$ on $e,f,v$ via $d,L_a,\dots,e$, $d,L_b,\dots,f$, and $Q$ omits $y$ and has at most one unit arm, giving a pyramid. Otherwise $d$ avoids the suffix, with last line contact $L_a$ ($0 \le a \le i$). If $a=0$, Test~1 succeeds via $d$ and $Q$. If $a \ge 2$, taking apex $d$ on $e,f,v$ via $d,L_a,\dots,e$, $d,x,y,\dots,f$, and $Q$ omits $A$ (separating $x$ from $L_a,\dots,e$) and has at most one unit arm. If $a=1$, then $d$ is an outer hat at $0$ adjacent to $w$, yielding jewel $[A,d,w,y;x]$ returning along the line.

For each allocated $d$ (in both orders of $x,y$), run the flank test on: (1) every internal hat adjacent to $d$ (requiring $de,df \notin E(F)$), and (2) for each blank component $C_0$ touched by $d$, one incident internal hat of each of the six types (green or non-green, at index $1$, an intermediate index $2 \le i \le m-3$, or the last index $m-2$) plus one incident internal hat of least index. Coverage in \Cref{sec:pyramid-algorithm} relies only on these choices and the next two tests.

\paragraph{The marker test.}
First observe that any red vertex $r$ touching an attached blank component $C_0$ lies off the line (blank vertices avoid $A$) and touches only $\{x\}$ or $\{x,A\}$ on the line: a last contact $L_j$ ($2 \le j \le m-1$) gives the line $x,r,L_j,\dots,y$ of length at least $3$ on which a walk from $w$ through $C_0$ makes a single first contact $r$, violating the hat rule. Thus $r$ either triggers Test~1 (via an internal hat touching $C_0$) or is an outer hat at $0$ (reflect for blue at $m-1$).

For a prescribed green hat $v \in W \cap S$ on $ef=L_{m-2}B$ (trying every assigned green marker of $w$ that is a hat on $L_{m-2}B$) and every vertex $s$ of an attached blank component $C_0$ touching $v$, put $Q(z) = I_e(z)I_f(z)+I_e(z)I_v(z)+I_f(z)I_v(z) \pmod 2$ and query over $\F_2$
\begin{equation*}
  P_{v,s}(z) = I_s(z)\bigl(I_x(z)+I_y(z)\bigr)\bigl(I_w(z)+Q(z)\bigr) \pmod 2,
\end{equation*}
excluding $\{x,y,A,B\}$. Since $\binom{k}{2} \equiv 1 \pmod 2$ for $k \in \{2,3\}$ and $0$ for $k \in \{0,1\}$, $Q(z)=1$ if and only if $z$ touches at least two of $\{e,f,v\}$. Expanding gives eight degree-$\le 4$ products, answered via four-index queries over $\F_2$. Only $\{x,y,A,B\}$ need exclusion because $I_x+I_y$ (and $I_s$) vanishes on $L_2,\dots,L_{m-2}$.

This query detects any outside $d$ touching $s,w$, one of $x,y$, and at most one of $\{e,f,v\}$. Conversely, any $d \notin \{x,y,A,B\}$ with $P_{v,s}(d)=1$ touches $C_0$ at $s$, touches one of $x,y$, and satisfies $I_w(d)+Q(d) \equiv 1 \pmod 2$. If $I_w(d)=1$ and $Q(d)=0$, the flank test succeeds via $C_0$ regardless of allocation. If $I_w(d)=0$ and $Q(d)=1$, then $d$ is red or blue touching $C_0$, so it triggers Test~1 or is an outer hat. On the primary line ($m \ge 5$), an outer hat at $0$ avoids $e,f$, excluding $Q(d)=1$. Thus $d$ is an outer hat at $m-1$ (and even if $m=3$, where $e=A$, an outer hat at $0$ with $Q(d)=1$ touches $v$ at index $1$, again giving adjacent hats at consecutive indices). An outer hat $d$ at $m-1$ avoids $e=L_{m-2}$, so $Q(d)=1$ forces $dB,dv \in E(F)$, giving adjacent hats $v,d$ at consecutive indices and hence the jewel of Test~2.

\paragraph{The outer-hat test.}
Let $b$ be an outer hat at $m-1$ ($bw \notin E(F)$) reached from $w$ via a shortest blank path $P$, with first blank vertex $z \in W$ after $w$ ($z \neq b$). Let $d$ be an allocated vertex touching $x,w$, avoiding $y,B$, and touching $\{L_1,\dots,L_{m-2}\}$, with last contact $L_j$ ($1 \le j \le m-2$). Then $d$ lies off the line and off $P$.

If $d$ avoids $P \setminus \{w\}$, taking apex $w$ on $y,B,b$ via $wy$, $w,d,L_j,\dots,B$, and $P$ omits $x$ and gives a pyramid (only $wy$ has length $1$). Otherwise let $u \neq w$ be the last contact of $d$ on $P$ toward $b$. Taking apex $d$ on $y,B,b$ via $d,L_j,\dots,B$ (length $\ge 2$), $d,u$ plus $P[u,b]$ (length $\ge 1$, unit only if $u=b$), and reaching $y$ via $x$ if $j \ge 2$ (omitting $A,w$) or via $w$ if $j=1$ and $u \neq z$ ($uw \notin E(F)$, omitting $x$) yields a pyramid. If $j=1$ and $u=z$, then $[A,x,w,z;d]$ returning along $A,\dots,B,b$ and $P[z,b]$ reversed is a jewel (its interior contains $B,b$ and avoids $x,w,d$ by last contacts $A,z$, edge $wz$, and the outer-hat property of $b$).

Run this test on every allocated $d$ (in both orders of $x,y$) whenever such an outer hat $b$ exists. If $d$ avoids $\{L_1,\dots,L_{m-1}\}$ yet touches an attached blank component $C_0$, then $d$ avoids both endpoints of every internal hat incident to $C_0$ and is already caught by the flank test (via Test~1).

%% file: tex/09-great-pyramids-algorithm.tex
\section{Exhausting Great-Pyramid Cases and Running the Search}\label{sec:pyramid-algorithm}

This section completes Stage~3 in three steps. \Cref{subsec:nonadj-flank,subsec:both-flanks} finish the proof of \Cref{prop:active-witness} according to whether the candidate $w$ is nonadjacent to a flank or adjacent to both, and \Cref{subsec:activating-lists} proves \Cref{lem:pure-pivots} and \Cref{thm:great-pyramids}. Only \Cref{thm:great-pyramids} is exported beyond Stage~3 (to \Cref{thm:stages}).

Throughout \Cref{subsec:nonadj-flank,subsec:both-flanks}, we retain the standing setup of \Cref{sec:pyramid-structure} and \Cref{prop:active-witness}: $F \in \{G,\overline{G}\}$ has no jewel or odd hole of length at most nine, with a minimum-height great pyramid of height $\rho$, base $x,y,t$, apex $a=c_L$, flanks $\alpha=c_1,\gamma=c_{N-1}$, and rim $C=(x=c_0,\dots,c_N=y,x)$ of length $N+1\ge 11$ ($N=L+M$ even, $L,M\ge 3$ sharing parity opposite to $\rho$). Let $S$ be the pyramid component of $D=F-(N[x]\cup N[y])$, and let $w\in N(x)\cap N(y)$ be an active pooled non-base big major with $W=N(w)\cap D$, allocated adjacent flanks, assigned markers (at least one by \Cref{lem:nongenuine-major}), and primary line $x=L_0,A=L_1,\dots,B=L_{m-1},y=L_m$ ($m\ge 5$ odd, middle in $S-W$). We assume every pooled triangle is negative (\Cref{cor:many-trees}) and every test of \Cref{sec:pyramid-structure} fails in both directions of $xy$, aiming for a contradiction.

\subsection{When the candidate is nonadjacent to a flank}\label{subsec:nonadj-flank}

Suppose $w$ is nonadjacent to at least one flank. Reflecting the rim if needed, assume $w\gamma\notin E(F)$. Let $\mu\le\nu$ be the first and last marker indices of $w$ in $\{2,\dots,N-2\}$. Closing $w,c_\nu,\dots,c_N,w$ gives an induced cycle of length $N-\nu+2\in[4,N]$, which must be even by shortestness of $C$. Because $N$ is even, $\nu$ is even, and symmetrically $\mu$ is even if $w\alpha\notin E(F)$. Moreover, $\mu<\nu$, since otherwise the big major $w$ has contacts $\{y,x,\alpha,c_\nu\}$ on $C$, a four-contact major with two adjacent pairs ($yx,x\alpha$), contradicting \Cref{lem:rim-contacts}(1).

Let $J\subseteq\{2,\dots,N-2\}$ be the indices $k$ for which $c_k$ touches the internal line $\{L_1,\dots,L_{m-1}\}$, and set $p=\max(J\cap\{2,\dots,\mu\})$ and $q=\min(J\cap\{\nu,\dots,N-2\})$ when nonempty. Walking from $w$ along $c_\mu,\dots,c_p$ (if $p$ exists) or $c_\nu,\dots,c_q$ (if $q$ exists) makes $c_p,c_q$ accessible internal hats by the hat rule of \Cref{sec:pyramid-structure}. If $q$ is absent, then $c_\nu,\dots,c_{N-2}$ are blank vertices in an attached component touched by blue $\gamma=c_{N-1}$, so by the single-contact observation of \Cref{sec:pyramid-structure} (used in \Cref{lem:opposite-branch}), either Test~1 succeeds or $\gamma$ is an accessible outer hat at $m-1$ reached through blank vertices. Symmetrically, if $w\alpha\notin E(F)$ and $p$ is absent, then $\alpha$ is an accessible outer hat at $0$.

\paragraph{Separated extreme markers ($\nu-\mu\ge 2$).}
Assume $\nu-\mu\ge 2$. First suppose both approaches from $w$ produce hats, $u_1\in\{c_p,\alpha\}$ backward from $c_\mu$ and $u_2\in\{c_q,\gamma\}$ forward from $c_\nu$. Since $\nu-\mu\ge 2$ and $c_1,c_{N-1}$ lie at cyclic distance $3$, the segments $\{u_1,\dots,c_\mu\}$ and $\{c_\nu,\dots,u_2\}$ are disjoint and anticomplete, giving an induced path through $w,u_1,u_2$ with blank remaining vertices. Failure of Test~2 forces $u_1,u_2$ to share a hat index $i$. Because $m\ge 5$, outer hats at $0$ and $m-1$ cannot share an index with a hat from the opposite approach, so $u_1=c_p$ and $u_2=c_q$ are internal hats on $ef=L_iL_{i+1}$. By \Cref{lem:hat-host}(3) on $c_q$, we have $p<\mu$. Both rim arcs between $c_p$ and $c_q$ have length at least $3$ ($q-p\ge 3$ and $N+1-(q-p)\ge 5$), so $e,f\notin V(C)$ are majors of $C$.

We show both $e,f$ are big majors. Suppose some $z\in\{e,f\}$ has three contacts on $C$: one isolated contact and one adjacent pair by \Cref{lem:rim-contacts}(1). Since $z$ lies on the internal line, $wz\notin E(F)$, so \Cref{lem:three-contact-rule} applies to $w,z$. If $c_p$ is isolated and $c_q$ lies in the pair, then $wc_p\notin E(F)$ ($p<\mu$) forces $w$ to touch the whole pair, so $q=\nu$ and (as $w\gamma\notin E(F)$) the pair is $\{c_{\nu-1},c_\nu\}$. Then $c_{\nu-1}$ is a green internal hat on a line edge at $z$, sharing index $i$ with $c_\nu$ (excluded by \Cref{lem:hat-host}(3)) or lying at an adjacent index (excluded by the Test~2 jewel). If instead $c_q$ is isolated and $c_p$ lies in the pair, then $wc_p\notin E(F)$ forces $wc_q\in E(F)$ ($q=\nu$) and forbids $w$ from having any contact at distance at least $2$ from $c_\nu$ on one rim path from $c_\nu$ to the pair. Yet the backward path contains $c_\mu$ ($\nu-\mu\ge 2$) and the forward path contains $y,x$ ($N-\nu\ge 2$, with the pair in $\{c_1,\dots,c_\mu\}$), contradicting \Cref{lem:three-contact-rule}. Thus $e,f$ are big majors.

For either $z\in\{e,f\}$, let $c_k$ be its last rim contact in $\{c_q,\dots,c_N\}$ (so $k\ge q\ge\nu\ge\mu+2>p+2\ge 4$, hence $k\ge 5$). We claim $k$ is even. This holds for $k\in\{\nu,N\}$, while for $\nu<k<N$ the induced path $w,y=c_N,\dots,c_k,z$ between nonadjacent big majors has even length $N-k+2$ by \Cref{lem:rim-contacts}(2). Hence $zx\notin E(F)$, since otherwise $zy\notin E(F)$ ($m\ge 5$) and $k<N$ is even ($k\ge 6$), giving the shorter odd hole $z,c_k,\dots,y,x,z$ of length $N-k+3\in[5,N-3]$. If $w\alpha\notin E(F)$ too, reflection gives an even first contact index $k'\in[2,p]$ for $z$ and $zy\notin E(F)$, so $k-k'\ge 4$ yields the shorter odd hole $z,c_k,\dots,y,x,\dots,c_{k'},z$ of length $N-k+k'+3\in[7,N-1]$. Thus $w\alpha\in E(F)$. Now $\mu>p\ge 2$ implies $\mu\ge 3$, and closing $w,c_1,\dots,c_\mu,w$ (length $\mu+1\in[4,N-1]$) forces $\mu$ odd, so $\nu-\mu\ge 3$. By \Cref{lem:gp-common-edge}, $w$ and $z$ share a rim edge, which must be a marker pair $c_hc_{h+1}$ ($\mu\le h<\nu$) because $zx,w\gamma,wc_2\notin E(F)$. By the hat rule, $c_h$ is an internal hat, and \Cref{lem:hat-host}(3) separates its index from that of $c_p,c_q$. Since $(h-\mu)+(\nu-h)=\nu-\mu\ge 3$, either $h-\mu\ge 2$ or $\nu-h\ge 2$. Pairing $wc_h$ with $w,c_\mu,\dots,c_p$ or $w,c_\nu,\dots,c_q$ triggers Test~2.

Thus the backward approach from $c_\mu$ yields no hat, meaning $w\alpha\in E(F)$ and $p$ is absent ($J\cap\{2,\dots,\mu\}=\varnothing$).

Suppose first that $q$ is also absent, so $\gamma$ is an accessible outer hat at $m-1$ reached via blank $c_\nu,\dots,c_{N-2}$. We claim $B\alpha\notin E(F)$. If $B\alpha\in E(F)$, then since $\gamma$ is an outer hat at $m-1$, the vertex $B$ touches $\gamma,y,\alpha$ and avoids $x$. It cannot be a three-contact major because isolated $\alpha$ lies at rim distance $2$ from $\gamma y$ (a height-$1$ great pyramid with arms $1,2$, hence a jewel as in \Cref{sec:prelim}), so $B$ is a big major by \Cref{lem:rim-contacts}(1). By \Cref{lem:gp-common-edge}, $B$ and $w$ share a rim edge, which must be a marker pair $c_hc_{h+1}$ with $\mu\le h\le\nu-2$ (since $Bx,w\gamma\notin E(F)$ and $c_2,c_\nu\notin J$). Then $c_h$ is an internal hat anticomplete to $\{c_\nu,\dots,c_{N-2},\gamma\}$, so $c_h,w,c_\nu,\dots,c_{N-2},\gamma$ triggers Test~2 with outer hat $\gamma$. Hence $B\alpha\notin E(F)$. Since $\alpha$ is allocated to $w$, if $\alpha$ touches the internal line then the outer-hat test at $\alpha$ succeeds, while otherwise $c_2,\dots,c_\mu$ lie in an attached blank component touching $\alpha$ and the flank test succeeds.

Suppose next that $q$ exists, and set $l=\min J$ ($\mu<l\le q\le N-2$, $l\ge 3$). Vertices $c_2,\dots,c_{l-1}$ lie in an attached blank component touching $\alpha,c_l$, and shortening from the last marker of $w$ in $\{c_\mu,\dots,c_l\}$ makes $c_l$ an accessible internal hat on $ef=L_iL_{i+1}$. If $\alpha f\notin E(F)$, then since $\alpha c_l\notin E(F)$ ($l\ge 3$), failure of the prefix test at $c_l$ forces $\alpha$ to avoid $\{L_1,\dots,L_{i+1}\}$. The least-index internal hat incident to $c_2$'s component then has index at most $i$, so both endpoints avoid $\alpha$ and the flank test at $\alpha$ succeeds.

Assume now that $\alpha f\in E(F)$. Since $i\ge 1$ and $l=\min J$, the vertex $f$ avoids $x$ and $c_2,\dots,c_{l-1}$. Three cases arise for $f$:
\begin{enumerate}
  \item \emph{Big major $f$.} By \Cref{lem:gp-common-edge}, $f$ and $w$ share a rim edge, which must be a marker pair $c_hc_{h+1}$ ($l\le h<\nu$) since $f$ avoids $x,c_2,\dots,c_{l-1}$ and $w\gamma\notin E(F)$. By the hat rule, both are green internal hats on line edges incident to $f$, sharing a hat index $r$ (consecutive indices give the Test~2 jewel). If $r\neq i$, then $h>l$ ($h+1\ge l+2$), so $wc_{h+1}$ pairs with the shortened walk to $c_l$ for Test~2. If $r=i$, then \Cref{lem:hat-host}(3) on earlier marker $c_h$ makes $c_q$'s index differ from $i$. Thus $c_{h+1}\neq c_q$, which excludes $h+1=\nu$ (since $c_{h+1}\in J$ would force $q=\nu$ and $c_q=c_{h+1}$). Hence $l\le h\le\nu-2$, and pairing the shortened walk to $c_l$ with $w,c_\nu,\dots,c_q$ triggers Test~2.

  \item \emph{Three-contact major $f$.} Its rim contacts must be isolated $\alpha$ and adjacent pair $\{c_l,c_{l+1}\}$ ($l+1\le N-1$, so $fx,fy\notin E(F)$). Closing $f,\alpha,c_2,\dots,c_l,f$ (length $l+1\in[4,N-1]$) forces $l$ odd, and $l\neq 3$ (else $\alpha,c_3$ at distance $2$ give a jewel), so $l\ge 5$ is odd. If $wc_l,wc_{l+1}\in E(F)$, then $c_{l+1}\neq\gamma$ (as $w\gamma\notin E(F)$) and the big-major argument ($h=l,r=i$) applies. Otherwise \Cref{lem:three-contact-rule} forbids $w$ from having any contact at distance at least $2$ from $\alpha$ on one rim path from $\alpha$ to $\{c_l,c_{l+1}\}$. Because the backward path contains $y$ at distance $2$, $w$ avoids $c_3,\dots,c_l$, forcing $\mu=2$. Existence of a three-contact major forces $\rho=1$, with $L,M\ge 4$ even and $N(t)\cap V(C)=\{x,y,a=c_L\}$. Apply \Cref{lem:three-contact-class} to $f$: if $tf\in E(F)$, all contacts $\{\alpha,c_l,c_{l+1}\}$ lie on the $x$-arm with $fa\in E(F)$, giving $L=l+1$. If $tf\notin E(F)$, then $fa\notin E(F)$ because $L\ge 4$ excludes $c_L=\alpha$, parity excludes $c_L=c_l$ ($L$ is even, $l$ is odd), and $c_L=c_{l+1}$ puts all contacts on the $x$-arm and forces $tf\in E(F)$ by \Cref{lem:three-contact-class}(1). Thus \Cref{lem:three-contact-class}(2) gives contacts $\{\alpha,c_{L+1},c_{L+2}\}$, so $L=l-1$. If $wt\notin E(F)$, the jewel $[t,y,w,\alpha;x]$ returns via $t,f,\alpha$ (when $tf\in E(F)$) or $t,c_L,c_{L+1},f,\alpha$ (when $tf\notin E(F)$, interior $\{c_{l-1},c_l,f\}$ avoiding $y,w,x$ since $w$ avoids $c_3,\dots,c_l$ and $l\ge 5$). If $wt\in E(F)$, then $w,c_2,\dots,c_l,f,t,w$ (length $l+2$) or $w,c_2,\dots,c_L,t,w$ (length $L+1$) is a shorter odd hole in $[5,N]$.

  \item \emph{Clean $f$.} First, $f\notin V(C)$: the only rim neighbor of $\alpha$ and $c_l$ ($3\le l\le N-2$) avoiding $x$ is $c_2$ ($l=3$), which lies outside $J$ ($p$ absent), whereas $f$ touches $L_i$. Cleanliness with $f\alpha,fc_l\in E(F)$ and $fx,fc_2\notin E(F)$ forces $l=3$, $N(f)\cap V(C)=\{\alpha,c_3\}$, and $\mu=2$. If $wc_3\notin E(F)$, let $c_h$ ($4\le h\le\nu$) be the next marker of $w$. Closing $w,c_2,\dots,c_h,w$ (length $h\in[4,N-2]$) makes $h$ even, giving the shorter odd hole $w,\alpha,f,c_3,\dots,c_h,w$ of length $h+1\in[5,N-1]$. Thus $wc_3\in E(F)$ and $\nu\ge 4$ is even. If $\nu\ge 6$, then \Cref{lem:hat-host}(3) separates the indices of $c_3,c_q$ and $c_3,w,c_\nu,\dots,c_q$ triggers Test~2. If $\nu=4$, then $f$ avoids $x,y,w$ and is a middle vertex in $S$. Replacing $c_2$ by $f$ on $C$ yields a rim $C'=(x,\alpha,f,c_3,c_4,\dots,\gamma,y,x)$ of length $N+1$ whose interior stays in $S$ and on which $N(w)\cap V(C')=\{x,\alpha,c_3,c_4,y\}$, reducing to consecutive markers below with $\mu=3,\nu=4$.
\end{enumerate}

\paragraph{Consecutive markers ($\nu=\mu+1$).}
Now suppose $\nu=\mu+1$, covering also the substituted rim $C'$ above (the argument uses only $C$, $\{c_2,\dots,c_{N-2}\}\subseteq S$, the fixed line, $N(w)\cap V(C)$, and negative pooled triangles, never $t$). We have $w\alpha\in E(F)$, by construction on $C'$ and by \Cref{lem:rim-contacts}(1) on the original rim (else $N(w)\cap V(C)=\{y,x,c_\mu,c_{\mu+1}\}$). Because $\nu=\mu+1$ is even and $\mu\ge 2$, the index $\mu$ is odd and satisfies $\mu\ge 3$. Put $u=c_\mu$ and $v=c_\nu$, so $N(w)\cap V(C)=\{x,\alpha,u,v,y\}$. If $q$ is absent, set $q=N-1$ ($c_q=\gamma$ outer hat at $m-1$), and let $j$ be the hat index of $c_q$. No internal line vertex touches both $u$ and $v$, since otherwise both would be green internal hats at that vertex with equal indices (excluded by \Cref{lem:hat-host}(3) on $v=c_\nu$) or consecutive indices (Test~2 jewel).

Switch to the pooled triangle $(u,v,w)$ (tested by \Cref{cor:many-trees} and \Cref{lem:opposite-branch} in \Cref{subsec:activating-lists}). Set $D'=F-(N[u]\cup N[v])$ and let $S'$ be the component of $D'$ containing $\alpha,x,y$. Deleting the triangle edges of $(u,v,w)$, the walks $w,\alpha=c_1,\dots,c_{\mu-1},u$ and $w,y=c_N,\gamma,\dots,c_{\nu+1},v$ meet $S'$ nonemptily ($\mu\ge 3,\nu\le N-2$), end at private neighbors $c_{\mu-1}$ of $u$ and $c_{\nu+1}$ of $v$, and are anticomplete except at $w$. Thus \Cref{lem:opposite-branch} applies to $(u,v,w)$ and $S'$.

For the rest of this subsection, redefine \emph{red} and \emph{blue} relative to $(u,v,w)$: private neighbors of $u$ (respectively $v$) touching $S'$ are red (respectively blue), extended to every component of $S'-N[w]$ touching them. By \Cref{lem:opposite-branch}, there is no red--blue edge or overlap. Moreover, no $z\in S'\cap N(w)$ touches both colors, else shortest paths from $z$ through the red and blue parts of $S'-N[w]$ to red and blue private vertices, extended to $u,v$ and joined with $zw$, form a pyramid on $(u,v,w)$. Because $c_2,\dots,c_{\mu-1}$ are red and $c_{\nu+1},\dots,c_{N-1}$ are blue, $\alpha\in S'\cap N(w)$ touches red and avoids blue, while $y\in S'\cap N(w)$ touches blue and avoids red.

Under these $(u,v,w)$-colors, every internal vertex $L_1,\dots,L_{m-1}$ avoids $w$, and the only internal vertices outside $D'-N[w]$ are the disjoint consecutive pairs adjacent to $u$ when $p=\mu$ (the \emph{red block}) and to $v$ when $q=\nu$ (the \emph{blue block}). Every maximal outside segment reaching $x$ or $y$ lies in $S'-N[w]$, so each outermost block vertex facing $x$ or $y$ touches $S'$ and colors the segment to $x$ or $y$.

Suppose first that $p$ exists. Both blocks must occur ($p=\mu,q=\nu$): without either block, the whole internal line lies in one component of $S'-N[w]$ touched by red $c_p$ and blue $c_q$, while with one block, both of its vertices touch $S'$, giving the whole internal line one color that clashes with the opposite rim contact. Put $i,j$ for the hat indices of $u,v$. The rightmost block colors the suffix to $y$. Since $y$ avoids red, that block is blue, forcing $i+1<j$. Hence $L_{j+1},\dots,B$ are blue and anticomplete to $\{\alpha,c_2,\dots,c_{\mu-1}\}$. Because $\alpha$ is allocated to $w$ and avoids $v,L_{j+1}$, the prefix test at $v$ lets us assume $\alpha$ avoids $\{L_1,\dots,L_j\}$, hence the whole internal line. Now apply the hat rule twice on the negative pooled triangle $(x,w,\alpha)$:
\begin{enumerate}
  \item On $x,A,\dots,L_i,u,w$, walking from $\alpha$ along $c_2,\dots,c_{\mu-1}$ stays in $F-(N[x]\cup N[w])$ and reaches $u$ at $c_{\mu-1}$. The first contact must touch two consecutive internal vertices, hence touches $\{A,\dots,L_i\}$.
  \item On $x,A,\dots,L_j,v,w$, the first contact $c_r$ ($2\le r\le\mu-1$) is a hat on this line. Since $c_rv\notin E(F)$, its contacts form a pair $L_sL_{s+1}$ ($1\le s\le j-1$). Because red $c_r$ avoids $\{L_{j+1},\dots,B\}$ and avoids $x,y$, $c_r$ is an internal hat on the original line while $c_2,\dots,c_{r-1}$ are blank. Since $\alpha$ avoids the whole original internal line, the flank test at $\alpha$ succeeds directly ($r=2$) or via $c_2$'s blank component ($r>2$).
\end{enumerate}

Suppose finally that $p$ is absent. Then $c_2,\dots,u$ are blank in an attached component (via $u\in W$) and the red block is absent. Set $z^*=L_{j+1}$ if $c_q$ is internal ($q\le N-2$) and $z^*=B$ if $c_q=\gamma$ is outer ($q=N-1$). Whether $q=\nu$ (outermost blue-block vertex facing $y$) or $q>\nu$ (entire internal line in $S'-N[w]$ touching blue $c_q$), $z^*$ is blue, so $\alpha z^*\notin E(F)$. If $c_q$ is internal, $\alpha$ avoids $c_q$ and $L_{j+1}$, so the prefix test at $c_q$ forces $\alpha$ to avoid $\{L_1,\dots,L_{j+1}\}$. Because $c_2$'s attached blank component touches $c_q$ (via $u$ if $q=\nu$, or $u,v,\dots,c_{q-1}$ if $q>\nu$), its least-index incident internal hat has index at most $j$ and both endpoints avoid $\alpha$, so the flank test succeeds. If $c_q=\gamma$ is outer, then $\alpha B\notin E(F)$, so either the outer-hat test succeeds (if $\alpha$ touches the internal line) or the flank test succeeds via any internal hat incident to $c_2$'s attached blank component.

\subsection{When the candidate is adjacent to both flanks}\label{subsec:both-flanks}

Now assume $w\alpha,w\gamma\in E(F)$ (both allocated to $w$), returning to the original colors on $(x,y,w)$. Let $K$ be the component of $S-W$ containing the middle $L_2,\dots,L_{m-2}$. One flank avoids $K$, else the jewel $[\alpha,x,y,\gamma;w]$ closes through $K\subseteq S-W$. Reflecting the rim and line if needed, assume $\alpha$ avoids $K$. Then $\alpha A\notin E(F)$ too, else $[A,\alpha,w,y;x]$ (if $\alpha B\notin E(F)$) or $[A,x,y,B;\alpha]$ (if $\alpha B\in E(F)$) returns along the line.

Keep $\mu\le\nu$ for the extreme marker indices of $w$. By the hat rule on $w,c_\mu$, the marker $c_\mu\in W$ is blank or a green internal hat at some index $i\in\{1,\dots,m-2\}$. We exhaust the four cases: blank, middle ($2\le i\le m-3$), own end ($i=1$), and opposite end ($i=m-2$).

\paragraph{Case 1: A blank marker or a middle hat.}
Suppose first that $c_\mu$ is blank. When $\mu>2$, vertices $c_2,\dots,c_{\mu-1}$ lie in $S-W$ outside $K$ (since $\alpha c_2\in E(F)$ and $\alpha$ avoids $K$). None touches the internal line, since a first contact walking backward from $w,c_\mu$ would be an internal hat touching the middle $\subseteq K$ ($m\ge 5$), forcing it into $K$. Hence $c_2,\dots,c_\mu$ lie in an attached blank component touching $\alpha$. Take the first $c_l$ ($l>\mu$) in $\{c_2,\dots,c_{N-2}\}$ touching the internal line (making $c_l$ an internal hat incident to $c_2$'s component by shortening from $w$), or continue in $S$ if none exists. Since $\alpha$ avoids $A$ and $L_2,\dots,L_{m-2}$, the flank test at $\alpha$ succeeds unless $\alpha B\in E(F)$ and every internal hat incident to $c_2$'s component lies on $eB$ ($e=L_{m-2}$).

Assume $\alpha B\in E(F)$ and every incident hat of $c_2$'s component lies on $eB$. If $\gamma B\notin E(F)$, then $\gamma$ avoids $K$ (else $[B,\alpha,w,\gamma;y]$ returns through $K$) and $\gamma A\notin E(F)$ (else apex $A$ on $(x,w,\alpha)$ via $Ax$, $A\gamma w$, and $A,\dots,B,\alpha$ forms a pyramid on negative pooled $(x,w,\alpha)$). Thus $\gamma$ avoids the entire internal line. Reflecting the rim and line puts $\gamma$ in $\alpha$'s role, where this case or Cases~2--3 succeed with no further reflection (we reflect only when the chosen flank touches the opposite end). If instead $\gamma B\in E(F)$, then $c_l$ exists ($3\le l\le N-2$), else $N(B)\cap V(C)=\{\gamma,y,\alpha\}$, a three-contact major with $\alpha$ at distance $2$ from $\gamma y$ (a jewel). If $c_l\notin W$, it is a non-green hat at $m-2$, hence lies in $K$ (touching $e\in K$) and avoids $\alpha$, so the flank test (trying an incident non-green hat at $m-2$) succeeds. If $c_l\in W$, it is an assigned green marker, and the marker test on $c_l$ and $s=c_2$ detects $\alpha$ (adjacent to $c_2,w,x,B$ and avoiding $y,e,c_l$).

Suppose next that $v=c_\mu$ is a green middle hat on $ef=L_iL_{i+1}$ ($2\le i\le m-3$), so $e,f\in K$. Again $c_2,\dots,c_{\mu-1}$ (when $\mu>2$) lie outside $K$ and touch the line only at $A$ or $B$. If any vertex there touches $\{A,B\}$, let $d$ be the last, so the rim subpath $P_d$ from $d$ to $v$ has blank interior. We get a pyramid on $(v,e,f)$ in all three cases. If $dA,dB\in E(F)$, take apex $d$ via $P_d$, $d,A,\dots,e$ (length $i\ge 2$), and $d,B,\dots,f$ (length $m-1-i\ge 2$). If $dA\in E(F)$ and $dB\notin E(F)$, take apex $A$ via $A,d,\dots,v$ (length $\ge 2$), $A,\dots,e$ (length $i-1\ge 1$), and $A,x,y,B,\dots,f$ (length $m-i+1\ge 4$). If $dB\in E(F)$ and $dA\notin E(F)$, reflect. In each case $2\le i\le m-3$ ensures at most one length-$1$ arm and the blank interior of $P_d$ prevents cross edges. Because this relies only on a vertex $d\in S$ with line contacts $\{A\}$, $\{B\}$, or $\{A,B\}$ reaching a green intermediate hat through blank internal vertices, we include this direct \emph{end-contact test} (implemented in \Cref{subsec:activating-lists}). If $\{c_2,\dots,c_{\mu-1}\}$ avoids $\{A,B\}$ (including $\mu=2$), then $c_2,\dots,c_{\mu-1}$ are blank and $\alpha$ avoids $e,f\in K$, so the flank test at $\alpha$ succeeds directly ($\mu=2$) or via $c_2$'s blank component's representative green intermediate hat ($\mu>2$).

\paragraph{Case 2: A first marker next to its own end ($i=1$).}
Suppose $v=c_\mu$ is a green hat on $AL_2$. If $\mu=2$, then $\alpha$ touches precisely $x,w,v$ among the six corners of the prism on $(x,y,w)$ and $(A,L_2,v)$, so the determinant test at $v$ succeeds.

Assume $\mu\ge 3$. Closing $w,c_1,\dots,c_\mu,w$ (length $\mu+1\in[4,N-1]$) makes $\mu$ odd. Vertex $A$ touches $x,v$ at rim distance $\min(\mu,N+1-\mu)\ge 3$ and avoids $\alpha,y$, so $A\notin V(C)$ is a major. Because $x,v$ are consecutive common contacts of $A,w$ with odd gap $\mu$, \Cref{lem:gp-common-edge} rules out $A$ being big. By \Cref{lem:rim-contacts}(1), $A$ is a three-contact major with isolated contact $x$ and adjacent pair containing $v$ at even gap $\ge 4$ from $x$. Since $\mu$ is odd, $N(A)\cap V(C)=\{x,c_{\mu-1},c_\mu\}$ ($5\le\mu\le N-3$) and $\rho=1$, so $L,M\ge 4$ are even and $N(t)\cap V(C)=\{x,y,a=c_L\}$.

Because $\gamma=c_{N-1}$ avoids $A,v$, the reverse prefix test at $v$ lets us assume $\gamma$ avoids the whole internal line $L_1,\dots,L_{m-1}$. Let $z$ be the largest index in $\{\mu,\dots,N-2\}$ such that $c_z$ touches the internal line.
\begin{itemize}
  \item \emph{Subcase $z\le\nu$.} Walking backward from the smallest marker $c_k$ ($k\ge z$) makes $c_z$ an accessible internal hat while $c_{z+1},\dots,c_{N-2}$ are blank, so the flank test at $\gamma$ succeeds directly ($z=N-2$) or via $c_{N-2}$'s blank component.
  \item \emph{Subcase $z>\nu$ and $z>\mu+1$.} On negative pooled $(y,w,\gamma)$, use the induced line $y,B,\dots,L_2,v,w$ (internal vertices avoid $\gamma$). Walking $c_{N-2},\dots,c_z$ stays outside $N[y]\cup N[w]$ ($z>\nu$) and first touches $\{B,\dots,L_2,v\}$ at $c_z$ (since $z>\mu$ gives $c_zA\notin E(F)$). By the hat rule, $c_z$ is a hat on this line. Since $z>\mu+1$ gives $c_zv\notin E(F)$, $c_z$ is an internal hat on the original line and $c_{z+1},\dots,c_{N-2}$ are blank, so the flank test at $\gamma$ succeeds.
  \item \emph{Subcase $z=\mu+1>\nu$.} Here $\nu=\mu$ ($v$ is $w$'s sole marker), and the same hat rule on $(y,w,\gamma)$ gives $N(c_z)\cap\{B,\dots,L_2,v\}=\{L_2,v\}$. Since $L\ge 4$ is even and $\mu\ge 5$ is odd, $L\neq\mu$. If $L>\mu$, then $tw\in E(F)$ (else $x,t,c_L,\dots,\gamma,w,x$ has odd length $M+3\in[7,N-3]$) and $tA\in E(F)$ (else $x,t,c_L,\dots,v,A,x$ has odd length $L-\mu+4\in[5,N-5]$), yielding the shorter odd hole $\alpha,c_2,\dots,c_{\mu-1},A,t,w,\alpha$ of length $\mu+2\in[7,N-1]$. If $L<\mu$, then $tL_2\notin E(F)$ (else $t,L_2,c_z,\dots,\gamma,y,t$ has odd length $N-\mu+2\in[5,N-3]$), and $tA\in E(F)$ else $[c_{\mu-1},A,L_2,c_z;v]$ returns via $c_{\mu-1},\dots,c_L,t,y,\gamma,\dots,c_z$ (interior avoids $L_2\in K$ as $c_2,\dots,c_{\mu-1}\notin K$, $tL_2\notin E(F)$, and $c_{z+1},\dots,\gamma$ avoid the line). Next $L=\mu-1$ (else $t,A,c_{\mu-1},\dots,c_L,t$ has odd length $\mu-L+2\in[5,N-5]$) and $c_LB\notin E(F)$ (else $5$-hole $c_L,A,x,y,B,c_L$). Finally, $[t,c_L,v,L_2;A]$ is a jewel (note $tv,tL_2\notin E(F)$ and $c_L=c_{\mu-1}\notin K$ avoids $L_2\in K$) returning by a shortened path inside $\{t,y,B,L_{m-2},\dots,L_2\}$ (nonempty interior since $tL_2\notin E(F)$, avoiding $c_L,v,A$).
\end{itemize}

\paragraph{Case 3: A first marker at the opposite end ($i=m-2$).}
Suppose $v=c_\mu$ is a green hat on $eB$ ($e=L_{m-2}$). First, $\mu=2$: if $\mu>2$, on negative pooled $(x,w,\alpha)$ with line $x,A,\dots,e,v,w$, walking $c_2,\dots,c_{\mu-1}$ stays outside $N[x]\cup N[w]$ and $K$, touching the internal line only at nonconsecutive $\{A,v\}$ ($m\ge 5$) and reaching $v$ at $c_{\mu-1}$, violating the hat rule. Thus $v=c_2$.

We force six adjacencies: (i) $\alpha B\in E(F)$, else the determinant test at $v$ detects $\alpha$ (contacts $x,w,v$); (ii) $Bt\in E(F)$, else $B$ is private for $y$ on $(x,y,t)$ while touching $\alpha$, contradicting \Cref{lem:private-flanks}; (iii) $\gamma B\in E(F)$, else the $\gamma B\notin E(F)$ argument of Case~1 shows $\gamma$ avoids the whole internal line and reflecting succeeds without another reflection (Case~3 triggers~(i)); (iv) $\gamma e\in E(F)$, else the determinant test at $v$ detects $\gamma$ (contacts $y,w,B$); (v) $et\notin E(F)$, else $5$-hole $x,t,e,v,\alpha,x$ (as $e\in K$ avoids $x,\alpha$ and $t$ avoids $\alpha,v$); and (vi) $tw\in E(F)$, else the determinant test at $v$ detects $t$ (contacts $x,y,B$).

We next force the induced path $P_1=(v=c_2,\dots,c_L=a=R_0,\dots,R_\rho=t)$ to have length $D=L+\rho-2=3$. If $L=3$, opposite parity forces $\rho=2$, giving $D=3$. Assume $L\ge 4$, and also take $P_2=(\gamma=c_{N-1},\dots,a,\dots,t)$ of length $E=M+\rho-1$. Number them $u_0,\dots,u_D$ and $q_0,\dots,q_E$. Since $e$ touches $v,\gamma$ (at rim distance $4$ across $xy$ and $\ge 7$ via $a$, both at distance $\ge 2$ from $a$), $e\notin V(P_1\cup P_2)$. Let $i<D$ and $j<E$ be the last contact indices of $e$ on $P_1$ and $P_2$ (as $et\notin E(F)$).
\begin{itemize}
  \item If $i\ge 2$, then $u_i,\dots,t$ avoids $\{v,\alpha,\gamma\}$ and meets $\{x,y\}$ only at $t$. Closing $e,u_i,\dots,t$ via $t,y,\gamma,e$ or $t,x,\alpha,v,e$ yields induced cycles of consecutive lengths $D-i+4\ge 5$ and $D-i+5=L+\rho-i+3\le L+M=N$ ($\rho\le M-1$), giving a shorter odd hole. Thus $i\le 1$.
  \item If $j\ge 2$, the same two closures of $e,q_j,\dots,t$ ($L\ge 4$ separates $v,\alpha$ from $a$) give induced cycles of consecutive lengths $E-j+4\ge 5$ and $E-j+5=M+\rho-j+4\le N+1$ ($\rho\le L-1$). Avoiding a shorter odd hole forces equality $E-j+5=N+1$, hence $j=2$ and $\rho=L-1\ge 3$. Then apex $e$ on $(x,y,t)$ with arms $e,v,\alpha,x$ (length $3$), $e,\gamma,y$ (length $2$), and $e,q_2,\dots,t$ (length $E-1=N-3$) forms a great pyramid of height $2<\rho$, contradicting minimality of $\rho$. Thus $j\le 1$.
\end{itemize}
All rim contacts of $e$ therefore lie in $\{v,c_3\}\cup\{c_{N-2},\gamma\}$. Since $e$ touches $v,\gamma$, it is a major with at most four contacts. By \Cref{lem:rim-contacts}(1) it cannot have two adjacent pairs, so $e$ is a three-contact major, forcing $i+j=1$ and $\rho=1$. If $i=0$, closing $P_1$ via $t,y,\gamma,e$ gives a shorter odd hole of length $D+4=L+3\in[7,N-1]$. Hence $i=1,j=0$, and closing $P_2$ via $t,x,\alpha,v,e$ gives odd length $E+5=M+5\ge N+1$, forcing $L=4$ and $D=3$.

We finish uniformly for $D=3$. Write $P_1=(v,d,h,t)$ ($d,h\in S$ avoid $x,y,\gamma$) and put $J'=\{A=L_1,\dots,L_{m-3}\}$. First, $he\notin E(F)$ (else $5$-hole $e,h,t,y,\gamma,e$) and $de\in E(F)$ (else $7$-hole $v,e,\gamma,y,t,h,d,v$). Next, $t$ avoids $J'$: a last contact $L_r$ of $t$ on $\{L_2,\dots,L_{m-3}\}$ gives jewel $[t,x,\alpha,v;w]$ returning via $t,L_r,\dots,e,v$ (interior in $K$), while a lone contact $tA\in E(F)$ gives $[A,x,\alpha,B;t]$ returning along $A,\dots,e,B$. Also $w$ touches $d$ or $h$ (else $5$-hole $w,v,d,h,t,w$). If $wd\in E(F)$, the hat rule makes $d$ a hat on a line edge at $e$, and index $m-3$ is excluded by the Test~2 jewel with adjacent $v$, so $d$ is a hat on $eB$ ($dB\in E(F)$ and $d$ avoids $J'$). If $wd\notin E(F)$, then $wh\in E(F)$, so the hat rule with $he\notin E(F)$ gives $hB\notin E(F)$, forcing $dB\in E(F)$ (else $5$-hole $t,h,d,e,B,t$). Finally, split on $h$ against $J'$: if $h$ avoids $J'$, then $d$ avoids $J'$ (already proved if $wd\in E(F)$, while if $wd\notin E(F)$ then $wh\in E(F)$ and blank $h$ makes $d$ a hat on $eB$ via $w,h,d$), giving jewel $[t,h,d,e;B]$ returning via $t,x,A,\dots,L_{m-3},e$. If $h$ touches $J'$ and $wh\in E(F)$, then $h$ is a green internal hat at index $\neq m-2$ ($he\notin E(F)$) with $hv\notin E(F)$, so $h,w,v$ triggers Test~2. If $h$ touches $J'$ and $wh\notin E(F)$, then $wd\in E(F)$ and $d$ avoids $J'$, so taking the first contact $L_r$ of $h$ on $J'$ yields jewel $[x,w,d,h;t]$ returning via $x,A,\dots,L_r,h$.

Every case reaches a contradiction, proving \Cref{prop:active-witness}.

\subsection{Activating the lists and running the great-pyramid search}\label{subsec:activating-lists}

We now build the active candidate lists and complete Stage~3. Call $w\in N(x)\cap N(y)$ \emph{active} at $(xy,S)$ precisely when listed by \Cref{lem:pure-pivots} below. This step runs before candidate sampling and needs only to retain $t$ at the true $(xy,S)$ whenever no earlier certificate is found.

\begin{lemma}[Activating candidate lists]\label{lem:pure-pivots}
Assume $F\in\{G,\overline{G}\}$ has no jewel or odd hole of length at most nine. At exponent four with prescribed confidence, we can either find a checked odd hole in $F$ or output, for every edge $xy$ and component $S$ of $D_{xy}=F-(N[x]\cup N[y])$, a list of active $w\in N(x)\cap N(y)$ such that:
\begin{enumerate}
  \item each listed $w$ satisfies $W\cap S\neq\varnothing$ ($W=N(w)\cap D_{xy}$) and comes with nonadjacent red and blue vertices $A,B$ touching a common component $K$ of $S-W$ and contact witnesses in $K$, and
  \item for any minimum-height great pyramid with rim base edge $xy$, third corner $t$, and interior component $S$, the vertex $t$ is listed at $(xy,S)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Set $D_{ij}=F-(N[i]\cup N[j])$ and precompute the components and orders $|C_{ij}(q)|$ of every $D_{ij}$ in $O(n^4)$ time. For each triangle $(x,y,w)$, write $D=D_{xy}$, $W=D\cap N(w)$ (green), and $Z=D-W$ (neutral), with red and blue private for $x,y$. Run \Cref{lem:triple-forests} at exponent four to compute all components $K$ of $Z$ and degrees $\deg_Z(u)$ ($u\in Z$) across all $(x,y,w)$.

\paragraph{Four-index contact counting and the first listing rule.}
Because $D_{yw}$ partitions into the red set $R$, $Z$, and $\{x\}$, and every $q\in K$ avoids $x$ and has all neutral neighbors in $K$, any $0$--$1$ mask $H$ on $D_{yw}$ (such as $1$ or $1-A(b,u)$ for a blue pivot $b$, optionally intersected with a dyadic sample and bit mask) satisfies
\begin{equation*}
  \sum_{q\in K}\sum_{u\in N(q)\cap R} H(u)
  = \sum_{q\in K}\sum_{u\in N(q)\cap D_{yw}} H(u)
  - \sum_{u\in K} H(u)\,\deg_Z(u).
\end{equation*}
The inner sum depends on at most four indices ($(q,y,w)$ and optional pivot $b$, never $x$), so it evaluates globally via an $(n^2,n,n^2)$ product at exponent $\Psi(2,1,2)=4$ (\Cref{sec:shared}), while summing over $K$ and subtracting takes $O(|K|)$ per component ($O(n^4)$ total). Permuting $(x,y,w)$ gives the blue and green counts. Randomized isolation (\Cref{sec:shared}) recovers a witness $u$, and an $O(|K|)$ scan finds its neighbor in $K$. Testing for every $(p,x,y,w)$ whether $p$ touches red, blue, or green is likewise a four-index product.

In each $(x,y,w)$ and component $K$ of $Z$, choose one red contact $r_K$ and one blue contact $b_K$ (when present) with witnesses in $K$. For each $S$ of $D_{xy}$ with $W\cap S\neq\varnothing$ and each $K\subseteq S-W$ touching both colors, pivot on $b_K$ (seeking red nonadjacent to $b_K$) and on $r_K$ (seeking blue nonadjacent to $r_K$). If either count is positive, isolate a witness and list $w$ at $(xy,S)$. For any \emph{unlisted} $(xy,S,w)$ meeting $W$, every $K\subseteq S-W$ touching both colors has $r_K$ complete to all blue contacts of $K$ and $b_K$ complete to all red contacts of $K$.

\paragraph{Height-one detection by overcount certification.}
For every unlisted $(xy,S,w)$ with $W\cap S\neq\varnothing$ and every $q\in Z$, define $\delta(q)=|C_{yw}(q)|-|C_{xw}(q)|$. Since $Z=D_{yw}\cap D_{xw}$, $\delta$ takes a constant value $\delta(K)$ on each component $K$ of $Z$. Positive $\delta(K)$ implies $|C_{yw}(K)|>|K|$, so $K$ touches red, and negative $\delta(K)$ implies $K$ touches blue. For $p\in W\cap S$, set $a_+=\max(a,0)$ and define
\begin{equation*}
  E(p) = \sum_{q\in N(p)\cap Z}\delta(q)_+
       - \biggl(\sum_{q\in N(p)\cap Z}\delta(q)\biggr)_+.
\end{equation*}
Always $E(p)\ge 0$, with $E(p)>0$ precisely when $p$ touches components $K,K'\subseteq S-W$ with $\delta(K)>0>\delta(K')$. Let $P_0(S)$ be the vertices $p\in W\cap S$ \emph{not} touching both red and blue. We compute a certifiable upper bound on $\sum_{p\in P_0(S)}E(p)$. For the second term, setting $f_{yw}(q)=|C_{yw}(q)|$ on $D_{yw}$ and $0$ outside expresses $\sum_{q\in N(p)\cap Z}|C_{yw}(q)|=\sum_q A(p,q)(1-\ind{N[x]}(q))f_{yw}(q)$ as a four-index product in $(p,x,y,w)$. Subtracting the swapped sum evaluates $\sum_{q\in N(p)\cap Z}\delta(q)$ exactly for every $p\in P_0(S)$. For the first term, at each $K\subseteq S-W$ with $\delta(K)>0$ and chosen red $r=r_K$, set the green mask $H_K(p)=1-A(r,p)$ if $r$ touches \emph{any} blue vertex and $H_K(p)=1$ otherwise. Computing $M_K=\sum_{q\in K}\sum_{p\in N(q)\cap W}H_K(p)$ via the green four-index formula (every green neighbor of $K$ lies in $W\cap S$), form
\begin{equation*}
  \widetilde{T}(S)
  = \sum_{\substack{K\subseteq S-W \\ \delta(K)>0}} \delta(K)\,M_K
  - \sum_{p\in P_0(S)}\biggl(\sum_{q\in N(p)\cap Z}\delta(q)\biggr)_+.
\end{equation*}

We check two mask properties. First, no $p\in P_0(S)$ touching $K$ is excluded: if $H_K(p)=0$, then $r$ touches $p$ and some blue $b$, so the $5$-cycle $w,p,r,b,y,w$ forces $pb\in E(F)$, giving $p\notin P_0(S)$. Second, any erroneously included $p\in(W\cap S)\setminus P_0(S)$ touching $K$ with $H_K(p)=1$ yields a pyramid. Because $p\notin P_0(S)$, it has a blue neighbor $b'$, and we must have $pr\notin E(F)$ (else $x,r,p,b',y,x$ forces $rb'\in E(F)$, making $H_K(p)=0$), and then $rb'\notin E(F)$ (else $5$-hole $x,r,b',p,w,x$). Since $(xy,S,w)$ is unlisted, $b'$ avoids $K$, so apex $p$ on $(x,y,w)$ via $pw$, $pb'y$, and a shortest path from $p$ to $r$ through $K$ extended by $rx$ forms a pyramid.

Hence $\widetilde{T}(S)\ge\sum_{p\in P_0(S)}E(p)$ with every overcount certifiable. Stop at the \emph{first} unlisted $(xy,S,w)$ with $\widetilde{T}(S)>0$ and scan directly in $O(n^3)$ time. If an overcounted $p\notin P_0(S)$ exists, recover its pyramid above. Otherwise $\sum_{p\in P_0(S)}E(p)=\widetilde{T}(S)>0$, so scan $P_0(S)$ for a vertex $p$ touching $K,K'\subseteq S-W$ with $\delta(K)>0>\delta(K')$, and set $r=r_K,b=b_{K'}$. If $p$ has a red neighbor $u$ (hence no blue neighbor), then $ub\notin E(F)$ (else $5$-hole $w,p,u,b,y,w$), so $u$ avoids $K'$ (unlisted) and apex $p$ on $(x,y,w)$ via $pw$, $pux$, and $K'$ to $by$ gives a pyramid (reflect for blue). Otherwise $p$ touches neither red nor blue. Take shortest paths $P$ from $p$ to $r$ through $K$ and $Q$ from $p$ to $b$ through $K'$ (lengths $\ge 2$, interiors anticomplete). At most one of ``$r$ touches $K'$'' or ``$b$ touches $K$'' holds, else $K,K'$ share components in both $D_{yw}$ and $D_{xw}$, forcing $\delta(K)=\delta(K')$. By symmetry, assume $b$ avoids $K$. If $r$ avoids the interior of $Q$, then $rb\notin E(F)$ gives a pyramid (apex $p$ on $(x,y,w)$ via $pw$, $P+rx$, $Q+by$), while $rb\in E(F)$ gives an odd hole via $P+rx+xw+wp$ ($\len(P)$ even), $Q+by+yw+wp$ ($\len(Q)$ even), or $P+Q+rb$ (both odd, length $\ge 7$). If $r$ touches the interior of $Q$, then $rb\in E(F)$ (unlisted). Let $z$ be the first contact of $r$ on $Q$ from $p$. If $zb\notin E(F)$, apex $r$ on $(x,y,w)$ via $rx$, $rby$, and $r,z$ back along $Q$ to $p,w$ gives a pyramid. If $zb\in E(F)$, apex $p$ on $(r,z,b)$ via $P$, $Q[p,z]$, and $p,w,y,b$ gives a pyramid (only $Q[p,z]$ can have length $1$).

\paragraph{Retention of $w=t$ at the true $(xy,S)$.}
Suppose no certificate is found, so $p_*=R_{\rho-1}\in W\cap S$. If $\rho\ge 2$, then $c_2,\dots,c_{N-2}$ lie in one component $K^*$ of $S-W$ touched by $\alpha,\gamma$, and \Cref{lem:private-flanks} gives $r_{K^*}\gamma\notin E(F)$, listing $t$. If $\rho=1$ and $t$ is unlisted, then $p_*=a=c_L\in W\cap S$ with $L,M\ge 4$ even. Let $K_1,K_2\subseteq S-W$ contain $c_2,\dots,c_{L-1}$ and $c_{L+1},\dots,c_{N-2}$. Since $\alpha$ touches $K_1$ and avoids all blue vertices (\Cref{lem:private-flanks}) while $t$ is unlisted, $K_1$ touches no blue vertex, so $|C_{xw}(K_1)|=|K_1|<|C_{yw}(K_1)|$ and $\delta(K_1)>0$. Symmetrically $\delta(K_2)<0$. Moreover, $a$ touches neither red nor blue: a red neighbor $r$ of $a$ avoids blue-only $K_2$ and $\gamma$ (\Cref{lem:private-flanks}), yielding the shorter odd hole $x,r,a,c_{L+1},\dots,\gamma,y,x$ of length $M+3\le N-1$ (reflect for blue). Thus $a\in P_0(S)$ gives $E(a)>0$, forcing $\widetilde{T}(S)\ge E(a)>0$, a contradiction. Fresh randomness before each adaptive step (forests, isolation, pivoting) preserves exponent four and prescribed confidence.
\end{proof}

We now prove \Cref{thm:great-pyramids}.

\begin{proof}[Proof of \Cref{thm:great-pyramids}]
Run the procedure in both $F=G$ and $F=\overline{G}$, returning the first checked odd hole, drawing fresh independent randomness before each adaptive stage, and conditioning on the high-probability success of all subroutines. Set $g=\lceil n^{1/10}\rceil$, $b=3g$, and $\ell=|S|$ for a component $S$ of $D_{xy}=F-(N[x]\cup N[y])$.

Run \Cref{cor:fewbases} at exponent $m(2.9)<3.987<4$. If negative, $F$ has fewer than $g$ pyramid bases and at most $3g=b$ base vertices. Next run \Cref{lem:pure-pivots} at exponent four to obtain active lists at all $(xy,S)$, retaining $t$ at the true $(xy,S)$.

\paragraph{Few contributors: large versus small components.}
Split components at $\ell=g^2$. For \emph{large components} ($\ell\ge g^2$), pass each active list to \Cref{cor:manycontacts} with threshold $H=4g+\lceil\ell/g\rceil$. Disjointness yields at most $n/g^2$ large components per edge $xy$ with orders summing to at most $n$, so $\sum_{\ell\ge g^2}H=O(n/g)$ per edge ($O(n^3/g)$ total), costing exponent $m(2.9)<4$. If negative, the true active list (when $\ell\ge g^2$) has more than $4g+\ell/g$ contributors, so subtracting at most $3g$ base vertices leaves more than $g+\ell/g$ non-base contributors.

For \emph{small components} ($\ell<g^2$), scan $N(x)\cap N(y)$ in $O(n^4)$ total time to form at each $(xy,S)$ and $p'\in S$ the sublist $L(xy,S,p')$ of active vertices adjacent to $p'$. For every short sublist $|L(xy,S,p')|\le 2b$, every $w\in L(xy,S,p')$, and every $(z,u)\in S^2$:
\begin{enumerate}
  \item Using fresh four-index isolation tables (subtracting $S$ in $\tO(\ell)$ time), find a red witness $d\in N(u)\setminus(S\cup N[y]\cup N[w]\cup N[z])$ (any neighbor of $u\in S$ avoiding $x,y$ lies in $S$, so $d$ is red), skipping if empty.
  \item For every $v\in S$, find via reflected tables a blue witness $b_v\in N(v)\setminus(S\cup N[x]\cup N[w]\cup N[z])$ and—using a second fresh batch of four-index tables drawn after fixing all $d$—a blue witness $b'_v\in N(v)\setminus(S\cup N[x]\cup N[w]\cup N[d])$, whenever nonempty.
  \item Test the triangle chart of $(x,y,w)$ on $S\cup\{d\}\cup\{b_v,b'_v\colon v\in S\}$ (plus $O(\ell)$ terminal auxiliaries) using the exact three-in-a-tree algorithm~\cite[Theorem~1.1]{LLT2020} in $\tO(\ell^2)$ time.
\end{enumerate}
At $p'=p_*$ and $w=t$, taking $u=A_{L-2}$, $v=B_{M-2}$, and $z=a$ (or $p_*$ if $\rho=2$) succeeds by \Cref{lem:private-flanks,lem:choose-x}. Across all $O(n^3b)$ short-list entries, the $\ell^2$ pairs $(z,u)$ cost $\tO(\ell^2)$ each, totaling $\tO(n^3b\ell^4)\le\tO(n^3g^9)=\tO(n^{3.9})$. If negative, $|L(xy,S,p_*)|>2b$ leaves more than $b=3g$ non-base active vertices adjacent to $p_*$. Each such $w$ is a contributor (else replacing $t$ by $w$ makes $w$ a base vertex). Since $\ell<g^2$ gives $\ell/g<g<3g$, we again have more than $\max(g,\ell/g)$ non-base contributors.

\paragraph{Random-prefix isolation, selection, and allocation.}
Let $U$ be all non-base contributors in the true active list at $(xy,S)$ ($u=|U|\ge\max(g,\ell/g)$), and let $B_{\mathrm{base}}$ be the base vertices ($|B_{\mathrm{base}}|\le 3g\le 3u$). Draw one uniformly random permutation $\pi$ of $V(F)$ shared by all $(xy,S)$, and inspect every power-of-two prefix length
\begin{equation*}
  r \le m_\ell = \min\bigl(\lceil n/g\rceil,\;\lceil ng/\ell\rceil\bigr).
\end{equation*}
With constant probability, some prefix $P$ of length $r\le m_\ell$ satisfies $P\cap(U\cup B_{\mathrm{base}})=\{w^*\}$ for a unique $w^*\in U$. If $u\ge n/8$, take $r=1$ (probability $u/n\ge 1/8$). If $u<n/8$, take the power of two $r\in(n/(16u),n/(8u)]\le m_\ell$: for each $k\le r$, $\pi(k)\in U$ with probability $u/n$, and conditional on this, the fewer than $4u$ remaining vertices of $(U\cup B_{\mathrm{base}})\setminus\{\pi(k)\}$ hit the other $r-1$ positions with probability at most $(r-1)\cdot 4u/(n-1)\le(r-1)n/(2r(n-1))\le 1/2$. Summing disjoint successes over $k=1,\dots,r$ gives probability at least $ru/(2n)>1/32$. Repeating $O_c(\log(n+2))$ times achieves prescribed confidence.

For each $\pi$ and prefix $P$ of length $r\le m_\ell$ at $(xy,S)$, select at each $h\in S$ the first active vertex in $P$ adjacent to $h$ (assigning $h$ to it), forming $W_{\mathrm{sel}}\subseteq P$ ($|W_{\mathrm{sel}}|\le\ell$). Allocate a vertex $d$ to $w\in W_{\mathrm{sel}}$ if $d$ touches one of $x,y$ and uniquely $w$ in $W_{\mathrm{sel}}$. On $P\cap(U\cup B_{\mathrm{base}})=\{w^*\}$, every active vertex in $P$ touching a marker $h$ of $w^*$ lies in $U\cup B_{\mathrm{base}}$ (at $h=p_*$, a noncontributor adjacent to $p_*$ replaces $t$ and is a base vertex), so $w^*$ is selected at all its markers (at least one by \Cref{lem:nongenuine-major}). Likewise, every true flank adjacent to $w^*$ avoids every $w'\in W_{\mathrm{sel}}\setminus\{w^*\}$ (else $w'$ would be a contributor) and is allocated to $w^*$. Running the tests of \Cref{prop:active-witness} in both directions on a single fixed line per selected $w$ (running the marker test at $h\in S$ only for its assigned vertex) therefore yields a certificate on the successful prefix.

\paragraph{Pooled triangles, lines, and local costs.}
Fix one permutation $\pi$. Since $m_\ell\le\lceil n/g\rceil$, all prefix vertices belong to the pool $Q_0$ of the first $\lceil n/g\rceil=O(n^{0.9})$ vertices of $\pi$. Test all $O(n^{2.9})$ triangles meeting $Q_0$ via \Cref{cor:many-trees} at exponent $m(2.9)<4$, covering $(x,y,w)$ and every changed triangle ($(u,v,w),(x,w,\alpha),(y,w,\gamma)$) of \Cref{subsec:nonadj-flank,subsec:both-flanks}.

For each ordered $(x,y,w)$ with $w\in Q_0$, pack all disjoint anticomplete active components $S$ of $D_{xy}$ into one general row ($O(n^{2.9})$ rows, $p=2.9$). Adjacency products give independent neighborhood sums inside each $S$ at exponent $m(2.9)$, while named vertices per $S$ (such as $A,B$) are checked by $O(|S|)$ scans. Run \Cref{lem:spanner-batch} on $S-W$ with $k=200$: since $p+2/k=2.91$ satisfies $m(2.91)=3.91+1/11.64<3.996<4$, we obtain a stretch-$399$ spanner with $\tO(n^{1+1/200})$ edges per row. Take a shortest spanner path in $S-W$ between the witnesses of $A,B$ from \Cref{lem:pure-pivots}, shorten on forward chords within index distance $399$ (\Cref{sec:shared}), and shorten against all contacts of $A,B$ by a scan. Return an odd hole if $m$ is even.

Count middle contacts and isolate up to three witnesses on $\{L_2,\dots,L_{m-2}\}$ (exponent $m(2.9)$) and scan $A,B$ to identify blank vertices and internal hats (with indices). Compute blank components via \Cref{lem:spanner-batch} ($k=200$, $m(2.91)<4$), mark attached components and accessible hats, and isolate per blank component one incident internal hat of each of the six types (green or non-green $\times$ index $1$, intermediate $2\le i\le m-3$, or $m-2$). For the end-contact test of \Cref{subsec:both-flanks}, mark blank components touching green intermediate hats, mark vertices of $S$ touching those hats or marked components, and scan for line contacts $\{A\}$, $\{B\}$, or $\{A,B\}$.

To find a least-index incident internal hat per blank component, split at $\ell=\sqrt{n}$. When $\ell\le\sqrt{n}$, at most $\tO(\ell)$ vertices $w$ are selected at $(xy,S)$ across $O(\log n)$ prefixes, so scanning blank--hat pairs takes $O(\ell^2)$ per $w$, totaling $\tO(\sum_{xy}\sum_{\ell\le\sqrt{n}}\ell^3)=\tO(n^4)$ (since $\sum_S\ell\le n$ gives $\sum_S\ell^3\le n^2$). When $\ell>\sqrt{n}$, we have $m_\ell\le\lceil ng/\ell\rceil\le\lceil n^{0.6}\rceil$, giving $O(n^{2.6})$ rows. Partition the ordered internal hats of each $S$ into $g$ blocks of size at most $\lceil\ell/g\rceil$. One product per block runs as $O(n^{2.7})$ products at exponent $m(2.7)<3.793<4$, identifying touched blocks per blank vertex. Scanning each blank component $C_B\subseteq S$ for its first incident block ($O(|C_B|g)$) and scanning pairs against that block ($O(|C_B|(\ell/g+1))$) takes $O(\ell g+\ell^2/g+\ell)=O(\ell^2/g+\ell)$ per $w$ ($g^2<\sqrt{n}<\ell$), so multiplying by $m_\ell$ gives $O(n\ell)$ per $(xy,S)$ and $O(n^4)$ overall.

Selection and allocation take $O(n\ell)$ per prefix at $(xy,S)$ ($|W_{\mathrm{sel}}|\le\ell$). Disjoint allocated sets total at most $n$ vertices at $(xy,S)$, each scanned against the line, hats, and blank components in $O(\ell)$ time ($O(n\ell)$ per $(xy,S)$, $O(n^4)$ overall). Determinant queries (one per accessible hat) and marker queries (at each $h\in S$, only for its assigned $w$, scanning attached components touching $h$ and querying each vertex while excluding $\{x,y,A,B\}$) use $O(\ell^2)$ four-index queries per $(xy,S)$, totaling $O(n^4)$.

\paragraph{Outer hats, opposite-branch separation, and Test~2 rows.}
First observe on any negative triangle $(x,y,w)$ that if a red vertex $r$ touches a component $S$ of $D_{xy}$ meeting $W$, then every blue neighbor $b$ of $r$ touches $S$: the first contact from $w$ through $S$ with the $3$-edge line $x,r,b,y$ touches both $r,b$ by the hat rule (reflect for blue).

To enforce \Cref{lem:opposite-branch} across all $O(n^{2.9})$ pooled triangles, form a separate $O(n^{2.9})$-row batch ($p=2.9$) choosing one line for every $S$ meeting $W$: detect a red--blue edge with red end touching $S$ (sending from blue to red and from successful red vertices to $S$, retaining witnesses), or compute components of $S-W$ via \Cref{lem:spanner-batch} ($k=200,m(2.91)<4$), find one touching both colors, and shorten a spanner path between their witnesses against forward chords and contacts of the two ends. Even if components share an endpoint of a $3$-edge line, endpoints are checked by $O(|S|)$ lookups inside each $S$, while middle vertices ($m\ge 5$) lie in disjoint anticomplete components, so hat and blank-component products work identically.

On either batch, for any blue vertex $d$ touching an attached blank component of an included $S$, isolate one component identifier $\mathrm{id}(d)=S$ ($m(2.9)$) and test $dB_S\in E(F)$. If $dB_S\notin E(F)$, $O(n^2)$ recovery yields a certificate via Test~1 or the single-contact hat-rule violation of \Cref{lem:opposite-branch}. Otherwise $d$ is an accessible outer hat at $m-1$ for $S$ (reflect for red). Then check via $O(\log n)$ bit-masked products ($m(2.9)$) whether any marked outer hat $d$ of $S=\mathrm{id}(d)$ also touches a second component $S'\neq S$ of $D_{xy}$ meeting $W$.

Any conflict $(d,S,S')$ yields a certificate in $O(n^2)$ time. Because $S'$ avoids the middle of $S$'s line, the hat rule implies either $S'$ avoids all internal vertices of $S$'s line, or $S$'s line has $m=3$ and a first contact from $w$ through $S'$ touches both $A_S,B_S$. In the former case, take a shortest route $Q$ from $w$ to $d$ through $S'$ and a shortest route $P$ from $w$ through $S$ to an internal hat $v$ at index $i\le m-2$. In the latter case, swap $S$ and $S'$, taking $Q$ via $S$'s attached blank component to $d$ and $P$ via $S'$ to its first contact $v$ with $\{A_S,B_S\}$ ($i=1$). Both $P,Q$ have blank interiors in distinct components of $D_{xy}$, so no edge joins $V(P)\setminus\{w\}$ to $V(Q)\setminus\{w,d\}$. If $d$ touches $P$ at distance at least $2$ from $w$ (last contact $z$), apex $d$ on $(x,y,w)$ with arms $dy$, $d,z,\dots,v,L_i,\dots,L_1,x$ (omitting $B_S$ and the first vertex $p_1$ of $P$ after $w$), and $Q$ reversed to $w$ gives a pyramid. Otherwise $d$ avoids $P\setminus\{p_1\}$ (recall $dw\notin E(F)$ for any outer hat), so joining $d$ to $p_1$ (if $dp_1\in E(F)$, giving $w,v,d$ when $p_1=v$ or $P\cup\{p_1d\}$ otherwise) or taking $P\cup Q$ (if $dp_1\notin E(F)$) yields a Test~2 tree for $v$ (index $i\le m-2$) and $d$ (index $m-1$).

Without conflicts, every accessible outer hat belongs to a unique included $S$ and avoids all other included $S'$, and no edge joins a red outer hat of $S$ to a blue outer hat of $S'\neq S$ by the first-contact property above.

Finally, implement Test~2 across all $O(n^{2.9})$ rows by separating hat indices on each bit $b\in\{0,\dots,\lceil\log_2 n\rceil-1\}$. For fixed $(x,y,w)$ and bit $b$, pack all included $S$ into one general row:
\begin{itemize}
  \item In each $S$, include its blank vertices, the hats $H_0$ (internal or accessible outer) with index bit $b=0$, the hats $H_1$ with index bit $b=1$, a local copy $w_S$ of $w$ linked explicitly to $S\cap W$, a pendant leaf $\ell_S$ attached solely to $w_S$, and terminals $t_0,t_1$ adjacent precisely to $H_0,H_1$ (total explicit size $O(n)$ across the row).
  \item Suppress physical red--red and blue--blue outer-hat edges, removing all physical edges between distinct components $S\neq S'$.
  \item Within each $S$, complete $H_0$ and $H_1$ into cliques. Same-side outer hats of $S$ share one index ($0$ or $m-1$) and hence one class, so clique completion restores every required intra-component edge among them.
\end{itemize}
Run \Cref{cor:many-trees} on these $\tO(n^{2.9})$ general rows at exponent $m(2.9)<4$. Any minimal induced tree spanning $\{\ell_S,t_0,t_1\}$ uses at most one vertex from each clique $H_0,H_1$ (two in $H_0$ form a triangle with $t_0$), hence uses one hat per class and no added clique edge, giving a Test~2 tree after dropping $\{\ell_S,t_0,t_1\}$. Conversely, any Test~2 tree for hats at indices $i<j$ is separated on some bit $b$ and retains every required edge.

Only the first positive test requiring recovery constructs explicit paths or a minimal tree, in $\tO(n^3)$ time by ordinary searches, vertex deletion, or~\cite[Theorem~1.1]{LLT2020}, followed by the odd-hole verification of \Cref{sec:prelim}. Drawing fresh independent randomness before each adaptive stage and enforcing the worst-case time and space caps of \Cref{sec:prelim} proves \Cref{thm:great-pyramids}.
\end{proof}

%% file: tex/10-rims-and-heavy-edges.tex
\section{Stage 4: Isometric Rims, Nonnormal Profiles, and Three Heavy Edges}\label{sec:rims-heavy}

We now enter Stage~4 of \Cref{thm:stages}. Throughout \Cref{sec:rims-heavy,sec:cuts-compact-adj,sec:separated-completion}, assume neither $G$ nor $\overline{G}$ contains an odd hole of length at most nine, a jewel, or a great pyramid, and fix $F \in \{G, \overline{G}\}$. Every rim $C$ in $F$ has odd length $h = 2d + 1 \ge 11$ ($d \ge 5$), major set $M = M(C)$, and \emph{clean} vertices outside $M$. Every major is big: by \Cref{lem:rim-contacts}(1), a major with at most four contacts has three or four contacts with one adjacent pair, and three such contacts yield a forbidden height-$1$ great pyramid (\Cref{sec:prelim}). All six main results below (\Cref{thm:rim-isometry,lem:common-major-test,thm:nonnormal-heavy,cor:parent-meets-all,thm:weighted-balls,thm:three-heavy}) are used in \Cref{sec:cuts-compact-adj,sec:separated-completion}.

\subsection{Isometric rims and a common neighbor of all majors}

\begin{theorem}[Isometric rims and geodesic substitution]\label{thm:rim-isometry}
Every rim $C$ of length $h = 2d + 1$ with major set $M = M(C)$ is isometric in $F - M$, and replacing any arc of length at most $d$ by a clean shortest path yields a rim with major set $M$.
\end{theorem}
\begin{proof}
Let $P$ be a shortest path in $F - M$ joining the endpoints of a rim arc of length $k \le d$. If $\len(P) < k$, then $P$ is a shortcut~\cite[Section~3]{CSS2021}, and an interior-minimal shortcut over all rims yields a great pyramid by~\cite[4.1]{CSS2021}, impossible. Thus $\len(P) = k$. Since $P$ has clean interior and $F$ has no jewel or great pyramid, replacing the arc by $P$ yields a rim by~\cite[4.2]{CSS2021} preserving $M$ by~\cite[4.3]{CSS2021}.
\end{proof}

Recall (\Cref{sec:prelim}) that \emph{distance through} $K \subseteq V(F)$ minimizes length over paths with internal vertices in $K$ and arbitrary endpoints ($0$ on the diagonal, $1$ across an edge, $\infty$ if unreachable).

\begin{lemma}[Testing for a rim vertex adjacent to all majors]\label{lem:common-major-test}
A deterministic certifying search in $O(n^4)$ time and $O(n^2)$ space finds a checked odd hole in $F$ whenever some rim has a vertex complete to its majors (including $M = \varnothing$).
\end{lemma}
\begin{proof}
For each $u \in V(F)$, set $K = V(F) \setminus N[u]$ and run Floyd--Warshall using only intermediate vertices in $K$ to get distances $D_z(x)$ through $K$ and predecessor pointers. For each ordered edge $LR$ in $K$, place every $x \in N(u)$ with $D_L(x) = i$, $D_R(x) = i + 1$ ($i \ge 1$, as $x \neq L$) into left bucket $i$, and symmetrically every $y \in N(u)$ with $L, R$ swapped into right bucket $i$. For each $i$ nonempty on both sides, pick one $x$ and one $y$; if $xy \notin E(F)$, trigger, expand and verify the cycle below in $O(n^2)$ time, and return it.

\paragraph{Soundness.}
On trigger $(u, L, R, i, x, y)$, we have $x \neq y$ (as $D_L(x) \neq D_L(y)$) and $xy \notin E(F)$. Let $x = x_0, \dots, x_i = L$ and $y = y_0, \dots, y_i = R$ be shortest paths through $K$ (induced, in $K$ past index $0$). No edge joins $x_0$ to $y_k$ ($k \ge 1$), else $D_R(x) \le i$; symmetrically $y_0$ is anticomplete to $\{x_1, \dots, x_i\}$. If $x_j, y_k$ ($j, k \ge 1$) coincide ($e = 0$) or are adjacent ($e = 1$), crossing gives $i + 1 \le j + e + i - k$ and $i + 1 \le k + e + i - j$, whose sum $0 \le 2e - 2$ forces $e = 1$ and $j = k$. Thus $\{x_1, \dots, x_i\}$ and $\{y_1, \dots, y_i\}$ are disjoint with only same-index cross-edges; the smallest $j \ge 1$ with $x_j y_j \in E(F)$ (at worst $LR$) closes via $u$ to an induced odd cycle of length $2j + 3 \ge 5$.

\paragraph{Coverage and complexity.}
Let $C = (c_{-d}, \dots, c_0, \dots, c_d)$ ($d \ge 5$, $c_{-d} c_d \in E(F)$) be a rim with $u = c_0$ complete to $M$. Then $K = V(F) \setminus N[u]$ is clean and contains $L = c_{-d}, R = c_d$, and \Cref{thm:rim-isometry} puts $c_{-1}, c_1$ in the buckets for $i = d - 1$. The picked $x$ in left bucket $d - 1$ satisfies $x c_{-j} \notin E(F)$ for $3 \le j \le d$ (else $D_L(x) \le d - 2$) and $x c_j \notin E(F)$ for $2 \le j \le d$ (else $D_R(x) \le d - 1$), confining its contacts on $C$ to $\{c_{-2}, c_{-1}, c_0, c_1\}$. Any major outside $V(C)$ is big and would touch all four, contradicting \Cref{lem:rim-contacts}(1); hence $x$ (symmetrically $y$) is clean. Prepending $u$ to shortest paths through $K$ from $x$ to $L$ and $y$ to $R$ gives clean length-$d$ geodesics; substituting left then right via \Cref{thm:rim-isometry} (preserving $M$ and the right arc first) yields a rim with $x, u, y$ consecutive, so $xy \notin E(F)$ and the search triggers.

Floyd--Warshall takes $O(n^3)$ time and $O(n^2)$ space per $u$, and each edge $LR$ takes $O(n)$ via stamped size-$n$ bucket arrays, totaling $O(n^4)$ time and $O(n^2)$ space (one $O(n^2)$ expansion and check).
\end{proof}

\subsection{Nonnormal profiles yield three consecutive heavy edges}

When no rim vertex is complete to $M$, we adapt~\cite[Section~8]{CCLSV2005} (we exclude only great pyramids and need \Cref{thm:nonnormal-heavy}). A set $X \subseteq V(F)$ is \emph{anticonnected} if nonempty and connected in $\overline{F}$; an \emph{antipath} is an induced path in $\overline{F}$. The \emph{profile} of $X$ on a disjoint induced path $P$ or rim $C$ is the set $I$ of vertices complete to $X$, and an \emph{$I$-edge} has both endpoints in $I$. For nonempty $I$ on $P$ (containing both endpoints) or on a rim $C$ of odd length $h$, its \emph{gaps} are the subpaths or arcs between consecutive vertices of $I$ (a full turn of length $h$ if $|I| = 1$). A profile is \emph{normal} if nonempty with every gap of length $1$ or positive even length; thus a singleton rim profile (one odd gap of length $h > 1$) is never normal. Summing gap lengths modulo $2$ shows that on any path, rim, or subarc $S$ with endpoints in normal $I$, the $I$-edge count has the parity of $\len(S)$, so every normal rim profile has at least two vertices and an odd edge count. A rim edge is \emph{heavy} if every major touches an endpoint, and a \emph{parent} of $C$ is an anticomponent of $M(C)$. To ensure noncircularity, we prove \Cref{lem:marked-path} first without rim properties, then prove \Cref{thm:nonnormal-heavy} invoking \Cref{lem:marked-path} in Propagation and Heaviness.

\begin{lemma}[Marked path]\label{lem:marked-path}
Let $P$ be an induced path of length at most $h - 3$ ($h \ge 11$ a rim length in $F$), and let $X \subseteq V(F) \setminus V(P)$ be anticonnected with both endpoints of $P$ complete to $X$. If some $w \in V(F) \setminus (X \cup V(P))$ is complete to $X$ and anticomplete to the interior of $P$, then the profile of $X$ on $P$ is normal.
\end{lemma}
\begin{proof}
Take an inclusion-minimal anticonnected failure $X$ with profile $I$ on $P$ and \emph{marker} $w$. Since $I$ contains both endpoints of $P$, it has an odd gap $S$ of length at least $3$ with no $I$-edge; every proper anticonnected $Y \subsetneq X$ keeps marker $w$, hence contributes an odd edge count in $S$.

\paragraph{Case 1: $X$ is stable in $F$.}
If $X = \{x\}$, closing $S$ through $x$ gives a shorter odd hole. Assume $|X| \ge 2$ and mark vertices of $S$ touching $X$ (including both endpoints). On an odd interval $J$ of length $\ell$ between successive marks $u, v$: a common neighbor $x \in X$ forces $\ell = 1$ (else a shorter odd hole); else pick $x_u \in X \cap N(u)$, $x_v \in X \cap N(v)$ (distinct, nonadjacent as $X$ is stable), and since neither $u$ nor $v$ is an endpoint of $P$ (complete to $X$), $J$ lies in the interior of $P$ ($\ell \le h - 5$), making $w, x_u, u, \dots, v, x_v, w$ a shorter odd hole. Thus the odd intervals are precisely $\bigcup_{x \in X} E_x$ ($E_x$ the edges of $S$ complete to $x$), of odd size. Yet $e(Y) = \bigl|\bigcap_{x \in Y} E_x\bigr|$ has $e(X) = 0$ and $e(Y) \equiv 1 \pmod 2$ for all $2^{|X|} - 2$ proper nonempty $Y \subsetneq X$ (each anticonnected), so modulo-$2$ inclusion-exclusion yields $\bigl|\bigcup_{x \in X} E_x\bigr| \equiv e(X) + \sum_{\varnothing \neq Y \subsetneq X} e(Y) \equiv 0 \pmod 2$, contradiction.

\paragraph{Case 2: $X$ is not stable in $F$.}
Pick a maximal antipath $Q = (a = x_0, \dots, x_k = b)$ in $X$ ($k \ge 2$). Both $X \setminus \{a\}$ and $X \setminus \{b\}$ remain anticonnected (any cut-off anticomponent would extend $Q$); write $A, B$ for their profiles ($A \cap B = I$), calling $A \setminus B$ \emph{red} (nonadjacent only to $a$ in $X$) and $B \setminus A$ \emph{blue} (nonadjacent only to $b$). Both colors appear in $S$ by the odd counts.

If every red-blue pair on $P$ is adjacent, triangle-freeness forbids edges within either color, so each odd count uses one boundary edge at endpoints $l, m \in I$ of $S$. Up to reversing $S$, the neighbor $r$ of $l$ in $S$ is red and the neighbor $s$ of $m$ is blue, giving $S = (l, r, s, m)$ and complementary jewel $r, m, l, s$ with return $r, a, x_1, \dots, x_k, s$ and fifth vertex $w$ (anticomplete in $F$ to internal $r, s$), impossible.

Otherwise pick a nonadjacent red-blue pair $p, q$ on $P$ and put $T = X \setminus \{a, b\}$. No $x \in T$ is anticomplete to $\{a, b\}$, else $x, p, b, a, q, x$ is a $5$-hole ($ab \in E(F)$); thus $k \ge 3$ and $T$ is anticonnected (any other anticomponent extends $Q$). Its profile is $H = A \cup B$, since any vertex of $P$ complete to $T$ and anticomplete to $\{a, b\}$ gives complementary jewel $a, p, q, b$ with return $Q$. Call a red-blue edge a \emph{switch}. Comparing odd counts of $H, A, B$ on $S$ (no $I$-edge) leaves an odd switch count; pick one, $r_0 s_0$ ($r_0$ red, $s_0$ blue). We get a switch $rs$ in $S$ ($r$ red, $s$ blue, up to swapping $a, b$) and a red $c \neq r$ nonadjacent to $s$: take $(r_0 s_0, p)$ if $s_0 p \notin E(F)$; swap $a, b$ and take $(s_0 r_0, q)$ if $r_0 q \notin E(F)$; else $q, r_0, s_0, p$ are consecutive ($pq \notin E(F)$) with $q \in V(S)$ (as $r_0 \notin I$), and take $(r_0 q, p)$. Since $r, s \notin I$ are internal to $P$, $w$ is anticomplete to $\{r, s\}$, giving complementary jewel $a, r, w, s$ with return $a, x_1, \dots, x_k, s$ and fifth vertex $c$, contradiction.
\end{proof}

\begin{theorem}[Nonnormal profiles yield three heavy edges]\label{thm:nonnormal-heavy}
If any anticonnected subset of $M(C)$ has a nonnormal profile on a rim $C$, then $C$ has three consecutive heavy edges.
\end{theorem}
\begin{proof}
First classify every inclusion-minimal anticonnected failure $X \subseteq M(C)$ with profile $I$ on $C$. Take an odd gap $S$ of $I$ of length at least $3$ if $I \neq \varnothing$ ($S = C$ if $|I| \le 1$); every proper anticonnected $Y \subsetneq X$ has an odd edge count in $S$, while $S$ has no $I$-edge.

\paragraph{Eliminating stable failures.}
Suppose $X$ is stable. If $X = \{x\}$, big major $x$ has at least four contacts, so $I \neq \varnothing$ and $\len(S) \le h - 3$, giving a shorter odd hole through $x$. If $|X| \ge 2$, mark vertices of $S$ touching $X$ (at least two, as each $\{x\} \subsetneq X$ has an edge in $S$). On any odd interval $J$ of length $\ell$ between successive marks $u, v$: a common neighbor $x \in X$ has $\ell \le h - 3$ (big major), forcing $\ell = 1$; else $x_u \in X \cap N(u), x_v \in X \cap N(v)$ give an odd induced path $x_u, u, \dots, v, x_v$ between nonadjacent big majors, contradicting \Cref{lem:rim-contacts}(2). Modulo-$2$ inclusion-exclusion fails as in Case~1 of \Cref{lem:marked-path}.

\paragraph{Red-blue decomposition.}
Hence $X$ is not stable; pick a maximal antipath $Q = (a = x_0, \dots, x_k = b)$ ($k \ge 2$) and define anticonnected $X \setminus \{a\}, X \setminus \{b\}$, profiles $A, B$, and red/blue as in Case~2 of \Cref{lem:marked-path}. If every red-blue pair on $C$ is adjacent, neither color induces an edge, so every $A$-edge or $B$-edge in $S$ meets $I$. This excludes $I = \varnothing$, and excludes $|I| = 1$ ($I = \{l\}$) since the two rim neighbors of $l$ would have opposite colors yet are nonadjacent ($h \ge 11$). Hence $|I| \ge 2$ and, as in \Cref{lem:marked-path}, $S = (l, r, s, m)$ ($l, m \in I$, $r$ red, $s$ blue). Any further $w \in I \setminus \{l, m\}$ is anticomplete to $\{r, s\}$, giving complementary jewel $r, m, l, s$ with return $r, a, x_1, \dots, x_k, s$ and fifth vertex $w$. No further red vertex exists (it must touch $s$, whose rim neighbors are $r, m$), nor blue symmetrically. Thus $A = \{l, r, m\}$, $B = \{l, s, m\}$, and $I = \{l, m\}$ on consecutive rim vertices.

\paragraph{Ruling out a nonadjacent red-blue pair via propagation.}
Suppose some red-blue pair $p, q$ on $C$ is nonadjacent. As in Case~2 of \Cref{lem:marked-path}, $T = X \setminus \{a, b\}$ has $k \ge 3$ and is anticonnected with profile $H = A \cup B$, $S$ has an odd switch count, and (up to swapping $a, b$) some switch $r_1 s_1$ in $S$ has a further red $c_1 \neq r_1$ nonadjacent to $s_1$ ($r_0 \notin I$ puts $q \in V(S)$ even if $S = C$). For any switch $rs$ ($r$ red, $s$ blue) with a further red $c$ nonadjacent to $s$, no $v \in V(C)$ complete to $V(Q)$ is anticomplete to $\{r, s\}$: else path $a, r, v, s$, return $a, x_1, \dots, x_k, s$, and fifth vertex $c$ form a jewel in $\overline{F}$ ($v \notin \{r, s, c\}$). Applied to $r_1 s_1$, this confines the profile of $V(Q)$ to its two nonadjacent outer neighbors ($h \ge 11$), which is nonnormal; minimality gives $X = V(Q)$.

For a switch $rs$ ($r$ red, $s$ blue) inside consecutive rim vertices $l, r, s, m$, call vertices outside $\{l, r, s, m\}$ \emph{remote} from $rs$. We prove the \emph{propagation rule} (symmetrically with colors swapped): if an arc $J_0$ from red $c$ to the first neighbor $d$ of $a$ along $J_0$ has length $1 \le j \le h - 5$, no internal vertex in $H$, and only remote vertices except possibly $c = l$, then $d$ is blue and $j = 1$.

Indeed, $cs \notin E(F)$ ($c \neq r$) and $d$ remote give $d \notin I$ by jewel $a, r, d, s$ with fifth vertex $c$. If $d \in H$, then $da \in E(F)$ makes $d$ blue, and normality of $H$ gives $j = 1$ (done) or $j$ even. If $d \notin H$, appending $a, s$ to $J_0$ gives an induced path of length $j + 2 \le h - 3$ ($s$ anticomplete to $V(J_0)$) with endpoints $c, s \in H$ complete to $T$, no internal vertex complete to $T$ ($a x_1 \notin E(F)$), and marker $r$; \Cref{lem:marked-path} forces $j$ even (excluding $j = 1$ for $d \notin H$). To exclude even $j \ge 2$ (whether $d \in H$ or not), apply \Cref{lem:marked-path} to $(c, \dots, d, a)$ of odd length $j + 1 \le h - 4$ with anticonnected $T' = \{x_2, \dots, x_k\}$ ($k \ge 3$) and marker $r$: some internal $z \in V(J_0) \setminus \{c\}$ is complete to $T'$. If $z x_1 \in E(F)$, then $z$ is complete to $T \cup \{b\}$, forcing $z = d \in H$, making $d$ blue and nonadjacent to $b \in T'$, impossible. Thus $z x_1, zs \notin E(F)$, giving complementary jewel $x_1, a, c, s$ ($x_1 \neq b$) with return $x_1, \dots, x_k = b, s$ and fifth vertex $z$ (valid even if $z = d$, as no constraint applies between $z$ and $a, c$), proving propagation.

Thus any remote arc (length at most $h - 5$) with a red vertex and a neighbor of $a$ contains a switch (apply propagation to a shortest such subarc, whose interior avoids $H$); symmetrically for blue and $b$. Switch $r_1 s_1$ (neighborhood $l_1, r_1, s_1, m_1$) has a remote colored vertex: else $c_1 = l_1$, and since big major $a$ is anticomplete to $\{l_1, r_1\}$, at least two contacts of $a$ are remote, so walking from $l_1$ away from $r_1$ hits a first remote contact $d$ at distance $j \le h - 5$ with interior outside $H$, making $d$ blue by propagation, contradiction. Since $a, b$ each have remote contacts (at least four total), the remote-arc consequence yields a second switch $r_2 s_2$ mutually remote from $r_1 s_1$.

Every switch now has a remote colored vertex (four consecutive vertices cannot cover $r_1 s_1, r_2 s_2$), confining $I$ to its two outer neighbors. Because $r_1 s_1, r_2 s_2$ are mutually remote ($h \ge 11$), their outer-neighbor pairs differ, so $|I| \le 1$ and $C$ has no $I$-edge. Counting $H, A, B$ edges on $C$ gives an odd switch count, hence at least three; since any vertex is an outer neighbor of at most two switches, $I = \varnothing$.

Now $H = A \cup B$ is a partition. Around $C$, colors change evenly often, giving evenly many opposite-colored gaps of $H$, each of length $1$ (a switch) or positive even length (normality of $H$). Since the switch count is odd, some opposite-colored gap $G_0$ has even length at least $2$, from red $u$ to blue $v$. Neither $u$ nor $v$ lies in a switch: a blue outer neighbor $u'$ of $u$ gives a gap of $B$ from $u'$ to $v$ of odd length $\len(G_0) + 1 \ge 3$ (symmetrically at $v$). Nor is $G_0$ remote from any switch, else propagation on $u, v \in N(a)$ forces a switch inside $G_0$. With outer neighbors $u' \neq v'$ ($\len(G_0)$ even, $h$ odd), every switch meets $V(G_0) \cup \{u', v'\}$, leaving at most the two other edges at $u', v'$, contradicting at least three switches.

\paragraph{Heaviness of the three consecutive edges.}
Choose a failure $X \subseteq M(C)$ of \emph{minimum cardinality} $|X|$ (hence inclusion-minimal), with maximal antipath $Q = (a = x_0, \dots, x_k = b)$ ($k \ge 2$) and profiles $A = \{l, r, m\}$, $B = \{l, s, m\}$, $I = \{l, m\}$ on consecutive $l, r, s, m$. Every member of $X$ touches $lr, rs, sm$; take any $w \in M(C) \setminus X$.

If $w$ is anticomplete to $\{r, s\}$, it is not complete to $X$ (else fifth vertex for complementary jewel $r, m, l, s$ with return $r, a, x_1, \dots, x_k, s$). Up to swapping $a, b$, $w$ has a nonneighbor in $X \setminus \{a\}$, so $(X \setminus \{a\}) \cup \{w\}$ is a size-$|X|$ failure with profile $I' \subseteq \{l, m\}$ ($lm \notin E(F)$); minimality forces $I' = \{l, m\}$, making $w, l, r, s, m, w$ a $5$-hole, impossible. Thus $rs$ is heavy.

If $w$ is anticomplete to $\{l, r\}$ (reflect $C$ for $sm$), heaviness of $rs$ gives $ws \in E(F)$, and $w$ is complete to $X \setminus \{a\}$ (else $(X \setminus \{a\}) \cup \{w\}$ is a size-$|X|$ failure with profile in $\{m\}$, impossible) and adjacent to $a$ (else complementary jewel $l, m, r, a$ with return $l, s, x_k, \dots, x_1, a$ and fifth vertex $w$). Thus $w$ is complete to $X$. On outer $l$--$m$ arc $C_{\mathrm{out}}$ (length $h - 3$), big major $w$ has at least two internal contacts (anticomplete to $\{l, r\}$). Let $u$ be the first from $l$, at distance $j \le h - 5$ (so $um \notin E(F)$). Following $C_{\mathrm{out}}$ from $l$ to $u$ and appending $w$ gives an induced path of length $j + 1 \le h - 4$, endpoints complete to $X$, interior avoiding $I$, and marker $m \in I$. By \Cref{lem:marked-path}, $j + 1$ is even; yet $s, r, l, \dots, u$ is a gap of $w$ of odd length $j + 2 \le h - 3$, closing through $w$ to a shorter odd hole, impossible. Thus $lr, sm$ are heavy.
\end{proof}

\begin{corollary}[Every major touches a normal parent profile]\label{cor:parent-meets-all}
If a parent $P_0$ of a rim $C$ has a normal profile $B$ on $C$, then every major of $C$ touches $B$.
\end{corollary}
\begin{proof}
Suppose $x \in M(C)$ is anticomplete to $B$. Since $B \neq \varnothing$, $x \notin P_0$, so $x$ is complete to $P_0$. Because the $B$-edge count on $C$ is odd and each lies in a gap of $x$, some gap $G$ of $x$ contains an odd number of $B$-edges (with distinct extreme vertices $b_1, b_2 \in B$ on $G$). Since $x$ is big, $\len(G) \le h - 3$, and $\len(G)$ is even (else a shorter odd hole). By normality of $B$, $b_1, b_2$ lie at odd distance on $G$, so one end segment outside $b_1$--$b_2$ has even length at least $2$. By symmetry, traverse it from $b_1$ to its endpoint of $G$ and append $x$: as at least two edges of $G$ lie outside it, this induced path has odd length at most $\len(G) - 1 \le h - 4$, endpoints complete to $P_0$, interior avoiding $B$, and marker $b_2 \in B$ (distance at least $2$ along $G$, at least $4$ around $C \setminus G$), contradicting \Cref{lem:marked-path}.
\end{proof}

\subsection{Weighted balls and terminal distances across masks}

Both \Cref{thm:three-heavy} and \Cref{sec:cuts-compact-adj,sec:separated-completion} operate across $\tO(n^2)$ \emph{masks} $U \subseteq V(F)$ (membership arrays and vertex lists). Write $D_U(x, y)$ for distance through $U$ (internal vertices in $U$, $0$ on the diagonal, $1$ on edges, $\infty$ if unreachable), storing first and last steps of a shortest path through $U$ when $1 \le D_U(x, y) < \infty$.

\begin{theorem}[Weighted balls and terminal distances]\label{thm:weighted-balls}
Given $\tO(n^2)$ masks $U \subseteq V(F)$, we can compute at exponent four, with prescribed confidence simultaneously across all masks:
\begin{enumerate}
  \item For $\tO(\sqrt{n})$ named vertices per mask (in or out of $U$), all distances $D_U(x, y)$ from named $x$ to $y \in U$ and other named $y$, with first and last steps when $1 \le D_U(x, y) < \infty$.
  \item For word-valued weights $f \colon U \to \Z \cup \{-\infty\}$ per mask, all maxima $B_f(q, t) = \max\{f(z) : z \in U,\; D_U(q, z) \le t\}$ ($q \in U$, $0 \le t \le n$), with an attaining $z^* \in U$ when finite, and when $z^* \neq q$, the first step of a \emph{walk through $U$ from $q$ to $z^*$ of length at most $t$} (not necessarily shortest).
\end{enumerate}
\end{theorem}
\begin{proof}
All randomized events hold simultaneously with prescribed confidence (\Cref{sec:prelim}); handle bounded $n$ directly so $T \le B \le n$.

\paragraph{Delayed breadth-first searches.}
Generally, on $\tO(n^b)$ masks ($b \ge 1$) with $\tO(n^\alpha)$ starts per mask ($\alpha \in (0, 1]$), we run breadth-first searches to radius $R = O(n^\alpha)$ across all masks at exponent $m(b) + \alpha$ ($m(b) = b + 1 + 1/(4b)$, \Cref{sec:shared}). Each start is a subset of $U$ or one external $x \notin U$ sending only into $N(x) \cap U$ on step $1$.

Delay each search $s$ independently by $d_s$ uniform in $\{0, \dots, \lceil n^\alpha \rceil - 1\}$ over $\lceil n^\alpha \rceil + R = O(n^\alpha)$ ticks. Internal starts initialize at distance $0$ at tick $d_s$; external $x \notin U$ initializes $N(x) \cap U$ at distance $1$ at tick $d_s + 1$ (predecessor $x$, first step self) by local scan. At tick $\tau$, every $u \in U$ newly reached by $s$ at tick $\tau - 1$ (distance $< R$) broadcasts $s$ to $N(u) \cap U$.

In an ideal run, fix $U$, $v \in U$, and tick $\tau$, letting $\delta_s(v)$ be the distance from $s$ to $v$ through $U$. Since $|\delta_s(u) - \delta_s(v)| \le 1$ for $u \in N(v) \cap U$, neighbor distances differ by at most $2$, so $s$ starts or arrives at $v$ only at ticks $d_s + \delta_s(v) + \{0, 1, 2\}$ (at most three values of $d_s$). Distinct arriving names at $(U, v, \tau)$ sum $\tO(n^\alpha)$ independent indicators of expectation at most $3 / \lceil n^\alpha \rceil$ (polylogarithmic total); Chernoff and a union bound cap every count at $L_{\max} = \tO_c(1)$, aborting on overflow.

At tick $\tau$, draw fresh randomness and recover arriving names via group-name isolation (\Cref{sec:shared}): hash into $O(L_{\max})$ buckets over $O_c(\log(n + 2))$ trials, test both bits per position by Boolean matrix products ($\tO(n^b)$ rows total), and keep a witnessing $u \in N(v) \cap U$ via single-witness isolation, verified against tick $\tau - 1$. Ignore repeats; on first arrival record distance $\tau - d_s$, last step $u$, and propagated first step ($v$ at distance $1$). Amortized local work is $\tO(n)$ per mask per tick, and each tick costs exponent $m(b)$, totaling $m(b) + \alpha$ (conditioning up to the first error). Taking $b = 2, \alpha = 3/4$ gives $m(2) + 3/4 = (2 + 1 + 1/8) + 3/4 = 3.875 < 4$.

\paragraph{Landmarks and terminal distances.}
Let $T, B$ be the smallest powers of two at least $n^{1/4}, \sqrt{n}$. Fix shortest paths $P_U(x, y)$ through $U$ in advance for all masks and reachable pairs in $U$ or named for $U$. For dyadic $D \in [T, n]$, sample $\Theta_c((n / D) \log(n + 2))$ uniform vertices and restrict to $U$ as \emph{scale-$D$ landmarks} $L_D(U)$; since every length-$\ge D$ subpath has at least $D - 1$ internal vertices in $U$, a union bound ensures every such subpath hits $L_D(U)$ internally.

Run two delayed-BFS batches ($b = 2, \alpha = 3/4$, exponent $3.875 < 4$): from $L_D(U)$ to radius $2D$ for dyadic $D \in [T, B]$; and from $W(U) = \bigcup_{D \ge B} L_D(U) \cup (\text{internal named})$ ($|W(U)| = \tO(\sqrt{n})$) plus external named vertices to radius $2B$, giving truncated $\widehat{D}_U$ and steps. Recover exact item~(1) distances and steps in $\tO(n^2)$ per mask ($\tO(n^4)$ total), keeping first/last steps of first/last nonempty pieces (or direct edge): (i) Floyd--Warshall on $W(U)$ using $\widehat{D}_U$ in $\tO(n^{3/2})$ (scale-$B$ landmarks); (ii) for $w \in W(U), y \in U$, $D_U(w, y) = \min_{w' \in W(U)} (D_U(w, w') + \widehat{D}_U(w', y))$ (last vertex of $W(U)$); (iii) for external named $x \notin U, y \in U$, $D_U(x, y) = \min\{\widehat{D}_U(x, y),\; \min_{w \in W(U)} (\widehat{D}_U(x, w) + D_U(w, y))\}$ (first vertex of $W(U)$); (iv) for external named $y \notin U$, minimize $D_U(x, z) + 1$ over $z \in N(y) \cap U$ (allowing $0$ if $x = y$, $1$ if $xy \in E(F)$). Reversing the stored path for $D_U(w, q)$ gives a shortest $q$--$w$ path whose first step is the stored last step of $D_U(w, q)$.

\paragraph{Weighted ball maxima.}
For $0 \le t \le T$, set $B_f(q, 0) = f(q)$ ($q$ if finite) and run $T$ rounds of $B_f(q, t) = \max\{B_f(q, t - 1),\; \max_{v \in N(q) \cap U} B_f(v, t - 1)\}$. In round $t$, sort finite $v \in U$ per mask by $B_f(v, t - 1)$ into $O(\sqrt{n})$ blocks of size $\lceil \sqrt{n} \rceil$, multiply the $\tO(n^{5/2}) \times n$ block-membership matrix across all masks by the adjacency matrix of $F$ at exponent $m(5/2) = 3.6$, and for each mask and $q \in U$, scan the first block meeting $N(q)$ for maximizing $v^*$. If $B_f(v^*, t - 1) > B_f(q, t - 1)$, adopt its value and attaining $z^*$ ($z^* \neq q$ as $B_f(v^*, t - 1) > f(q)$) with first step $v^*$; else copy round $t - 1$ (induction gives a walk of length at most $t$). Sorting and scanning cost $\tO(n^{7/2})$ per round, so $T = O(n^{1/4})$ rounds cost exponent at most $1/4 + \max(m(5/2), 7/2) = 1/4 + \max(3.6, 3.5) = 3.85 < 4$.

For $T < t \le n$, process increasing dyadic intervals $D < t \le \min(2D, n)$ ($D = T, 2T, \dots < n$). Each $w \in L_D(U)$ has exact $D_U(w, z)$ and steps for $D_U(w, z) \le 2D$ (delayed searches for $D \le B$; step~(ii) for $D > B$). Bucket such $z$ by $r = D_U(w, z)$ for prefix maxima $P_w(r) = \max\{f(z) : z \in U,\; D_U(w, z) \le r\}$ with attaining $z_w(r)$ and first step from $w$ ($z_w(r) \neq w$). For $q \in U$ and $D < t \le \min(2D, n)$, set
\begin{equation*}
  B_f(q, t) = \max\Bigl\{B_f(q, D),\; \max_{\substack{w \in L_D(U) \\ D_U(q, w) \le t}} P_w\bigl(t - D_U(q, w)\bigr)\Bigr\}.
\end{equation*}
Every proposal is feasible (concatenating shortest paths from $q$ to $w$ and from $w$ to the attaining vertex); any optimum $z^*$ with $D < D_U(q, z^*) \le t \le 2D$ has $P_U(q, z^*)$ hitting some $w \in L_D(U)$, giving $P_w(t - D_U(q, w)) \ge f(z^*)$. Copy the record of $B_f(q, D)$ if it wins; if $w$ wins with $z^* \neq q$, step toward $w$ (last step of $D_U(w, q)$) when $w \neq q$, or use the step of $P_w(t)$ when $w = q$ (a walk within budget $t$, not necessarily shortest). Per mask and scale, building $P_w$ takes $\tO(n^2 / D)$ and evaluating $B_f$ performs $O(|U| \cdot D \cdot |L_D(U)|) = \tO(n^2)$ inspections, totaling $\tO(n^4)$ time and space.
\end{proof}

\subsection{A direct search from three consecutive heavy edges}

Work in $F \in \{G, \overline{G}\}$ with a family $\mathcal{R}$ of rims of length $h = 2d + 1 \ge 11$ ($d \ge 5$) sharing major set $M$, with $V(F) \setminus M$ \emph{clean}. We use three properties (holding for all rims sharing $M$ by \Cref{thm:rim-isometry} and \Cref{lem:rim-contacts}(2)): (1) rims in $\mathcal{R}$ are isometric in $F - M$; (2) replacing any arc of length at most $d$ by a clean shortest path gives another rim in $\mathcal{R}$; (3) no two nonadjacent majors are joined by an induced length-$3$ path with interior on a rim in $\mathcal{R}$.

\begin{theorem}[Search from three consecutive heavy edges]\label{thm:three-heavy}
Suppose some $C \in \mathcal{R}$ has consecutive vertices $l, r, s, m$ with $lr, rs, sm$ heavy, such that replacing $r$ alone by any clean common neighbor $r'$ of $l, s$ leaves $r's$ heavy, and symmetrically for $s$. Then a randomized certifying search at exponent four finds a checked odd hole in $F$ with prescribed confidence. Both persistence conditions hold automatically if $C$ minimizes the number of heavy edges in $\mathcal{R}$.
\end{theorem}
\begin{proof}
For the last claim, replacing $r$ by a clean common neighbor $r'$ of $l, s$ substitutes the length-$2$ geodesic $l, r', s$ ($2 \le d$) to give $C' \in \mathcal{R}$ by~(2); only $lr, rs$ change (both heavy), so minimality keeps both heavy (symmetrically for $s$).

\paragraph{Row setup and degree separation.}
Try every ordered edge $rs$ (at most $n^2$ rows) and form pairwise disjoint $U = V(F) \setminus (N[r] \cup N[s])$, $L = N(r) \setminus N[s]$, $R = N(s) \setminus N[r]$, with weights $w(x) = |R \setminus N(x)|$ on $L$ and $w(y) = |L \setminus N(y)|$ on $R$. On the \emph{promised row} $rs$, heaviness puts $M \subseteq N(r) \cup N(s)$, so $U$ is clean, $l \in L$, $m \in R$, $lm \notin E(F)$. Every major $x \in L \cap M$ satisfies $w(x) < w(l)$ (symmetrically $w(y) < w(m)$ on $R$): heaviness of $sm$ and $x \notin N[s]$ give $xm \in E(F)$, so $m \notin R \setminus N(x)$; any $y \in R \setminus N(x)$ is clean (else $x, r, s, y$ violates~(3)) and nonadjacent to $l$ (else persistence makes $ys$ heavy, contradicting that $x \in M$ is anticomplete to $\{y, s\}$). Thus $R \setminus N(x) \subseteq (R \setminus N(l)) \setminus \{m\}$ with $m \in R \setminus N(l)$, giving $w(x) < w(l)$.

\paragraph{Arm tables and backtracking.}
On row $rs$, a \emph{left arm of cutoff $a$} to $z \in U$ starts at $r$, steps to $x \in L$ with $w(x) \ge a$, and stays in $U$; $D_L^a(z)$ is its minimum length ($\ge 2$, or $\infty$). Define right arms of cutoff $b$ from $s$ and $D_R^b(z)$ symmetrically. For $v \in U$, set $f_L(v) = \max\{w(x) : x \in L \cap N(v)\}$ and $f_R(v) = \max\{w(y) : y \in R \cap N(v)\}$ ($\max \varnothing = -\infty$), storing attaining neighbors $x_L(v), x_R(v)$. Run \Cref{thm:weighted-balls}(2) across all $O(n^2)$ masks $U$ for $f_L, f_R$ at exponent four. For $t \ge 2$, $D_L^a(z) \le t$ if and only if $B_{f_L}(z, t - 2) \ge a$ (false for $t < 2$), and symmetrically for $D_R^b(z)$, giving $O(1)$-time comparisons.

We check that the walk-within-budget first step of \Cref{thm:weighted-balls}(2) yields a penultimate vertex of a shortest arm whenever exact arm length is verified. Assume correct tables and $D_L^a(z) = t > 2$ ($a$ finite). Let $v^* \in U$ attain $B_{f_L}(z, t - 2)$; then $f_L(v^*) \ge a$ and $D_U(z, v^*) \le t - 2$, giving a cutoff-$a$ left arm of length $D_U(z, v^*) + 2 \le t$. Since $D_L^a(z) = t$, $D_U(z, v^*) = t - 2 \ge 1$ ($v^* \neq z$). The stored first step $u \in N(z) \cap U$ starts a $z$--$v^*$ walk through $U$ of length at most $t - 2$; deleting $zu$ gives $D_U(u, v^*) \le t - 3$. Since $D_U(z, v^*) = t - 2$, that walk uses its full budget, giving $D_U(u, v^*) = t - 3$ and $D_L^a(u) \le t - 1$; the triangle inequality across $uz$ forces $D_L^a(u) = t - 1$. Crucially, this works both for $a = B_{f_L}(z, t - 2)$ and for $a < B_{f_L}(z, t - 2)$ (in later steps), as $f_L(v^*) \ge a$ still forbids a shorter walk to $v^*$. Iterating down to $t = 2$ (reaching $z_2 \in U$ with $f_L(z_2) \ge a$, then appending $x_L(z_2), r$) recovers a shortest cutoff-$a$ arm in $O(n)$ time (symmetrically for right arms).

\paragraph{Sound trigger.}
On each row $rs$, try all $q \in U$ and $d \ge 5$ with $2d + 1 \le n$. Put $a = B_{f_L}(q, d - 2)$, $b = B_{f_R}(q, d - 2)$; require $a, b$ finite and $D_L^a(q) = D_R^b(q) = d$. Let $u, v \in U$ be the stored first steps for $B_{f_L}(q, d - 2), B_{f_R}(q, d - 2)$, and require $u \neq v$, $uv \notin E(F)$, $uq, vq \in E(F)$, $D_L^a(u) = D_R^b(v) = d - 1$, and $D_R^b(u), D_L^a(v) \ge d$.

Assume correct tables (no coverage hypothesis). Backtracking gives shortest arms $P = (p_0 = r, \dots, p_{d-1} = u)$ (left, cutoff $a$) and $Q = (q_0 = s, \dots, q_{d-1} = v)$ (right, cutoff $b$); append $p_d = q_d = q$ to form $P^+, Q^+$. Both are induced length-$d$ paths ($r, s$ are anticomplete to $U$; any other chord shortens an arm to $q$). For $2 \le i \le d - 1$, $D_L^a(p_i) = i$ (else $D_L^a(u) < d - 1$) and $D_R^b(p_i) \ge i + 1$ (following $p_i, \dots, u$ in $U$ gives $D_R^b(p_i) + d - 1 - i \ge D_R^b(u) \ge d$); symmetrically $D_R^b(q_j) = j$ and $D_L^a(q_j) \ge j + 1$. Since $\{r, s\}, L, R, U$ are disjoint, any meeting $p_i = q_j$ needs $2 \le i, j \le d - 1$, forcing $i \ge j + 1$ and $j \ge i + 1$, impossible; thus $P, Q$ are disjoint and omit $q$.

For cross-edges, $p_0 = r$ is anticomplete to $\{q_1, \dots, q_{d-1}\} \subseteq R \cup U$, and $q_0 = s$ to $\{p_1, \dots, p_{d-1}\} \subseteq L \cup U$. On any edge $p_i q_j$ ($1 \le i, j \le d - 1$), if $j \ge 2$ then appending $p_i q_j$ to $p_0, \dots, p_i$ gives a cutoff-$a$ left arm to $q_j \in U$ of length $i + 1 \ge D_L^a(q_j) \ge j + 1$, so $i \ge j$; symmetrically $i \ge 2$ gives $j \ge i$. Together these force $i = j$ (ruling out $i = 1 < j$ and $j = 1 < i$). Taking the largest $k \in \{0, \dots, d - 2\}$ with $p_k q_k \in E(F)$ (allowing $p_0 q_0 = rs$; $k \le d - 2$ as $uv \notin E(F)$) yields the induced odd hole $p_k, \dots, p_{d-1}, q, q_{d-1}, \dots, q_k, p_k$ of length $2(d - k) + 1 \ge 5$.

\paragraph{Coverage and complexity.}
On the promised row $rs$, take the true $d \ge 5$ and opposite rim vertex $q \in U$ at distance $d$ from $r, s$. Rim arcs give $a \ge w(l)$ and $b \ge w(m)$ (finite), so all cutoff-$a, b$ arms are clean by degree separation, and isometry gives $D_L^a(q) = D_R^b(q) = d$. On the success event of \Cref{thm:weighted-balls}, backtracking gives clean length-$d$ arms $P^+, Q^+$ (penultimate $u, v$); two substitutions via~(2) yield a rim $C'' \in \mathcal{R}$ with $u, q, v$ consecutive, whose isometry satisfies all trigger conditions.

Setup and trigger checks take $O(n^2)$ per row ($O(n^4)$ total), and \Cref{thm:weighted-balls}(2) runs at exponent four. On the first trigger, expand $P^+, Q^+$ with strictly decreasing verified arm distance, truncate at the largest $k \le d - 2$ with $p_k q_k \in E(F)$, and verify in $O(n^2)$ time; abort without certificate on failure (impossible on the success event of \Cref{thm:weighted-balls}). Worst-case time and space remain exponent four on every input.
\end{proof}

%% file: tex/11-cuts-compact-adjacent.tex
\section{Priority Cuts, Two-Root Search, and Compact or Adjacent Profiles}\label{sec:cuts-compact-adj}

Under the standing assumptions of Stage~4 (\Cref{sec:rims-heavy}), neither $G$ nor $\overline{G}$ contains an odd hole of length at most nine, a jewel, or a great pyramid, and $F \in \{G,\overline{G}\}$ is the active graph. Every rim $C$ in $F$ has length $h=2d+1 \ge 11$, satisfies clean isometry and geodesic substitution preserving its major set $M$ (\Cref{thm:rim-isometry}), has only big majors (at least four contacts, by \Cref{lem:rim-contacts} and no height-$1$ great pyramids), and has no vertex complete to $M$ (\Cref{lem:common-major-test}).

In this section we reduce an unknown major set $M$ to two disjoint profiles $A$ and $B$ via priority cuts (\Cref{lem:priority-cuts}), build a batched two-root search engine at exponent four (\Cref{lem:grouped-roots,cor:plain-anchors}), and resolve compact profiles (\Cref{thm:compact-profile,cor:four-step}) and adjacent profiles (\Cref{thm:adjacent-profile,cor:adjacent-shift}). \Cref{sec:separated-completion} uses these seven results, together with the complement spanning-forest step of \Cref{subsec:adj-order}, to resolve separated profiles and complete Stage~4.

\subsection{Priority cuts and isolating two profiles}\label{subsec:priority-cuts}

Fix $F \in \{G,\overline{G}\}$ and one possible major set $M$ of at least one rim in $F$, before random sampling. Let $\mathcal{R}$ be the union of the vertex sets of \emph{all} rims in $F$ with major set $M$ (neither $M$ nor $\mathcal{R}$ is known). By \Cref{lem:common-major-test}, no vertex of $\mathcal{R}$ is complete to $M$, so $M \neq \varnothing$.

Call the anticomponents of $M$ its \emph{parents}. Distinct parents are complete to each other in $F$. For $J,T \subseteq V(F)$, let $Q(T)$ be the union of all anticomponents of $T$ meeting $J$, so $P = Q(M)$ is a union of parents. For a parent $E \subseteq M \setminus P$, write $A$ and $B$ on each rim with major set $M$ for the profiles of $P$ and $E$ (rim vertices complete to $P$ and $E$, respectively). For any $D \subseteq V(F)$, define $H_D = \{x \in V(F)\setminus D \colon D \not\subseteq N(x)\}$. When $D$ is a union of parents, $H_D$ is clean because every major outside $D$ is complete to $D$. Write $I(u,v) = N(u)\cap N(v)$. For vertices $u,v$ on a rim with major set $M$ at rim distance at least three, \Cref{thm:rim-isometry} gives $I(u,v) \subseteq M$. If also $u,v \in A$, then $P \subseteq I(u,v) \subseteq M$ and every parent outside $P$ is complete to $P$ and disjoint from $J$, so $Q(I(u,v)) = P$.

A uniform random permutation would isolate a disjoint pair $(A,B)$ at the step eliminating the last vertex of $\mathcal{R}$, but yields $\Theta(n)$ prefixes. Instead, \Cref{lem:priority-cuts} doubles the sampling rate $p$ every $k^4$ rounds to keep $p|D_z| \le 20/k^3$ for survivors $z$, avoiding collisions in the critical round using only polylogarithmically many cut pairs.

\begin{lemma}[Priority cuts]\label{lem:priority-cuts}
Fix $F \in \{G,\overline{G}\}$, a major set $M$ of at least one rim in $F$ with no vertex of $\mathcal{R}$ complete to $M$, and a constant $b \ge 0$. In $\tO_c(n)$ time and space we can generate $O_c(\log^6(n+2))$ known pairs $J \subset J' \subseteq V(F)$ such that, with prescribed confidence, some pair $(J,J')$ satisfies the following for $P = Q(M)$ and some parent $E \subseteq M \setminus P$:
\begin{enumerate}
  \item the profile $A$ is nonempty on at least one rim with major set $M$, and $A \cap B = \varnothing$ on \emph{every} rim with major set $M$;
  \item we have $|E \cap J'| = 1$;
  \item each of at most $b$ designated vertices complete to $P$ is complete to every parent of $M$ meeting $J'$ other than $E$.
\end{enumerate}
The designation rule may depend on $F,M,J,E$, and auxiliary data fixed independently of the cut sampling, but not on $J' \setminus (J\cup E)$. In particular, it may first pick a rim with major set $M$ and $A \neq \varnothing$ deterministically from the allowed data.
\end{lemma}
\begin{proof}
For each $z \in V(F)$, let $D_z$ be the union of all parents of $M$ to which $z$ is not complete. Call $z$ a \emph{survivor} of $J$ if $D_z \cap J = \varnothing$ (equivalently, $P \subseteq N(z)$).

Set $k = \lceil \log_2(n+2)\rceil \ge 2$, so $2^k \ge n+2$. One repetition starts at $J_0 = \varnothing$ and runs $(k+1)k^4 + k^5 = O(k^5)$ rounds: for $j=0,\dots,k$, execute $k^4$ rounds at rate $p_j = 2^{j-k}/k^4$ (independently adding each undrawn vertex with probability $p_j$), followed by $k^5$ final rounds at rate $p_k = 1/k^4$. Recording $(J,J')$ before and after each nonempty round takes $O(nk^5) = \tO(n)$ time and yields $O(k^5)$ pairs. We verify three events that each hold with probability $1-o(1)$, giving success probability at least $1/2$ for large $n$ (bounded $n$ uses exhaustive fallback per \Cref{sec:prelim}).

First, every vertex is drawn: in the final $k^5$ rounds at rate $1/k^4$, any vertex escapes with probability at most $(1-1/k^4)^{k^5} \le e^{-k}$, and a union bound over $V(F)$ gives at most $ne^{-k} \le n(n+2)^{-1/\ln 2} = o(1)$.

Second, at the start of every round of rate $p$, every survivor $z$ satisfies $p|D_z| \le 20/k^3$. For $j=0$, we have $p_0|D_z| \le (2^{-k}/k^4)n < 1/k^4 < 20/k^3$ deterministically. Before any later round of rate $p$, any survivor $z$ has survived at least $k^4$ earlier rounds at rate at least $p/2$. If $p|D_z| > 20/k^3$, this happens with probability at most $(1-p/2)^{k^4|D_z|} \le e^{-(p/2)k^4|D_z|} < e^{-10k}$. Summing over $n$ vertices and $O(k^5)$ rounds gives $O(nk^5 e^{-10k}) = o(1)$.

Third, fix a round $r$ of rate $p$ and condition on $J$ before round $r$, assuming $p|D_w| \le 20/k^3$ for all survivors $w$ of $J$. If no vertex of $\mathcal{R}$ survives $J$, set $\mathcal{B}_r = \varnothing$. Else pick a canonical survivor $z \in \mathcal{R}$ from $(F,M,J)$ (say, minimum index), so $D_z \neq \varnothing$ and $D_z \cap J = \varnothing$. For each $g \in D_z$, let $E_g \subseteq D_z$ be its parent, $W(J,E_g)$ the at most $b$ vertices complete to $P$ chosen by the designation rule for $(F,M,J,E_g)$ and the auxiliary data, and $z'(g) \in \mathcal{R}$ a canonical survivor of $J$ complete to $E_g$ if one exists. Put
\begin{equation*}
  U_g = D_z \cup \bigcup_{w \in W(J,E_g)} D_w \cup D_{z'(g)},
\end{equation*}
omitting $D_{z'(g)}$ if none exists. Since $z, z'(g)$, and every $w \in W(J,E_g)$ survive $J$, we have $U_g \cap J = \varnothing$ and $p|U_g| \le 20(b+2)/k^3$. Let $\mathcal{B}_r$ be the event that round $r$ draws some $g \in D_z$ and some $g' \in U_g \setminus \{g\}$. Since $D_z$ and each $U_g$ depend only on $J$, independence of round $r$ gives
\begin{equation*}
  \Pr[\mathcal{B}_r \mid J] \le (p|D_z|)\max_{g \in D_z}(p|U_g|) \le \frac{400(b+2)}{k^6} = O\bigl(k^{-6}\bigr).
\end{equation*}
Summing over $O(k^5)$ rounds bounds $\Pr[\bigcup_r \mathcal{B}_r]$ by $O(k^{-1}) = o(1)$.

When all three events hold, every vertex of $\mathcal{R}$ survives initially and none survives at the end (as $D_w \neq \varnothing$ on $\mathcal{R}$). Let $r^*$ be the round eliminating the last survivors in $\mathcal{R}$, with sets $J \subset J'$ before and after $r^*$. Then $(J,J')$ is recorded and $A \neq \varnothing$ on some rim. Because $z$ loses survival, round $r^*$ draws some $g \in D_z$. Set $E = E_g \subseteq D_z$ (outside $P$). Avoiding $\mathcal{B}_{r^*}$ means round $r^*$ draws nothing from $U_g \setminus \{g\}$. If some survivor of $J$ in $\mathcal{R}$ were complete to $E$, then $z'(g)$ existed with $D_{z'(g)} \subseteq U_g \setminus \{g\}$ and would still survive $J'$, contradiction, proving~(1). Since $E \subseteq D_z \subseteq U_g$ and $E \cap J = \varnothing$, we get $E \cap J' = \{g\}$, proving~(2). For each $w \in W(J,E)$, the inclusion $D_w \subseteq U_g$ yields $D_w \cap J' \subseteq \{g\} \subseteq E$, proving~(3). Repeating independently $O_c(\log(n+2))$ times achieves prescribed confidence with $O_c(\log^6(n+2))$ pairs in $\tO_c(n)$ time and space.
\end{proof}

\subsection{Batched search from two roots with optional terminals}\label{subsec:grouped-roots}

A \emph{group} fixes disjoint sets $H,T \subseteq V(F)$ ($t = |T|$) and a root $u \in V(F)\setminus(H\cup T)$, with at most $n$ \emph{rows}. Each row specifies $K \supseteq H\cup\{u\}$ and a second root $b \in W$ nonadjacent to $u$, where $W = H \cup (T\cap K)$ combines $H$ with the \emph{active terminals} $T\cap K$. Write $D_H(x,z)$ for the shortest path length between $x$ and $z$ through $H$ (internal vertices in $H$, arbitrary endpoints, with $0$ if $x=z$ and $+\infty$ if unreachable). In a row $(K,b)$, call a walk $v_0,\dots,v_r$ from $v_0=u$ \emph{admissible} if $v_1,v_2 \in K$ (when present) and $v_s \in W$ for $s \ge 3$, and let $D_u(z)$ be the minimum length of an admissible walk from $u$ to $z \in W$.

\begin{lemma}[Batched two-root search with optional terminals]\label{lem:grouped-roots}
Across $\tO(n^{5/3})$ groups with $\sum t = \tO(n^2)$, we can at exponent four:
\begin{enumerate}
  \item compute in every group all distances $D_H(x,z)$ whenever at least one of $x,z$ lies in $H\cup T$;
  \item compute in every row the restricted distance $D_u(b)$;
  \item run a certifying search succeeding whenever some row has $K$ clean and containing a rim through $u$ and $b$ whose vertices at rim distance at least three from $u$ lie in $W$.
\end{enumerate}
Distances are exact with prescribed confidence on arbitrary inputs ($0$ on the diagonal, $+\infty$ when unreachable). In particular, the group count bound holds whenever every group has $t \ge n^{1/3}$ and $\sum t = \tO(n^2)$. Polylogarithmically many batches are permitted.
\end{lemma}
\begin{proof}
Across all $\tO(n^{8/3})$ rows, compute $F_1 = N(u)\cap K$ locally ($O(n)$ per row), then compute $F_2 = N(F_1)\cap K$ and $N(F_2)\cap H$ (where $N(S) = \bigcup_{v\in S}N(v)$), keeping one witness in $F_1$ per vertex of $F_2$ and one in $F_2$ per vertex of $N(F_2)\cap H$. A bounded number of batched witnessed neighbor queries (\Cref{sec:shared}) across $\tO(n^{8/3})$ rows run at exponent
\begin{equation*}
  m(8/3) = \frac{8}{3} + 1 + \frac{1}{4\cdot(8/3)} = \frac{361}{96} < 4.
\end{equation*}

\paragraph{Part (1): $H$-interior distances.}
In each group, fix $O(n)$ source sets in $H$: singletons $\{h\}$ ($h\in H$), neighborhoods $N(x)\cap H$ ($x\notin H$), and the row sets $F_2\cap H$ and $N(F_2)\cap H$. With fresh independent randomness, run the delayed BFSs from the proof of \Cref{thm:weighted-balls} on the $\tO(n^{5/3})$ masks $H$ with $O(n)$ sources per mask to radius $n$ ($b=5/3$, $\alpha=1$), at exponent
\begin{equation*}
  1 + m(5/3) = 1 + \frac{5}{3} + 1 + \frac{1}{4\cdot(5/3)} = \frac{229}{60} < 4,
\end{equation*}
with $\tO(n^{11/3})$ local work and space. Singletons give $D_H(h,z)$ ($h,z\in H$), and $N(x)\cap H$ plus one step gives $D_H(x,h)$ ($x\notin H, h\in H$, taking $0$ on the diagonal). For each remaining pair $(a,z)$ with $a\in T$ and $z\notin H$, set $D_H(a,a)=0$, allow direct edge $az$, and scan $h\in N(z)\cap H$ for $\min(D_H(a,h)+1)$, costing $O(n^2t)$ per group and $O(n^2\sum t) = \tO(n^4)$ total.

\paragraph{Part (2): Row distances $D_b$ and $D_u$.}
In each row $(K,b)$, let $D_b(z)$ be the distance from $b$ to any $z\in V(F)$ through $W$ (external endpoint $z$ allowed). Run dense Dijkstra on $T\cap K$ with edge lengths $D_H(a,a')$ and initial distances $D_H(b,a)$ ($O(t^2)$ time), then set $D_b(z) = \min\bigl(D_H(b,z),\,\min_{a\in T\cap K}(D_b(a)+D_H(a,z))\bigr)$ for all $z\in V(F)$. All $D_H$ values come from Part~(1) since $b,a \in H\cup T$, and splitting walks at internal active terminals gives exactness.

For $D_u(z)$ on $W$, compute the base term $d_0(z) = \min(\{1 \colon z\in F_1\} \cup \{2 + \min_{y\in F_2} D_H(y,z)\})$. For $z\in T\cap K$, scan $y\in F_2$ directly in $O(nt)$ time via Part~(1). For $z\in H$, an $H$-path from $y\in F_2$ to $z$ stays in $H$ if $y\in F_2\cap H$ and otherwise steps into $N(F_2)\cap H$ first (stepping out of $F_2\cap H$ into $N(F_2)\cap H$ cannot decrease distance by the triangle inequality in $H$), so
\begin{equation*}
  2 + \min_{y\in F_2} D_H(y,z) = \min\bigl(2 + \dist_H(F_2\cap H, z),\; 3 + \dist_H(N(F_2)\cap H, z)\bigr),
\end{equation*}
read in $O(1)$ time from the source-set BFSs. Running dense Dijkstra on $T\cap K$ with edge lengths $D_H$ and initial values $d_0(a)$, then setting $D_u(z) = \min\bigl(d_0(z),\,\min_{a\in T\cap K}(D_u(a)+D_H(a,z))\bigr)$ on $W$, is exact: admissible walks of length at least two hit $F_2$ at step two and stay in $W$, while concatenating a $d_0$-walk with $H$-paths stays admissible (even when $d_0(a)=1$, since $H \subseteq W \subseteq K$). Local work is $O(t^2 + n(t+1)) = O(n(t+1))$ per row, summing to $O(n^2\sum t + n^{11/3}) = \tO(n^4)$.

\paragraph{Induced paths and flags.}
In each row, fix an attaining path to each reachable $z\in W$ from $b$ (predecessor $b$ if $D_b(z)=1$, else $w\in W\cap N(z)$ with $D_b(w)=D_b(z)-1$) and from $u$ (stored witnesses of $F_1,F_2,N(F_2)$ for $D_u(z)\in\{1,2,3\}$, or $w\in W\cap N(z)$ with $D_u(w)=D_u(z)-1$ for $D_u(z)\ge 4$). Along edges in $W$, both $D_b$ and $D_u$ vary by at most one (appending $W\subseteq K$ preserves admissibility), so splitting senders modulo three finds all predecessors across $\tO(n^{8/3})$ rows by batched witnessed neighbor queries at exponent $m(8/3)=361/96<4$. All selected paths are induced. For $D_b$, any shortcut stays in $W$. For $D_u$, removing a repetition or taking a chord shifts surviving vertices to equal or smaller indices, never moving a vertex of $K\setminus W$ to step three or later, contradicting minimality.

Let $\Pi$ be the selected $u$--$b$ path of length $\ell = D_u(b)$, skipping $\ell=+\infty$. Since $ub\notin E(F)$, we have $\ell\ge 2$. Recover $\mathrm{int}(\Pi)$ in $O(n)$ per row ($\tO(n^{11/3})$ total) and mark $N[\mathrm{int}(\Pi)]$ across all rows by one batched neighbor query at exponent $m(8/3)$. In $O(n)$ local time per row, propagate flags by increasing distance to mark every $c\in W$ whose selected paths from $b$ and $u$ avoid $N[\mathrm{int}(\Pi)]$ after the roots, testing $D_b=1$ and $D_u\le 3$ segments directly and propagating $(A_0=u, A_1, A_2)$ from $D_u=3$ onward.

\paragraph{Part (3): The closing trigger.}
For each $c\in W$ flagged from both $u$ and $b$ (finite distances), write the selected paths as $A_0=u,\dots,A_i=a,A_{i+1}=c$ and $B_0=b,\dots,B_j=c$. Trigger at $c$ if $i\ge 4$, $j\ge 1$, $\ell+i+j$ is even, and
\begin{equation*}
  D_b(a) \ge j+1 \qquad \text{and} \qquad D_b(A_s) \ge j-i+s+1 \quad \text{for } s\in\{0,1,2\}.
\end{equation*}
Here $+\infty$ satisfies any lower bound. Testing each $c$ takes $O(1)$ time ($O(n)$ per row, $\tO(n^{11/3})$ total), and we expand and check only the first trigger in $O(n^2)$ time.

\emph{Soundness.} Suppose $c$ triggers, and let $(s,k)$ ($0\le s\le i$, $0\le k\le j$) satisfy $A_s=B_k$ ($e=0$) or $A_sB_k\in E(F)$ ($e=1$). Switching from $A_0,\dots,A_s$ to $B_k,\dots,B_j=c$ is admissible (as $B_{k'}\in W\subseteq K$), giving $i+1 = D_u(c) \le s+e+j-k$, or $i-s \le j-k+e-1$. Conversely, if $s\ge 3$ then $A_s,\dots,a\in W$, so routing $B_0,\dots,B_k$ to $A_s,\dots,a$ gives $j+1 \le D_b(a) \le k+e+i-s$. If $s\le 2$, routing $B_0,\dots,B_k$ to external endpoint $A_s$ gives $j-i+s+1 \le D_b(A_s) \le k+e$. Either way $j-k \le i-s+e-1$. Summing gives $0\le 2e-2$, so $e=0$ is impossible and every cross edge $A_sB_k$ has $i-s=j-k$. The cross edge minimizing $s$ (available via $ac$) also minimizes $k$, so the induced prefixes $A_0,\dots,A_s$ and $B_0,\dots,B_k$ are disjoint with unique cross edge $A_sB_k$. By the flags, neither prefix after its root meets $N[\mathrm{int}(\Pi)]$, so joining them with $\Pi$ and $A_sB_k$ yields an induced cycle of odd length $\ell+s+k+1 = \ell+i+j+1-2(i-s)$. Length~$3$ would force $\ell=2$ and $s=k=0$, contradicting $ub\notin E(F)$. Thus the cycle is an odd hole of length at least five.

\emph{Completeness.} Suppose row $(K,b)$ has clean $K$ containing a rim $C$ of length $2d+1\ge 11$ through $u,b$ whose vertices at rim distance at least three from $u$ lie in $W$. Let $\ell_C = \dist_C(u,b)\in[2,d]$, and let $c$ be the vertex at rim distance $d$ from $u$ along the longer $u$--$b$ arc. The $u$--$b$ arc (length $\ell_C\le d$) and $u$--$c$ arc (length $d$, so $c\in W$ as $d\ge 5$) are admissible, and the $b$--$c$ arc (length $d+1-\ell_C\le d-1$) lies through $W$ since $b,c\in W$ and its internal vertices lie at distance at least $\ell_C+1\ge 3$ from $u$. By \Cref{thm:rim-isometry}, $\ell=\ell_C$, $i=d-1\ge 4$, $j=d+1-\ell\ge 1$, $\ell+i+j=2d$ is even, and substituting $\Pi$, the $u$--$c$ path, and the $b$--$c$ path successively gives a rim $C'$ with major set $M$, so both flags hold. Applying \Cref{thm:rim-isometry} to $C'$ yields $D_b(a) \ge \dist_{C'}(b,a) = j+1 \le d$, and for $s\in\{0,1,2\}$,
\begin{equation*}
  D_b(A_s) \ge \dist_{C'}(b,A_s) = \min(\ell+s,\; 2d+1-\ell-s) \ge 3-\ell+s = j-i+s+1,
\end{equation*}
using $\ell\ge 2$, $d\ge 5$, and $s\le 2$. Hence $c$ triggers.
\end{proof}

\begin{corollary}[Single-mask two-root search]\label{cor:plain-anchors}
Given $K\subseteq V(F)$ and nonadjacent $u,b\in K$, a deterministic $O(n^2)$-time certifying search succeeds whenever $K$ is clean and contains a rim through $u$ and $b$.
\end{corollary}
\begin{proof}
Set $W=K$, compute BFS trees in $F[K]$ from $u$ and $b$, mark $N[\mathrm{int}(\Pi)]$ and propagate flags by $O(n^2)$ scans, and run the trigger of \Cref{lem:grouped-roots} (verifying only the first triggered cycle in $O(n^2)$ time).
\end{proof}

\subsection{Compact profiles and the opposite-edge test}\label{subsec:opposite-edge}

We next handle compact profiles for a single known cut $J\subseteq V(F)$.

\begin{theorem}[Compact profiles]\label{thm:compact-profile}
For any cut $J\subseteq V(F)$, a deterministic certifying search in $\tO(n^4)$ time and space succeeds if, on some rim with major set $M$, some $u\in A$ lies within rim distance two of every vertex of $A$.
\end{theorem}

Throughout \Cref{subsec:opposite-edge,subsec:compact-scan,subsec:compact-proposals}, for fixed $K\subseteq V(F)$ and $L\in V(F)$, write $D_L(x)$ for the shortest path length between $x$ and $L$ through $K$ (internal vertices in $K$, arbitrary endpoints).

\paragraph{The opposite-edge test.}
Given $K\subseteq V(F)$ (not assumed clean), adjacent $L,R\in K$, $d\ge 5$, and an induced path from $y$ via $u$ to $z$ with sides of lengths $i,j\in\{2,3\}$ around $u$, set $I=d-i\ge 2$ and $J_0=d-j\ge 2$ (so $|I-J_0|\le 1$). Test in $O(1)$ time whether $D_L(y)=I$, $D_R(z)=J_0$, $D_R(y)\ge I+1$, $D_L(z)\ge J_0+1$, and $D_L(s)\ge I+1$, $D_R(s)\ge J_0+1$ for every internal vertex $s$ of the $y$--$z$ path.

When all tests hold, $F$ contains an odd hole of length at least five, expanded and verified in $O(n^2)$ time only on the first pass. Take attaining paths $p_0=y,\dots,p_I=L$ and $q_0=z,\dots,q_{J_0}=R$ through $K$, so $p_a,q_b\in K$ for $a,b\ge 1$. No internal $s$ of the central path coincides with or is adjacent to any $p_a$ ($a\ge 1$), else $D_L(s)\le 1+I-a\le I$. The same holds symmetrically for $q_b$ ($b\ge 1$). For any coincidence ($e=0$) or edge ($e=1$) between $p_a$ and $q_b$, we cannot have $a=b=0$ because the central path is induced of length $i+j\ge 4$. If $a,b>0$, tail switching through $K$ gives
\begin{equation*}
  I+1 \le D_R(y) \le a+e+J_0-b \qquad \text{and} \qquad J_0+1 \le D_L(z) \le b+e+I-a,
\end{equation*}
whose sum forces $e=1$ and $I-a=J_0-b$. If $a=0<b$, the first bound still holds ($q_b,\dots,q_{J_0}\in K$) and gives $b \le e+(J_0-I)-1 \le e$ (as $J_0-I\le 1$), forcing $e=1, b=1, J_0-I=1$, and again $I-a=J_0-b$. Reflecting handles $b=0<a$. Thus the paths are vertex-disjoint and every cross edge $p_aq_b$ satisfies $I-a=J_0-b$ ($i+a=j+b$). Choosing the cross edge minimizing $a$ (available via $LR$) also minimizes $b$ and closes with the central path into an induced odd hole of length $i+j+a+b+1 = 2(i+a)+1 \ge 5$.

Conversely, on a rim $C=(c_{-d},\dots,c_0=u,\dots,c_d)$ of length $2d+1\ge 11$ with $L=c_{-d}$, $R=c_d$, central path $c_{-i},\dots,c_j$ ($i,j\in\{2,3\}$), and both remaining tails in clean $K$, \Cref{thm:rim-isometry} gives all endpoint bounds, and every internal $c_r$ ($-i<r<j$) satisfies $\dist_C(c_r,c_{-d}) = \min(d+r,d+1-r) \ge d-i+1 = I+1$ (since $1-i \le r \le j-1 \le 2 \le i$) and symmetrically $\dist_C(c_r,c_d)\ge J_0+1$.

\paragraph{Fixed-arm opposite search.}
Given both arms out of $u$ ending at $w_-$ (left, depth $k\in\{1,2,3\}$) and $w_+$ (right, depth $k'\in\{1,2,3\}$) with distances and first steps through $K$ precomputed, try each $R\in K$, set $d=D_R(w_-)+k-1$ (skip $d<5$ or $+\infty$), and let $L$ be the first step from $R$ toward $w_-$ through $K$. Extend any depth-$1$ arm to depth two by one tail step ($w_-$ toward $L$, $w_+$ toward $R$), check in $O(1)$ time that the arms form an induced path, and run the opposite-edge test ($O(n)$ time). On a true rim with $R=c_d$, $w_-=c_{-k}$, $w_+=c_{k'}$, and clean $K$ containing the tails beyond $w_-,w_+$, the $R$--$w_-$ arc through $c_{-d}$ has length $d+1-k\in[3,d]$ and substitutes by \Cref{thm:rim-isometry} (placing $L$ at the new $c_{-d}$ while preserving both arms and the right tail). Any depth-$1$ arm then extends via its length-$(d-1)$ tail, so the test succeeds.

\subsection{A linear scan for both arms}\label{subsec:compact-scan}

Number a rim $C$ of length $2d+1\ge 11$ as $c_{-d},\dots,c_0=u,\dots,c_d$, and call $\{c_r \colon 3\le|r|\le d\}$ its \emph{far arc} relative to $u$. Given clean $K$ containing the far arc, $L=c_{-d}$, $R=c_d$, and a candidate $d\ge 5$, define
\begin{align*}
  X &= \{x\in N(u) \colon D_L(x)\ge d-1 \text{ and } D_R(x)\ge d-1\}, \\
  Y_- &= \{y\in V(F)\setminus N[u] \colon D_L(y)=d-2 \text{ and } D_R(y)\ge d-1\},
\end{align*}
and $Y_+$ by swapping $L$ and $R$.

\begin{lemma}[Clean neighbors and major contacts near the root]\label{lem:compact-screen}
If $K$ is clean and contains the far arc of $C$, and $L=c_{-d}$, $R=c_d$, then at the true $d$:
\begin{enumerate}
  \item the set $X$ consists of exactly the clean neighbors of $u$;
  \item we have $c_{-2}\in Y_-$ and $c_2\in Y_+$;
  \item every major in $Y_-\cup Y_+$ is adjacent to both $c_{-1}$ and $c_1$.
\end{enumerate}
\end{lemma}
\begin{proof}
For any clean $x\in N(u)$, prepending $ux$ to any path from $x$ to $L$ or $R$ through clean $K$ gives a clean path of length at least $d$ (\Cref{thm:rim-isometry}), so $x\in X$. Similarly, \Cref{thm:rim-isometry} and the far arc in $K$ give $c_{-2}\in Y_-$ and $c_2\in Y_+$.

Every major $\mu$ of $C$ touches the far arc: if all contacts lay in $\{c_{-2},\dots,c_2\}$ with extremes $r_-<r_+$, then $r_+-r_-\in\{3,4\}$. Span~$4$ gives a complementary rim arc of odd length $2d-3$ closing through $\mu$ to a $(2d-1)$-hole, contradicting that $C$ is a rim. Span~$3$ with at least four contacts forces four consecutive contacts, contradicting \Cref{lem:rim-contacts}(1). Thus $\mu$ has a contact $c_r$ ($3\le|r|\le d$), and far-arc routes yield $\min(D_L(\mu),D_R(\mu))\le 1+(d-|r|)\le d-2$ and $\max(D_L(\mu),D_R(\mu))\le d-1$, excluding $\mu$ from $X$ and proving~(1).

For a major $\mu\in Y_-$, far-arc routes rule out contacts at $r\le -4$ (else $D_L(\mu)\le d-3$) and $r\ge 3$ (else $D_R(\mu)\le d-2$). Hence all contacts lie in $\{-3,-2,-1,1,2\}$ with $c_{-3}$ present, and the rightmost contact $r_+$ lies in $\{1,2\}$ (since $\mu$ is a major avoiding $c_0$). Taking $r_+=1$ gives complementary gap $2d-3$ and a $(2d-1)$-hole, so $r_+=2$. If $\mu c_{-1}\notin E(F)$, having at least four contacts forces $\mu c_{-2},\mu c_1\in E(F)$, creating the $5$-hole $\mu,c_{-2},c_{-1},c_0,c_1,\mu$. Thus $\mu c_{-1}\in E(F)$. Then $\mu c_1\notin E(F)$ would create the $5$-hole $\mu,c_{-1},c_0,c_1,c_2,\mu$. Hence $\mu$ is adjacent to $c_{-1}$ and $c_1$. Reflecting proves the same for $Y_+$.
\end{proof}

Call $x\in X$ \emph{supported on the left} if $xy\in E(F)$ for some clean $y\in Y_-$. Then $u,x,y$ plus an attaining $y$--$L$ path through $K$ is a clean length-$d$ geodesic that substitutes by \Cref{thm:rim-isometry} while keeping the far arc in $K$. By \Cref{lem:compact-screen} on the substituted rim, every left-supported $x$ is adjacent to every major in $Y_-\cup Y_+$. Any left-supported $x_-$ and right-supported $x_+$ \emph{coexist} by successive substitution, placing $x_-,x_+$ as the neighbors of $u$ on a rim with major set $M$.

\paragraph{The linear scan.}
Given $(u,K,L,R)$ and an $O(1)$-time oracle giving $O(1)$ proposed common neighbors of $u$ and $y$ for each $y\in Y_-\cup Y_+$ (including at least one in $X$ at $y=c_{-2}$ or $c_2$ on the true trial whenever no direct choice exists), recover both arms for a candidate $d\ge 5$:
\begin{enumerate}
  \item \emph{Left first vertex $x_-\in X$.} If some $x\in X$ has $D_L(x)=d-1$, pick it. On the true trial, $ux$ plus its $x$--$L$ path substitutes as a length-$d$ geodesic (putting its step-$2$ vertex in $Y_-$), giving left support (this succeeds whenever $c_{-2}\in K$). Else scan $y\in Y_-$ holding a candidate $x_-\in X$ (initially empty): whenever $x_-$ is empty or $x_-y\notin E(F)$, replace $x_-$ by any proposal for $y$ in $X$ (if any). After $c_{-2}$, $x_-$ is left-supported. Thereafter majors in $Y_-$ are adjacent to $x_-$ and never trigger replacements, while clean $y\in Y_-$ preserve left support.
  \item \emph{Right first vertex $x_+\in X$.} Run the reflected scan on $R,Y_+$.
  \item \emph{Second vertices and test.} Pick $y_-\in Y_-$ adjacent to $x_-$ and nonadjacent to $x_+$, and symmetrically $y_+\in Y_+$. Coexistence supplies clean choices, while \Cref{lem:compact-screen} on the coexisting rim forces cleanliness since majors in $Y_-\cup Y_+$ are adjacent to both $x_-,x_+$. Substituting both geodesics makes $y_-,x_-,u,x_+,y_+$ an induced central path on a rim with far arc in $K$. Verify inducedness in $O(1)$ time and run the opposite-edge test of \Cref{subsec:opposite-edge}.
\end{enumerate}
Running this scan simultaneously for \emph{all} $d\in\{5,\dots,n\}$ takes $O(n)$ total time for fixed $(u,K,L,R)$ and $O(1)$-time proposals, since $Y_-(d)$, $Y_+(d)$, and the direct left and right candidates ($\{x\in X(d)\colon D_L(x)=d-1\}$, checked via $D_R(x)\ge D_L(x)$, and reflected) fall into pairwise disjoint distance buckets as $d$ varies.

\subsection{Supplying the proposals and proving \texorpdfstring{\Cref{thm:compact-profile}}{Theorem 11.4}}\label{subsec:compact-proposals}

\begin{proof}[Proof of \Cref{thm:compact-profile}]
Process one root $u\in V(F)$ at a time. For each $y\notin N[u]$, compute $Q_y=Q(I(u,y))$ and $f(y)=|Q_y|$ by BFS in $\overline{F}[I(u,y)]$ from $I(u,y)\cap J$, keeping $Q_y$ in discovery order (so every vertex in $Q_y\setminus J$ has a nonedge to an earlier entry). Put $f=+\infty$ on $N[u]$ and $K_t=\{v\colon f(v)\le t\}$. Run Floyd--Warshall admitting $V(F)\setminus N[u]$ in nondecreasing $f$-order, updating distances and first steps only on strict improvements and snapshotting after each $t$: $O(n^3)$ time and space per $u$, $O(n^4)$ total.

On the intended trial, let $C=(c_{-d},\dots,c_0=u,\dots,c_d)$ have all of $A$ within distance two of $u$, and put $p=|P|$. Since $P\subseteq N(u)$, every major $y\notin N[u]$ lies in $M\setminus P$, giving $P\subseteq Q_y$ and $f(y)\ge p$. Every clean $y$ at clean distance at least three from $u$ has $I(u,y)\subseteq M$ (\Cref{thm:rim-isometry}), so $Q_y\subseteq P$ with equality precisely when $P\subseteq N(y)$. Since the far arc avoids $A$, we have $a=\max_{3\le|r|\le d}f(c_r)<p$. Pick $w^*=c_{-\ell}$ ($3\le\ell\le d$) attaining $a$, reflecting $C$ if needed.

We precompute two $O(1)$-time proposals for each $y\notin N[u]$ (used when $f(y)>t$).

\paragraph{Proposal 1 (Opposite landmark, $t<f(y)\le p$).}
For the current $u$, every $y\notin N[u]$ with $f(y)\ge 1$, and every opposite landmark $L'\in V(F)$ ($R$ for $Y_-$, $L$ for $Y_+$), precompute $x\in I(u,y)$ maximizing $D_{L'}^{(K_{f(y)-1})}(x)$ (allowing $+\infty$), costing $O(n^3)$ per $u$ ($O(n^4)$ total). If $y\in\{c_{-2},c_2\}$ has $t<f(y)\le p$, then $t\le f(y)-1<p$, so $K_{f(y)-1}$ is clean and contains the far arc. The true first vertex on $y$'s side has distance at least $d$ to $L'$ (\Cref{thm:rim-isometry}), while every major touches the far arc and has distance at most $d-1$. Hence the maximizer is clean and lies in $X$ by \Cref{lem:compact-screen}.

\paragraph{Proposal 2 (Short list from the priority cut, $f(y)>p$).}
For the current $u$ and all $y,z\notin N[u]$, precompute the filtered list $Q_y\setminus Q_z$ preserving discovery order ($O(n^3)$ per $u$, $O(n^4)$ total). For each dyadic scale $\Delta\in\{1,2,4,\dots,2^{\lceil\log_2 n\rceil}\}$, each $t=\Delta(1+q)-1<n$ ($O(n/\Delta)$ values), and each $L\in K_t$, choose $z\in K_t$ minimizing $D_L(z)$ through $K_t$ subject to $f(z)\ge t+1-\Delta$ (skip if none). For every $y\notin N[u]$, maximize $D_L(x)$ through $K_t$ (allowing $+\infty$) over the first $\min(3\Delta,|Q_y\setminus Q_z|)$ entries of $Q_y\setminus Q_z$, used as Proposal~2 on \emph{both} $Y_-$ and $Y_+$. This costs $O(n\Delta)$ per $(u,\Delta,t,L)$, summing to $O(n^3)$ per $(u,\Delta)$ and $O(n^4\log n)=\tO(n^4)$ overall.

\paragraph{Trials and completeness.}
For each $u$, try every $w^*\notin N[u]$, $R\in V(F)$, and dyadic $\Delta\le n$. Put $t=\Delta(1+\lfloor f(w^*)/\Delta\rfloor)-1$ and $K=K_t$ (skip $t\ge n$, $R\notin K$, or $D_R(w^*)=+\infty$), take $L$ as the first step from $R$ toward $w^*$ through $K$, and run the linear scans of \Cref{subsec:compact-scan} for all $d$ using Proposals~1 and~2 ($O(n)$ per quadruple, $\tO(n^4)$ total).

At the true $u$, $w^*=c_{-\ell}$ attaining $a<p$, $R=c_d$, and unique dyadic $\Delta$ with $\Delta\le p-a<2\Delta$, write $a=q\Delta+r$ ($0\le r<\Delta$). Then
\begin{equation*}
  a \le t = (q+1)\Delta-1 = a+\Delta-1-r < p \qquad \text{and} \qquad t+1-\Delta = a-r \le a,
\end{equation*}
so $K=K_t$ is clean and contains the far arc. The arc $c_d,c_{-d},\dots,c_{-\ell}$ has length $d+1-\ell\le d-2<d$ inside $K$, so its attaining path substitutes by \Cref{thm:rim-isometry}, putting $L$ at the new $c_{-d}$ while keeping $c_{-2},c_{-1},u,c_1,c_2$ and the far arc in $K$.

Now check Proposal~2 at $y\in\{c_{-2},c_2\}$ with $f(y)>p$ when no direct choice succeeded. Since $w^*\in K_t$ has $f(w^*)=a\ge t+1-\Delta$ and $D_L(w^*)=d-\ell\le d-3$, the minimizer $z\in K_t$ satisfies $D_L(z)\le d-3$. Cleanliness of $K_t$ and $\dist_{F-M}(u,L)=d$ give clean distance at least $3$ from $u$ to $z$, so $Q_z\subseteq P$ and $|P\setminus Q_z| = p-f(z) \le p-(t+1-\Delta) = (p-a)+r < 3\Delta$. Since $|Q_y|>|P|$, let $v_0$ be the first vertex of $Q_y\setminus P$ in discovery order. As $Q_z\subseteq P$, the vertex $v_0$ survives in $Q_y\setminus Q_z$ preceded only by entries in $P\setminus Q_z$ ($<3\Delta$ entries), so Proposal~2 scans $v_0$. Because $v_0\in J$ or $v_0$ has a nonedge to an earlier vertex in $P$, $v_0$ cannot be a major outside $P$ and is therefore a clean vertex of $I(u,y)$, substituting for the first vertex on $y$'s side by \Cref{thm:rim-isometry}. Every major has $D_L\le d-1$. If $y=c_2$, then $v_0$ at $c_1$ has $D_L(v_0)\ge d$. If $y=c_{-2}$, then $v_0$ at $c_{-1}$ has $D_L(v_0)\ge d-1$, and equality would already have supplied a direct left choice, so whenever Proposal~2 is needed $D_L(v_0)\ge d$. In both cases the maximizer has $D_L\ge d$, is clean, and belongs to $X$ (\Cref{lem:compact-screen}), so the scan succeeds.
\end{proof}

\begin{corollary}[Other prefix orders]\label{cor:other-prefix}
Suppose each root $u\in V(F)$ has a total preorder on $V(F)\setminus N[u]$. Suppose on some rim $C$ with $u=c_0$, letting $w^*$ be maximum among the far arc and some designated subset of $\{c_{-2},c_2\}$, the tie-inclusive prefix $K$ through $w^*$ is clean, and given $(u,w^*)$ we can build in $O(n^2)$ time a table proposing $O(1)$ common neighbors of $u,y$ per $y\notin N[u]$ so that each vertex in $\{c_{-2},c_2\}\setminus K$ receives a clean proposal. Then a deterministic certifying search succeeds in $O(n^4)$ time and space.
\end{corollary}
\begin{proof}
Build Floyd--Warshall tables for all tie-inclusive prefixes per root $u$ in $O(n^3)$ time ($O(n^4)$ total). For each $(u,w^*)$ ($w^*\notin N[u]$), build the proposal table in $O(n^2)$ time ($O(n^4)$ total). For each $R\in K$, take $L$ as the first step from $R$ toward $w^*$ through $K$ and run the linear scans of \Cref{subsec:compact-scan} for all $d$ in $O(n)$ time. On the true trial, reflecting so $w^*=c_{-\ell}$ ($2\le\ell\le d$), the arc $c_d,c_{-d},\dots,c_{-\ell}$ has length $d+1-\ell\le d-1<d$ (even for $\ell=2$) with internal vertices in the far arc $\subseteq K$, substituting by \Cref{thm:rim-isometry} to place $L$ at the new $c_{-d}$ while keeping $c_{-2},c_{-1},u,c_1,c_2$. Second vertices in $K$ use the direct choice and those outside $K$ get a clean proposal in $X$ (\Cref{lem:compact-screen}), succeeding in $O(n^4)$ time.
\end{proof}

\begin{corollary}[Four-edge intervals]\label{cor:four-step}
For any cut $J\subseteq V(F)$, a deterministic certifying search in $\tO(n^4)$ time and space succeeds if, on some rim $C$ with major set $M$, the profile $A$ is nonempty and lies in four consecutive edges of $C$. In particular, if $B$ is normal on $C$ at rim distance at least two from $A$, then $\diam_C(A)\le 4$ suffices.
\end{corollary}
\begin{proof}
Let $A\neq\varnothing$ lie in $v_0,v_1,v_2,v_3,v_4$ on $C$, and run \Cref{thm:compact-profile} first so no vertex of $A$ lies within distance two of all of $A$.

If $|A|=2$, say $A=\{u,w\}$, then $\dist_C(u,w)\ge 3$. Trying every nonadjacent $(u,w)$, forming $P'=Q(I(u,w))$ and $H_{P'}$ in $O(n^2)$ time, and running \Cref{cor:plain-anchors} on $H_{P'}\cup\{u,w\}$ takes $O(n^4)$ total time and succeeds on the true pair ($P'=P$, $C\subseteq H_P\cup\{u,w\}$).

If $|A|\ge 3$, avoiding a center within distance two forces $v_0,v_4\in A$, $v_2\notin A$, and one of $v_1,v_3$ in $A$. Reflecting so $v_1\in A$ and setting $u=c_0=v_1$ gives $c_{-1},u,w=c_3\in A$, $c_1,c_{-2}\notin A$, and every far-arc vertex besides $w$ outside $A$. Precompute $Q_y,f(y)$ and the Floyd--Warshall prefix tables $K_t$ as in \Cref{thm:compact-profile} ($O(n^4)$). For each nonadjacent pair $(u,w)$, set $P'=Q_w$ and $p'=f(w)$ (skipping $p'=0$), insert $w$ into $K_{p'-1}$ by one Floyd--Warshall pivot update ($O(n^2)$) to get $K=K_{p'-1}\cup\{w\}$, form $H^*=H_{P'}\cup(J\setminus P')$, and propose one vertex of $I(u,y)\cap H^*$ per $y\notin N[u]$ ($O(n^2)$ per pair). Then try every $L\in K$, set $R$ to the first step from $L$ toward $w$ through $K$, and run the linear scans of \Cref{subsec:compact-scan} for all $d$ ($O(n)$ per triple, $O(n^4)$ total). On $(u,w=c_3)$, we have $p\ge 1$ (since $A\neq V(C)$) and recover $P'=P$, clean $K=K_{p-1}\cup\{w\}$ containing the far arc, and clean $H^*=H_P\cup(J\setminus P)$. At $L=c_{-d}$, the arc $c_{-d},c_d,\dots,c_3$ (length $d-2<d$) substitutes to put $R$ at $c_d$. On the right, $c_1\in I(u,c_2)\cap H_P\subseteq H^*$. On the left, if $c_{-2}\notin K$ then $f(c_{-2})\ge p$ while $c_{-2}\notin A$ forbids $P\subseteq Q_{c_{-2}}$, so the first vertex of $Q_{c_{-2}}\setminus P$ in discovery order lies in $(J\setminus P)\cup H_P=H^*$. Both second vertices outside $K$ get clean proposals in $X$, so the scan succeeds.

Finally, because $C$ has odd length and gaps of normal $B$ have length one or even length, $B$ contains a rim edge $e_B$. The claim is immediate if $|A|=1$. If $|A|\ge 2$, then $\dist_C(A,B)\ge 2$ puts $e_B$ inside a gap of $A$ of length at least five, whose complementary arc contains $A$ and has length at most four by $\diam_C(A)\le 4$.
\end{proof}

\subsection{Adjacent profiles}\label{subsec:adj-order}

We now resolve adjacent profiles, without requiring any extremality on $|A|$.

\begin{theorem}[Adjacent profiles]\label{thm:adjacent-profile}
Under the standing assumptions of Stage~4, let $C$ be a rim of length $h=2d+1\ge 11$ with major set $M$ in $F\in\{G,\overline{G}\}$, let $J\subseteq J'\subseteq V(F)$ be known sets, $P=Q(M)$, and $E$ a parent of $M$ outside $P$ with $|E\cap J'|=1$. Assume that:
\begin{enumerate}
  \item we have $A\cap B=\varnothing$ on every rim with major set $M$;
  \item on $C$, the profile $B$ is normal, every major of $M$ touches $B$, and in cyclic coordinates $C=(c_{-d},\dots,c_0,\dots,c_d)$ we have $u=c_0\in A$ and $v=c_1\in B$;
  \item each of a bounded number of designated clean vertices complete to $P$ (chosen in the proof using only $F,M,J,E,C$, never $J'\setminus(J\cup E)$) is complete to every parent of $M$ meeting $J'$ other than $E$.
\end{enumerate}
Then there is a randomized certifying search at exponent four covering this case.
\end{theorem}

Throughout the proof (\Cref{subsec:adj-order,subsec:adj-anchored,subsec:adj-near}), put $p=|P|$, $e=|E|$, $H=H_P$, and $H^*=H\cup(J\setminus P)$. Both are clean on the true trial, and in trials we apply the same formulas $H_D, H_D\cup(J\setminus D)$ to candidate sets $D$. Label the central vertices $Z=c_{-3}$, $Y=c_{-2}$, $X=c_{-1}$, $u=c_0$, $v=c_1$, $w=c_2$, $m=c_3$, calling $u,v,w,m,\dots,c_d$ the \emph{positive side} and $u,X,Y,Z,\dots,c_{-d}$ the \emph{negative side}.

\paragraph{Classes and two first-step sets.}
Run \Cref{thm:compact-profile} upfront for $J$. Compute $Q_z=Q(I(u,z))$ and $f(z)=|Q_z|$ for all $u$ and $z\notin N[u]$, and group $V(F)\setminus N[u]$ into nonempty classes $C(u,D)=\{z\notin N[u]\colon Q_z=D\}$ by radix sorting characteristic vectors ($O(n^3)$ total). Since $\sum_{u,D}|C(u,D)|\le n^2$, there are at most $n^2$ nonempty pairs $(u,D)$. In a trial indexed by $C(u,D)$, write $P$ for $D$ and $p=|P|$. At every root $u\in A$ used below (even after changing roots or substituting an arc), $C(u,P)=\varnothing$ would imply all of $A$ lies within distance two of $u$, already handled by \Cref{thm:compact-profile}. Thus we may assume $C(u,P)\neq\varnothing$.

For each nonempty class $(u,P)$, define $W=N(N(u)\cap H)$, $W^*=N(N(u)\cap H^*)$, and $S=\{s\in W\colon P\subseteq N(s)\}$, storing one witness in $N(u)\cap H$ (respectively $N(u)\cap H^*$) per vertex of $W$ (respectively $W^*$). On the true trial, $v\in B\setminus A\subseteq N(u)\cap H$ gives $E\subseteq S$, and every clean vertex of $S$ lies within clean distance two of $u$. Moreover, for any $z$ (clean or major):
\begin{equation}\label{eq:adj-support}
  \text{if } z\notin N[u], \quad f(z)\ge p, \quad \text{and} \quad Q_z\neq P, \qquad \text{then } z\in W^*.
\end{equation}
Indeed, if $z\notin W^*$ then $I(u,z)\cap H^*=\varnothing$, so every vertex of $I(u,z)\setminus P$ (clean or major, since $P=Q(M)$) avoids $J$ and is complete to $P$. Hence no edge of $\overline{F}[I(u,z)]$ crosses between $P$ and $I(u,z)\setminus P$, forcing $Q_z\subseteq P$ and then $Q_z=P$ by $f(z)\ge p$, contradiction.

\paragraph{A third coordinate and the prefix $K$.}
For class $(u,P)$ and $b\in V(F)$, set $T_b=S\cap N(b)$. Call an anticomponent of $T_b$ \emph{qualifying} if it contains both a vertex of $J'$ and a nonneighbor of $u$ (possibly the same vertex). Let $g(b)$ be the size of the unique qualifying anticomponent of $T_b$ if there is one, $0$ if none, and $+\infty$ if at least two. Fix a total order on subsets of $V(F)$, assign each $z\notin N[u]$ the lexicographic key $(f(z),Q_z,g(z))$ (with $g(z)$ in $(u,Q_z)$), and assign $N[u]$ the key $(+\infty,+\infty,+\infty)$. On the true trial, put $K=\{z\colon(f(z),Q_z,g(z))<(p,P,e)\}$ and \emph{designate $u$} for the priority-cut condition.

On the true trial, $K$ has three properties. First, \emph{$K$ is clean}: any major $\mu\notin N[u]$ lies in $M\setminus P$, so $Q_\mu\supseteq P$ and $f(\mu)\ge p$. If $Q_\mu=P$, then $\mu\notin E$ (else $v\in I(u,\mu)\setminus A$ has a nonedge to $P$ and enters $Q_\mu$, contradiction), so $\mu\in M\setminus E$ is complete to $E\subseteq S$, giving $E\subseteq T_\mu$. Because $E$ is anticonnected, meets $J'$, and contains a nonneighbor of $u$ ($A\cap B=\varnothing$), it lies in a qualifying anticomponent of size at least $e$, so $g(\mu)\ge e$ and $\mu\notin K$. Second, any clean $z$ at clean distance at least three from $u$ has $I(u,z)\subseteq M$ (\Cref{thm:rim-isometry}), so $Q_z\subseteq P$ (with equality precisely when $P\subseteq N(z)$). Whenever $T_z\subseteq M$, every anticomponent lies in one parent, and by the designation at $u$ every parent meeting $J'$ other than $E$ is complete to $u$. Hence every qualifying anticomponent lies in $E$ and is unique by $|E\cap J'|=1$, giving $g(z)\le e$ (with equality precisely when $E\subseteq N(z)$). Third, every far rim vertex from depth four onward lies in $K$:
\begin{equation}\label{eq:adj-tail}
  c_r\in K \qquad \text{for all } 4\le|r|\le d.
\end{equation}
Indeed, clean distance at least four excludes clean vertices from $T_{c_r}$. If $c_r\notin A$ then $f(c_r)<p$, while if $c_r\in A$ then $Q_{c_r}=P$ and $c_r\notin B$ gives $g(c_r)<e$.

Call $y\in\{Y,w\}$ a \emph{tie} if $Q_y=P$. Then $y$ and the first vertex $x$ on $y$'s side both lie in $A$ (any nonedge from $x\in I(u,y)$ to $P$ would put $x\in Q_y$, contradicting $Q_y=P$). Since $v\in B\setminus A$, only $Y$ can be a tie. Call $z\in\{Z,m\}$ an \emph{overrun} if $z\notin K$. Since $\dist_C(u,z)=3$ gives $Q_z\subseteq P$, exclusion from $K$ forces $Q_z=P$ ($z\in C(u,P)\cap A$) and $g(z)\ge e$. Since $z\notin B$, $T_z$ must contain a clean vertex $s\in S$ (else $g(z)<e$) with neighbor $a\in N(u)\cap H$. By \Cref{thm:rim-isometry}, this yields a clean geodesic:
\begin{equation}\label{eq:overpath}
  u,a,s,z \qquad \text{with } a\in N(u)\cap H \text{ and } s\in S.
\end{equation}

\paragraph{Complement spanning forests and prefix tables.}
Computing all classes and $H,H^*,W,W^*,S$ with witnesses takes $O(n^2)$ per class ($O(n^4)$ total). To find the anticomponents of $T_b=S\cap N(b)$ across all $O(n^2)$ classes $(u,P)$ and all $b\in V(F)$, run the Bor{\r{u}}vka sketching procedure of \Cref{lem:triple-forests} in $\overline{F}$. In each of $O(\log(n+2))$ rounds (with $O_c(\log(n+2))$ dyadic trials), for each class $(u,P)$ (mask $S$), vertex $b$, and receiver $i\in T_b$, evaluate the $\F_2$ parity sum
\begin{equation*}
  \sum_{j\in V(F)} \ind{S}(j)\cdot A_F(b,j)\cdot \overline{A}_{\mathrm{samp}}(i,j),
\end{equation*}
where $A_F(b,j)$ tests $bj\in E(F)$ and $\overline{A}_{\mathrm{samp}}(i,j)$ tests a sampled edge $ij\in E(\overline{F})$ with bit restriction. Indexing rows by $(u,P)$, inner index by $j$, and columns by $(b,i)$ gives matrix shape $O(n^2)\times n$ by $n\times n^2$, running at exponent $\Psi(2,1,2)=4$. Aggregating parities and scanning the resulting complement spanning forests takes $\tO(n^4)$ local time and yields all anticomponents of $T_b$ and $g(b)$.

For each $u$, order $V(F)\setminus N[u]$ by $(f(z),Q_z,g(z))$ and compute Floyd--Warshall external-endpoint distance and first-step tables for all prefixes in $O(n^3)$ per $u$ ($O(n^4)$ total). A nonempty class $C(u,P)$ of size $k$ defines at most $k+1\le 2k$ relevant prefixes $K=\{z\colon(f(z),Q_z,g(z))<(p,P,\tau)\}$, so at most $2n^2=O(n^2)$ relevant triples $(u,P,K)$ exist. Below, $D_x(z)$ denotes external-endpoint distance through the current prefix, skipping infinite required lengths.

\paragraph{Recovering a parent and short arms.}
Catalogue all anticomponents of $I(i,j)$ over all pairs $i,j\in V(F)$ by complement-BFS ($O(n^4)$ total). The sum of sizes across the catalogue (even with repetitions) is at most $n^3$. Compute $H_D$ in $O(n|D|)$ per entry ($O(n^4)$ total) and match sets by radix sorting characteristic vectors ($O(n^4)$ total). For each nonempty $(u,P)$ and $b\in H$, \emph{retain} $(u,P,b)$ if $T_b$ has a unique qualifying anticomponent $D_b$ in the catalogue (retrieving $H_{D_b}$). On the true trial, if $b\in B$ lies at rim distance at least four from $u$, then $b\in H$, $T_b\subseteq M$ (a clean vertex in $T_b$ would give clean distance at most three to $u$), and $E\subseteq T_b$, so $D_b=E$ by the designation at $u$. Also $\dist_C(v,b)\ge 3$ gives $I(v,b)\subseteq M$ (\Cref{thm:rim-isometry}), so $E$ is an anticomponent of $I(v,b)$ and matches the catalogue. The same holds at $b=Z\in B$ when $T_Z\subseteq M$, since $\dist_C(v,Z)=4\ge 3$.

For every retained $(u,P,b)$, set $U_b=H\cup H_{D_b}$ and build short arms from $u$ (at most one per endpoint and type):
\begin{enumerate}
  \item \emph{Type~1 (depth~1):} $u,x$ for $x\in N(u)\cap U_b$;
  \item \emph{Type~2 (depth~2):} $u,a,y$ for $y\in W^*\cap U_b$ via its witness $a\in N(u)\cap H^*$, and $u,x,y$ for $y\in C(u,P)\cap U_b$ via any $x\in I(u,y)\cap U_b$;
  \item \emph{Type~3 (depth~3):} $u,a,s,z$ for $z\in C(u,P)\cap U_b$ having $s\in W\cap U_b$, via $s$ and its witness $a\in N(u)\cap H$.
\end{enumerate}
This costs $O(n(|C(u,P)|+1))$ per retained record, summing to $O(n^2\sum|C(u,P)|)=O(n^4)$ (independent of $K$). On a true record ($D_b=E$), $U_b=H_P\cup H_E$ is clean and covers every rim with major set $M$ (by $A\cap B=\varnothing$), so every arm is clean and any arm to $c_{\pm k}$ ($k\in\{1,2,3\}$) substitutes by \Cref{thm:rim-isometry}. Each side of $C$ has a listed arm to some $c_{\pm k}$ whose remaining tail lies in $K$. If $z\in\{Z,m\}$ is an overrun, substituting \eqref{eq:overpath} puts $s\in S\subseteq W$ on a rim with major set $M$, so $s\in U_b$ and $z$ gets a Type~3 arm with tail in $K$ by \eqref{eq:adj-tail}. Otherwise $z\in K$. If $y\in K$, Type~1 covers the first vertex. If $y\notin K$, either $Q_y\neq P$ ($f(y)\ge p$ gives $y\in W^*\cap U_b$ by \eqref{eq:adj-support}, Type~2 via $H^*$) or $Q_y=P$ ($y\in C(u,P)\cap U_b$ with its true first neighbor in $I(u,y)\cap U_b$, Type~2 via $U_b$).

\subsection{When \texorpdfstring{$B$}{B} has a vertex at distance at least four from \texorpdfstring{$u$}{u}}\label{subsec:adj-anchored}

Assume $B$ contains a vertex $b_0$ at rim distance at least four from $u$. This subsection uses neither normality of $B$ nor major contact coverage by $B$, and uses designation only at $u$.

\paragraph{Case 1: No second or third vertex of $C$ lies in $C(u,P)\setminus K$.}
Apply \Cref{cor:other-prefix} to the preorder $(f(z),Q_z,g(z))$ on $V(F)\setminus N[u]$, with $w^*$ maximum among the far arc and $\{Y,w\}\cap K$. Third vertices have $Q_z\subseteq P$, so $z\notin C(u,P)\setminus K$ forces $z\in K$. Together with \eqref{eq:adj-tail}, the entire far arc lies in $K$. Thus $w^*\in K$ and the tie-inclusive prefix $K_{\le w^*}\subseteq K$ is clean. Unless \Cref{thm:compact-profile} already succeeded, some far-arc vertex lies in $A$ with $(f,Q)=(p,P)$, forcing $Q_{w^*}=P$. Given $(u,w^*)$, recover $P=Q_{w^*}$ and read $W^*$ in $O(n)$ time, proposing each $y\in W^*$'s stored witness in $N(u)\cap H^*$. Every $y\in\{Y,w\}\setminus K_{\le w^*}$ lies outside $K$ and hence outside $C(u,P)$, so $f(y)\ge p$ and $Q_y\neq P$. By \eqref{eq:adj-support}, $y\in W^*$ has a clean witness in $H^*$, so \Cref{cor:other-prefix} succeeds in $O(n^4)$ time.

\paragraph{Case 2: Some second or third vertex of $C$ lies in $C(u,P)\setminus K$.}
Try all $O(n^2)$ relevant triples $(u,P,K)$ and all $R\in K$ ($O(n^3)$ quadruples). In the analysis, take $R\in\{c_d,c_{-d}\}$ on $b_0$'s side, calling that the \emph{right side} and the opposite the \emph{left side}.

For $5\le r\le n$, let $b(r)$ be a retained $(u,P,b)$ with $b\in H$ and $D_R(b)\le r-4$ maximizing $|D_b|$ (if any). Call $r$ \emph{eligible} if $b(r)$ exists and some $y\in C(u,P)\setminus K$ satisfies $r-3\le D_R(y)\le r-1$ and $y\in H_{D_{b(r)}}$. Computing all eligible $r$ takes $O(n)$ per quadruple by bucketing retained $b$ by $D_R(b)$ for the running maximizer $b(r)$ and inspecting $r\in\{D_R(y)+1,D_R(y)+2,D_R(y)+3\}$ per $y\in C(u,P)\setminus K$.

On the true quadruple, the smallest eligible integer $r_{\min}$ satisfies $d-2\le r_{\min}\le d$ and $D_{b(d)}=E$. First, for $r\le d$, any $b\in H$ with $D_R(b)\le r-4\le d-4$ has clean distance at least $4$ from $u$ (triangle inequality and \Cref{thm:rim-isometry}), so $T_b\subseteq M$ and $D_b\subseteq E$ by designation at $u$. Second, at $r=d$, the tail from $b_0$ to $R$ lies in $K$ by \eqref{eq:adj-tail}, giving $D_R(b_0)\le d-4$ and retained $(u,P,b_0)$ with $D_{b_0}=E$, so maximizing $|D_b|$ forces $D_{b(d)}=E$. Choosing a rim vertex $y\in C(u,P)\setminus K$ (a third vertex if one exists, else a second vertex whose third neighbor lies in $K$) gives $y\in A\subseteq H_E=H_{D_{b(d)}}$ and $d-3\le D_R(y)\le d-1$ (upper bound via its arc in $K$ away from $u$ to $R$, lower bound by \Cref{thm:rim-isometry}), so $d$ is eligible. Third, if $r\le d$ is eligible via $y\in(C(u,P)\setminus K)\cap H_{D_{b(r)}}$, then $y$ is clean (majors in $C(u,P)$ lie outside $E$ and are complete to $E\supseteq D_{b(r)}$) and not complete to $E$. Clean distance at least $4$ from $u$ would yield $T_y\subseteq M$ and $g(y)<e$, contradicting $y\notin K$. Thus $y$ has clean distance at most $3$ from $u$, giving $D_R(y)\ge d-3$ and $r\ge d-2$.

Consequently, $d\in\{r_{\min},r_{\min}+1,r_{\min}+2\}$ with $D_{b(d)}=E$. For each $d'\in\{r_{\min},r_{\min}+1,r_{\min}+2\}$ and $b=b(d')$, scan the short arms of $(u,P,b)$: fix one arm of depth $i\in\{1,2,3\}$ and endpoint $z$ with $i+D_R(z)=d'$ (skip $d'$ if none), then for every arm of depth $j\in\{1,2,3\}$ and endpoint $y$ with $j+D_R(y)=d'+1$, take $L$ as the first step from $R$ toward $y$ through $K$, extend depth-$1$ arms to depth two along their tails ($z$ toward $R$, $y$ toward $L$), check inducedness in $O(1)$ time, and run the opposite-edge test of \Cref{subsec:opposite-edge}. At $d'=d$ ($D_b=E$), the right side supplies an arm with $i+D_R(z)=d$, and \emph{any} such listed arm plus its $z$--$R$ path is a clean length-$d$ geodesic substituting for the right arc without affecting the left side. The left side supplies a listed arm to $y$ whose tail through $c_{\mp d}$ to $R$ lies in $K$ of length $d+1-j\le d$, so $j+D_R(y)=d+1$. Substituting that arm, the $R$--$y$ path (placing $L$ at the new opposite landmark), and any length-$(d-1)$ tail satisfies the opposite-edge test. Cost is $O(n)$ per quadruple, $O(n^4)$ total.

\subsection{When \texorpdfstring{$B$}{B} lies within three steps of \texorpdfstring{$u$}{u}}\label{subsec:adj-near}

Assume $B\subseteq\{c_{-3},\dots,c_3\}$ with extreme indices $r_-\le r_+$, where $1\in B$ and $0\notin B$. The complementary gap outside $[r_-,r_+]$ has length $(2d+1)-(r_+-r_-)\ge 5>1$, so normality of $B$ makes it even and forces $r_+-r_-$ to be odd.

\paragraph{Subcase 1: $B$ contains a third vertex ($r_-=-3$ or $r_+=3$).}
We first arrange $Z,v,w\in B$ while keeping $u\in A$ and $v\in B$. If $r_-=-3$, odd $r_++3$ forces $r_+=2$. If $r_+=3$, odd $3-r_-$ and $0\notin B$ force $r_-=-2$, then $Y,v\in B$ and $u\notin B$ force $X\in B$ (else the gap from $-2$ to $1$ has odd length $3$, violating normality), and reflecting around $u$ maps $(X,Y,m)\mapsto(v,w,Z)$.

If $T_Z$ contains a clean vertex, pick one canonically as $s\in T_Z$ (minimum index) with neighbor $a\in N(u)\cap H$. Replacing $u,X,Y,Z$ by the clean geodesic $u,a,s,Z$ via \Cref{thm:rim-isometry} gives a rim $C'$ with major set $M$ on which $s\in S$ is complete to $P$, adjacent to $Z\in B$, and at rim distance four from $w\in B$ (via $s,a,u,v,w$). Running \Cref{subsec:adj-anchored} from root $s$ (needing neither normality nor major coverage on $C'$) succeeds. Because $S,C$, the reflection, and $s$ use only $F,M,J,E$, we may \emph{designate $s$} in \Cref{lem:priority-cuts}.

Otherwise $T_Z\subseteq M$, so $(u,P,b=Z)$ is retained with $D_b=E$ (\Cref{subsec:adj-order}), and $|D_b|$ determines $K=\{z\colon(f(z),Q_z,g(z))<(p,P,|D_b|)\}$. For every retained $(u,P,b)$ with its determined $K$, scan its Type~1 and Type~2 arms to fix one $3$-step walk from $u$ to $b$ (an arm of depth $k\in\{1,2\}$ to $q$ plus an attaining path of length $3-k$ to $b$ through $K$, skipping if none exists). On $b=Z$, since $Z\in B\setminus A$ lies in $K$, either $Y\in K$ (Type~1 to $X$ with $D_Z(X)=2$) or $Y\notin K$ (Type~2 to $Y$ with $D_Z(Y)=1$), and every such clean length-$3$ walk substitutes. Now handle $m=c_3$:
\begin{enumerate}
  \item If $m\notin K$ (overrun), $m$ has a Type~3 arm of $(u,P,b)$ (at most $|C(u,P)|$ choices). Pair each Type~3 arm with the fixed $3$-step negative arm and run the fixed-arm opposite search of \Cref{subsec:opposite-edge}, taking $O(n|C(u,P)|)$ per record and $O(n^2\sum|C(u,P)|)=O(n^4)$ total.
  \item If $m\in K$, the positive tail from depth three lies in $K$ and $w\in W\cap H$. Precompute once per relevant triple $(u,P,K)$ ($O(n^2)$ triples) and $R\in K$ a minimizer $y^*(R)\in W\cap H$ of $D_R$ through $K$ with its $2$-step arm via $N(u)\cap H$ ($O(n^2)$ per triple, $O(n^4)$ total). For each retained $(u,P,b)$ (with its determined $K$ and fixed $3$-step arm) and each $R\in K$, set $d'=D_R(b)+2$, let $L$ be the first step from $R$ toward $b$ through $K$, look up $y^*(R)$'s $2$-step arm, check inducedness in $O(1)$ time, and run the opposite-edge test ($O(n)$ per record, $O(n^4)$ total). At $b=Z$ and $R=c_d$, the $R$--$Z$ arc through $c_{-d}$ (length $d-2$) substitutes to place $L$ at $c_{-d}$. Since $w\in W\cap H$ has $D_R(w)=d-2$ while every clean vertex of $W\cap H$ lies within distance $2$ of $u$ and hence has $D_R\ge d-2$ (\Cref{thm:rim-isometry}), we get $D_R(y^*(R))=d-2$, so its $2$-step arm plus tail substitutes and the test succeeds.
\end{enumerate}

\paragraph{Subcase 2: $B\subseteq[-2,2]$.}
Odd $r_+-r_-$ with $1\in B$ and $0\notin B$ leaves $(r_-,r_+)\in\{(1,2),(-1,2),(-2,1)\}$. In the third case normality forces $X\in B$ (else the gap from $-2$ to $1$ has odd length $3$), and reflecting around $u$ maps $\{Y,X,v\}$ to $\{X,v,w\}$. Up to reflection, $v,w\in B$ and $B\subseteq\{X,v,w\}$.

Replace $g(z)$ by a bit $\beta(z)\in\{0,1\}$. For each nonempty $(u,D)$, set $N_1(u,D)=N(u)\cap H_D$ and $N_2(u,D)=N(N_1(u,D))\cap H_D$. For each $z\notin N[u]$, set $\beta(z)=1$ if $z$ has a neighbor in $N_1(u,Q_z)\cup N_2(u,Q_z)$ and $0$ otherwise ($O(n^2)$ per class, $O(n^4)$ total). Run Floyd--Warshall on $(f(z),Q_z,\beta(z))$ to build tables for the unique prefix $K'=\{z\notin N[u]\colon(f(z),Q_z,\beta(z))<(p,P,1)\}$ of each nonempty $(u,P)$ ($O(n^4)$ total). On the true trial, $K'$ is clean because any major $\mu\notin N[u]$ with $Q_\mu=P$ touches $B\subseteq N_1(u,P)\cup N_2(u,P)$ and has $\beta(\mu)=1$. Every $c_r$ with $4\le|r|\le d$ lies in $K'$ because vertices of $N_1\cup N_2$ are clean within distance two of $u$, so $(Q_z=P,\beta(z)=1)$ implies clean distance at most three from $u$. Any $z\in\{Z,m\}\setminus K'$ has $Q_z=P$ and $\beta(z)=1$, and rim isometry rules out a neighbor in $N_1(u,P)$, forcing a neighbor $s\in N_2(u,P)=W\cap H$ and hence a clean $3$-step geodesic $u,a,s,z$ through $H$.

Per nonempty $(u,P)$, precompute one $3$-step walk $u,a,s,z$ ($a\in N_1, s\in N_2$) for each $z\in C(u,P)$ adjacent to $N_2(u,P)$ ($O(n|C(u,P)|)$) and the minimizing table $y^*(R)\in N_2(u,P)$ for $R\in K'$ ($O(n^2)$). Form $O(n)$ candidate negative arms: all $1$-step $u,x$ ($x\in N(u)$), all $2$-step $u,a,y$ ($y\in W^*$ via witness in $N(u)\cap H^*$), and all stored $3$-step walks for $C(u,P)$. Pair each negative arm (endpoint $w_-$, depth $k$) with (i) every stored $3$-step walk for $C(u,P)$ on the positive side via fixed-arm opposite search ($O(n^2|C(u,P)|)$ per class), and (ii) $y^*(R)$ on the positive side for every $R\in K'$, with $d'=D_R(w_-)+k-1$, $L$ the first step from $R$ toward $w_-$ through $K'$, depth-$1$ extension, and the opposite-edge test ($O(n^2)$ per class). Summing over classes gives $O(n^2\sum(|C(u,P)|+1))=O(n^4)$ total time. Unconditional soundness handles unclean $1$-step guesses. On the true class, the positive side is covered by a $3$-step walk ($m\notin K'$) or $y^*(R)$ ($m\in K'$), and the negative side is covered by a $3$-step walk ($Z\notin K'$), by $u,X$ ($Z,Y\in K'$), or by $W^*$ ($Z\in K', Y\notin K', Q_Y\neq P$, since $Y\notin K'$ gives $f(Y)\ge p$ and \eqref{eq:adj-support} applies).

\paragraph{The remaining case: $Y$ is a tie and $Z\in K'$.}
Only $Z\in K'$ and $Q_Y=P$ remain. Being a tie forces $X,Y\in A$ (\Cref{subsec:adj-order}), so $X\notin B$ and $B=\{v,w\}$.

\emph{Final Case A: $m\in A$.} Try all nonadjacent $(u,m)$ ($O(n^2)$ pairs). Set $P'=Q_m$, $H'=H_{P'}$, compute $S_{\mathrm{int}}$ as the union of interiors $\{a,s\}$ of all $3$-step paths $u,a,s,m$ through $H'$ ($O(n^2)$ by scanning edges between $N(u)\cap H'$ and $N(m)\cap H'$), and run \Cref{cor:plain-anchors} on $K_{\mathrm{mask}}=H'\cup\{u,m\}\cup(V(F)\setminus N[S_{\mathrm{int}}])$ with roots $u,m$ ($O(n^2)$ per pair, $O(n^4)$ total). On $(u,m=c_3)$, we have $P'=P$, $H'=H$, and $B=\{v,w\}\subseteq S_{\mathrm{int}}$, so every major touches $S_{\mathrm{int}}$ and $K_{\mathrm{mask}}$ is clean. Conversely, every $3$-step path $u,a,s,m$ through $H$ is a clean length-$3$ geodesic and substitutes by \Cref{thm:rim-isometry}, so $\{a,s\}$ is disjoint from and anticomplete to $C\setminus\{u,v,w,m\}$. Thus $C\subseteq K_{\mathrm{mask}}$ and \Cref{cor:plain-anchors} succeeds.

\emph{Final Case B: $m\notin A$.} Then $\dist_C(u,m)=3$ gives $Q_m\subsetneq P$, so $f(m)<p$ and $m\in K'$ (with $Z\in K'$). Try all nonadjacent $(u,Y)$ ($O(n^2)$ pairs): set $P'=Q_Y$, retrieve $H'=H_{P'}$ and $K'$ for $(u,P')$, form $\widehat{K}=K'\cup H'\cup\{u,Y\}$, and build BFS trees $\mathcal{T}_u,\mathcal{T}_Y$ in $F[\widehat{K}]$ with distances $\delta_u,\delta_Y$ ($O(n^2)$). For each $x\in I(u,Y)$, top-down tree scans flag vertices of $\widehat{K}$ whose path after the root avoids $N[x]$. Then scan every doubly flagged $q\in\widehat{K}$ for an integer $d'\ge 5$ with $\delta_u(q)=d'-1$, $\delta_Y(q)=d'$, and parent $q'$ of $q$ in $\mathcal{T}_Y$ having $\delta_u(q')\ge d'$ ($O(n^2)$ per pair, $O(n^4)$ total), expanding and verifying only the first pass in $O(n^2)$ time.

For soundness, write the induced $\mathcal{T}_u$-path to $q$ as $u_0=u,\dots,u_{d'-1}=q$ and $\mathcal{T}_Y$-path to $q'$ as $y_0=Y,\dots,y_{d'-1}=q'$. Along the suffixes to $q$ and $q'$, every $r\in\{0,\dots,d'-1\}$ satisfies $\delta_Y(u_r)\ge\delta_Y(q)-(d'-1-r)=r+1$ and $\delta_u(y_r)\ge\delta_u(q')-(d'-1-r)\ge r+1$. Any coincidence ($e=0$) or edge ($e=1$) between $u_r$ and $y_s$ gives $r+1\le s+e$ and $s+1\le r+e$, forcing $e=1$ and $r=s$: the paths are disjoint and cross edges join equal depths. Pick minimal $r$ with $u_ry_r\in E(F)$ (available via $qq'$). Since $uY\notin E(F)$, we have $r\ge 1$. By the flags on $q$ (and $q'$ being $q$'s parent), $u_1,\dots,u_r,y_1,\dots,y_r\notin N[x]$, so closing both prefixes with $u_ry_r$ and $x\in I(u,Y)$ yields an induced odd hole of length $2r+3\ge 5$.

For completeness, take $(u,Y=c_{-2})$, which gives $P'=P$ since $Y$ is a tie. Then $\widehat{K}=K'\cup H\cup\{u,Y\}$ is clean and contains $C\setminus\{X\}$ (as $v,w\in H$, while $m,Z$ and depth $\ge 4$ lie in $K'$). At $x=X$, $q=c_{d-1}$, $d'=d\ge 5$, the arcs $u,c_1,\dots,c_{d-1}$ (length $d-1$) and $Y,c_{-3},\dots,c_{-d},c_d,c_{d-1}$ (length $d$) lie in clean $\widehat{K}$, so \Cref{thm:rim-isometry} gives $\delta_u(q)=d-1$ and $\delta_Y(q)=d$. Substituting both tree paths successively yields a rim $C''$ with major set $M$ formed by $X$ and those paths, so $q$ is doubly flagged for $x=X$ and $q'$ sits at distance $d$ from $u$ on $C''$, giving $\delta_u(q')\ge d$. The test succeeds.

In all branches we designate at most two clean vertices complete to $P$ ($u$, and canonical $s\in T_Z$ in Subcase~1 when present), using only $F,M,J,E,C$ and never $J'\setminus(J\cup E)$. Every step runs in $O(n^4)$ or $\tO(n^4)$ time and space except the complement spanning-forest step of \Cref{subsec:adj-order} at exponent four. This proves \Cref{thm:adjacent-profile}.

\begin{corollary}[Adjacent profiles with a far vertex of $B$]\label{cor:adjacent-shift}
If $u=c_0\in A$ and $v=c_1\in B$ are adjacent on a rim $C$ (with $A\cap B=\varnothing$ on every rim with major set $M$, and $|E\cap J'|=1$) and $B$ contains another vertex at rim distance at least four from $u$, then the certifying search at exponent four succeeds without assuming that $B$ is normal or that every major touches $B$, and needs priority-cut designation only at $u$.
\end{corollary}
\begin{proof}
Run \Cref{thm:compact-profile} (deterministic, needing no normality, major coverage, or designation) together with \Cref{subsec:adj-order} and \Cref{subsec:adj-anchored}, neither of which uses normality of $B$ or major contact coverage by $B$ and both of which designate only $u$.
\end{proof}

%% file: tex/12-separated-and-completion.tex
\section{Separated Profiles and Completing the Recognition Algorithm}\label{sec:separated-completion}

Having resolved compact (\Cref{thm:compact-profile,cor:four-step}) and adjacent (\Cref{thm:adjacent-profile}) profiles in \Cref{sec:cuts-compact-adj}, we now treat the \emph{separated} case, where $A$ and $B$ lie at rim distance at least two (\Cref{thm:separated-profile}), and assemble Stage~4 in \Cref{thm:clean-search} (the only result here invoked by \Cref{thm:stages}) to prove \Cref{thm:main}.

\begin{theorem}[Separated profiles]\label{thm:separated-profile}
Under the hypotheses of \Cref{thm:adjacent-profile}, replace adjacency of $A$ and $B$ on $C$ by $A \neq \varnothing$ and $\dist_C(A,B) \ge 2$ (keeping $A \cap B = \varnothing$ on every rim with major set $M$, normality and major coverage of $B$ on $C$, $|E \cap J'|=1$, and deterministic designation of boundedly many clean vertices complete to $P$, chosen from $F,M,J,E,C$ without $J' \setminus (J \cup E)$). Then a randomized certifying search succeeds at exponent four.
\end{theorem}

Put $e=|E|$, $H = H_P = \{x \notin P \colon P \not\subseteq N(x)\}$ (clean as distinct parents are complete to each other), $I(u,z) = N(u) \cap N(z)$, $C(u,P') = \{z \notin N[u] \colon Q(I(u,z))=P'\}$, and $X_u = C(u,P)$. Whenever $C(u,P') \neq \varnothing$, the sets $\{u\}$, $H_{P'}$, and $C(u,P')$ are pairwise disjoint since $P' \subseteq N(u) \cap N(z)$ for every $z \in C(u,P')$ and $C(u,P') \cap N[u] = \varnothing$. For $u \in A$ and $z \in V(C)$ with $\dist_C(u,z) \ge 3$, isometry (\Cref{thm:rim-isometry}) gives $I(u,z) \subseteq M$, so $z \in X_u$ if $z \in A$ and $z \in H$ otherwise. Every rim vertex at distance at least three from $u$ therefore lies in $H \cup X_u$.

If $\diam_C(A) \le 4$, then \Cref{cor:four-step} succeeds in $\tO(n^4)$ deterministic time. Otherwise $\diam_C(A) \ge 5$. If $A = \{u,w\}$, then $\dist_C(u,w) \ge 5$; trying every nonadjacent pair $(u,w)$ and running \Cref{cor:plain-anchors} on $H_{Q(I(u,w))} \cup \{u,w\}$ takes $O(n^4)$ deterministic time and succeeds since $Q(I(u,w))=P$ and $C \setminus \{u,w\} \subseteq H_P$. Assume henceforth that $|A| \ge 3$.

The vertices of $A$ partition $C$ into \emph{gaps}, each \emph{occupied} if it meets $B$. Call $X_u$ \emph{small} if $|X_u| \le n^{1/3}$ and \emph{large} otherwise. Since $C(u,P')$ partitions $V(F) \setminus N[u]$ for each $u$, the large groups $(u,P')$ satisfy $\sum|C(u,P')| \le n^2$ and number at most $n^{5/3}$. Write $\dist_U(x,y)$ for the shortest-path length between $x,y \in V(F)$ through $U$ ($0$ if $x=y$, $+\infty$ if unreachable).

For $u \in V(F)$ and $S \subseteq V(F)$, an anticomponent of $S$ \emph{qualifies at $u$} if it meets $J'$ and contains a nonneighbor of $u$. Let $D_u(S)$ be their union. This operator is inclusion-monotone because each anticomponent of $S_1 \subseteq S_2$ lies inside one of $S_2$ inheriting both vertices. When $u \in A$ is designated and $S \subseteq M$, each anticomponent of $S$ lies in one parent of $M$ (distinct parents are complete to each other), forced to be $E$ if qualifying. Thus $D_u(S) \subseteq E$, with equality whenever $E \subseteq S \subseteq M$ (as $|E \cap J'|=1$ and $u$ has a nonneighbor in $E$ by $A \cap B = \varnothing$).

\subsection{A single occupied gap}

Suppose only one gap of $A$ is occupied, with endpoints $u,w \in A$. Normality of $B$ on odd $C$ puts a $B$-edge inside it, so $\dist_C(A,B) \ge 2$ forces gap length at least five.

\paragraph{Short occupied gap (length at most $d$).}
Here $\dist_C(u,w) \ge 5$. For each nonadjacent pair $(u,w)$, compute $P'=Q(I(u,w))$ and $H=H_{P'}$, collect via two breadth-first searches in $H$ the internal vertices $Z$ of all shortest $u$--$w$ paths through $H$, and run \Cref{cor:plain-anchors} on $K = H \cup \{u,w\} \cup (V(F) \setminus N[Z])$ with roots $u,w$ ($O(n^4)$ deterministic). On the true pair, $P'=P$ and the gap interior lies in clean $H$, so \Cref{thm:rim-isometry} makes the gap a shortest $u$--$w$ path through $H$. Hence $B \subseteq Z$, every major touches $B$ and enters $N[Z]$, and $K$ is clean. Conversely, each $z \in Z$ lies strictly inside a clean shortest $u$--$w$ path substituting into $C$ (\Cref{thm:rim-isometry}), so $z$ avoids and is nonadjacent to the complementary arc's interior. Thus $C \subseteq K$ and \Cref{cor:plain-anchors} succeeds.

\paragraph{Long occupied gap (length exceeding $d$).}
Let $g$ be the length of the complementary \emph{short arc} containing $A$, so $5 \le \diam_C(A) \le g \le d$. Label $u,w$ so $X_u$ is large if either class is. Let $q$ be a midpoint of the occupied gap breaking ties toward $u$, with arm lengths $\ell,r$ to $u,w$. Then $\ell+r=2d+1-g$ and $\ell \le r \le \ell+1$, giving $\ell \ge 3$ ($\ell+r \ge d+1 \ge 6$) and $r \le d-2$ ($\ell+r \le 2d-4$). Since $q \in H$, isometry gives $\dist_H(q,u)=\ell$ and $\dist_H(q,w)=r$.

Distances from $q$ through $H$ separate majors from the short arc $u=c_0,\dots,c_g=w$. Every $m \in M$ touches some $v \in B$ within $\max(\ell-2,r-2)=r-2$ steps of $q$ in $H$, giving $\dist_H(q,m) \le r-1$. Meanwhile, isometry gives $\dist_H(q,c_i) \ge \min(\ell+i,r+g-i)$, which is at least $r$ for $i=1$ and at least $r+1$ for $2 \le i \le g-1$ ($r \le \ell+1$, $g \ge 5$) and persists after clean geodesic replacement of the short arc (\Cref{thm:rim-isometry}).

\emph{Subcase 1: $|X_u| > n^{1/3}$.}
Call \Cref{lem:grouped-roots}(1) on all large groups $(u,P')$ ($T=C(u,P')$, $H=H_{P'}$) for $\dist_H(x,z)$ when an endpoint lies in $H \cup T$. In two batches ($\delta_r \in \{0,1\}$, fresh randomness), for each group and $q \in H \setminus N[u]$ with finite $\ell=\dist_H(u,q)$, set $r=\ell+\delta_r$, second root $q$, and mask $K = H \cup \{u\} \cup \{z \in V(F) \colon \dist_H(q,z) \ge r\}$, then run \Cref{lem:grouped-roots}(3) at exponent four. On the true trial, the separation bounds make $K$ clean and contain $C$ ($\dist_H(q,w)=r$), while rim vertices at distance at least three from $u$ lie in $H \cup (X_u \cap K)$, so \Cref{lem:grouped-roots}(3) succeeds.

\emph{Subcase 2: $|X_u|,|X_w| \le n^{1/3}$.}
Try all $O(n^2)$ nonadjacent pairs $(u,w)$ whose $P'=Q(I(u,w))$ gives small $X_u,X_w$, putting $H=H_{P'}$ and $T = X_u \cup X_w$ ($u,w \in T$, $|T| \le 2n^{1/3}$). On the true pair, $P'=P$ ($g \ge 5$), and each $a \in A$ has rim distances to $u,w$ summing to $g \ge 5$, so one is at least three and $A \subseteq T$.

Two exponent-four calls to \Cref{thm:weighted-balls}(1) across all $O(n^2)$ masks $H$ (fresh randomness on the second) prepare $\dist_H$. First, with named sets $T$ ($|T| \le 2n^{1/3}=O(\sqrt{n})$), compute $\dist_H(x,z)$ for $x \in T$ and $z \in H \cup T$ with fixed first and last steps of attaining $H$-paths. Next, form $S^*$ by taking, for each $x \in T \setminus \{u\}$ with finite $\dist_H(u,x)$, either $x$ (if $\dist_H(u,x)=1$) or the stored first step from $u$ toward $x$ through $H$, and symmetrically from $w$. Since $|S^*| \le 2|T| \le 4n^{1/3}$, we have $|T \cup S^*| \le 6n^{1/3}=O(\sqrt{n})$, and the second call gives $\dist_H$ between $T \cup S^*$ and $H \cup T \cup S^*$.

For each $(u,w)$ and $q \in H$, read $\ell=\dist_H(q,u)$ and $r=\dist_H(q,w)$, skipping unless $\ell \ge 3$ and $\ell \le r \le \ell+1$. Put $T_q = \{u,w\} \cup \{z \in T \colon \dist_H(q,z) \ge r\}$ and $G_q = F[H \cup T_q]$. Splitting shortest paths in $G_q$ at internal $T_q$-vertices computes $\dist_{G_q}(x,y)$ via dense Dijkstra on $T_q \cup \{x,y\}$ with weights $\dist_H$ in $O(|T_q|^2)=O(n^{2/3})$ time whenever $x,y \in H \cup T \cup S^*$ with at least one in $T \cup S^*$. Compute $g=\dist_{G_q}(u,w)$ and take a shortest $u$--$w$ path $P_{\mathrm{short}}$ built from stored attaining $H$-segments between terminals. Its first step $s_u$ from $u$ and last step $s_w$ before $w$ lie in $S^*$. Let $Q_u,Q_w$ be the fixed $H$-interior shortest paths from $q$ to $u,w$, with first steps $q_u,q_w \in H$ and last steps $u',w' \in H$ (in $H$ as $\ell,r \ge 3$). Require: $g \ge 5$, $g+\ell+r=2d+1 \le n$, and $\max(g,\ell,r) \le d$; $\dist_{G_q}(q,u)=\ell$ and $\dist_{G_q}(q,w)=r$; and at each junction ($q,u,w$) where paths of lengths $a,b$ meet, the $G_q$-distance from the far endpoint of the length-$a$ path to the first step on the length-$b$ path is at least $\min(a+1,d)$, and symmetrically at least $\min(b+1,d)$. The six pairs $(u,q_w),(w,q_u),(q,s_u),(w,u'),(q,s_w),(u,w')$ each pair $T \cup S^*$ with $H$, costing $O(n)$ per $q$ and $O(n^4)$ total.

For soundness, let two of the three paths be $v_0,\dots,v_a$ and $w_0,\dots,w_b$ ($v_0=w_0$), with third length $c \ge 3$ ($a+b+c=2d+1$, $a,b,c \le d$). If $v_i=w_j$ ($\eta=0$) or $v_iw_j \in E(G_q)$ ($\eta=1$) for $1 \le i \le a$ and $1 \le j \le b$, then $\dist_{G_q}(v_a,w_1) \le a-i+j+\eta-1$ and $\dist_{G_q}(w_b,v_1) \le b-j+i+\eta-1$. Summing both junction bounds gives
\begin{equation*}
  \min(a+1,d) + \min(b+1,d) \le a+b+2\eta-2 \le a+b.
\end{equation*}
Yet $a,b \le d$ and $a+b=2d+1-c \le 2d-2$ forbid $a=b=d$, making the left-hand side at least $a+b+1$, a contradiction (stronger for $\eta=0$). Since each path is shortest (hence induced) and distinct-path pairs have positive indices from their shared junction, $Q_u \cup Q_w \cup P_{\mathrm{short}}$ is an odd hole of length $2d+1 \ge 11$. On the true triple $(u,w,q)$, $G_q$ is clean and contains $C$ by the separation bounds, so $Q_u,Q_w,P_{\mathrm{short}}$ substitute successively into $C$ to form a rim $C'$ isometric in $G_q$ (\Cref{thm:rim-isometry}), where each junction distance is $\min(a+1,2d-a) \ge \min(a+1,d)$. Only on the first passing triple, three breadth-first searches in $G_q$ (between $q_u$ and $u'$, $q_w$ and $w'$, $s_u$ and $s_w$, reattaching endpoints to preserve lengths and first steps) reconstruct and verify the odd hole in $O(n^2)$ time.

\subsection{A short occupied gap with a small class}

When an occupied gap has length at most $d$ and one endpoint class $X_u$ is small, shortest $u$--$w$ paths through $H$ trap $E$ inside a neighborhood $S$, letting us order vertices by qualifying anticomponents and run weighted-ball threshold queries after deleting the gap interior.

\begin{lemma}\label{lem:small-gap}
Under the hypotheses of \Cref{thm:separated-profile}, suppose an occupied gap of $A$ with endpoints $u,w \in A$ has length $g \le d$ and $|X_u| \le n^{1/3}$. Designating $u$, a randomized certifying search succeeds at exponent four.
\end{lemma}
\begin{proof}
Try all $O(n^2)$ ordered nonadjacent pairs $(u,w)$, compute $P'=Q(I(u,w))$, $H=H_{P'}$, and $X_u=C(u,P')$, skipping if $|X_u| > n^{1/3}$. Find a shortest $u$--$w$ path $J_0$ through $H$ of length $g$, skipping unless $4 \le g < \infty$. Two breadth-first searches in $H$ collect the set $Z$ of vertices at positions $2,\dots,g-2$ on shortest $u$--$w$ paths through $H$. Set $S=N(Z)$. On the true pair, a gap vertex of $B$ gives $4 \le g \le d$ and $P'=P$ (\Cref{thm:rim-isometry}). Because the gap interior lies in $H$, the path $J_0$ has length $g$, every gap vertex of $B$ lies in $Z$, and $E \subseteq S$. For any $z \in A \setminus \{u,w\}$ and $x \in Z$ on a shortest $u$--$w$ path $Q$ through $H$, substituting $Q$ gives a rim $C'$ with $\dist_{C'}(z,x) \ge 3$ (\Cref{thm:rim-isometry}). Isometry forbids clean walks of length at most two between $z$ and $x$, so $z \notin S$ and $S \cap N(z) \subseteq M$.

\paragraph{Insertion times.}
Assign time $0$ to $H \cup \{u,w\}$, time $+\infty$ to $S \setminus (H \cup \{u,w\})$, and time $1+|D_u(S \cap N(z))|$ to every other vertex $z$. The $O(\log(n+2))$-round Bor{\r{u}}vka sketching algorithm of \Cref{lem:triple-forests} in $\overline{F}$ finds anticomponents of $S \cap N(z)$ across all $O(n^2)$ masks $S$ and $z \in V(F)$ via $(O(n^2),n,O(n^2))$ products evaluating $\sum_j S(j)A_F(z,j)\widetilde{A}_{\overline{F}}(i,j)$ at exponent $\Psi(2,1,2)=4$ (\Cref{sec:shared}), followed by an $O(n^4)$ forest scan. On the true pair with $u$ designated, vertices of time at most $e$ are clean and cover $C$. Every major $m \in M \setminus S$ lies outside $E$ ($E \subseteq S$), hence is complete to $E$, giving $E = D_u(E) \subseteq D_u(S \cap N(m))$ and time at least $e+1$. Conversely, each $z \in A \setminus \{u,w\}$ satisfies $z \notin S$, $S \cap N(z) \subseteq M$, and has a nonneighbor in $E$ ($A \cap B = \varnothing$), so designation gives $D_u(S \cap N(z)) \subsetneq E$ and time at most $e$.

\paragraph{Deleting the gap interior and threshold trigger.}
Delete $N[I(J_0)] \setminus \{u,w\}$ (where $I(J_0)$ is the interior of $J_0$), calling remaining vertices \emph{surviving}. The opposite arc survives by \Cref{thm:rim-isometry}. Put $U = H \setminus N[I(J_0)]$ and $T = (X_u \setminus N[I(J_0)]) \cup \{w\}$, so $|T| \le n^{1/3}+1$ and $\{u\},U,T$ are pairwise disjoint. For each finite time $k$ appearing in $T$ (including $0$ from $w$), form $W = W_k = U \cup \{z \in T \colon \mathrm{time}(z) \le k\}$. At $k^* = \max\{\mathrm{time}(z) \le e \colon z \in T\}$, the set $W_{k^*}$ is clean and holds the opposite arc from step $3$ onward from $u$ (rim distance at least $\min(3,g) \ge 3$, so in $H \cup X_u$, surviving, with time at most $e$).

Fix $W=W_k$ and put $D_w(q)=\dist_W(w,q)$. For $q \in W$ and $L \ge 4$, let $\tau(q,L)$ be the least $\tau \ge k$ (allowing $+\infty$) permitting an \emph{admissible walk at threshold $\tau$}: $v_0=u,\dots,v_m=q$ ($1 \le m \le L$) with first two steps (or first if $m=1$) on surviving vertices of time at most $\tau$ and later steps in $W$. Since every vertex of $W$ is surviving with time at most $k \le \tau$, shortening preserves admissibility (no non-$W$ vertex shifts past index $2$). For each $q \in W$ with finite $j=D_w(q) \ge 1$, set $i=j+g-2$. Require $i \ge 4$, $g+i+j+1 \le n$, finite $\tau = \tau(q,i+1) < \tau(q,i)$, and $D_w(a) \ge j+1$ for the penultimate vertex $a \in W$ of the attaining walk at $L=i+1$.

On a passing query, $\tau < \tau(q,i)$ forces the attaining walk $A_0=u,\dots,A_i=a,A_{i+1}=q$ to be shortest admissible at threshold $\tau$ (length $i+1$, hence induced). Let $B_0=w,\dots,B_j=q$ be a shortest $w$--$q$ path in $W$. We check the closing trigger of \Cref{lem:grouped-roots} with $P=J_0$, $b=w$, and $c=q$: $g+i+j$ is even, $i \ge 4$, $j \ge 1$, and for $s \in \{0,1,2\}$ we have $j-i+s+1=s+3-g \le 1$, so $D_w(A_s) \ge j-i+s+1$ needs only $A_s \neq w$ ($A_0=u \neq w$, and $A_s=w$ for $s \in \{1,2\}$ joined to $B$ yields an admissible walk of length $s+j < i+1$, contradicting $\tau < \tau(q,i)$). Deletion, $u \notin W$, and inducedness keep $A_1,\dots,A_{i+1}$ and $B_1,\dots,B_j$ out of $N[I(J_0)]$ unless $A_s=w$ for some $3 \le s \le i$. Then joining $A_0,\dots,A_s$ to $B$ forces $s+j \ge i+1$, whence $D_w(a) \le i-s \le j-1$, contradicting $D_w(a) \ge j+1$. The closing trigger thus returns an odd hole of length at least five.

For coverage on the true pair and $W_{k^*}$, take $q$ at depth $d$ from $u$ on the opposite arc. The true arcs give $j=d+1-g \ge 1$, $i=d-1 \ge 4$, $g+i+j+1=2d+1 \le n$, and $\tau=\tau(q,i+1) \le e$, so every admissible walk at threshold $\tau$ is clean. Isometry forbids clean $u$--$q$ walks of length at most $i=d-1$, forcing $\tau < \tau(q,i)$ and making $A$ a clean geodesic. We also have $D_w(q)=j$, and substituting $J_0,A,B$ (\Cref{thm:rim-isometry}) gives a rim $C'$ where $a=A_i$ lies at distance $j+1=d+2-g < d$ from $w$, yielding $D_w(a) \ge j+1$.

\paragraph{Query implementation and cost.}
Three neighbor-minimum scans on surviving vertices ($O(n^2)$ per pair) compute $c_1(v_1)=\mathrm{time}(v_1)$ for surviving $v_1 \in N(u)$ (else $+\infty$), $c_2(v_2)=\max(\mathrm{time}(v_2),\min_{v_1 \in N(v_2)}c_1(v_1))$, and $c(z)=\min_{v_2 \in N(z)}c_2(v_2)$ (saving witnesses $v_1,v_2$), giving the least activation time of a surviving three-step $u$--$z$ walk charging only its first two steps. Invoke \Cref{thm:weighted-balls} on the $O(n^2)$ masks $U$ with named sets $T$ ($|T| \le n^{1/3}+1=O(\sqrt{n})$) and weights $-c$ at exponent four to get $\dist_U(x,z)$ ($x \in T$, $z \in U \cup T$, with first and last steps) and $B_{-c}(q,r) = -\min\{c(z) \colon z \in U,\ \dist_U(q,z) \le r\}$ ($q \in U$, with attaining vertex and first step). Bucket $z \in U \cup \{x\}$ by $\dist_U(x,z)$ for each $x \in T$ to precompute prefix minima $M_x(r) = \min\{c(z) \colon z \in U \cup \{x\},\ \dist_U(x,z) \le r\}$ ($0 \le r \le n$) with attaining vertex and first step from $x$ ($O(n|T|)$ per pair).

For each prefix $W_k$ with active terminals $T_k = \{z \in T \colon \mathrm{time}(z) \le k\}$, compute all-pairs $\dist_W$ on $T_k$ by dense Dijkstra ($O(|T_k|^3)$) and $\dist_W(q,x) = \min_{y \in T_k}(\dist_U(q,y)+\dist_W(y,x))$ for $q \in U$ and $x \in T_k$ ($O(n|T_k|^2)$), recording first steps from $q$ (and $D_w(q)=\dist_W(q,w)$). Splitting a shortest $q$--$z$ walk in $W$ of length at most $L-3$ at its last active terminal $x \in T_k$ evaluates $\tau(q,L)$ ($L \ge 4$) in $O(|T_k|)$ time: take the minimum of $-B_{-c}(q,L-3)$ (if $q \in U$) and $\min_{x \in T_k \colon \dist_W(q,x) \le L-3} M_x(L-3-\dist_W(q,x))$, raise it to at least $k$, and also include $k$ if $q \in N(u)$ (length $1$) and $\max(k,c_2(q))$ (length $2$, since $\mathrm{time}(q) \le k$). Whenever $\tau(q,i+1) < \tau(q,i)$, no walk of length at most $3$ attains $\tau(q,i+1)$ ($i \ge 4$), so $\dist_W(q,z)=i-2 \ge 2$ and the step back $a$ from $q$ comes from the winning table ($B_{-c}$, $\dist_W(q,x)$ if $x \neq q$, or $M_q$ if $x=q$). Local work is $O(n|T|^2)$ per prefix, $O(n|T|^3)=O(n^2)$ per pair, and $O(n^4)$ total. Only on the first passing trigger, breadth-first searches reconstruct $J_0$, $B$, and a shortest $z$--$a$ path in $W$, attach $u,v_1,v_2,q$, truncate, and verify the odd hole in $O(n^2)$ time.
\end{proof}

\subsection{A short occupied gap with a large class}

When $X_u$ is large, there are at most $n^{5/3}$ groups $(u,P')$, so attaching every outside candidate $b \in H$ produces $O(n^{8/3})$ rows on which synchronous binary search locates the radius isolating $E$.

\begin{lemma}\label{lem:large-gap}
Under the hypotheses of \Cref{thm:separated-profile}, let $u,w \in A$ be the endpoints of an occupied gap of length $g \le d$ with $|X_u| > n^{1/3}$, let $v \in B$ lie inside this gap at distance $i$ from $u$, and let $b \in B$ lie outside this gap. If $\delta = \dist_C(u,b) \ge i+2$, then (designating $u$ and, when applicable, one canonically chosen clean vertex $x$ complete to $P$) a randomized certifying search succeeds at exponent four.
\end{lemma}
\begin{proof}
Designate $u$. For each of the at most $n^{5/3}$ large groups $(u,P')$ ($T=C(u,P')$, $H=H_{P'}$), form one row per $b \in H \setminus N[u]$ ($O(n^{8/3})$ rows total, including $(u,P,b)$). Let $Y_r$ be the radius-$r$ ball around $u$ in $F[H \cup \{u\}]$ ($u \in Y_0$), and put $S_r = (N(Y_r) \setminus H) \cap N(b)$ and $D_r = D_u(S_r)$, both nondecreasing in $r$.

On the true row, set $a=3$ if $\delta \ge i+3$ and $a=2$ if $\delta=i+2$, so $\delta-a \ge i$. We claim either $D_{\delta-a}=E$, or \Cref{cor:adjacent-shift} already succeeds. The gap interior lies in $H$, so $v \in Y_i \subseteq Y_{\delta-a}$ and $E \subseteq S_{\delta-a}$ ($E$ is complete to $B$ and $P$). Any clean $x \in S_{\delta-a}$ yields a clean $u$--$b$ walk $W_x$ of length at most $\delta-a+2$ through $H$ to $Y_{\delta-a}$. For $a=3$, this length is at most $\delta-1$, contradicting isometry (\Cref{thm:rim-isometry}), so $S_{\delta-3} \subseteq M$ and designation of $u$ gives $D_{\delta-3}=E$. For $a=2$ ($\delta=i+2$), isometry makes $W_x$ a clean geodesic of length $\delta$ with penultimate vertex $x$. Because $b$ lies outside the gap with $\dist_C(w,b) \ge 2$, the route via $w$ has length at least $g+2$, whereas $\dist_C(v,w) \ge 2$ gives $i \le g-2$ and $\delta=i+2 \le g \le d < g+2$. The shortest $u$--$b$ arc thus avoids $v$. Replacing it by $W_x$ (\Cref{thm:rim-isometry}) yields a rim $C'$ with major set $M$ retaining the occupied gap ($u,v,w$) and $b$. Since $x$ is clean and outside $H_P$, we have $x \in A'$ adjacent to $b \in B'$. Directing $C'$ from $x$ toward $b$ puts $u$ at negative depth $i+1 \ge 3$ ($i \ge 2$) and $v \in B'$ at distance $\dist_{C'}(x,v) = \min(2i+1,h-2i-1) \ge 4$ ($2 \le i \le d-2$ gives $2i+1 \ge 5$ and $2(d-i) \ge 4$). Choosing the first clean $x \in S_i$ in fixed physical order (from $F,M,P,u,b,i$ only) and designating $x$, \Cref{cor:adjacent-shift} succeeds on $C'$ without normality or major coverage. Otherwise $S_i \subseteq M$ and $D_{\delta-2}=E$.

\paragraph{Synchronous capped binary search.}
Assume $D_{\delta-a}=E$, and run independently for $a \in \{2,3\}$. For each row $(u,P',b)$ and $0 \le r \le n$, put $K_r = H \cup \{u\} \cup \{z \notin N[b] \colon z\text{ is nonadjacent to some vertex of }D_r\}$, and let $L(r)$ be the restricted $u$--$b$ distance from \Cref{lem:grouped-roots}(2) on $(u,P')$, $T=C(u,P')$, and row $(K_r,b)$. On the true row and true $a$, if $r \le \delta-a$, monotonicity gives $D_r \subseteq E$, so every major outside $N[b]$ lies outside $E$ and is complete to $D_r$, making $K_r$ clean and forcing $L(r) \ge \delta \ge r+a$ by isometry. Conversely, if $r \ge \delta-a$, then $D_r \supseteq E$, so $C \subseteq K_r$ ($C \setminus A \subseteq H$, while $A$ avoids $N[b]$ and has a nonneighbor in $E$) and rim vertices at distance at least three from $u$ lie in $H \cup (X_u \cap K_r)$, making the true shortest $u$--$b$ arc admissible and giving $L(r) \le \delta$. Hence $L(r) \ge r+a$ holds if and only if $r \le \delta-a$.

Initialize $[\mathrm{lo},\mathrm{hi}]=[0,n]$ on every row and run $\lceil\log_2(n+1)\rceil$ synchronous rounds unconditionally (without assuming monotonicity): test $r=\lceil(\mathrm{lo}+\mathrm{hi})/2\rceil$, setting $\mathrm{lo} \gets r$ if $L(r) \ge r+a$ and $\mathrm{hi} \gets r-1$ otherwise (keeping $r=\mathrm{lo}$ once $\mathrm{lo}=\mathrm{hi}$). Finally, run \Cref{lem:grouped-roots}(3) on $K_{r_{\mathrm{final}}}$ for $r_{\mathrm{final}}=\mathrm{lo}$. On the true row and true $a$, this lands on $r_{\mathrm{final}}=\delta-a$, where $K_{r_{\mathrm{final}}}$ is clean and covers $C$, returning a checked odd hole.

\paragraph{Cost and randomness.}
One breadth-first search per large group in $F[H \cup \{u\}]$ supplies all $Y_r$ in $O(n^{11/3})$ time. Each of the $O(\log(n+2))$ rounds draws fresh independent randomness conditional on prior rounds. In each round, multiplying the $O(n^{8/3}) \times n$ indicator matrix of current $Y_r$ by $A_F$ forms $N(Y_r)$ and $S_r$, the $O(\log(n+2))$-round Bor{\r{u}}vka algorithm of \Cref{sec:shared} in $\overline{F}$ across the $O(n^{8/3})$ sets $S_r$ computes $D_r$, and multiplying $D_r$ indicators by $A_{\overline{F}}$ forms $K_r$. Every batched product and neighbor-parity query has $O(n^{8/3})$ rows and runs at exponent $m(8/3)=361/96 < 4$ (\Cref{sec:shared}) with $\tO(n^{11/3})$ local work, while \Cref{lem:grouped-roots}(2) and~(3) run at exponent four since $\sum|T| \le n^2$.
\end{proof}

\subsection{Exhausting the gaps}

\begin{proof}[Proof of \Cref{thm:separated-profile}]
For the given pair $(J,J')$, run unconditionally all exponent-four certifying searches above: \Cref{cor:four-step}, the $|A|=2$ search, the single-occupied-gap search (all three subcases), \Cref{lem:small-gap}, \Cref{lem:large-gap}, and \Cref{cor:adjacent-shift} (part of \Cref{thm:adjacent-profile}). Every subroutine runs at exponent four and returns only checked odd holes.

Assume \Cref{cor:four-step}, the $|A|=2$ search, and the single-occupied-gap search do not apply. Then $\diam_C(A) \ge 5$, $|A| \ge 3$, and at least two gaps are occupied. Because gap lengths sum to $h=2d+1$, at most one exceeds $d$, so some occupied gap has length $g \le d$.

Take any occupied gap of length $g \le d$, indexing $C$ cyclically as $c_0,\dots,c_{h-1}$ with $u=c_0$, $w=c_g$, and outside vertices $c_{-k}=c_{h-k}$ ($1 \le k \le h-g-1$). Assume $|X_u|,|X_w| > n^{1/3}$, or \Cref{lem:small-gap} applies. Since at least two gaps are occupied and $\dist_C(A,B) \ge 2$, both an inside $c_i \in B$ ($2 \le i \le g-2$) and an outside $c_{-k} \in B$ ($2 \le k \le h-g-2$) exist. From $u$ to $c_{-k}$, the route via $w$ has length $h-k \ge g+2 > i+2$, so failing \Cref{lem:large-gap} at $u$ ($\dist_C(u,c_{-k}) < i+2$) forces $k \le i+1$. Symmetrically, failing \Cref{lem:large-gap} at $w$ forces $h-g-k \le g-i+1$ (the route via $u$ has length $g+k \ge g+2 > g-i+2$).

Adding both inequalities gives $h-2g \le 2$. Because $g \le d$ and $h=2d+1$, the difference $h-2g$ is a positive odd integer, forcing $h-2g=1$, hence $h=2g+1$ and $g=d$. Substituting back gives $i \le k \le i+1$ for every inside $i$ and outside $k$. Two distinct inside indices $i_1 < i_2$ cannot exist: otherwise $i_1+1 \le i_2 \le k \le i_1+1$ forces $i_2=i_1+1$ and unique outside index $k=i_1+1$. Taking $i_1$ minimal then makes the arc through $u$ from $c_{-(i_1+1)}$ to $c_{i_1}$ a gap of $B$ of odd length $2i_1+1 \ge 5 > 1$, contradicting normality of $B$.

Thus every occupied gap of length at most $d$ has length $d$ and holds one vertex of $B$. Fix one such gap. Its complementary arc has length $h-d=d+1$ and contains another vertex of $A$ ($|A| \ge 3$), splitting into gaps all of length at most $d$. By normality on odd $C$, the set $B$ contains a rim edge. Both endpoints lie in a single complementary gap of length at most $d$, contradicting single-vertex occupancy. Hence some search succeeds.

Finally, the designation rule inspects only $F,M,J,E,C$ (never $J' \setminus (J \cup E)$): choosing the first applicable branch in fixed canonical order requires zero designations for $\diam_C(A) \le 4$, $|A|=2$, and one occupied gap, at most one for \Cref{lem:small-gap}, and at most two ($u$ and, when $\delta=i+2$ and $S_i$ contains a clean vertex, its first clean vertex $x$ in physical order) for \Cref{lem:large-gap}.
\end{proof}

\subsection{Completing the recognition algorithm}

We now assemble Stage~4---\Cref{lem:common-major-test}, \Cref{thm:three-heavy}, \Cref{lem:priority-cuts}, and the profile searches (\Cref{thm:compact-profile,cor:four-step,thm:adjacent-profile,thm:separated-profile})---to prove Stage~4 of \Cref{thm:stages}.

\begin{theorem}[Removing the majors]\label{thm:clean-search}
Suppose neither $G$ nor $\overline{G}$ contains a jewel, a great pyramid, or an odd hole of order at most nine. Fix $F \in \{G,\overline{G}\}$. If $F$ contains an odd hole, then a randomized certifying search at exponent four returns a checked odd hole in $F$ with prescribed confidence.
\end{theorem}
\begin{proof}
Run unconditionally until the first checked odd hole is found: \Cref{lem:common-major-test}, \Cref{thm:three-heavy}, and, for each cut pair $(J,J')$ from \Cref{lem:priority-cuts}, the searches of \Cref{thm:compact-profile}, \Cref{cor:four-step}, \Cref{thm:adjacent-profile} (including \Cref{cor:adjacent-shift}), and \Cref{thm:separated-profile}. This schedule never guesses a major set, rims, or the designations below. Each subroutine runs at exponent at most four and returns only checked odd holes, while \Cref{lem:priority-cuts} outputs polylogarithmically many pairs in $\tO(n)$ time, giving exponent four overall (\Cref{sec:prelim}).

Suppose $F$ contains a rim. Excluding odd holes of order at most nine forces length $h=2d+1 \ge 11$. Fix the major set $M$ of some rim before sampling, and let $\mathcal{R}(M)$ be all rims in $F$ with major set $M$. Every rim in $\mathcal{R}(M)$ satisfies \Cref{thm:rim-isometry}. By \Cref{lem:rim-contacts} and great-pyramid exclusion, every major in $M$ has at least four contacts and no two nonadjacent majors are joined by an odd induced path through a rim in $\mathcal{R}(M)$.

If some rim in $\mathcal{R}(M)$ has a vertex complete to $M$ (including $M=\varnothing$), \Cref{lem:common-major-test} succeeds deterministically. Otherwise \Cref{lem:priority-cuts} yields with prescribed confidence a pair $(J,J')$ isolating a parent $E$ outside $P=Q(M)$ such that $A$ is nonempty on some rim in $\mathcal{R}(M)$, $A \cap B = \varnothing$ on every rim in $\mathcal{R}(M)$, $|E \cap J'|=1$, and every vertex in our bounded deterministic designation list (specified below from $F,M,J,E$ without $J' \setminus (J \cup E)$) is complete to every parent of $M$ meeting $J'$ other than $E$. Among rims in $\mathcal{R}(M)$ with $A \neq \varnothing$, choose $C$ minimizing heavy edges, breaking ties deterministically (using only $F,M,J$).

If $|A|=1$ on $C$, \Cref{thm:compact-profile} succeeds deterministically without normality on $B$ or designations. Assume therefore that $|A| \ge 2$ on $C$. Replacing any single vertex $r \in V(C)$ by a clean common neighbor of its two rim neighbors (a length-$2 \le d$ clean geodesic) yields a rim $C' \in \mathcal{R}(M)$ (\Cref{thm:rim-isometry}) retaining a vertex of $A \setminus \{r\}$, hence in the minimizing family. If any anticonnected subset of $M$ has a nonnormal profile on $C$, \Cref{thm:nonnormal-heavy} gives four consecutive vertices $l,r,s,m$ with heavy edges $lr,rs,sm$. Replacing $r$ alone changes only the two previously heavy edges $lr,rs$, so minimality preserves heaviness of both and hence of the middle edge (symmetrically for $s$). Combined with \Cref{lem:rim-contacts}(2), \Cref{thm:three-heavy} succeeds.

Otherwise every anticonnected subset of $M$---in particular $E$---has a normal profile on $C$, so $B \neq \varnothing$ and every major touches $B$ (\Cref{cor:parent-meets-all}). Since $A \cap B = \varnothing$ on every rim in $\mathcal{R}(M)$, either $A$ and $B$ contain adjacent vertices (\Cref{thm:adjacent-profile}) or $\dist_C(A,B) \ge 2$ (\Cref{thm:separated-profile}), with designations chosen deterministically from $F,M,J,E,C$ to satisfy \Cref{lem:priority-cuts}.
\end{proof}

Together with \Cref{thm:order-nine}, \Cref{thm:jewels}, and \Cref{thm:great-pyramids}, \Cref{thm:clean-search} completes all four stages of \Cref{thm:stages} at exponent four, proving \Cref{thm:main}.